\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage[margin=29mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{pdftitle={A determinantal Fano fourfold with no degeneration to a Gorenstein toric Fano variety},
 pdfauthor={OpenAI Codex (manuscript), Simon Felten (research direction and prompting)},
 pdfsubject={Fano fourfolds and toric degenerations},
 pdfkeywords={Fano fourfolds, toric degenerations, determinantal varieties, deformation theory}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\tagref}[1]{\cite[Tag~#1]{Stacks}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{targetconclusion}{Proposition}[section]
\newtheorem{mainthm}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\title{A determinantal Fano fourfold with no degeneration to a Gorenstein toric Fano variety}
\author{Manuscript by OpenAI Codex\\[2pt]
  \small\itshape Research direction and prompting by Simon Felten}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $Y\subset\PP^8$ be the fourfold cut out by the $3\times3$ minors
of a general $4\times4$ matrix of linear forms. It is a smooth
irreducible Fano fourfold of Picard rank two, Fano index one and anticanonical degree twenty,
embedded by its complete anticanonical system. We prove that no flat
proper family over a smooth connected complex curve contains both $Y$
and a normal Gorenstein toric Fano variety as fibers. The anticanonical Hilbert polynomial and the classification of
reflexive four-polytopes leave 69 possible toric fibers. The two contractions of
$Y$ onto smooth quadrics give complementary divisor classes whose
intersection numbers exclude 30 candidates. Deformation theory
excludes another 21. For each of the remaining eighteen, the limiting contraction
forces a section-ring or center obstruction incompatible with the
blowup of a smooth quadric along a smooth surface. A computational
appendix gives the finite certificates.
\end{abstract}
\setcounter{tocdepth}{2}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum\c@tocdepth>\z@
    \addpenalty\@secpenalty
    \addvspace{0.35em\@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent\z@ \rightskip\@pnumwidth
      \parfillskip-\@pnumwidth
      \leavevmode\bfseries
      \advance\leftskip\@tempdima
      \hskip-\leftskip
      #1\nobreak\hfil
      \nobreak\hb@xt@\@pnumwidth{\hss#2\kern-\p@\kern\p@}\par
    \endgroup
  \fi}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.0em}}
\makeatother
\begingroup\fontsize{10}{10.7}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
Which smooth Fano varieties can occur in a flat proper family over a
smooth connected curve with a normal Gorenstein toric Fano fiber?
We study the fourfold $Y$ obtained by intersecting the locus of $4\times4$
matrices of rank at most two in $\PP^{15}$ with a general $\PP^8$.
Exactly 69 normal Gorenstein toric Fano fourfolds have the same
anticanonical Hilbert polynomial as $Y$. We prove that none can occur
as the toric fiber of such a family containing $Y$.

\begin{definition}\label{def:normal-toric}
A \emph{normal toric degeneration} of a smooth Fano variety $Y/\C$
consists of a flat proper morphism $f\colon X\to S$ of schemes of
finite type over $\C$ and two distinct closed points $s,0\in S$.
The base $S$ is a connected smooth separated curve, $X_s\simeq Y$,
and $X_0$ is a normal Gorenstein toric Fano variety.
\end{definition}

We call such a triple $(f,s,0)$ an \emph{allowed family} for $Y$.
The definition requires neither a relative polarization nor a torus
action on the family. Only the fiber over $s$ is required to be
isomorphic to $Y$. If disconnected bases were allowed, one could put the
constant families with fibers $Y$ and $\PP^{\dim Y}$ on different
components, and every smooth Fano variety would admit such a degeneration.

Fix four-dimensional complex vector spaces $U_a$ and $U_b$, and set
$V=\Hom(U_a,U_b)$ and $B=\Gr(9,V)$. Let
$D_r\subset\PP(V)$ denote the scheme of matrices of rank at most $r$.
For $L\in B$, set
\[
 Y_L=\PP(L)\cap D_2\subset\PP(L)\simeq\PP^8,
\]
with the scheme structure defined by the restricted cubic minors.
In coordinates $x_0,\ldots,x_8$ on $\PP(L)$, the matrix at $[x]$ is
$\sum_{i=0}^8 x_i M_i$, where $M_0,\ldots,M_8$ form a basis of $L$.
Conversely, the nine coefficient matrices of a general $4\times4$ matrix
of linear forms on $\PP^8$ span such an $L$.
Let $\Omega\subset B$ be the open subset specified in
Definition~\ref{def:omega}. Proposition~\ref{prop:open} proves that it is nonempty.
For $L\in\Omega$, the linear space $\PP(L)$ avoids $D_1$ and meets the
smooth stratum $D_2\setminus D_1$ transversely. Thus every point of
the intersection $Y_L$ is represented by a matrix of rank two.

\begin{mainthm}\label{thm:main}
For every $L\in\Omega(\C)$, the variety $Y_L$ is a smooth irreducible Fano
fourfold of Picard rank two and Fano index one. Its anticanonical
divisor $-K_{Y_L}=\OO_{Y_L}(1)$ is very ample.
It admits no normal toric degeneration in the sense of
Definition~\ref{def:normal-toric}.
\end{mainthm}

\paragraph{Why this fourfold?}
A point $[\varphi]\in Y_L$ determines two planes. Since
$\varphi\colon U_a\to U_b$ has rank two, its image is a plane in $U_b$.
Its row plane is the image of the dual map
$\varphi^\vee\colon U_b^\vee\to U_a^\vee$. As $[\varphi]$ varies,
these planes define the morphisms
\[
 \begin{aligned}
 \pi_+\colon Y_L&\longrightarrow G_+=\Gr(2,U_b),
     & [\varphi]&\longmapsto\operatorname{im}\varphi,\\
 \pi_-\colon Y_L&\longrightarrow G_-=\Gr(2,U_a^\vee),
     & [\varphi]&\longmapsto\operatorname{im}\varphi^\vee .
 \end{aligned}
\]
Both Grassmannians are smooth quadric fourfolds in their Pl\"ucker
embeddings. Proposition~\ref{prop:blowup} identifies $\pi_+$ with the
blowup of $G_+$ along a smooth surface $Z_+$. An image plane outside
$Z_+$ determines a unique point of $Y_L$. Over an image plane in
$Z_+$, the matrices up to scalar form a projective line. The row-plane
map $\pi_-$ likewise identifies $Y_L$ with the blowup of $G_-$ along
a smooth surface $Z_-$.

Pulling back the hyperplane classes of the two quadrics gives divisor
classes $H_\pm=\pi_\pm^*\OO_{G_\pm}(1)$ on $Y_L$. Each has fourth
self-intersection two, the degree of its quadric, and together they
satisfy $H_++H_-=2(-K_{Y_L})$ by Proposition~\ref{prop:blowup}.

Now suppose $X_s\simeq Y_L$ in an allowed family with toric fiber $X_0$.
After a finite base change, the generic fiber also has a determinantal
presentation, so the same construction gives two hyperplane pullbacks
there (Proposition~\ref{prop:local-complete}). Their specializations
are Weil divisor classes $D_+,D_-$ on $X_0$ satisfying
$D_++D_-=2[-K_{X_0}]$ (Proposition~\ref{prop:complementary-classes}).
Thus each proposed $D_+$ determines the only possible $D_-$, and both
must satisfy the numerical bounds for a limit of a quadric hyperplane
pullback. Testing the two classes together rules out 30 of the 69
toric fourfolds with the correct anticanonical Hilbert polynomial
(Section~\ref{sec:uniform}).

\paragraph{Existence results.}
Balletti, Kasprzyk and Nill record the expectation that a smooth Fano
variety with very ample anticanonical divisor admits a $\Q$-Gorenstein
degeneration to a Gorenstein canonical toric Fano variety \cite[Section~1.2]{BKN}. Steinert asks a related
question for anticanonically polarized Gorenstein Fano varieties and
constructs such degenerations for partial flag varieties of classical
type and type $G_2$ \cite[Question~2 and Theorem~3]{Steinert}.
His definition prescribes the variety on every nonzero fiber over
$\mathbb A^1$ and requires compatible divisorial sheaves
\cite[Definition~5.2 and Remark~5.3]{Steinert}.
Definition~\ref{def:normal-toric} prescribes just one smooth fiber.
Theorem~\ref{thm:main} gives a negative answer even when the family
is allowed to vary away from its toric fiber. The very ampleness
assumption matters for the question. Without it, smooth del Pezzo
surfaces of degrees one and two already give elementary counterexamples:
joining the origin to the edges of a reflexive polygon expresses its
normalized area as a sum of at least three positive integers. For a toric del Pezzo surface $T$ this area is $(-K_T)^2=2!\operatorname{area}(P)$ in the character lattice. The
anticanonical degree is constant by the argument of
Proposition~\ref{prop:anti}, which applies in every dimension.

The closest positive result in dimension three is due to Kasprzyk,
Katzarkov, Przyjalkowski and Sakovics. For a general smooth Fano
threefold with very ample anticanonical divisor they construct an embedded
degeneration to a Gorenstein toric Fano threefold with smooth deformation
space \cite[Theorem~5.1]{KKPS}. Prince proves that every smooth Fano threefold with $b_2\ge2$ and very
ample anticanonical bundle is a smoothing of a Gorenstein toric Fano
threefold \cite[Theorem~1.1]{Prince}. In anticanonical degrees
$4,6,8,10,12$, Christophersen and Ilten determine which components of the
Hilbert scheme contain each anticanonically embedded Gorenstein toric
Fano threefold \cite[Theorem~1.1]{CIHilb}. Corti, Hacking and Petracci give
a sufficient condition for a toric Fano threefold to admit a smoothing,
in terms of admissible Minkowski decomposition data for its reflexive
polytope \cite[Theorem~1.17]{CHP}. Other constructions impose
different conditions on the special fiber. Galkin studies small toric
degenerations with ordinary double points \cite{Galkin}. Christophersen
and Ilten construct degenerations of Mukai varieties and their linear sections to unobstructed Fano Stanley--Reisner schemes \cite{CI}. Ilten, Lewis and Przyjalkowski relate
toric degenerations of rank-one Fano threefolds to weak
Landau--Ginzburg models \cite[Theorem~3.1]{ILP}.

\paragraph{The determinantal embedding.}
The rank-one locus in $\PP^{15}$ is the Segre variety
$\PP^3\times\PP^3$. Its secant variety is $D_2$, since every rank-two
matrix is a sum of two rank-one matrices \cite[Lecture~9, Example~9.2]{Harris}.
Gulliksen and Neg{\aa}rd give a free resolution of the quotient by the
submaximal minors of a generic square matrix \cite{GN}.
Bertin specializes this resolution to the $4\times4$ matrix of linear
forms and explicitly obtains a smooth fourfold of degree twenty with
$\omega_{Y_L}\simeq\OO_{Y_L}(-1)$ \cite[\S2 and \S3, Example~2]{Bertin}.
Bernardara, Bolognesi and Faenzi describe linear determinantal sections
by incidence correspondences over Grassmannians. With their parameters
$m=n=4$, $r=2$ and $c=7$, their canonical bundle formula gives
$\omega_{Y_L}=\OO_{Y_L}(-1)$
\cite[Proposition~3.3 and Lemma~3.8]{BBF}.
The same fourfold occurs for $c=7$ in Bernardara, Marcolli and Tabuada's
study of algebraic cycles on determinantal sections
\cite[Remark~1.9(a) and Theorem~1.10]{BMT}.
Kleppe and Mir\'o-Roig study the Hilbert loci defined by submaximal
minors of square matrices \cite[\S4]{KMR}. In
Proposition~\ref{prop:local-complete} we prove the local deformation
statement needed at every $L\in\Omega$.

Toric degenerations of spherical varieties are constructed in
\cite[Section~3]{AB}. Bruns, R\"omer and Wiebe embed the ambient
determinantal ring in a polynomial ring via matrix multiplication.
Its initial algebra in that presentation is a normal affine semigroup
ring \cite[Theorem~3.5(a)--(b)]{BRW}.
A general linear section introduces seven additional equations.
Passing to an initial algebra need not commute with taking their
quotient, and a linear section of the resulting toric variety need
not be toric. Our obstruction uses the two contractions of the section.

\paragraph{Laurent-polynomial mirrors.}
Coates, Corti, Galkin and Kasprzyk compute the quantum periods of
all 105 deformation families of smooth Fano threefolds \cite{CCGK}.
Kasprzyk and Przyjalkowski conjecture that every smooth Fano variety
has a toric Landau--Ginzburg model and that a Laurent-polynomial mirror
partner gives a $\Q$-Gorenstein degeneration to the toric variety
defined by the fan over the faces of its Newton polytope
\cite[Conjectures~9 and~17]{KP}.
For a generic klt Fano variety, Corti conjectures that the torus charts
of a polarized cluster variety describe its toric specializations \cite[Conjecture~18]{Corti}. A reflexive
Newton polytope satisfying the toric condition for $Y_L$ would give
a normal Gorenstein toric Fano special fiber. Theorem~\ref{thm:main}
excludes this possibility. Equality of the period series alone does
not imply the toric condition. A degeneration of $Y_L$ to a
non-Gorenstein toric Fano variety remains an open possibility:
if the anticanonical divisor is only $\Q$-Cartier, its section
polytope may have nonintegral vertices, so the reflexive classification
used below no longer applies.

Restricting the defining matrix of $Y_L$ to a general hyperplane
$\PP^7\subset\PP^8$ gives a member of the Gulliksen--Neg{\aa}rd family
of Calabi--Yau threefolds. Gross and Popescu record the Hodge numbers
$h^{1,1}=2$ and $h^{1,2}=34$ for the general determinantal threefold
\cite[Remark~6.16]{GP}. Jockers, Kumar, Lapan, Morrison and Romo give
predictions for its genus-zero Gromov--Witten invariants \cite[\S5]{JKLMR}.

For comparison, the index-one table in \cite[Appendix~A,
Table~5]{CGKS} contains no entry of Picard rank two and
anticanonical degree twenty. Its example $\mathrm{Str}_2$ is also a
blowup of a four-dimensional quadric, but has anticanonical degree
240 \cite[Section~8 and Table~5]{CGKS}. The quiver flag zero loci and
Laurent polynomials studied in \cite{Kal,KalMirror} provide further
explicit families.

\paragraph{From a family to a finite list.}
Suppose $f\colon X\to S$ satisfies Definition~\ref{def:normal-toric} with $X_s\simeq Y_L$.
The relative anticanonical bundle exists on an open subset of $S$ containing both
marks. Its Euler polynomial identifies the lattice-point counts of the
anticanonical section polytope of $X_0$ with the Hilbert polynomial of
$Y_L$ (Proposition~\ref{prop:anti}). In particular the polytope has
nine lattice points, one of them interior, and normalized volume twenty.
It therefore has at most eight vertices. Filtering the complete
four-dimensional reflexive classification gives exactly 69 polytopes
(Proposition~\ref{prop:69}). The problem becomes one of deciding which
of these 69 toric fourfolds can occur in the specified family.

\paragraph{How the exclusions fit together.}
The identification $X_s\simeq Y_L$ gives the two morphisms $\pi_\pm$
on the marked smooth fiber. Proposition~\ref{prop:local-complete} shows
that, after a finite cover of $S$, the chosen determinantal presentation
extends to a neighborhood of a point over $s$. Write $L_\eta$ for
the matrix subspace at the generic point $\eta$ of this cover.
Applying the same construction to $X_\eta\simeq Y_{L_\eta}$
gives maps $\pi_{\pm,\eta}$ and hyperplane pullbacks $H_{\pm,\eta}$.
Section~\ref{sec:adapted-models} specializes $H_{+,\eta}$ and $H_{-,\eta}$
to divisor classes $F_+$ and $F_-$ on the respective models
\[
 (W_+,F_+)\ \xrightarrow{\ h_+\ }\ X_0\
                  \xleftarrow{\ h_-\ }\ (W_-,F_-).
\]
Their pushforwards $D_\pm=(h_\pm)_*F_\pm$ satisfy
$D_++D_-=2[-K_{X_0}]$ in $\Cl(X_0)$ (Proposition~\ref{prop:complementary-classes}).
Section~\ref{sec:uniform} tests this pair of classes on the fan of
each candidate and excludes 30 targets. The successive numbers of
surviving toric fibers are
\[
 69\xrightarrow{\text{divisors}}39
 \xrightarrow{\text{dimension}}28
 \xrightarrow{\text{polygon}}22
 \xrightarrow{\text{formal}}18
 \xrightarrow{\text{contraction}}0 .
\]
The dimension step uses $h^1(T_{Y_L})-h^0(T_{Y_L})=33$, tangent
spaces at the candidate toric fibers and necessary quadratic equations.
For the last eighteen, Sections~\ref{sec:flat-centers}--\ref{sec:adapted-targets}
follow the quadric together with its center and the sections of the
opposite contraction.
Section~\ref{sec:conclusion} collects the disjoint counts. The same
six-character enumeration gives the candidate divisor classes on the
original fans of the eighteen remaining targets. For example,
v08-076 starts with six effective coefficient vectors. Here 08 counts
vertices of the anticanonical section polytope, and 076 is record 76
in that file, counting from zero.

To follow one contraction, start with $\pi_+$ in
Proposition~\ref{prop:blowup}. Section~\ref{sec:adapted-models}
constructs the model for its hyperplane pullback $H_{+,\eta}$. The
\hyperref[guide:procedure]{five-step procedure} on page~\pageref{guide:procedure}
gives the equations that every marked pair satisfies. The
\hyperref[guide:worked]{worked example} on page~\pageref{guide:worked}
follows v07-207 to the resulting singular quadric.
Section~\ref{subsec:v207} verifies that example in full.
The linked index on page~2 of \cite{CA} opens the corresponding tables.
\section{The determinantal fourfolds}\label{sec:geometry}

Let $U_\pm$ be the tautological rank-two subbundles on $G_\pm$.
Put $F_+=U_+^\vee\otimes U_a$ and $F_-=U_-^\vee\otimes U_b^\vee$.
Fix $L\in B$. For a plane $P\in G_+$, restrict the linear forms in $L^\perp$ to
$\Hom(U_a,P)\subset V$. As $P$ varies these restrictions define
\[
 \alpha_+(L)\colon L^\perp\otimes\OO_{G_+}\longrightarrow F_+.
\]
Via $\varphi\mapsto\varphi^\vee$ we can also view $V$ as $\Hom(U_b^\vee,U_a^\vee)$.
Restricting the same forms to $\Hom(U_b^\vee,P)$ for $P\in G_-$
defines $\alpha_-(L)\colon L^\perp\otimes\OO_{G_-}\to F_-$.

\begin{definition}\label{def:omega}
The set $\Omega$ consists of the $L\in B$ satisfying all three conditions:
\begin{enumerate}
\item $\PP(L)$ avoids $D_1$ and meets $D_2\setminus D_1$ transversely
in dimension four;
\item each $\alpha_\pm(L)$ has rank at least six everywhere;
\item the rank-drop scheme $Z_\pm(L)=D_6(\alpha_\pm(L))$, cut out by
the maximal minors, is a smooth surface for each sign.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:open}
$\Omega$ is a nonempty Zariski open subset of $B$.
\end{proposition}
\begin{proof}
The rank-two stratum is smooth of dimension eleven. Indeed, on a chart
where a $2\times2$ block $B_0$ is invertible, its equations are the four
entries of the complementary Schur block $E-DB_0^{-1}C$. They are
independent transverse coordinates. The rank-one locus has dimension
six. The incidence of a point of this locus and a nine-dimensional
linear subspace containing its line has dimension
\[
 6+\dim\Gr(8,15)=62<63=\dim B.
\]
The projection is proper, so its image is closed of dimension at most 62. Its complement in $B$ is the required nonempty open subset.
Bertini smoothness on the embedded rank-two stratum gives transverse
seven-hyperplane sections; see \tagref{0FD6}. The closure of the nontransverse incidence in $D_2\times B$ adds points only over $D_1$. Its proper projection is therefore closed on this open subset.
The projective dimension theorem ensures a nonempty four-dimensional
intersection. This gives a nonempty open subset $B_0$ for the first condition.

For one sign, first use the affine space of seven ordered sections of
$F_+$. This bundle is globally generated, so universal evaluation onto
the bundle of $8\times7$ matrices is a smooth surjection. The rank at
most five stratum has codimension six. Over the four-dimensional $G_+$,
its incidence has image of codimension at least two in the parameter
space; projectivity of $G_+$ makes this image closed.

On its complement the universal rank-six locus is smooth of codimension
two and closed in $G_+$ times that parameter space. Its projection is
proper. Its generic fiber is regular, being a localization of a regular
scheme, and hence smooth over the characteristic-zero function field
\tagref{0B8X}. Removing the proper images of nondominating components
and of the nonsmooth locus gives smooth fibers of dimension two.

These fibers are nonempty. Otherwise the seven sections would give a
subbundle with line-bundle quotient, forcing $c_2(F_+)=0$. With
$x=c_1(U_+^\vee)$ and $y=c_2(U_+^\vee)$ one has
\[
 c_2(F_+)=6x^2+4y,\qquad \int_{G_+}x^2c_2(F_+)=16.
\]
Here $\int x^4=2$, $\int x^2y=1$ and $\int y^2=1$: these follow from
the Pl\"ucker quadric, the plane cut out by a general section of $U_+^\vee$,
and the single plane annihilated by two independent linear forms.

Linearly independent seven-tuples form a dense open subset, so some
satisfy these rank and smoothness conditions.
Changing the basis of the seven equations preserves the rank conditions.
The map from independent seven-tuples in $V^\vee$ to $B$ sends them
to their common kernel $L$. This is the frame bundle of the
annihilator $L^\perp$ as $L$ varies, hence a smooth open morphism.
The good locus therefore descends to a nonempty open subset $B_+\subset B$. The good locus itself
is open: at a smooth surface fiber, the tangent kernel has dimension
two, equal to the difference between the dimensions of the smooth
universal rank-six locus and the parameter space. Its differential is
therefore surjective, giving smoothness of the projection there.
Properness then identifies the bad parameter set with a closed image.
Transposition gives $B_-$. Since $B$ is integral,
$B_0\cap B_+\cap B_-$ is nonempty and is precisely $\Omega$.
\end{proof}

The next two propositions also apply to a point of $\Omega$ over a field
extension of $\C$. Indeed the incidence bundles, minors and both incidence
maps commute with extension of scalars. One may check smoothness and the
codimension conditions over an algebraic closure. The line-bundle
identities and blow-up maps below are defined over the field of the
point. This is the version used at the generic point in Section~\ref{sec:family}.

\begin{proposition}\label{prop:eligible}
For every $L\in\Omega$, $Y=Y_L$ is smooth, projective and irreducible,
of dimension four, with very ample $A=-K_Y=\OO_Y(1)$. Moreover
\begin{equation}\label{eq:hilbert}
 A^4=20,\qquad
 \sum_{m\geq0}h^0(Y,mA)t^m=
 \frac{1+4t+10t^2+4t^3+t^4}{(1-t)^5}.
\end{equation}
\end{proposition}
\begin{proof}
Write $G=G_+$, $E=U_+\otimes U_a^\vee$, and
$\pi\colon M=\PP_G(E)\to G$, with $\PP(E)$ parametrizing lines.
Put $H=\OO_M(1)$. A point of $M$ is a plane $U\subset U_b$ and a line of maps
$U_a\to U$. The map $j\colon M\to\PP(V)$ forgets $U$ and is an isomorphism
over the rank-two stratum. Thus $j^{-1}(\PP(L))\simeq Y$ is the regular intersection of
seven sections of $H$ on this smooth elevenfold. Under this identification
$\pi|_Y=\pi_+$. The determinant
identities $K_G=(\det U_+)^4$ and $\det E=(\det U_+)^4$ give
\[
 K_M=\pi^*(K_G\otimes\det E^\vee)\otimes H^{-8}=H^{-8}.
\]
Adjunction gives $K_Y=H^{-1}|_Y$. Independently, the displayed closed
immersion $Y\hookrightarrow\PP(L)$ proves that $H|_Y$ is very ample.

For $1\leq j\leq7$, all direct images of $\OO_M(-jH)$ vanish by
cohomology on the $\PP^7$ fibers. The Koszul resolution therefore gives
$H^0(Y,\OO_Y)=H^0(G,\OO_G)=\C$. Hence $Y$ is connected. Distinct
components of a smooth scheme cannot meet, so $Y$ is irreducible.

Write $\mathcal F=\PP_G(U_+)=\operatorname{Flag}(1,2;U_b)$.
Its points are pairs $(\ell,U)$ with $\ell$ a line in the plane $U$.
The two projections are
\[
 p\colon\mathcal F\longrightarrow G,\quad (\ell,U)\longmapsto U,
 \qquad q\colon\mathcal F\longrightarrow\PP^3,\quad (\ell,U)\longmapsto[\ell].
\]
The fiber of $\OO_p(-1)$ is $\ell$, so
$\OO_p(1)=q^*\OO_{\PP^3}(1)$. Projective-bundle pushforward gives
$h^0(G,U_+^\vee)=4$ and consequently $h^0(M,H)=16$.
Twisting the Koszul complex by $H$ gives
\[
 0\longrightarrow L^\perp\longrightarrow H^0(M,H)
 \longrightarrow H^0(Y,A)\longrightarrow0.
\]
Thus $h^0(Y,A)=9$, and the displayed embedding is complete.

For the degree, $c(E)=(1-x+y)^4$, so
\[
 s_4(E)=35x^4-60x^2y+10y^2.
\]
The projective-bundle formula and $[Y]=H^7$ give
$A^4=35\cdot2-60\cdot1+10\cdot1=20$.
The degree-four polynomial $P(m)=\chi(Y,mA)$ has leading coefficient
$20/4!$, satisfies $P(m)=P(-m-1)$ by Serre duality, and has
$P(0)=1$, $P(1)=9$. The symmetry makes $P$ a quadratic in
$m(m+1)$. Its leading coefficient and the two values determine it:
\[
 P(m)=\frac{5m^4+10m^3+19m^2+14m+6}{6}.
\]
Kodaira vanishing, applied to $mA=K_Y+(m+1)A$, identifies $P(m)$
with $h^0(Y,mA)$ for $m\geq0$; see \cite[Theorem~4.2.1]{Lazarsfeld}.
Its first values are $1,9,45,149,381$; taking fifth finite differences
gives \eqref{eq:hilbert}.
\end{proof}

\begin{proposition}\label{prop:blowup}
For each sign, $\pi_\pm\colon Y\to G_\pm$ is the blowup of the Pl\"ucker
quadric $G_\pm$ along the smooth irreducible surface $Z_\pm=Z_\pm(L)$
of Definition~\ref{def:omega}. With $H_\pm=\pi_\pm^*\OO_{G_\pm}(1)$ one has
\begin{equation}\label{eq:intersections}
 H_++H_-=2A,\qquad
 (A^4,A^3H_\pm,A^2H_\pm^2,AH_\pm^3,H_\pm^4)
 =(20,20,16,8,2).
\end{equation}
Furthermore $\Pic(Y)=\Z H_+\oplus\Z E_+$, where $E_+$ is the
exceptional divisor. The Fano index of $Y$ is one, and
\[
 h^i(Z_\pm,\OO_{Z_\pm})=(1,0,7)\quad(i=0,1,2).
\]
\end{proposition}
\begin{proof}
Fix an image plane $U\in G_+$. The matrices with image in $U$ form the
eight-dimensional vector space $\Hom(U_a,U)$. The seven equations
of $L$ cut out a line in this space where they have rank seven, and
a two-dimensional kernel where they have rank six. Projectivizing
gives the fiber of $\pi_+$ over $U$, a point in the first case and a $\PP^1$ in the second.
Definition~\ref{def:omega} excludes lower rank and identifies the
rank-six locus as a smooth surface. Applying the same argument to
$\varphi^\vee$ describes the fibers of $\pi_-$. To identify the blowup scheme, invert a
nonzero $6\times6$ minor of $\alpha$.
The remaining column has entries $a,b$, forming a regular sequence
because its zero scheme is a smooth surface. The wedge map gives
\begin{equation}\label{eq:center-sequence}
 0\longrightarrow\OO_G^7\longrightarrow F
 \longrightarrow I_Z(4x)\longrightarrow0.
\end{equation}
Locally its nontrivial part is $(v_1,v_2)\mapsto av_2-bv_1$,
whose kernel is generated by $(a,b)$. The incidence is therefore
$\Proj_G\Sym I_Z$, up to an invertible twist. A two-element regular
sequence is of linear type: reduction modulo $a$, then induction on
degree, shows that the relations on $(a,b)$ are generated by $bs-at$.
On $s=1$ the equation reads $b=at$, and on $t=1$ it reads $a=bs$.
These are the two charts of $\Bl_ZG$. Thus $\Sym I_Z$ is its Rees
algebra and the incidence is the blowup.
The tautological bundle becomes $4H-E$, agreeing with $A$.

Pull $U_\pm$ back to $Y$ by $\pi_\pm$ and keep the same notation.
The universal matrix $U_a\otimes\OO_Y\to U_b\otimes\OO_Y(A)$ has
kernel the annihilator of $U_-$ in $U_a\otimes\OO_Y$. Its induced
rank-two isomorphism and determinant are
\[
 U_-^\vee\simeq U_+\otimes\OO_Y(A),\qquad
 \det U_-^\vee\simeq \det U_+\otimes\OO_Y(2A).
\]
Since $\det U_\pm^\vee=\OO_Y(H_\pm)$, this gives $H_++H_-=2A$.
For the two exceptional divisors this gives
$A=4H_+-E_+=4H_--E_-$ by the blowup description above.

The bundle $U$ is acyclic. On the flag variety above,
\[
 p^*\det U=q^*\OO_{\PP^3}(-1)\otimes\OO_q(-1),
\]
and $U$ is computed by the pushforward of
$\OO_p(1)\otimes p^*\det U=\OO_q(-1)$, acyclic on the $\PP^2$
fibers. By Serre duality $U^\vee(-4x)$ is also acyclic. Twisting
\eqref{eq:center-sequence} by $-4x$ gives
$H^3(I_Z)=\C^7$ and all other cohomology zero. The structure-sheaf
sequence yields the stated dimensions. Thus the smooth $Z$ is
connected and integral.

Each $H_\pm$ is the hyperplane pullback from its own quadric and has
degree zero on a line contracted by that map. In \eqref{eq:center-sequence}, the trivial rank-seven source of the
presentation gives $c_2(F_+)=[Z_+]$: the rank-one quotient
$I_Z(4x)$ has second Chern class $[Z]$, by the sequence
$I_Z(4x)\subset\OO_G(4x)$ with quotient $\OO_Z(4x)$ in codimension
two. Thus $\deg Z=\int x^2c_2(F_+)=16$ as computed above, and
the transposed calculation is identical. The blowup formula gives
$H^4=2$, $H^3E=0$, and $H^2E^2=-\deg Z=-16$.
Consequently $AH^3=8$ and $A^2H^2=16$. Expanding
$(2A-H)^4=H_-^4=2$ then gives $A^3H=20$.

For clarity, $\Pic(Q^4)=\Z[\OO(1)]$ can be seen without an additional
generality assumption: in coordinates $x_0x_5-x_1x_4+x_2x_3=0$,
the chart $x_0\ne0$ is $\mathbb A^4$ and its complement is an
irreducible hyperplane divisor. The divisor-class localization sequence
therefore gives generation by that divisor, and its degree one on a
line excludes torsion. Finally, every divisor on $Y$ pushes to a
Cartier divisor on $Q^4$;
subtracting its pullback leaves a multiple of the sole exceptional
prime. Thus $H,E$ generate $\Pic(Y)$. To test $mH+nE=0$, intersect first
with an exceptional line: $H\cdot\ell=0$ and $E\cdot\ell=-1$, so $n=0$.
Intersecting the remaining relation with $H^3$ gives $2m=0$.
Thus the Picard rank is two. For an exceptional line $\ell$,
$A\cdot\ell=(4H-E)\cdot\ell=1$. The Fano index is the largest positive
integer dividing $-K_Y$ in $\Pic(Y)$, and any such integer divides
$A\cdot\ell$. This proves the index assertion. The same argument
applies after transposition.
\end{proof}

\paragraph{The induced birational map of quadrics.}
Write $G=G_+$, $H=H_+$, $E=E_+$ and $I=I_{Z_+/G}$.
The identities $A=4H-E$ and $H_-=2A-H$ give $H_-=7H-2E$.
Thus $\pi_-\circ\pi_+^{-1}$ is given by septics vanishing to order
two along $Z_+$. Its inverse has the same description with the signs
exchanged. The base scheme is supported on $Z_+$ and is nonreduced
there: the system is free off $Z_+$ and its base ideal is contained
in $I^2$. Hern\'andez's classification of special maps assumes a smooth
base scheme \cite[Theorem~2]{Hernandez}.

The stronger assertion in \cite[Theorem~4.4.5]{HernandezThesis}
would also exclude this map. The issue occurs in the proof of
\cite[Proposition~4.4.4, Case~C]{HernandezThesis}, which uses
surjectivity of
\[
 \bigoplus_{i+j=7,\ i,j\ge0} H^0(G,I(i))\otimes H^0(G,I(j))
 \longrightarrow H^0(G,I^2(7)).
\]
Here the source is zero. Indeed, twisting \eqref{eq:center-sequence}
by $\OO_G(-1)$ gives $H^0(G,I(3))=0$, since
$U_+^\vee(-1)\simeq U_+$ has no sections and
$H^1(G,\OO_G(-1))=0$. Multiplication by a nonzero form gives
the same vanishing in smaller degrees. The target has dimension six:
$\pi_{+*}\OO_Y(-2E)=I^2$ for the blowup of the smooth center, and
\[
 H^0(G,I^2(7))=H^0(Y,H_-)=H^0(G_-,\OO_{G_-}(1)).
\]
Thus the multiplication map fails to be surjective for this center.

\begin{proposition}\label{prop:ring}
The full section ring of $A$ is the polynomial ring in the sixteen
matrix entries, modulo the cubic minors and the seven equations of
$\PP(L)$. In particular $\mu_{A,2}\colon\Sym^2 H^0(Y,A)\to H^0(Y,2A)$ is an
isomorphism between spaces of dimension $45$.
\end{proposition}
\begin{proof}
The generic determinantal ring is Cohen--Macaulay by
\cite[Theorem 3.5(c)]{BRW}. Its dimension is twelve. Its quotient by
the seven linear equations has dimension five, since its Proj is the
nonempty fourfold just constructed. At the homogeneous maximal ideal,
the dimension criterion \tagref{02JN} makes these equations a regular
sequence. This proves global exactness of their homogeneous Koszul
complex: a nonzero finite graded homology module remains nonzero at
that maximal ideal. The quotient is Cohen--Macaulay of dimension five.
Its depth at the irrelevant ideal is at least two, so the homogeneous
Cech sequence identifies it with the full section ring in every degree.
Eliminating the seven independent linear equations leaves nine variables
and only cubic defining equations. There is no quadratic relation.
\end{proof}
\section{Anticanonical polarization and the generic fiber}\label{sec:family}

\begin{proposition}\label{prop:anti}
Let $f\colon X\to S$ be a flat proper morphism over a smooth connected
complex curve as in Definition~\ref{def:normal-toric}. Fix distinct points
$s,0\in S$ with $X_s\simeq Y_L$ for some $L\in\Omega$ and with $X_0$
a normal Gorenstein toric Fano variety. After replacing $S$ by an open subset containing
both marks, there is a relatively ample line bundle
$\mathcal A=\omega_{X/S}^{-1}$ restricting to the anticanonical bundle
on every fiber. The anticanonical section polytope $P$ of $X_0$ is a
reflexive four-polytope and
\[
 \#(mP\cap M)=\chi(Y_L,mA)\qquad(m\geq0).
\]
\end{proposition}
\begin{proof}
A connected smooth curve is integral. Thus an open subset of $S$
containing $s$ and $0$ still connects the two fibers used below.
The base is Noetherian, so $f$ is of finite presentation. Properness
and flatness make the fiber dimension locally constant \tagref{0D4J}.
It is four at $s$ and hence also at $0$. The two marked fibers are
integral and pure of that dimension.
The Gorenstein locus of $f$ is open and contains both complete marked
fibers \tagref{0C08}. Remove the proper image of its closed
complement. The resulting morphism is Gorenstein. Its dualizing complex
is an invertible sheaf shifted by the locally constant relative dimension
\cite[Tags~0BV8 and 0C08]{Stacks}; remove the proper image of the components where that
dimension is not four. Both marks survive. Relative duality and base
change \cite[Tags~0E9W, 0E2Y and 0E2W]{Stacks} identify its
restrictions with the canonical dualizing complexes of the fibers.
Their canonical sheaves are the degree $-4$ terms
\tagref{0FVV}. Thus $\mathcal A$ is constructed from the original
unpolarized family. Fiberwise ampleness spreads near each mark
\tagref{0D2S}; the union of these neighborhoods retains both.

For each integer $m$, $\mathcal A^m$ is flat over the base. Proper
Euler-characteristic constancy \tagref{0B9T} on this connected open subset
gives $\chi(X_0,-mK_{X_0})=\chi(Y_L,mA)$.

Let $M$ be the character lattice of the dense torus $\mathbb{T}\subset X_0$.
Put $N=\Hom(M,\Z)$. For each ray $\rho$ of the fan of $X_0$, let $v_\rho\in N$
be its primitive generator and $D_\rho$ the corresponding prime divisor.
A logarithmic top form on $\mathbb T$ has a simple pole on every invariant
prime divisor, so $-K_{X_0}=\sum_\rho D_\rho$. Its ample Cartier polytope is
\[
 P=\{u\in M_\mathbb R:\langle u,v_\rho\rangle\geq-1
       \text{ for all }\rho\}.
\]
The toric divisor dictionary makes $P$ full dimensional with integral
vertices and normal fan the fan of $X_0$; its polar is
$P^\vee=\operatorname{conv}\{v_\rho\}\subset N_\mathbb R$, hence
$P$ is reflexive. Catalogue vertex counts refer to $P\subset M_\mathbb R$. For $m\geq0$, the character
basis gives $h^0(X_0,-mK_{X_0})=\#(mP\cap M)$
\cite[Proposition~4.3.3 and Theorem~6.1.14]{CLS}. Serre vanishing identifies this with its
Euler polynomial for large $m$. By Ehrhart polynomiality \cite[Theorem 3.8]{BR}, both sides are
polynomials in $m$. Agreement at every sufficiently large integer
makes them identical.
No degree-one generation on $X_0$ has been used.
\end{proof}

On the marked fiber $X_s\simeq Y_L$ we have the morphisms $\pi_\pm$.
To construct their counterparts on the generic fiber, we must show
that a deformation of $Y_L$ still has a determinantal presentation
near $s$, allowing the subspace of matrices to vary.

For a variety $Y$ over a field $k\supset\C$, a \emph{determinantal
presentation} here consists of a subspace $L\in\Omega(k)$ and an
isomorphism $Y\simeq Y_L=\PP(L)\cap D_2$. To regard $Y_L$ as a
subscheme of a fixed $\PP^8$, we choose a frame, that is, a linear
isomorphism $b\colon k^9\xrightarrow{\sim} L$. Let $\mathcal L$ be
the tautological rank-nine bundle on $\Omega$. Its frame bundle
$\operatorname{Fr}(\mathcal L)=\operatorname{Isom}_{\Omega}(\OO_\Omega^9,\mathcal L)$
parametrizes the pairs $(L,b)$. Pulling back the universal linear
section and using $b$ for its coordinates gives the Hilbert morphism
\[
 \Phi\colon\operatorname{Fr}(\mathcal L)\longrightarrow\operatorname{Hilb}(\PP^8),
 \qquad (L,b)\longmapsto [\PP(b)^{-1}(Y_L)].
\]
Here the universal sections form a flat family on $\Omega$:
they are relative complete intersections of the expected codimension
in the smooth incidence variety of Proposition~\ref{prop:eligible}.

\begin{proposition}\label{prop:local-complete}
For every complex point $(L,b)$ of $\operatorname{Fr}(\mathcal L)$, the morphism $\Phi$ is
smooth at $(L,b)$ and its image contains a Zariski-open neighborhood
of $\Phi(L,b)$. The Hilbert scheme is smooth of dimension $113$ at $\Phi(L,b)$.

Let $f\colon X\to S$ be as in Proposition~\ref{prop:anti} and fix a
presentation $X_s\simeq Y_L$. There is a finite surjective morphism of
smooth connected curves $\nu\colon S'\to S$ and a point $s'$ over $s$
such that, on a neighborhood of $s'$, the pullback family has a
determinantal presentation specializing to the chosen one. In
particular its generic fiber has a presentation over $\C(S')$.
\end{proposition}
\begin{proof}
First we compute the differential of $\Phi$. Write $Y=Y_L$ and use
the frame $b$ to identify $\PP(L)$ with $\PP^8$.

In the notation of Proposition~\ref{prop:eligible}, $N_{Y/M}=A^{\oplus7}$ and
\[
 H^0(T_M|_Y)=\C^{30},\qquad H^i(T_M|_Y)=0\quad(i>0).
\]
Here are the cohomological details. The relative Euler and tangent
sequences reduce this to $E\otimes H$, $\pi^*T_G$ and $\OO_Y$.
The Koszul complex and the seven acyclic negative fiber twists reduce
these to $\operatorname{End}E$, $E$ and $T_G$ on $G$.
Proposition~\ref{prop:blowup} proves that $U=U_+$ is acyclic. The trace-free summand
$\Sym^2(U^\vee)\otimes\det U$ of $\operatorname{End}U$ is computed
on the flag variety by $q^*\OO_{\PP^3}(1)\otimes\OO_q(-1)$ and is
also acyclic. Thus $h^0(\operatorname{End}E)=16$, with no higher
cohomology. On the smooth quadric $G\subset\PP^5$, the projective
Euler sequence and the normal sequence give $h^0(T_G)=15$ and no
higher cohomology: differentiating linear changes of coordinates
surjects onto the quadratic equations modulo the defining nondegenerate
form. The two restricted tangent sequences now give $16-1+15=30$.

The normal sequence yields
\[
 h^1(T_Y)-h^0(T_Y)=7\cdot9-30=33,
 \qquad H^i(T_Y)=0\ (i\geq2).
\]
The last vanishing follows directly from the same sequence and
$H^{>0}(Y,A)=0$. In particular no assumption about the automorphism
group is needed. In the complete embedding $Y\subset\PP^8$, the
restricted Euler sequence gives $h^0(T_{\PP^8}|_Y)=80$ and no higher
cohomology. Hence $H^1(N_{Y/\PP^8})=0$ and
$h^0(N_{Y/\PP^8})=80+33=113$. The usual embedded obstruction
calculation therefore makes the Hilbert scheme smooth at $[Y]$:
local lifts of this regular immersion glue with obstruction in
$H^1(N)$ and first-order choices in $H^0(N)$.

Varying the seven equations of $L$ identifies
$T_L\Omega=\Hom(L,V/L)$ with
$H^0(N_{Y/M})=(L^\perp)^\vee\otimes H^0(Y,A)$, since
$H^0(Y,A)=L^\vee$ by Proposition~\ref{prop:eligible}.
The connecting homomorphism in the normal sequence of $Y\subset M$
is its Kodaira--Spencer map and surjects onto $H^1(T_Y)$.
For $Y\subset\PP^8$, the kernel of the map
$H^0(N_{Y/\PP^8})\to H^1(T_Y)$ is the image of the projective
vector fields. Varying the frame $b$ gives exactly these directions,
as $\mathrm{GL}_9$ acts on $\PP^8$ through $\mathrm{PGL}_9$.
Thus $d\Phi_{(L,b)}$ is surjective. The frame bundle is smooth of
dimension $63+81=144$, and the target is smooth at $\Phi(L,b)$
by the preceding calculation. The differential criterion for
smoothness over $\C$ therefore gives smoothness of the morphism at
$(L,b)$. Its smooth locus is open and its restriction to that locus
is an open map \tagref{056G}.

Choose a neighborhood $U\subset S$ of $s$. After shrinking $U$, the
anticanonical bundle is relatively very ample there, and its direct
image is locally free of rank nine by vanishing and base change
(Proposition~\ref{prop:eligible}). Choose a basis extending the
coordinate basis at $s$ determined by $b$ and $X_s\simeq Y_L$.
The relative embedding then defines
$\psi\colon U\to\operatorname{Hilb}(\PP^8)$ with
$\psi(s)=\Phi(L,b)$. The projection
$U\times_{\operatorname{Hilb}(\PP^8)}\operatorname{Fr}(\mathcal L)\to U$ is smooth at
$(s,L,b)$ by base change. Its image contains an open neighborhood
of $s$, hence the generic point of the integral curve $S$.

To keep the specified presentation at $s$, take an étale slice through
$(s,L,b)$ in this fiber product \tagref{057G}. Its connected component
through that point is a smooth curve $C$ étale over $U$, so
$\C(C)/\C(S)$ is finite. Let $S'$ be the normalization of $S$ in
$\C(C)$. Normalization in a finite extension is finite for a curve
of finite type over $\C$. Thus $\nu\colon S'\to S$ is finite and
surjective, and the normal curve $S'$ is smooth. By Zariski's main
theorem $C$ is open in $S'$. At its chosen point $s'$ the map
$C\to\operatorname{Fr}(\mathcal L)$ gives precisely $(L,b)$. Over $C$ the two embedded
families agree by the defining property of the Hilbert scheme.
Surjectivity of $\nu$ also gives a point over $0$. The presentation
is needed near $s'$ and at the generic point, while the pullback
family $X\times_S S'$ is defined over both marked points.
\end{proof}

The subspace $L$ has to be allowed to vary. Indeed, the embedded
deformations of $Y_L$ fill a Hilbert neighborhood of dimension $113$,
whereas its $\operatorname{PGL}_9$-orbit has dimension at most $80$.
An isomorphism of two such fourfolds identifies their complete
anticanonical embeddings up to a projective transformation. Thus this
neighborhood contains determinantal fourfolds that are not isomorphic
to $Y_L$.

For the given family, write $K=\C(S)$, $K'=\C(S')$ and let $\eta'$
be the generic point of $S'$. The presentation just constructed gives
$X_K\times_KK'\simeq Y_{L_{\eta'}}$ for some $L_{\eta'}\in\Omega(K')$.
Using $L_{\eta'}$ in Proposition~\ref{prop:blowup} gives the two
blowup morphisms $\pi_{\pm,\eta'}$ and their smooth centers over $K'$.
\section{The 69 candidate toric fibers}\label{sec:classification}

A normal projective toric variety with an ample torus-invariant
Cartier divisor is determined by the normal fan of its section
polytope. Thus the question here is which reflexive four-polytopes
can have the Ehrhart polynomial prescribed by the marked smooth fiber.
We will use the Kreuzer--Skarke classification to answer this finite
question. The later sections decide which of the resulting varieties
can occur in a family.

\newpage
\begin{proposition}[The toric fibers with the required Hilbert polynomial]\label{prop:69}
Let $X_0$ be the toric fiber of a family as in
Proposition~\ref{prop:anti}. Its anticanonical section polytope is
lattice equivalent to one of the
69 polytopes listed in \cite[\S2]{CA}. Exactly eight have six vertices,
forty-two have seven vertices, and nineteen have eight vertices.
\end{proposition}
\begin{proof}
Write $L_P(m)=\#(mP\cap M)$. We first identify two lattice-point
counts that characterize the required polynomial. By
Propositions~\ref{prop:eligible} and~\ref{prop:anti}, its Ehrhart
series must have numerator $1+4t+10t^2+4t^3+t^4$ and denominator
$(1-t)^5$. For any reflexive four-polytope, the numerator has the
form $1+at+bt^2+at^3+t^4$ by palindromy
\cite[Lemma~3.14 and Theorem~4.6]{BR}. Comparing coefficients in
degrees one and two gives
\[
 L_P(1)=5+a,\qquad L_P(2)=15+5a+b.
\]
Consequently $L_P(1)=9$ and $L_P(2)=45$ are necessary and sufficient
within the reflexive classification. The normalized volume of such
a polytope is $h^*(1)=20$.

The origin is one of the nine lattice points and lies in the interior.
At most eight points can therefore be vertices. A four-dimensional
polytope needs at least five vertices. The vertex-count files
\texttt{v05.gz} through \texttt{v08.gz} of Kreuzer and Skarke
\cite{KS,KSdata} thus contain the entire search domain. We use their
classification in the ambient lattice, including cases in which
the vertices generate a proper sublattice. The columns of each
four-row coordinate matrix are the vertices of $P$ in the section
lattice $M$. We use the normal fan of this $P$ to recover $X_0$.

Most polytopes can be discarded as soon as we exhibit ten lattice
points in them. Start with the set $S$ of vertices and the origin.
For two distinct elements $u,v\in S$, put
$g=\gcd_i |v_i-u_i|$. The points
$u+k(v-u)/g$ for $0\leq k\leq g$ lie on their segment and are integral.
The union over all such segments eliminates $1\,034\,982$ records.
For the records still under consideration, adjoin $(u+v+w)/3$ whenever
$u,v,w$ are distinct members of $S$ and the average is integral.
Convexity puts each of these points in $P$. This eliminates another
$1\,054$ records. The third column below counts the records still
requiring a volume test or a lattice-point count.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Vertices & Catalogue records & After the ten-point test & Matching both counts\\
\midrule
5 & $1\,561$ & 141 & 0\\
6 & $24\,189$ & 532 & 8\\
7 & $177\,446$ & 762 & 42\\
8 & $834\,638$ & 363 & 19\\
\midrule
Total & $1\,037\,834$ & $1\,798$ & 69\\
\bottomrule
\end{tabular}
\end{center}

For each of the remaining $1\,798$ polytopes, take all quadruples of
vertices $v_1,\ldots,v_4$. When their determinant is nonzero, their
convex hull with the origin is a simplex of normalized volume
$|\det(v_1,\ldots,v_4)|$ contained in $P$. A value greater than
twenty therefore rules out $P$. This eliminates 67 records.

For the others we count directly. Four affinely independent vertices
determine a hyperplane. Keep it when all vertices lie on one side
and use its primitive inward normal to write its inequality. This
recovers every facet, since even a nonsimplicial three-dimensional
facet contains four affinely independent vertices. For $m=1,2$,
the vertices of $mP$ give a finite integer coordinate box. Enumerate
the coordinates successively in this box, using the facet inequalities
of $mP$. A partial assignment can be discarded if, even on maximizing
the remaining contribution over the box, some inequality fails.
Every lattice point in $mP$ therefore survives to its last coordinate,
where all the inequalities are tested exactly. The count can stop
as soon as it exceeds the required value. If it never does, exhaust
the box and compare the count with that value.

The first count differs from nine in 839 records. Of the rest, 823
have second count different from 45. This leaves
$1\,798-67-839-823=69$. The last column gives their distribution by
vertex number. For example, among the 141 five-vertex records left by the ten-point
test, 38 fail the volume bound, 90 fail the first count and the
remaining 13 fail the second. The file positions and vertex sets
are printed in \cite[\S\S2,~5]{CA}; the normal fan of each listed
polytope determines the corresponding toric fourfold.
\end{proof}

For example, \texttt{v06-000000841}, shortened to v06-841 in Section~\ref{subsec:v841}, designates record 841 (numbering
from zero) in the six-vertex file. This enumeration includes singular,
nonterminal and nonsimplicial toric varieties. It requires only the
ample Cartier anticanonical divisor constructed in
Proposition~\ref{prop:anti}.
\section{Specializing the two quadric hyperplane classes}
\label{sec:adapted-models}

Let $X\to S$ be a family as in Proposition~\ref{prop:anti}. Make
the finite base change of Proposition~\ref{prop:local-complete} and
write $\eta$ for the generic point of the new base, with residue field
$K$. The presentation $X_\eta\simeq Y_{L_\eta}$ gives the image-plane
map $\pi_{+,\eta}$ and the row-plane map $\pi_{-,\eta}$ over $K$.
Their targets are $G_{\pm,K}=G_\pm\times_{\C}\Spec K$, respectively.
We compare their hyperplane pullbacks
$H_{\pm,\eta}=\pi_{\pm,\eta}^*\OO_{G_{\pm,K}}(1)$ with divisor classes on
$X_0$. A divisor representing either class has a closure on the total
space, but that closure may fail to be Cartier along $X_0$. For each
sign we therefore modify the total space so that a positive multiple
of the closure becomes Cartier and relatively ample over $X$.

For either sign the modification is $g\colon Z\to X$, with
$W=Z_0$ and $h=g|_W$. The top map $g$ is small. Its restriction $h$
is crepant and can have exceptional divisors: such a divisor on $W$
has codimension two in $Z$.
Follow one hyperplane pullback $H_\eta$ from the generic fiber. The
two maps involving its modified central fiber have different targets:
\[
 \underbrace{X_0}_{\text{original toric fiber}}
 \ \xleftarrow{\ h\ }\
 \underbrace{W}_{\text{model for }H_\eta}
 \ \xrightarrow{\ g_0\ }\
 \underbrace{V_0}_{\text{limit of the quadric}} .
\]
This section constructs $h$ and an integral Weil class $F$ on $W$
which is relatively ample over $X_0$. We call $F$ the primitive limit
because it specializes $H_\eta$ itself. The classes for its powers
are the multiples of this one class in $\Cl(W)$, including torsion.
The map $g_0$ is constructed in Proposition~\ref{prop:nef-contraction},
when $F$ is globally nef and $2F$ is Cartier. The other hyperplane
pullback may require a different $W$. Both pushforwards live on $X_0$,
where they satisfy $D_++D_-=2[-K_{X_0}]$ in $\Cl(X_0)$. It is these
pushforwards whose rational Cartierness distinguishes the later cases.

\subsection{Normal toric fibers of small modifications}
\begin{proposition}\label{prop:small-model-fiber}
After the finite base change $S'\to S$ of Proposition~\ref{prop:local-complete},
choose the point $s'$ carrying the prescribed presentation and one
point $0'$ over $0$. Restrict to a connected open subset of $S'$ containing
$s'$ and $0'$ and excluding the other points over $0$. Denote the
fiber at $0'$ again by $X_0$. On a sufficiently small such open subset,
the total space $X$ of the pullback
is integral, terminal and Gorenstein. It is smooth away from its toric fiber $X_0$, and the pair $(X,X_0)$ is purely log
terminal. There is a projective small $\Q$-factorialization $X'\to X$.
For any projective small birational morphism $g\colon Z\to X$ with $Z$
normal, $Z$ is terminal Gorenstein and flat over the curve, and its
scheme fiber $W$ over zero is integral, normal and Gorenstein. The
map $h\colon W\to X_0$ is projective birational, toric and crepant, and
\[
 -K_W=h^*(-K_{X_0}).
\]
All noncentral fibers are unchanged. Neither $W$ nor a general $Z$
is asserted $\Q$-factorial.
\end{proposition}
\begin{proof}
First pull the family back along $\nu\colon S'\to S$ from
Proposition~\ref{prop:local-complete}. Both quadric classes now exist
over $\C(S')$. Apply Proposition~\ref{prop:anti} to this pullback. Ramification
is not presumed to preserve a previous total-space singularity claim.
Choose an affine base neighborhood containing both marks. Properness
and openness of smoothness allow removal of the other finitely many
nonsmooth fiber values. The resulting total space is Gorenstein,
hence $S_2$. At a codimension-one point outside $X_0$ it is smooth;
at a codimension-one point of $X$ lying in $X_0$ the fiber is at its
generically smooth point, so the morphism is smooth there. Thus $X$
is $R_1$ and normal. Its normal components are disjoint; flatness and
properness make each dominate the curve and meet the integral marked
fiber. There is just one component.

A normal Gorenstein toric variety is canonical: on a smooth toric
resolution its exceptional discrepancies are the integral height
minus one, hence nonnegative. It is therefore klt. The different of
the normal Cartier fiber $X_0$ is zero: at its codimension-one points,
regularity of the fiber and the nonzerodivisor quotient criterion
make $X$ regular, and residue adjunction is the ordinary one there.
Inversion of adjunction \cite[Theorem 11.17]{Kollar} makes $(X,X_0)$
plt. For an exceptional valuation centered in $X_0$ its discrepancy
in the convention of that source satisfies
\[
 a(v,X)=a(v,X,X_0)+v(X_0)>-1+v(X_0)\geq0,
\]
since $v(X_0)$ is a positive integer. Elsewhere use the smooth total
space. Thus $X$ is terminal.

BCHM \cite[Corollary 1.4.3 and Definition 3.6.6]{BCHM}, with empty
extraction set, gives the projective small $\Q$-factorialization.
Now consider any $g$ as stated. Using the same rational top form,
smallness gives the actual equality $K_Z=g^*K_X$; a difference could
only have exceptional prime support. Discrepancies agree, so $Z$
is terminal. The klt Cohen--Macaulay theorem
\cite[Theorem 11.18]{Kollar} and its Cartier canonical divisor make
it Gorenstein. Its local rings are torsion free over the base DVRs,
which proves flatness.

The fiber $W=g^*X_0$ is Cartier and Cohen--Macaulay. Smallness leaves
only the strict transform of $X_0$ as a component, with multiplicity
one at its generic point. Absence of embedded associated primes
makes $W$ reduced and integral. A small projective birational map
is an isomorphism over a locally $\Q$-factorial target locus: push
down a relatively ample Cartier divisor, make a multiple Cartier
downstairs, and pull it back. It agrees with the original multiple
at every prime divisor, so has degree zero on a contracted curve,
contradicting relative ampleness. A positive-dimensional projective
fiber contains such a curve; the remaining finite birational map
to a normal target is an isomorphism. This applies over the smooth
locus of $X$, in particular over the smooth locus of $X_0$.

The equality $K_Z+W=g^*(K_X+X_0)$ makes $(Z,W)$ plt: the exceptional
discrepancies agree and the small map extracts no divisor. At every
other fiber the total space and fiber are smooth. Thus $Z\to S$
is a plt morphism with klt total pair and zero boundary in the sense
of \cite[Definitions 2.1--2.2]{Fujino}. Lemma 2.1, implication
(1) to (4), of that source makes all fibers normal. That lemma has
no dimension or $\Q$-factoriality hypothesis; no flip-termination
theorem is used here. Adjunction now gives $K_W=h^*K_{X_0}$ as actual
canonical divisors with compatible residue forms.

\emph{Toricity of $W$.} We first identify the exceptional valuations
as monomial valuations. We then recover $W$ as a relative Proj using
the resulting character decomposition. Take
a smooth proper toric resolution $V\to X_0$. Its discrepancy divisor
is effective. Any exceptional valuation whose center on smooth $V$
has codimension $c\geq2$ has discrepancy at least $c-1>0$ over $V$:
choose local parameters for the generic center and use the order of
their top differential wedge. Adding its valuation of the effective
discrepancy divisor remains positive. A crepant exceptional valuation
over $X_0$ must therefore already be an exceptional prime on $V$,
which is torus invariant. This applies to every exceptional prime
of $h$.

Write $\mathbb{T}=\Spec\C[M]$ for the dense torus of $X_0$. The map $h$
is an isomorphism over $\mathbb{T}$. Choose an $h$-ample Cartier divisor
$D$ on $W$. Its restriction to $\mathbb{T}$ is principal because the
Laurent polynomial ring $\C[M]$ is factorial. Subtracting the divisor
of the same rational function on $W$, we may take $D|_{\mathbb{T}}=0$.

On an invariant affine chart $U_\sigma\subset X_0$, a section of
$\OO_W(kD)$ over $h^{-1}U_\sigma$ therefore restricts to a Laurent
polynomial. This supplies the regularity conditions at every prime
divisor meeting $\mathbb{T}$. Each remaining prime divisor $E$ in
the boundary of $h^{-1}U_\sigma$ is either the strict transform of a
toric boundary divisor or exceptional for $h$. In both cases its
valuation is monomial, given on characters by some $v_E\in\Hom(M,\Z)$.
Put $d_E=\operatorname{coeff}_E D$. Normality and the height-one
criterion \tagref{031T} now give, for every $k\geq0$,
\[
 \Gamma(h^{-1}U_\sigma,\OO_W(kD))=
 \bigoplus_{\substack{m\in M\\
       \langle m,v_E\rangle+kd_E\geq0\ \text{for every boundary }E}}
       \C\chi^m .
\]
Indeed the monomial valuation of a nonzero Laurent polynomial is the
minimum of the weights of its distinct monomials. These character
decompositions agree on chart overlaps inside $\operatorname{Frac}\C[M]$
and multiplication adds characters. Thus the full relative section
algebra is torus equivariant. Its relative Proj recovers $W$. Indeed
relative ampleness gives a canonical open immersion \tagref{01VJ}.
On each chart this immersion is proper since $h$ is proper and the
Proj is separated over $U_\sigma$. The section ring embeds in
$(\operatorname{Frac}\C[M])[t]$, so its Proj is integral.
The nonempty open and closed image is thus the entire Proj.
Over $\mathbb{T}$ the algebra is
$\C[M][t]$, so the action extends translation on the dense torus of the
normal variety $W$. This proves toricity of $h$. Finally $-K_W$
is nef and big because it is the birational pullback of the ample
Cartier divisor $-K_{X_0}$.
\end{proof}

\subsection{Relative ampleness for one quadric class}
\begin{proposition}\label{prop:quadric-adapted}
Fix either generic quadric class $H$. There is a projective
small model $g\colon Z\to X$ as above and a $g$-ample line bundle $N$
whose generic restriction is $mH$, for an integer $m>0$. The same
holds at the marked smooth fiber. The line bundle has an effective
divisor with no fiber component. In particular $N|W$ is effective
and $h$-ample.
\end{proposition}
\begin{proof}
On the determinantal neighborhood of the specified smooth point,
pull back a nonzero Pl\"ucker hyperplane from the chosen quadric.
Each quadric map is surjective, so this effective divisor contains
no fiber. Close its prime components in the small $\Q$-factorialization
$p\colon V\to X$ from Proposition~\ref{prop:small-model-fiber}, retaining
multiplicities. They remain horizontal. A positive multiple $D$
of this Weil divisor is Cartier and effective, with generic class
$qH$.

Choose rational $\epsilon>0$ small enough that $(V,\epsilon D)$
is klt; a log resolution of this fixed pair provides one common
choice. The morphism $p$ is birational, so its generic fiber is a
point. Hence $K_V+\epsilon D$ is big over $X$ in the precise relative
sense of \cite[Definition 3.1.1(7)]{BCHM}. The log canonical model
exists by \cite[Theorem 1.2(2)]{BCHM}. It is a normal projective
model $g\colon Z\to X$ with birational contraction $\phi\colon V\dashrightarrow Z$
and $K_Z+\epsilon D_Z$ relatively ample, by \cite[Definition~3.6.6 and Lemma~3.6.5(4)]{BCHM}.

This model is small; this is an extra argument. The birational
contraction extracts no divisor. A prime divisor $B$ on $V$ maps
to a divisor on $X$ because $p$ is small. Properness of $g$ extends
the rational map at the DVR of $B$. If $\phi$ contracted $B$, its
image in $Z$ would have codimension at least two and could not
dominate the divisor $p(B)$. Thus $\phi$ contracts no divisor
either, and $g$ is small. Proposition~\ref{prop:small-model-fiber}
now applies, including its equality $K_Z=g^*K_X$.

Subtracting this pulled-back canonical divisor shows that $D_Z$
is relatively ample as a rational divisor. It is $\Q$-Cartier:
the model initially makes the rational Weil divisor $\mathbb R$-Cartier,
and a finite rational linear system for its Cartier coefficients
has a rational solution whenever it has a real one. Clear denominators
to obtain a $g$-ample Cartier multiple $rD_Z$. Strict transform
retains effectivity and horizontal support. Put $N=\OO_Z(rD_Z)$
and $m=rq$. The small map is an isomorphism over the smooth marked
neighborhood, so it retains its specified quadric bundle. Restricting
the effective section to integral $W$ gives the final assertion.
\end{proof}

\subsection{The primitive class, including torsion}
\begin{lemma}\label{lem:reflexive-root}
Let $V$ be normal and integral, flat and proper over a DVR, with
normal integral reduced special fiber $W$. If a generic line bundle
$H$ has $H^{\otimes m}\simeq N_\eta$ for a line bundle $N$ on $V$,
there is an integral Weil class $F$ on $W$ with $mF=[N|W]$ and
\[
 h^0(W,\OO_W(kF))\geq h^0(V_\eta,kH)\quad(k\geq0).
\]
All powers here use the same integral class, rather than separate
roots that might differ by torsion.
\end{lemma}
\begin{proof}
Close the prime components of a Cartier divisor for $H$ to a Weil
divisor $E$ on $V$. The relation with $N$ extends up to a principal
divisor and a vertical divisor. The only vertical prime is $W$,
and $W=\operatorname{div}(t)$, so
$\OO_V(mE)\simeq N$ as reflexive sheaves.

For every $k$, the reflexive sheaf $\mathcal F_k=\OO_V(kE)$ is
$S_2$ and $t$ is a nonzerodivisor. At a nongeneric point of $W$
its depth is at least two, so $\mathcal F_k/t\mathcal F_k$ has
positive depth. At the generic point it has rank one. Thus this
quotient has no associated point except the generic point of $W$;
it is torsion free and injects into its double dual. At codimension-one
points of $W$, the total local ring is regular because its quotient
by $t$ is regular. It is factorial there, so $E$ is Cartier locally.
The double duals on $W$ therefore represent $kF$ for a single
integral class $F$, and $mF=[N|W]$. Reflexive extension gives these
identities everywhere. In particular, writing
$\mathcal G_k=\mathcal F_k/t\mathcal F_k$, we have
$\mathcal G_k\hookrightarrow\mathcal G_k^{\vee\vee}=\OO_W(kF)$.

The module $M_k=H^0(V,\mathcal F_k)$ is finite and torsion free over
the DVR, hence free. Localization of sections identifies its rank
with $h^0(V_\eta,kH)$: a finite affine Cech equalizer commutes with
flat localization. The multiplication-by-$t$ sequence gives
\[
 M_k/tM_k\hookrightarrow
 H^0(W,\mathcal F_k/t\mathcal F_k)
 \hookrightarrow H^0(W,\OO_W(kF)),
\]
which proves the inequalities simultaneously for this one class.
\end{proof}

Apply the specialization lemma to $H_\eta$ on the model
$g\colon Z\to X$ of Proposition~\ref{prop:quadric-adapted}. Its limiting divisor
$F$ is $\Q$-Cartier and $h$-ample, since $mF=N|W$. It has a
nonzero section. Taking a torus eigenvector gives an effective
invariant integral representative. Put $A=-K_W$. Comparing the
mixed Euler polynomials of the Cartier bundles $A$ and $N$ on the
flat family, and then dividing the intersection coefficients by
powers of $m$, gives
\begin{equation}\label{eq:adapted-intersections}
 (A^4,A^3F,A^2F^2,AF^3,F^4)=(20,20,16,8,2).
\end{equation}
This specializes Cartier multiples; it does not assume the root
is Cartier or that very ampleness specializes. Pullback of quadric
sections also gives
\begin{equation}\label{eq:quadric-section-bounds}
 h^0(W,\OO_W(kF))\geq
 \binom{k+5}{5}-\binom{k+3}{5}\quad(k\geq0),
\end{equation}
where a binomial coefficient with upper entry less than five is zero.
In particular the first two bounds are six and twenty.

\begin{proposition}\label{prop:complementary-classes}
The two quadric classes push forward to integral classes $D_+,D_-\in\Cl(X_0)$ satisfying
\[
 [D_+]+[D_-]=2[-K_{X_0}].
\]
Each is supplied by its corresponding model and divisor satisfying
\eqref{eq:adapted-intersections}--\eqref{eq:quadric-section-bounds}.
They are either both $\Q$-Cartier or both non-$\Q$-Cartier.
\end{proposition}
\begin{proof}
On the original normal DVR total space, horizontal closure of a
generic Cartier divisor defines a class in $\Cl(X)$ independent
of its rational section: the ambiguity is principal plus a multiple
of the principal fiber. At the generic and codimension-one points
of normal $X_0$, the total space is regular by the nonzerodivisor
quotient criterion. Restrict this locally invertible divisor there
and extend reflexively on $X_0$. This defines an additive integral map
$\Pic(X_\eta)\to\Cl(X_0)$ and agrees with ordinary restriction
for a line bundle on $X$.

Each small adapted model is an isomorphism at those regular points,
so the pushforward of its primitive class agrees with this map.
Apply it to the actual line-bundle identity
$H_{+,\eta}+H_{-,\eta}=2(-K_{X/S})|_\eta$ from the common presentation. The
claimed equality follows in the integral class group, including
torsion. Its right side is Cartier, which proves equivalence of
the two $\Q$-Cartier conditions. The proof never identifies the
two adapted models.
\end{proof}

\subsection{The Cartier rank of a modified fiber}
\begin{proposition}\label{prop:modified-picard}
Every modified fiber just constructed has Cartier Picard number two.
\end{proposition}
\begin{proof}
Complete the base at the toric mark. The base-changed total space
is Gorenstein, and is $R_1$ because its generic fiber is smooth and
its central fiber is generically smooth. It is normal and integral:
flatness and properness make its disjoint normal components meet the
single integral central fiber. Complete toric $W$ has $H^2(\OO_W)=0$.
Here is an explicit version of the finite toric multiplication
argument in Lemma~\ref{lem:toric-vanishing}. Choose an effective
invariant ample Cartier divisor $D=\sum d_\rho D_\rho$, a Serre
vanishing power $r$, and an integer $q>r\max_\rho d_\rho$.
Projection onto the characters in $qM$ splits $\OO_W$ from
$(\mu_q)_*\OO_W(rD)$: for those characters the inequalities
$q\langle m,v_\rho\rangle+rd_\rho\geq0$ are equivalent to
$\langle m,v_\rho\rangle\geq0$. This gives the required vanishing
even though $-K_W$ itself is only nef.

Every line bundle on $W$ lifts through each successive square-zero
thickening: its obstruction is in $H^2(\OO_W)$, by the units
sequence \tagref{0C6R}. Choose compatible lifts. Proper formal
existence \tagref{088C} algebraizes this coherent system. The
result is invertible: its completed local modules along $W$ are
free of rank one, faithful flatness descends this property, and
properness excludes a closed noninvertibility locus disjoint from
the special fiber of the local base.

Take any three central line bundles and lift them. The geometric
generic fiber is the blowup of a smooth quadric along a smooth
integral surface, so its Picard group is $\Z^2$ by the geometric
proof in Section~\ref{sec:geometry}. Their generic restrictions
satisfy a nonzero integral tensor relation. Triviality of this
relation descends from an algebraic closure to the fraction field:
its one-dimensional space of sections contains a section becoming
a nowhere-zero constant after that faithfully flat field extension.
Its divisor on the normal total space is vertical, hence a multiple
of the principal reduced fiber. It is therefore trivial on the total
space and on $W$. Every three central classes are dependent, giving
Cartier numerical rank at most two. This is a lifting argument,
not a constancy assertion across a singular fiber.

Finally $A,F$ are numerically independent: if $F=cA$, their first
mixed intersection in \eqref{eq:adapted-intersections} gives $c=1$,
contradicting $A^2F^2=16\ne20=A^4$. A positive multiple of $F$
is Cartier, so the Cartier rank is at least two as well.
\end{proof}

Section~\ref{sec:flat-centers} proves ordinary reflexive restriction and the full
scheme-center comparison. Nothing above asserts that $F$ is globally
nef, or that the quadric contraction extends across the toric mark.
The extension requires the additional nefness and Cartier-index
conditions stated there and checked in the target-specific arguments.
\section{A numerical test with both quadric classes}\label{sec:uniform}

Let $P\subset M_{\mathbb R}$ be the anticanonical section polytope of
one of the 69 targets $X_0$, and let $v_i\in N$ be its primitive inward
facet normals. In comparing fans, an \emph{old} ray or cone means
one in the fan of $X_0$. An old coefficient is the coefficient along
an invariant divisor of $X_0$; a new ray belongs to a subdivision.
The computational appendix denotes this same toric fiber by $T$.
Write $A_{X_0}=-K_{X_0}$. For an adapted model $h\colon W\to X_0$ set
$A=h^*A_{X_0}$ and $B=F-A$, where $F$ is the primitive quadric pullback.
The two pushforwards of $B$ to $X_0$ are negatives of one another,
since $D_++D_-=2A_{X_0}$. On each model \eqref{eq:adapted-intersections} gives
\begin{equation}\label{eq:uniform-required}
 A^3B=0,\quad A^2B^2=-4,\quad AB^3=0,\quad B^4=6,\qquad
 (A+tB)^4=20-24t^2+6t^4 .
\end{equation}
As $B$ is $h$-ample, $A+tB$ is ample for all sufficiently small
positive rational $t$: first make $mA+B$ ample for some $m$, then use
the nefness of $A$. The construction and these identities apply on
\emph{each} of the two models in Proposition~\ref{prop:complementary-classes}.

\subsection{Enumerating six characters without computing class groups}
Choose six distinct torus characters of $H^0(W,\OO_W(F))$ and change
the invariant representative so that the lexicographically least
character is zero. Call the six-set $U$ and write the old coefficients
of $h_*F$ as $a_i$. The normalization is integral, so it also keeps
track of torsion. Put $Q=2P\cap M$ and let $d_i$ be the normalized
three-dimensional volume of the $i$th facet in its affine lattice.
This is $A_{X_0}^3 D_i$ for the invariant divisor $D_i$, by restriction of
the ample toric polarization and the leading Ehrhart coefficient.
Projection formula gives $\sum_i d_i a_i=20$.
The other class has old representative $(2-a_i)_i$ and at least six
characters on its corresponding model. On pushing them down, they belong to
\[
 V(a)=\{q\in Q:2+\langle q,v_i\rangle\ge a_i\text{ for every }i\}.
\]
Indeed $0\in U$ implies $a_i\ge0$ and hence all old opposite
characters belong to $Q$. Every $q\in V(a)$ satisfies $q+U\subseteq Q$. In particular
$u=(q+u)-(q+0)\in Q-Q$ for each $u\in U$.

These observations give a finite enumeration using only $P$.
Enumerate five strictly lex-positive elements of $Q-Q$ in increasing
order, retaining a set $U$ containing those elements and zero when
at least six $q$ have $q+U\subseteq Q$. For each $U$ enumerate the
integer vectors
\begin{equation}\label{eq:uniform-domain}
 a_i\ge -\min_{u\in U}\langle u,v_i\rangle,\qquad
 \sum_i d_i a_i=20,\qquad |V(a)|\ge6 .
\end{equation}
The lower bounds are nonnegative and $d_i>0$, so this search ends.
Every putative family supplies such a choice in both orientations.
There can be several choices for the same divisor, and the six
characters on one model impose no assumption about their extensions
to the other model.

\subsection{What two anticanonical cuts determine}\label{subsec:two-cuts}
On an old ray the support height of $B$ is $b_i=1-a_i$. On an
additional crepant ray $w$ a surviving section gives the upper bound
\[
 \psi_B(w)\le C(w):=1+\min_{u\in U}\langle u,w\rangle .
\]
Indeed the support height of $A$ is $-1$ on the height-one boundary
of $P^\vee$. Every crepant new ray lies on this boundary by
adjunction. On an old two-cone, height one cuts out a lattice segment.
List all its unit-spaced positions $w_0,\ldots,w_n$, and define the
cap profile to be $C$ at the interior positions and $b_i,b_j$ at the
endpoints. It is concave: the minimum of affine-linear functions is
concave and the endpoint values have only been lowered. The actual
profile is concave there by relative ampleness. At positions not
selected in the fan of $W$, interpolate its support function linearly.
The bound by the cap continues to hold by concavity of the cap.

For clarity, the following formula computes the reference square for
arbitrary old coefficients. The two general high anticanonical cuts meet only orbits of codimension at most two. All cones there are simplicial, so the old Weil divisor restricts to a rationally Cartier divisor on the cut surface. On any simplicial refinement with only
old rays put $J_{ij}=A^2D_iD_j$. For distinct adjacent old rays
$i,j$, let $\alpha_{ij}$ be the normalized area of their dual face
and $n$ the lattice length just defined. Then $J_{ij}=\alpha_{ij}/n$.
All other off-diagonal entries vanish. Indeed two general high
anticanonical cuts avoid all old orbit closures of dimension at most
one. A transverse two-cone has multiplicity $n$, as seen by passing
to the sublattice generated by its two rays. The normalized area
is the degree of the orbit surface. The diagonals follow uniquely
from $\sum_j J_{ij}v_j=0$, by intersecting character principal
divisors. A compatible simplicial refinement exists by pulling the
old rays in a common order, and these intersection numbers are
independent of its choices over curves and points.

For example, suppose a height-one segment has two unit intervals.
Subtract the chord through its endpoints. A profile $(0,d,0)$ then
has squared differences $d^2+(-d)^2=2d^2$. On the transverse surface
there is one exceptional curve of self-intersection $-2$, so this
contribution is subtracted from the old square, with multiplicity
the degree of the orbit surface. The six surviving sections bound the
profile from above. We now show that the cap also has the largest sum
of squared differences, which makes the resulting square a lower bound.

Let $G$ be the cap minus the chord between the two old values. Write
$\Delta$ for unit differences and define
\begin{equation}\label{eq:uniform-square}
 s=b^{\mathsf T}Jb-
       \sum_{\{i,j\}}\alpha_{ij}\sum_{k=1}^{n}(\Delta G_k)^2 .
\end{equation}
To see that $s\le A^2B^2$, replace $G$ by the actual profile minus
the same chord, say $g$. The resulting right-hand side equals $A^2B^2$.
On the inverse image of the intersection of the two general divisors,
exceptional curves over
different strata are orthogonal, and the old pullback is orthogonal
to the exceptional part. Inserting every unit ray gives adjacent
intersection $1$ and each internal self-intersection $-2$ on the
transverse surface. This gives the displayed difference-of-squares
formula, including interpolation on rays absent from the model.
The same computation with partial subdivisions is given in
\eqref{eq:surface-energy}. Finally $0\le g\le G$ and both profiles
are concave with zero endpoints. Summation by parts yields
\[
 \sum(\Delta G)^2-\sum(\Delta g)^2
 =\sum(\Delta (G-g))^2+
 2\sum_{k=1}^{n-1}(G_k-g_k)(2g_k-g_{k-1}-g_{k+1})\ge0 .
\]
Equality forces $G=g$. The weights $\alpha_{ij}$ are positive.
Consequently $s>-4$ excludes the choice, and $s=-4$ forces the
actual support height at \emph{every} interior lattice position on
\emph{every} old two-cone. The argument used only a Cartier multiple
on $W$ and the old coefficients on $X_0$.

\subsection{Two volume bounds and the opposite class}
Assume now $s=-4$. Define two rational polytopes with the common old
inequalities $\langle x,v_i\rangle\ge-1+t b_i$. For $K_{\rm all}(t)$
add $\langle x,w\rangle\ge-1+tC(w)$ at every nonold lattice point
of $\partial P^\vee$. For $K_{\rm surf}(t)$ add those inequalities
only at interior lattice positions on old two-cones. For positive
rational $t$ sufficiently close to zero one has
\begin{equation}\label{eq:uniform-interval}
 K_{\rm all}(t)\ \subseteq\ P_{A+tB}(W)\ \subseteq\ K_{\rm surf}(t).
\end{equation}
The first inclusion follows by comparing at all the rays actually
present in $W$. For the second, equality of the profiles gives the
claimed lower inequalities even at the unselected surface positions,
by linear interpolation in the actual fan. No restrictions on the
subdivisions over curves or points enter this inclusion. For an ample
rational toric divisor, normalized polytope volume equals its top
self-intersection, by taking a Cartier multiple and the leading term
of its section count. Thus the two volume polynomials bound
\eqref{eq:uniform-required} near zero. Their coefficient vectors are
compared in increasing powers of $t$ using lexicographic order.

When $V(a)$ has exactly six members, they must all survive on the
other model. For $y=\min_{\rm lex}V(a)$ its normalized choice is
\[
 U'=V(a)-y,\qquad a'_i=2-a_i+\langle y,v_i\rangle .
\]
This orientation must also pass the surface and volume tests. This
use of complementarity is valid even when the two fans differ.

\subsection{The finite check}
\begin{proposition}\label{prop:uniform30}
The surface and volume inequalities in both orientations exclude the
following thirty original targets. Within each prefix column the
numbers are the integer suffixes of the catalogue records.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}lp{0.09\linewidth}p{0.405\linewidth}p{0.19\linewidth}@{}}
\toprule First decisive bound & v06 & v07 & v08\\\midrule
Surface & 173, 203 & 212, 227, 245, 275, 298, 318, 319, 372, 376,
411, 454, 518, 2714 & 86, 198, 299\\[3pt]
Lower volume, paired & & 142, 168, 200, 218, 307 & 105, 116, 149, 200, 273\\[3pt]
Upper volume, paired & & 3866, 5934 & \\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}

The calculation in \eqref{eq:uniform-domain} gives 5938 normalized
choices. Of their squares \eqref{eq:uniform-square}, 5796 exceed
$-4$ and 142 equal it. There are no smaller values. Each of the 142
has exactly six old opposite sections. Computing the two polynomials
and testing both orientations leaves 115 ordered choices on 39 targets.
The full lists of six-sets, coefficients, squares and volumes are given in \cite[\S5]{CA}. Appendix~\ref{app:evidence}
describes the calculation.

Here are two small checks on the mechanism. For v07-227 the lower
squares are zero 70 times and $-2$ fourteen times; for v07-2714
the corresponding counts are 73 and eleven. Both targets fail before
a four-dimensional volume is needed. For v07-3866, orientation $u22$
passes both volume bounds. Its six opposite sections force orientation
$u23$, whose upper volume is $20-24t^2-\tfrac{16}{3}t^3+12t^4$.
Subtracting the required volume gives
$t^3(-16/3+6t)<0$ for sufficiently small $t>0$. Any family would supply both classes, so the failure of
$u23$ excludes the target. The same upper volume excludes one of the
two complementary surface-equality choices for v07-5934.

For reproducibility, the boundary list is obtained by scanning the
integer box of the old normals and testing
$\min_{p\text{ vertex of }P}\langle p,w\rangle=-1$.
Each vertex of either moving polytope solves four independent
equalities, so its coordinates are affine functions of $t$. If
$R$ bounds the absolute normal coordinates and $H\ge1$ bounds the
absolute heights, every candidate vertex slack, after clearing its
determinant denominator, is $c+td$ with $c,d\in\Z$ and
$|d|\le120R^4 H$. Indeed there are four coordinates, each bounded
in its linear numerator by $4\cdot6R^3H$, and the determinant term
costs at most $24R^4H$. Consequently all slacks have constant sign
on $0<t<1/(120R^4H)$. Both polytopes contain zero in their interiors
near zero and are bounded by the old rays. Their face lattices are
constant in that interval. A fixed pulling triangulation now gives
the normalized volume as a sum of signed four-simplex determinants
of degree at most four, each with constant orientation there.

One evaluation constructs the two polynomials by exact clipping and
determinant expansion. A second enumeration reconstructs the
character choices by intersections of sets of translates, the facet
degrees by third differences of facet lattice counts, and the square
from the unit-subdivided intersection matrix with lattice areas
obtained by Pick's formula. It then verifies both polynomials at five
distinct positive rational parameters in the proved interval, using
integer-scaled inequalities and arbitrary-precision Normaliz. These
1420 normalized volumes determine the 284 polynomials. The two
lists of character sets, opposite sections, old coefficients and squares
agree entry by entry. Both calculations give the same surviving
orientations and the displayed partition.
\end{proof}
\section{Eleven exclusions by deformation dimension}\label{sec:early-dimension}

Let $X_0$ be a normal Gorenstein toric Fano fourfold with dense torus $\mathbb{T}\simeq(\mathbb G_m)^4$. Set
\[
 R=\bigoplus_{m\geq0}H^0(X_0,-mK_{X_0}),\qquad
 \delta=\dim_\C T^1(R/\C;R)_0,\qquad a=h^0(X_0,T_{X_0}).
\]
Here $T^1_0$ parametrizes graded first-order algebra deformations with
the given section degree preserved. Generators of $R$ can have degrees
greater than one. Write $d$ for the dimension of the abstract
first-order deformation space of $X_0$, $a$ for the dimension of its
infinitesimal automorphisms, and $g$ for the dimension of the projective
linear group of the embedding used below. By Proposition~\ref{prop:local-complete} and the tangent calculation below, the smooth marked fiber
lies on a unique Hilbert component of dimension $g+33$. At a proposed
toric fiber on that component the Hilbert tangent space has dimension
$g+d-a$, so $d\ge 33+a$. The graded tangent space surjects onto the
abstract one, and the torus gives $a\ge4$. Thus $\delta\ge37$ is the
first test. For a homogeneous polynomial presentation $R=S/I$,
\begin{equation}\label{eq:T1}
 T^1(R/\C;R)_0=
 \operatorname{coker}\bigl(\operatorname{Der}_\C(S,R)_0
       \longrightarrow\Hom_S(I,R)_0\bigr).
\end{equation}
Indeed first-order perturbations of generators of $I$ must respect
their syzygies modulo $I$, and changes of polynomial coordinates give
the derivation image.

\begin{lemma}\label{lem:toric-vanishing}
For $m\geq0$ and $i>0$, $H^i(X_0,-mK_{X_0})=0$.
\end{lemma}
\begin{proof}
Write $D=\sum D_\rho=-K_{X_0}$. Multiplication by $q$ on the character
lattice defines a finite toric map $F_q\colon X_0\to X_0$. For $0\leq r<q$,
the map $\chi^u\mapsto\chi^{qu}$ embeds
\[
 \OO_{X_0}(mD)\longrightarrow (F_q)_*\OO_{X_0}((qm+r)D).
\]
On each invariant chart it splits by killing exponents not divisible
by $q$ and dividing the others by $q$. The inequalities for a retained
exponent are $\langle qu,v_\rho\rangle\geq-(qm+r)$; integrality and
$r<q$ make these exactly $\langle u,v_\rho\rangle\geq-m$.
The maps are $\OO_{X_0}$-linear for the $F_q$ action and agree under
localization. For $m>0$ choose $r=0$ and $q$ large; for $m=0$ first
choose $r$ large and then $q>r$. Serre vanishing for the ample $D$
and finiteness of $F_q$ prove the result.
\end{proof}

\begin{proposition}\label{prop:tangent-bound}
If $X_0$ occurs in an allowed family containing $Y_L$, $L\in\Omega$,
then $\delta-a\geq33$, and in particular $\delta\geq37$.
\end{proposition}
\begin{proof}
On a square-zero deformation of $X_0$, the obstruction to lifting the
line bundle $-K_{X_0}$ belongs to $H^2(\OO_{X_0})$ and the ambiguity to
$H^1(\OO_{X_0})$, by the multiplicative unit sequence. Both vanish.
Ampleness survives a nilpotent thickening. Lemma~\ref{lem:toric-vanishing}
and the exact sequence for each power give free section modules with
base change. Lifting a finite homogeneous generating set and applying
Nakayama degree by degree therefore gives a flat graded deformation
of the full ring $R$. The Proj of that full ring recovers the given
deformation by clearing powers of a nonvanishing section on affine
charts. Thus the natural tangent map from $T^1_0$ to the abstract
deformation tangent space of $X_0$ is surjective. Write its target
dimension as $d$; then $d\leq\delta$.

Proposition~\ref{prop:anti} supplies a relatively ample bundle on the
actual curve retaining both marks. A sufficiently large power gives
a complete relative embedding. On an affine open subset retaining the marks,
choose a frame of its section bundle at both using the Chinese
remainder theorem, then remove the determinant's zero locus. This gives
a map to a fixed $\operatorname{Hilb}(\PP^N)$. Put $g=(N+1)^2-1$.
At $X_0$, the restricted Euler sequence and
Lemma~\ref{lem:toric-vanishing} give ambient vector fields of dimension
$g$ and vanishing first cohomology. The embedding-deformation exact
sequence consequently gives Hilbert tangent dimension $g+d-a$.
Equivalently, on this reduced variety the kernel of
$I/I^2\to\Omega_{\PP^N}|_{X_0}$ is generically zero; its dual into
$\OO_{X_0}$ vanishes, since $X_0$ is integral. The conormal sequence
therefore gives the same tangent exact sequence upon dualizing,
with $H^1(T_{\PP^N}|_{X_0})=0$ as above. It needs no regular-immersion hypothesis on $X_0$: local lifts of the
embedding differ by ambient vector fields and their gluing obstruction
is in the first ambient tangent cohomology.

At $Y_L$ the regular-immersion normal sequence, Kodaira vanishing and
$H^2(T_Y)=0$ from Proposition~\ref{prop:local-complete} make this
Hilbert scheme smooth of dimension $g+33$. The closure of the image
of the integral base lies in a component containing both marks.
The unique component through $[Y_L]$ therefore has dimension $g+33$,
so $g+d-a\geq g+33$. This gives $d-a\geq33$, hence $\delta-a\geq33$.
Differentiating the action of $\mathbb{T}$ on $X_0$ gives a linear map
\[
 \operatorname{Lie}(\mathbb{T})\longrightarrow H^0(X_0,T_{X_0}).
\]
On the open orbit $\mathbb{T}$, these vector fields are the
translation-invariant vector fields. Evaluating there at the identity
recovers the original tangent vector. The map is therefore injective,
and $a\geq\dim\mathbb{T}=4$. In v07-099, v07-122 and v07-127 the degree-zero derivation algebra has dimension six, giving $a=5$. Lemma~\ref{lem:equivariant-hull} below identifies the abstract and graded tangent dimensions, so $d=\delta$ there.
\end{proof}

\subsection{The tangent certificates}
For each of the following five targets an exact finite computation
gives the displayed dimension, strictly less than $37$:
\begin{center}
\begin{tabular}{lr}
\toprule Target & $\dim T^1_0$\\\midrule
\texttt{v06-000000151}&36\\
\texttt{v08-000000069}&35\\
\texttt{v07-000000284}&34\\
\texttt{v07-000000356}&35\\
\texttt{v08-000000185}&35\\
\bottomrule
\end{tabular}
\end{center}
The same inequality also excludes nine targets counted earlier in
Section~\ref{sec:uniform}. The dimensions for v07-212, 218, 298 and 454
are respectively $36,29,35,33$. Those for v08-086, 105, 116, 149 and 299
are $35,36,31,29,35$. Here and below an abbreviated suffix denotes the
same zero-based record number. Thus fourteen original targets admit
this short tangent argument. The disjoint count assigns nine to
Section~\ref{sec:uniform}.

Here is what these computations certify. The full section semigroup is
the lattice points of the cone over $P$. Triangulate it by its height-one
rays. Subtracting integer multiples of the rays in a containing
simplicial cone leaves a lattice point of height strictly less than
five. Thus enumerating lattice points through degree four finds a
generating set. The binomial presentation is checked by the semigroup
map, every Buchberger pair, and equality of the exact weighted Hilbert
series with the full Ehrhart series. Surjectivity and equality in
every grade identify the presentation with $R$.

In each full torus-character block, the space in \eqref{eq:T1} has
dimension at most
\begin{equation}\label{eq:rank-upper}
 c-\rank_{\mathbb F_p}(S_0)-\rank_{\mathbb F_p}(J_0),
 \qquad p=1000003,
\end{equation}
where $c$ is the number of coefficient positions, $S_0$ is a matrix
of valid syzygy constraints and $J_0$ the coordinate-derivation matrix.
Both modular ranks are lower bounds for the rational ranks; the
Jacobian image lies in the actual homomorphism space, itself contained
in $\ker S_0$. Consequently the direction of the bound is correct.
Completeness of the chosen syzygies is unnecessary for this upper
bound. Completeness of the character domain follows by enumerating all generator-to-section coefficient positions. The character tables in \cite[\S3]{CA} list the resulting
multiplicities. For example, for v06-151 at $\chi=(0,1,-1,-2)$, the
presentation by 21 binomials gives 15 coefficient positions. The
rational syzygy and derivation matrices have ranks 13 and 1, so this
block contributes $15-13-1=1$.

\subsection{Necessary quadratic equations}
\begin{proposition}\label{prop:hull-dimension}
Let $H=\C[[t_1,\ldots,t_\delta]]/J$, $J\subset(t)^2$, be a hull for
graded deformations of $R$. If an allowed family contains $Y_L$ and
$X_0$, then $\dim H\geq a+33$. If a homogeneous quadratic ideal $Q$
is contained in the maximal-ideal initial ideal of $J$, then
$\dim\C[t]/Q\geq a+33$.
\end{proposition}
\begin{proof}
A hull exists by Schlessinger's criterion
\cite[Theorem 2.11 and Lemma 3.4]{Schlessinger}. The hypotheses here
follow by gluing marked graded algebras degree by degree over an Artin
fiber product, with one arrow surjective; finite free modules glue,
and graded Nakayama gives finite algebra generation. Over the residue
field the markings fix the gluing, and \eqref{eq:T1} is finite
dimensional. These are the three hull conditions; prorepresentability
is not being claimed.

The line-bundle and section construction in the preceding proof works
inductively over every small Artin extension. It defines a map from
abstract deformations to graded deformations whose composite with
Proj is the identity. In particular its tangent map is injective.
Let $B_{X_0}$ be the completed local Hilbert ring at $[X_0]$ for the preceding
large-power embedding. The universal embedded family over the completed Hilbert scheme
gives a compatible system of graded section rings over the Artin
quotients of $B_{X_0}$. Formal smoothness of the hull lets us choose
successive lifts of their classifying maps, giving a continuous map $H\to B_{X_0}$. The tangent map has rank $d$: the Hilbert-to-abstract
map is surjective, followed by the injective section-ring map.

The cotangent image from $H$ can be completed by $g-a$ elements to
a basis of the cotangent space of $B_{X_0}$. Successive approximation
in the maximal-ideal topology gives a surjection
\[
 H[[u_1,\ldots,u_{g-a}]]\twoheadrightarrow B_{X_0}.
\]
The Hilbert component through the two marks has dimension $g+33$.
Faithful flatness of local completion \cite[Tags~00MC and 07NV]{Stacks} gives
$g+33\leq\dim B_{X_0}\leq\dim H+g-a$, proving the first assertion.

For the second, write $q=\dim\C[t]/Q$ and choose $q$ linear
parameters $\ell_1,\ldots,\ell_q$ in this standard graded ring.
The finite-dimensional ring $\C[t]/(Q,\ell_1,\ldots,\ell_q)$
surjects onto the associated graded ring of $H/(\ell_1,\ldots,\ell_q)$:
the initial ideal of $J+(\ell_1,\ldots,\ell_q)$ contains both $Q$
and the linear parameters. By Nakayama a sufficiently high power
of the maximal ideal of this local quotient vanishes. The parameter-ideal dimension
criterion gives $\dim H\leq q$ \tagref{00KQ}.
\end{proof}

Two initial operations enter the dimension bound. The lowest
maximal-ideal terms of the hull equations give forms on the tangent
cone. A monomial order on these homogeneous forms then bounds the
dimension by an ideal of leading monomials.
The six quadratic certificates use coordinates $t_i$ on the verified
tangent space. Within each certificate all leading monomials use the same graded reverse
lexicographic order on the ordered tangent variables. The selected leading monomials have pairwise disjoint
supports. If there are $r$ such monomials, their ideal has height $r$:
any coordinate prime containing it must choose at least one variable
from each support, and choosing one from each suffices. Thus the
necessary quadratic quotient has dimension at most $\delta-r=36$.
For example, v07-258 has $\delta=40$, above the coarse threshold 37.
Its four disjoint leading monomials in the table cut the upper
bound on the dimension of the deformation hull to $40-4=36$.
Any allowed family requires dimension at least $33+a\ge37$.
The indices below refer to the listed tangent bases.
\begin{center}\small
\begin{longtable}{lrp{0.58\textwidth}}
\toprule Target & $\delta$ & Selected leading monomials\\\midrule
\endfirsthead
\toprule Target & $\delta$ & Selected leading monomials\\\midrule
\endhead
\texttt{v07-000000258}&40&$t_5t_{40},t_{12}t_{39},t_7t_{38},t_{13}t_{37}$\\
\texttt{v07-000000464}&40&$t_{36}t_{39},t_{22}t_{35},t_{21}t_{34},t_{24}t_{33}$\\
\texttt{v08-000000113}&40&$t_{37}t_{38},t_8t_{35},t_{23}t_{34},t_{26}t_{33}$\\
\texttt{v08-000000135}&40&$t_{35}t_{39},t_{18}t_{36},t_{24}t_{34},t_{21}t_{33}$\\
\texttt{v07-000000122}&41&$t_{36}t_{39},t_9t_{35},t_{23}t_{34},t_{25}t_{33},t_{14}t_{22}$\\
\texttt{v07-000000127}&41&$t_{35}t_{40},t_{19}t_{37},t_{21}t_{34},t_{20}t_{33},t_{24}t_{32}$\\
\bottomrule
\end{longtable}\end{center}

Necessity, rather than the ability to solve one approximate family, is
the essential certificate condition. If $F_0$ is the equation row,
$R_0$ its syzygy matrix, and $F_1,R_1$ the universal first-order
perturbations, the certificates check
\[
 F_0R_0=0,\qquad F_0R_1+F_1R_0=0.
\]
A second-order lift would require
$F_1R_1+F_2R_0+F_0R_2=0$. Modulo $(F_0)$ its discrepancy must
vanish modulo the correction image induced by $R_0$. A Groebner basis
for that correction module is computed over the original ring before
adjoining the tangent parameters. Reduction after scalar extension
is parameter-linear; the coefficients of the normal form therefore
give necessary quadratic initial hull equations. The saved tangent
representatives are checked to form a basis. The 26 displayed rational
polynomial membership identities place the selected polynomials in
this necessary ideal, and their leading supports give the dimension
bound above. Proposition~\ref{prop:hull-dimension} excludes these six
endpoints.

The representatives, the quadratic equations and the 26 membership witnesses are given in \cite[\S3]{CA}.
\section{Six exclusions by slicing a toric chart}\label{sec:polygon}

For each of six fourfolds in Proposition~\ref{prop:69}, the fan
contains a three-dimensional cone $\sigma$ whose open chart is
$V_\sigma\times\mathbb G_m$. The singular threefold $V_\sigma$ has
no smoothing over a curve. To use this local obstruction in our
fourfold problem, we lift the coordinate of $\mathbb G_m$ to the
putative family and take a general level set. This would give a
smoothing of $V_\sigma$. The lemma proves this implication; the
table below locates the six cones and the polygons that obstruct
their smoothings.

\begin{lemma}\label{lem:artinian-product}
Suppose a three-dimensional cone of the fan of $X_0$ has affine
chart $V\times\mathbb G_m$, where $V$ is a singular affine threefold of
pure dimension with Artinian deformation hull. Then $X_0$ cannot occur as the toric fiber in Definition~\ref{def:normal-toric}.
\end{lemma}
\begin{proof}
Work over the local DVR of the toric mark with parameter $t$. The
generic fiber is smooth by properness and openness of smoothness at
the prescribed smooth fiber. By Proposition~\ref{prop:anti}, a high
anticanonical power gives a relative closed embedding and its sections
surject onto the central sections. For a sufficiently divisible such
power $n$, choose a lattice point in the relative interior of $n$ times
the edge dual to the cone. The corresponding monomial section vanishes
along precisely the invariant divisors whose rays lie outside the
cone. Its nonvanishing locus is therefore exactly the stated affine
chart. Lift the section to the DVR family. Its complement of zeros is
affine, being closed in the hyperplane complement of the relative
projective space (the section is primitive in the free module of sections).

In its coordinate ring $E$ lift the torus coordinate $u$ of
$E/tE=\OO(V)[u,u^{-1}]$ to $f$. Over the fraction field the map
$f$ from the smooth chart to the affine line is smooth over a dense
open subset of the line, by generic smoothness in characteristic zero
(components with nondense image can be avoided). Choose
$c\in\C^*$ in that open subset. The central slice by $f-c$ is $V$.
The slice ring $E/(f-c)$ is flat over the DVR: if $tx=(f-c)y$,
reduction modulo $t$ gives $y=tz$ since $u-c$ is regular; cancelling
$t$ in $E$ gives $x=(f-c)z$. Its generic fiber is nonempty by
flatness and is smooth of pure dimension three. Hence its third
relative differential Fitting ideal is the unit ideal after inverting
$t$ and contains $t^m$ for some $m$. By formal versality we can choose compatible maps from the hull to $\C[t]/(t^k)$ inducing the truncations successively. Their limit goes to the reduced ring $\C[[t]]$ and kills the maximal ideal of the Artinian hull. Each truncation is consequently trivial. In the trivial family modulo $t^{m+1}$ the quotient by the third Fitting ideal is $(\OO(V)/\operatorname{Fitt}_3\Omega_V)\otimes_\C\C[t]/(t^{m+1})$. Its first factor is nonzero at a singular point. Multiplication by $t^m$ does not annihilate this quotient, contrary to base change for Fitting ideals. See also \cite[Proposition~2.8]{Petracci} for the formal nonsmoothing criterion.
\end{proof}

For a three-dimensional cone $\sigma$ in a rank-four fan, its saturated
span $N_\sigma=N\cap\operatorname{span}_\mathbb R\sigma$ has free
quotient of rank one. Splitting that quotient identifies the open chart
with $V_\sigma\times\mathbb G_m$. By Altmann's component theorem \cite[\S8.1]{Altmann}, in the form of \cite[Theorem~3.4 and Corollary~3.5]{Petracci}, an isolated Gorenstein toric threefold from an indecomposable polygon with primitive edges has Artinian deformation hull. We apply the lemma to the following
six cones. The listed rays are in cyclic polygon order. The face column
gives the zero-based pair of vertices of the original section polytope
whose common active facets give the cone; those original coordinates
are given in \cite[\S5]{CA}.

\begin{center}\small
\begin{longtable}{lp{0.08\textwidth}p{0.58\textwidth}}
\toprule Target & Face & Cyclic height-one polygon rays\\\midrule
\endfirsthead
\toprule Target & Face & Cyclic height-one polygon rays\\\midrule
\endhead
\texttt{v06-000000171}&$(2,5)$&
$(-1,1,-1,2),\ (-1,3,-1,-1),$\newline
$(2,-1,-1,-1),\ (1,-1,-1,1)$\\[4pt]
\texttt{v07-000000236}&$(3,6)$&
$(-1,0,-1,-1),\ (-1,1,1,-1),$\newline
$(2,-1,0,-1),\ (1,-1,-1,-1)$\\[4pt]
\texttt{v07-000000238}&$(3,5)$&
$(-1,1,-1,-1),\ (-1,2,0,-1),$\newline
$(1,1,1,-1),\ (0,0,-1,-1)$\\[4pt]
\texttt{v07-000003823}&$(3,5)$&
$(-1,-1,-1,-1),\ (-1,0,-1,-1),$\newline
$(0,2,-1,-1),\ (1,0,-1,-1),\ (0,-1,-1,-1)$\\[4pt]
\texttt{v08-000000066}&$(6,7)$&
$(0,1,-1,-1),\ (0,2,-1,0),$\newline
$(2,-1,1,1),\ (1,-1,0,-1)$\\[4pt]
\texttt{v08-000000070}&$(5,7)$&
$(-1,1,-1,1),\ (-1,2,0,-1),$\newline
$(1,1,1,-1),\ (0,0,-1,2)$\\
\bottomrule
\end{longtable}\end{center}

Here are the finite checks and their geometric meaning. Reconstruct all
facets of the original polytope by exact rational linear algebra; the
common active facets expose precisely the displayed edge. Their primitive
normals are exactly the listed rays. The rays have rank three and their
differences rank two. An injective coordinate projection to a plane
checks strict cyclic convexity. Either endpoint of the exposed edge,
with sign reversed, is an integral height functional equal to one on
all these rays. Successive differences have coordinate gcd one; the
adjacent two-ray cones are regular in the saturated lattice (also
checked by the gcd of their $2\times2$ minors). The proper faces are
therefore smooth. The full three-cone has at least four extremal rays
and is singular, so its singularity is isolated and Gorenstein.

A lattice Minkowski summand of a unit-edge polygon takes either zero
or the entire primitive vector along each oriented edge, and its boundary
closes. Thus a nontrivial summand gives a nonempty proper zero-sum subset
of those vectors. For cyclically ordered vertices $r_i$ in the table,
the vectors to add are $r_{i+1}-r_i$, including $r_1-r_k$ at the
last vertex. None of the polygons has such a subset. This last
check is especially small: they have four or five edges, so replacing
a subset by its complement reduces to at most two edges. Each edge is
nonzero and no pair sums to zero. For example, the last two coordinates
are constant on the v07-3823 polygon. Its five edge vectors in the
first two coordinates are $(0,1),(1,2),(1,-2),(-1,-1),(-1,0)$. None
has its negative on this list. The polygons are indecomposable,
and Lemma~\ref{lem:artinian-product} excludes all six endpoints.

See \cite[\S3]{CA}.  The
Artinian-hull input is external; the slice argument and the displayed
finite tests explain its applicability in dimension four.
\section{Four exclusions using complete formal deformations}
\label{sec:early-formal}

Four cases remain for formal deformation theory. At v07-4075 the
smooth Hilbert dimension is too large. At v08-114 and v07-099
quadratic relations keep the multiplication rank below 45. At
v07-4073 an intermediate ring transfers the dimension obstruction
from v07-4075.

Consider the section ring
$R=\bigoplus_{m\geq0}H^0(X_0,-mK_{X_0})$ from
Section~\ref{sec:early-dimension}. A monomial section of $R$ has
both an anticanonical degree $m$ and a character of the dense torus.
A graded deformation preserves $m$. Its first-order terms may change
the character. For example, write a perturbed equation as $g+u h$,
where $g$ and $h$ have the same section degree and are torus
eigenvectors of characters $\alpha$ and $\beta$. The tangent map
$g\mapsto h$ has character $\beta-\alpha$. To make the whole equation
homogeneous for the torus action, the parameter $u$ must have
character $\alpha-\beta$. Along a one-parameter subgroup, if $g$ has
weight zero and $h$ weight one, then $u$ has weight $-1$.

We use this sign to determine which terms a formal deformation can
contain. If every parameter has nonpositive weight, no power series
in the parameters can supply a coefficient of positive weight.
Lemma~\ref{lem:protected-quadrics} applies this observation to a
quadric relation. For the action of coordinate substitutions on a
presentation, compare \eqref{eq:coefficient-character}.

\subsection{An equivariant hull for arbitrary families}
\begin{lemma}\label{lem:equivariant-hull}
Let $X_0$ be a normal Gorenstein toric Fano variety and $R$ its full
anticanonical section ring. Abstract deformations of $X_0$ and graded
deformations of $R$ have naturally isomorphic functors of marked
isomorphism classes on local Artin $\C$-algebras. They admit a
torus-equivariant hull $H$ carrying a miniversal formal deformation. For a
sufficiently high anticanonical embedding, its completed Hilbert ring is
\[
 B_{X_0}\simeq H[[z_1,\ldots,z_{g-a}]],\qquad
 a=h^0(X_0,T_{X_0}),\quad g=(N+1)^2-1.
\]
Moreover $a=\dim\operatorname{Der}_{\C}(R)_0-1$.
\end{lemma}
\begin{proof}
The vanishing in Lemma~\ref{lem:toric-vanishing} uniquely lifts the
isomorphism class of $-K_{X_0}$ over every small Artin extension, and makes
all its section modules free with base change. This constructs the
graded deformation. Conversely, for a graded deformation $R_A$, lift
a finite generating set; graded Nakayama gives finite generation.
The standard Proj charts are degree-zero direct summands of homogeneous
localizations, hence are $A$-flat. A divisible Veronese makes their
Proj projective. Its degree-one twist is invertible even if $R$ is
not generated in degree one: choose nonvanishing central sections
$g,f$ of sufficiently large consecutive degrees. On $D_+(fg)$ the
quotient $f/g$ is a degree-one unit. Lift these sections to $R_A$;
the corresponding open subsets still cover the nilpotent thickening and trivialize all
twists compatibly \tagref{01MU}. The natural maps
$(R_A)_m\to H^0(\Proj R_A,\OO(m))$ reduce to the identity; both
sides are finite free of equal rank, so they are isomorphisms.
Thus Proj and full sections are inverse on marked isomorphism classes.
Scalar automorphisms of the lifted line bundle disappear under Proj.
Their tangent is the Euler derivation; every infinitesimal automorphism
of $X_0$ lifts because $H^1(\OO_{X_0})=0$. This gives the formula for $a$.

The natural transformation from embedded deformations in $\PP^N$
to abstract deformations, which forgets the embedding, is formally smooth. Indeed its embedding bundle and section basis lift across
every small extension by the preceding vanishings. The induced proper
map is still a closed immersion: it is quasi-finite on the unchanged
underlying topological spaces, hence finite, and the map of finite
structure modules is surjective by Nakayama. The tangent kernel of
this smooth map is the orbit tangent space of dimension $k=g-a$.

Choose matrices $E_i$ in the Lie algebra of $\operatorname{PGL}_{N+1}$
mapping to a basis of that orbit tangent space, and elements $f_i$ of
the maximal ideal of $B_{X_0}$ whose differentials restrict to its dual
basis. Set $H=B_{X_0}/(f_1,\ldots,f_k)$ and
$\sigma(z)=\id+\sum z_iE_i$ near the identity. For every Hilbert
point over an Artin algebra, solve
\[
 f_i(\sigma(z)^{-1}\cdot b)=0.
\]
The Jacobian in $z$ is minus the identity at the central point.
Successive lifting gives a unique solution, naturally in the Artin
algebra. The resulting inverse maps $b\leftrightarrow(z,\sigma(z)^{-1}b)$
prove the displayed product for the \emph{embedded} Hilbert functor.
On forgetting the embedding, varying $z$ acts by isomorphisms inducing
the identity on $X_0$. Thus formal smoothness descends to the slice:
lift an embedded deformation across a small extension, then normalize
its orbit coordinates by the displayed equations. The tangent map of
the slice is bijective by the choice of the $f_i$. The family pulled
back from the Hilbert scheme to $\operatorname{Spf}H$ is therefore
miniversal for marked isomorphism classes \tagref{06IL}.

The orbit subspace is torus invariant. Choose the $E_i$ as eigenvectors
and lift dual eigenfunctions $f_i$ compatibly in the finite Artin
quotients of $B_{X_0}$. Such lifts exist since torus representations split
into character spaces. The construction is equivariant for conjugation
on the matrices, so the slice and the restriction of the universal
\emph{embedded} family are equivariant. An arbitrary formal curve acquires its actual compatible
map to this slice by choosing section bases in its high-power
embedding and applying the preceding coordinate change. No torus
action on that curve is imposed. The construction supplies a classifying map for the given
family. Different choices can give different maps.
\end{proof}

The distinction is already visible for the toric quadric cone
$XY-Z^2=0$ in $\PP^3$. Its smoothing $XY-Z^2=sW^2$ has nonzero
first-order class: on $W=1$ the constant term survives modulo
$(X,Y,Z)$, the Jacobian ideal. Over $B=\C[\epsilon]/(\epsilon^3)$,
the substitutions $s=\epsilon$ and $s=\epsilon+\epsilon^2$ give
isomorphic marked deformations by the coordinate change
$W\mapsto(1+\epsilon/2)W$. If a complete local ring represented
the functor, the smoothing would induce a map to $\C[[s]]$ sending
some element to $cs+O(s^2)$ with $c\ne0$. The two composites to
$B$ would differ on this element by $c\epsilon^2$. Hence uniqueness
of a classifying map fails. The arguments below use its existence.

We also use the following elementary obstruction description. If
$R=S/(F)$, $Z=\ker(F\colon S^m\to S)$, and $K\subset Z$ is generated by
the Koszul relations $f_ie_j-f_je_i$, an obstruction space is
\begin{equation}\label{eq:T2}
 T^2_0=\left(\Hom_S(Z/K,R)/
        \operatorname{im}\Hom_S(S^m,R)\right)_0.
\end{equation}
For clarity, its relevant lifting property follows directly from
relations. Lift an equation row and its first syzygy matrix across a
small extension with kernel $V$. Their product, modulo the central
ideal, is a functional on $Z$ with values in $V\otimes R$. It kills
the relations among syzygies and the Koszul relations: the equation
ideal and its successive relation kernels are flat, so those identities
lift over the smaller base. Changing the equations changes the
functional by the image in \eqref{eq:T2}. If its class is zero,
correct the equations and then the syzygies to make their product
zero. All central first syzygies now lift. The resulting quotient
has vanishing $\operatorname{Tor}_1$ with the residue field, and is
flat by \tagref{051K}. This also works degree by degree with the
additional character grading; projection of a solution onto the
required weight preserves it. This is the degree-zero obstruction space from the
Lichtenbaum--Schlessinger cotangent complex \cite{LS}, in the
presentation of \cite[Example~3.20, pp.~624--625]{Osserman}.

\subsection{A smooth deformation space of incompatible dimension}
\label{subsec:v4075}
If all auxiliary weights of $T^1_0$ are nonnegative and those of
$T^2_0$ are strictly negative, the hull is a power series ring.
Here is the full-order reason. Choose homogeneous tangent representatives
of weights $w_i\geq0$, and give parameters $t_i$ weights $-w_i$.
Lift the universal first-order deformation successively over
$P/(t)^n$, where $P=\C[[t_1,\ldots,t_\delta]]$. The small extension
kernel has nonpositive weights, so its tensor product with $T^2_0$
has no weight-zero part. The invariant obstruction therefore vanishes;
the preceding lifting argument gives homogeneous compatible lifts.
This constructs a formal family over $P$ with tangent isomorphism.
Hull smoothness gives $H\to P$ with tangent isomorphism, hence a
surjection by complete Nakayama. A minimal power-series presentation
$P'\twoheadrightarrow H$ has the same number of variables. The
composite $P'\to P$ has invertible linear term, so formal inversion
makes it an isomorphism. Thus $H\simeq P$.

For \texttt{v07-000004075}, the exact certificate uses
$\lambda(a,b,c,d)=b+c-d$ and gives
\[
\begin{array}{c|rrrrrrr}
\lambda&-2&-1&0&1&2&3&4\\\hline
\dim T^1_0&0&0&18&12&12&6&3\\
\dim T^2_0&30&38&0&0&0&0&0.
\end{array}
\]
All unlisted weights have dimension zero. The degree-zero derivation
dimension is five. Consequently $H$ is smooth of dimension $51$,
and Lemma~\ref{lem:equivariant-hull} makes the Hilbert scheme smooth
of dimension $g-4+51=g+47$ at this endpoint. In any allowed family,
the generic point lies in this open smooth locus. It also lies in
the open smooth Hilbert locus of dimension $g+33$ containing the
marked $Y_L$, by Proposition~\ref{prop:local-complete} and the same
high-power embedding calculation as Proposition~\ref{prop:tangent-bound}.
These dimensions cannot agree. This excludes the endpoint. In
particular we need no assertion about dimensions of components of a
singular completed local ring in this application.

Compute $T^2_0$ from the degree-zero Hom complex on generators, first and second syzygies, including the Koszul relations as in the preceding presentation. Gaussian elimination over $\Q$ gives the dimensions in the table and the character refinement in \cite[\S3]{CA}. There is also a direct exclusion of v07-4075: its three quadratic relations of weight zero cannot acquire terms in a degree-two generator of weight $-2$, by Lemma~\ref{lem:protected-quadrics}. We retain the smooth-hull calculation since it also treats v07-4073.

\subsection{Quadratic relations that persist to every order}
For a graded algebra $B$ over a field write
\[
 G_2(B)=B_2/\operatorname{im}(\Sym^2 B_1\longrightarrow B_2).
\]
This measures exactly the sections missing from quadratic products.
It vanishes for the anticanonical ring of $Y_L$ by
Proposition~\ref{prop:ring}. It also vanishes for the hyperplane
ring of a smooth quadric, which has six linear generators and one
quadratic relation. We will use these two multiplication tests on
their respective rings.
\begin{lemma}\label{lem:protected-quadrics}
Suppose all parameters in an equivariant hull, or its restriction
containing a given formal curve, have nonpositive auxiliary weight.
If $c$ independent central quadrics on nine degree-one generators
have weights greater than every degree-two generator's weight, their
lifts remain pure quadratic relations on degree-one sections. Every
such formal generic fiber has degree-two multiplication rank at most
$45-c$.
\end{lemma}
\begin{proof}
Choose homogeneous lifted equations and algebra generators in the
miniversal family on the slice. A degree-two generator of weight $q$ can appear in
an equation of weight $r>q$ only with a coefficient of weight $r-q>0$.
No formal series in the allowed parameters has that weight. Generators
of larger ordinary degree cannot occur either. A central nonzero
$c\times c$ coefficient minor remains a unit, so the pure quadrics
remain independent over the formal fraction field.
\end{proof}
For an allowed family the rank in this lemma must instead be $45$.
Indeed, the relative anticanonical construction, vanishing and base
change in degrees one and two give vector bundles of ranks nine and
45 on a connected open subset retaining both marks. Their multiplication
map restricts to $\mu_{A,2}$ at $Y_L$. The section ideal there has no
quadrics, so the map has rank 45 at the marked point and hence generically. Completion at the toric point
preserves a nonzero generic minor since the local DVR injects into
its completion. The full section algebra there is the formal graded
deformation in Lemma~\ref{lem:equivariant-hull}.

For \texttt{v08-000000114}, choose $\lambda(a,b,c,d)=a+b-2d$.
All negative $T^1_0$ weights vanish, so every hull parameter has
nonpositive weight. The four degree-two generators have weights
$-3,-2,-2,-1$. Three independent central quadrics are
\[
 x_6x_7-x_5x_8\ (\wt=1),\qquad
 x_2x_6-x_1x_8\ (\wt=0),\qquad
 x_3^2-x_1x_8\ (\wt=0).
\] Lemma~\ref{lem:protected-quadrics} gives rank at most 42, a contradiction. For instance the first relation has weight $1$. A term in its
deformation involving a degree-two generator of weight $-1$ would
need a coefficient of weight $2$, which the parameters cannot supply.

\subsection{Rescaling formal curves}
Consider an arc with a parameter $u(\tau)=\tau^2$ of weight one and a
parameter $v(\tau)$ of weight $-1$ vanishing at the origin. Acting
over the fraction field by $\tau^{-2}$ gives $(1,\tau^2v(\tau))$.
The new coordinates are integral and specialize to $(1,0)$, although
the original $u$ had zero first derivative. The lemma gives the
valuation that performs this normalization with several parameters.
\begin{lemma}\label{lem:positive-rescaling}
Write an equivariant hull as
$H=\C[[u_1,\ldots,u_r,v_1,\ldots,v_b]]/J$, with weights
$\wt(u_i)=a_i>0$, $\wt(v_j)=-b_j\leq0$.
If a formal curve has some $u_i(t)\ne0$, the positive slice
\[
 B=\Spec\C[u_1,\ldots,u_r]/(h_\ell(u,0)),
\]
where $h_\ell$ are homogeneous generators of $J$, has a nonzero
complex point. For a single positive parameter, if an explicit
equivariant flat family $R(u)$ realizes that tangent direction, the
given formal family can, after finite ramification, be replaced by
a flat graded family with special ring $R(1)$ and the same generic
graded ring after extending the field.
\end{lemma}
\begin{proof}
Choose homogeneous generators of $J$ by lifting an eigenbasis of
$J/\mathfrak mJ$ and applying Nakayama. Because the $u$ weights
are positive, $h_\ell(u,0)$ are polynomials. Put
\[
 \rho=\min_{u_i(t)\ne0}\frac{\operatorname{ord}_t u_i(t)}{a_i}.
\]
After ramifying, choose a uniformizer power $s$ of valuation $\rho$
and set $U_i=s^{-a_i}u_i(t)$, $V_j=s^{b_j}v_j(t)$.
All $U_i$ are integral, one is a unit, and all $V_j$ vanish at the
closed point. A homogeneous series of weight $d$ can be written
\[
 h(u,v)=\sum_\beta p_\beta(u)v^\beta,
 \qquad \wt(p_\beta)=d+\sum b_j\beta_j.
\]
Each $p_\beta$ is a polynomial. Evaluation at $(U,V)$ converges:
the $V^\beta$ orders tend to infinity, and for bounded $|\beta|$
there are finitely many terms. In the fraction field,
$h(u(t),v(t))=s^dh(U,V)$. Hence $h_\ell(U,V)=0$, and their
reductions give a nonzero point of $B$.

For the last assertion choose $s^{a_1}=u(t)$ after a finite ramified
extension, so $U_1=1$. The explicit axis has an equivariant classifying
map to the hull, by the section and slice construction in
Lemma~\ref{lem:equivariant-hull}. All $v_j$ map to zero by their
nonpositive weights; the remaining parameter maps to a nonzero scalar
multiple of $u$. Rescale it. Thus $J(u,0)=0$ and the axis family is
equivariantly isomorphic to $R(u)$. For fixed ordinary degree, all
coefficients of this isomorphism and its inverse are fixed-weight
series in the positive variable $u$, hence polynomials. They can be
evaluated at $u=1$.

Write the equations of the miniversal family as $F_\ell(u,v;x)$ and give $x_i$
weight $q_i$. The generic coordinate change $x_i=s^{q_i}y_i$ gives
\[
 F_\ell(u(t),v(t);s^qy)
       =s^{\wt(F_\ell)}F_\ell(1,V(t);y).
\]
The right equations have integral coefficients and special ring
$R(1)$. Their generic ring is the given one. Each ordinary graded
piece is a finite DVR-module with equal special dimension and generic
rank, namely the common Hilbert function of $R(u)$. It has no torsion
and is free. This proves flatness without claiming flatness of an
entire dehomogenized parameter space.
\end{proof}

\subsection{Four independent obstructed directions}
For \texttt{v07-000000099}, take $\lambda(a,b,c,d)=a-c-d$.
The negative tangent part consists of four one-dimensional characters
\[
 w_0=(-3,-2,-1,-1),\quad w_1=(-2,0,-1,0),\quad
 w_2=(0,0,0,1),\quad w_3=(0,0,1,0),
\]
all of weight $-1$. They are rationally independent: pairing with
$(0,-2,0,0)$, $(-2,3,0,0)$, $(0,-2,0,4)$ and $(-2,1,4,0)$
gives four times the identity. The four directions are obstructed
at second order, as checked explicitly below. In the positive slice
$v=0$, a hull equation with nonzero $u_i^2$ coefficient can be projected
to full character $-2w_i$. Here one uses the hull equivariance for the
full four-dimensional torus in Lemma~\ref{lem:equivariant-hull}; a
single cocharacter can give distinct characters the same weight. Independence leaves only the monomial
$u_i^2$. Thus all four squares vanish on this slice, whose only
complex point is the origin. Lemma~\ref{lem:positive-rescaling}
forces all four positive coordinates to vanish on every formal curve,
including curves with arbitrarily high order of first nonzero term.

Here are the four obstruction calculations. The needed equations are
\[
\begin{array}{ll}
 f_0=x_4x_7-x_3x_8,& f_1=x_4^2-x_2x_8,\\
 f_4=x_8x_{11}-x_4x_{12},& f_5=x_7x_{11}-x_3x_{12},\\
 f_9=x_8x_9-x_4x_{10},& f_{10}=x_7x_9-x_3x_{10},\\
 f_{14}=x_1x_6x_8-x_7x_{12},&f_{15}=x_1x_2x_8-x_7x_{10}.
\end{array}
\]
For axes $0,2,3$, put $a=0,5,6$ respectively. The tangent entries
are $D_0=x_ax_7$, $D_4=0$, $D_5=x_ax_1x_6$ and
$D_{14}=-x_ax_2x_4$. The syzygy
$x_{12}f_0+x_7f_4-x_8f_5=0$ lifts by adding $ux_a$ in slot 14,
giving second-order residual $-x_a^2x_2x_4$.
For axis 1 use $D_0=x_1x_7$, $D_9=0$, $D_{10}=x_1^2x_2$,
$D_{15}=-x_1^2x_4$ and
$x_{10}f_0+x_7f_9-x_8f_{10}=0$. Adding $ux_1$ in slot 15
gives residual $-x_1^3x_4$. All residuals are nonzero semigroup monomials.

For completeness the absent correction spaces have the following
facet witnesses. Set
\[
\begin{array}{lll}
 A=(1,-1,-1,-1,-1),&B=(1,-1,-1,-1,7),&C=(1,-1,-1,3,-1),\\
 D=(1,-1,1,3,-1),&E=(1,-1,3,-1,-1),&F=(1,1,0,-1,-1).
\end{array}
\]
These forms are nonnegative on the section semigroup. Each indicated
form evaluates to $-1$ on the required degree in the next table.
\begin{center}
\begin{tabular}{ccrc}
\toprule Axis&Entry&Required $(d,m)$&Form\\\midrule
0&$E_0$&$(2,-6,-3,-2,-2)$&$B$\\
0&$E_4$&$(3,-7,-5,-2,-2)$&$E$\\
0&$E_5$&$(3,-8,-4,-2,-2)$&$F$\\
1&$E_0$&$(2,-4,1,-2,0)$&$C$\\
1&$E_9$&$(3,-6,-1,-3,0)$&$D$\\
1&$E_{10}$&$(3,-7,0,-3,0)$&$F$\\
2&$E_0$&$(2,0,1,0,2)$&$A$\\
2&$E_4$&$(3,-1,-1,0,2)$&$E$\\
2&$E_5$&$(3,-2,0,0,2)$&$F$\\
3&$E_0$&$(2,0,1,2,0)$&$A$\\
3&$E_4$&$(3,-1,-1,2,0)$&$E$\\
3&$E_5$&$(3,-2,0,2,0)$&$F$\\\bottomrule
\end{tabular}
\end{center}
Thus no correction cancels any residual. This discrepancy is independent of the syzygy lift by the cocycle check above. 

The quadrics $f_0,f_1$ have weight zero, while the four degree-two
generators have weights $-2,-1,-2,-1$. Having forced all positive
parameters to vanish, Lemma~\ref{lem:protected-quadrics} bounds the
generic multiplication rank by 43. This excludes the target.

\subsection{Two specializations through an intermediate ring}
\label{subsec:v4073}
For \texttt{v07-000004073}, choose $\lambda(a,b,c,d)=2a-b-c+d$.
The sole negative tangent direction has character $(0,1,1,0)$ and weight $-2$. Its perturbation $T$ and all 41 equations of $F_0+uT$ are printed in \cite[\S3]{CA}. The parameter has weight two, and the Hilbert series agree at zero and one.
All nonzero fibers are isomorphic by the auxiliary torus action, so
every ordinary degree has constant fiber dimension over $\C[u]$;
the finite modules are torsion free, proving flatness.

On the hull locus $u=0$ all five independent central quadratic
relations are protected: each coefficient of one of the five extra
degree-two generators would have strictly positive parameter weight.
The certificate checks all 25 comparisons. The resulting rank bound
40 is impossible. Any proposed family must therefore have $u(t)\ne0$.
Lemma~\ref{lem:positive-rescaling} replaces its completed graded
family, after finite ramification, by one with special ring $R_*=R(1)$
and the same generic ring.

Write $R_\eta$ for the generic section algebra after the extension.
The two specialization arrows point from generic to special:
\[
 R_\eta\ \xrightarrow{\ \text{rescaled DVR family}\ }\ R_*
 \ \xrightarrow{\ \text{weight family}\ }\ R_{4075}.
\]
To distinguish the two generic rings, set $u=1$ in the five quadratic
equations of the axis. Two eliminate $x_{13}$ and $x_{11}$. The
quadratic relations on the nine linear generators that remain are
\[
 x_3x_5-x_2x_8+x_4^2,\qquad x_1x_3-x_0x_5,\qquad x_2^2-x_0x_5 .
\]
The monomials $x_4^2,x_1x_3,x_2^2$ witness their independence.
Every further defining equation has higher section degree. Hence
multiplication in degree two has rank $45-3=42$ at $R_*$, whereas
it has rank $45$ at $R_\eta$ by Proposition~\ref{prop:ring} and the
open-minor argument following Lemma~\ref{lem:protected-quadrics}.

The intermediate ring has a twelve-variable presentation of degrees
$1^9,2^3$, obtained by eliminating two variables using the explicit
axis equations. Its lowest-weight equations for
\[
 (-1,-1,0,1,0,1,-1,-1,0,-2,-2,-2)
\]
give the ring of \texttt{v07-000004075}, after the certified variable
permutation. The exact ideal argument is as follows. If $E$ is the
eliminated equation row and $E_0$ its lowest-weight terms, a polynomial
matrix expresses all 25 generators of $I_{4075}$ in $(E_0)$, so
\[
 I_{4075}\subset(E_0)\subset\operatorname{in}_{w}(E).
\]
The verified Hilbert series of the two end rings agree. Since weighted
initial ideals preserve ordinary graded Hilbert functions, both
inclusions are equalities. Weight homogenization yields a flat family
from $R_*$ to $R_{4075}$. Adding a multiple of the ordinary-degree
weight makes the auxiliary weights nonnegative without changing any
homogeneous initial form.

We spell out the geometric use of this second family. Its relative
Proj is projective and flat. The consecutive-degree units from
Lemma~\ref{lem:equivariant-hull} show that $L=\OO(1)$ is invertible
near the central fiber; properness removes the complementary image.
Geometric normality and the Gorenstein property hold on a neighborhood
of the central toric fiber by openness. The bundle $L\otimes\omega$
restricts to $\OO$ there; vanishing and base change lift its section
one, and properness removes its zero locus. Thus $L=-K$ on a smaller
neighborhood. All nonzero fibers are graded-isomorphic to $R_*$, so
$Z_*=\Proj R_*$ is normal Gorenstein Fano. For each fixed degree,
toric vanishing and base change recover its full sections from $R_*$
and give the required higher-cohomology vanishing. Each such conclusion
transfers to $Z_*$ along the isomorphic nonzero fibers; there is no
intersection of infinitely many open subsets.

With a sufficiently high common anticanonical embedding, the Hilbert
point of $Z_*$ lies in the smooth locus of dimension $g+47$ coming
from \texttt{v07-000004075}, by Section~\ref{subsec:v4075}. Take Proj
of the redirected family over the complete DVR. The same units
trivialize $\OO(1)$: any open subset containing its entire special fiber
contains the whole proper family over this local base. The central
vanishing identifies the finite free graded pieces with full sections.
A large power gives a Hilbert-scheme map whose closed point is $Z_*$.
On the smooth locus of the Hilbert scheme the dimension is the locally
constant rank of its cotangent bundle \tagref{02G1}. The inverse image
of the smooth locus of dimension $g+47$ contains the closed point of the
DVR and hence its generic point.
Its generic polarized variety, however, is the original generic fiber
after a field extension and has Hilbert tangent dimension $g+33$.
This last assertion follows on the smooth Hilbert neighborhood of the
original marked $Y_L$ and is preserved by field extension. The
contradiction excludes \texttt{v07-000004073}.

 See \cite[\S3]{CA} for all four formal cases. The mathematical implications here concern every
formal curve, not only equivariant or first-order deformations.
\section{Extending the quadric contraction and its center}
\label{sec:flat-centers}

The adapted model initially supplies a reflexive primitive class. To
use its section algebra or a limiting center, we must prove ordinary
restriction and multiplication compatibility. Throughout this section
$p\colon\mathcal Z\to S$ is an adapted family from
Section~\ref{sec:adapted-models}, with fibers $Y$ and $W$, and
$\mathcal A=-K_{\mathcal Z/S}$, $A=-K_W$. By Proposition~\ref{prop:local-complete} its generic fiber is
isomorphic to $Y_{L_\eta}$ for some $L_\eta\in\Omega(\C(S))$ on the
base after the finite extension. The Euler polynomial in Proposition~\ref{prop:mixed-euler} holds on
every adapted model. Nefness of $F$ turns it into a section count in
nonnegative bidegrees. Cartierness of $4F$ supplies the exceptional
divisor in Proposition~\ref{prop:exceptional-flat}. Nefness together
with Cartierness of $2F$ gives the contraction of
Proposition~\ref{prop:nef-contraction}.

The center enters in two steps. Proposition~\ref{prop:nef-contraction}
locates its support as the pure surface $g_0(|E_0|)$.
Proposition~\ref{prop:center-ideal} identifies its ideal as
$(g_0)_*\OO_W(-E_0)$. An embedded point of a surface leaves its
underlying set unchanged. Its local contribution will exclude several
models by Lemma~\ref{lem:embedded-point-persistence}.

\subsection{A local restriction lemma}
\begin{lemma}\label{lem:ordinary-restriction}
Let $X$ be a normal integral klt complex variety, localized over a
closed point of a smooth curve. Suppose $X\to\Spec R$ is flat and
proper, $R$ is its local DVR with parameter $t$, and $X_0$ is integral
and normal. For an integral $\Q$-Cartier divisor $D$ on $X$, put
$G=\OO_X(D)$ and $d=\operatorname{sp}(D)\in\Cl(X_0)$. Then $G$ is
$R$-flat and
\[
 G/tG=\OO_{X_0}(d)
\]
is maximal Cohen--Macaulay. These identifications respect divisorial
multiplication. Furthermore
\begin{equation}\label{eq:dvr-cohomology}
 h^i(X_0,\OO(d))\geq h^i(X_\eta,G_\eta),\qquad
 \chi(X_0,\OO(d))=\chi(X_\eta,G_\eta).
\end{equation}
If the special sheaf is invertible, $G$ is invertible near $X_0$.
If all its higher cohomology vanishes, then $H^i(X,G)=0$ for $i>0$,
and $H^0(X,G)$ is finite free with the expected special-fiber base
change.
\end{lemma}
\begin{proof}
In \cite[Theorem 11.18]{Kollar} take the zero boundary, auxiliary
effective divisor zero, and the divisor denoted $L$ there equal to
$-D$. It gives that $G$ is Cohen--Macaulay. This property localizes.
Torsion freeness of $G$ on the integral total space makes it flat
over $R$. At any point of $X_0$, multiplication by $t$ is regular
on $G$, so
\[
 \operatorname{depth}(G/tG)_x
 =\dim\OO_{X,x}-1=\dim\OO_{X_0,x}.
\]
The quotient has full support by Nakayama and generic rank one.
The depth equality excludes nongeneric associated points, hence gives
torsion freeness, and also gives $S_2$. It is therefore reflexive on
the normal fiber \tagref{0AY6}. At a codimension-one point of the
fiber, the local ring of $X$ is regular by the nonzerodivisor quotient
criterion and thus factorial. There $D$ is Cartier and its ordinary
restriction has precisely the defining class $d$. Reflexivity extends
the identification everywhere. Multiplication agrees on this same
open subset and therefore globally, since the target divisorial sheaf
is torsion free.

For completeness, set $M_i=H^i(X,G)$. These are finite $R$-modules;
flat localization computes their generic fibers \tagref{02O6},
\tagref{02KH}. The multiplication-by-$t$ sequence gives
\[
 0\longrightarrow M_i/tM_i\longrightarrow H^i(X_0,\OO(d))
 \longrightarrow M_{i+1}[t]\longrightarrow0.
\]
If $r_i=\rank_R M_i$ and $e_i$ is the number of cyclic torsion
summands of $M_i$, then
\[
 h^i(X_0,\OO(d))=r_i+e_i+e_{i+1}.
\]
Here $e_0=0$ because global sections are torsion free. Taking the
alternating sum cancels all torsion contributions; a finite affine
Cech cover gives the needed upper bound on cohomological degrees.
This proves \eqref{eq:dvr-cohomology}. If higher special cohomology
vanishes, Nakayama gives $M_i=0$ for $i>0$, and the degree-zero
sequence gives base change and freeness. This cohomology argument
uses only properness and $R$-flatness, so also applies to other flat
coherent sheaves below.

Finally a finite module on which $t$ is regular and whose quotient
is free of rank one is itself free of rank one
\tagref{00NS}. Apply this locally along the fiber;
local freeness is open. This step does not assume the total space
regular.
\end{proof}

\begin{lemma}\label{lem:toric-reflexive-cohomology}
On a normal projective toric $n$-fold, an integral $\Q$-Cartier
divisor $D$ has maximal Cohen--Macaulay sheaf $\OO(D)$. If $D$ is
nef, $H^i(\OO(D))=0$ for $i>0$. In all cases
\[
 H^i(\OO(D))^\vee=H^{n-i}(\OO(K-D)).
\]
\end{lemma}
\begin{proof}
Replace $D$ by an invariant representative and choose $r>0$ such
that $rD$ is Cartier. For the finite toric multiplication map
$\mu_r$, the character map $\chi^m\mapsto\chi^{rm}$ splits
$\OO(D)$ off $(\mu_r)_*\OO(rD)$: project onto characters in $rM$.
On each cone the divisorial inequalities are identical after division
by $r$, so the maps are defined on every affine chart and glue.
Normal affine toric rings are Cohen--Macaulay
\cite[Theorem~1]{Hochster}. A parameter sequence in a
target local ring remains a parameter sequence in the finite source
semilocal ring: its quotient is zero-dimensional by finiteness. It
is regular there, also on the source line bundle. Thus its finite
pushforward is maximal Cohen--Macaulay, and so is the summand.
No flatness of $\mu_r$ is required.

Nef integral $\Q$-Cartier vanishing is
\cite[Corollary 1.7]{FujinoMultip}; equivalently apply the same
splitting and nef Cartier vanishing to $rD$. For the last assertion,
local higher Ext into the dualizing sheaf vanishes for a maximal
Cohen--Macaulay module. Global duality reduces to cohomology of
$\mathcal Hom(\OO(D),\omega)=\OO(K-D)$, as in
\cite[Proposition 3.23 and Corollaries 3.24--3.25]{Perling}.
This is coherent-sheaf duality, rather than an assertion that a
non-Cartier divisor is a line bundle.
\end{proof}

\subsection{Mixed Euler polynomials and multiplication}
Close the generic quadric divisor to an integral Weil divisor
$P$ on $\mathcal Z$. A positive multiple differs from the Cartier
divisor representing $N$ only by a principal divisor and a finite
sum of vertical prime divisors. Each vertical prime is an entire
reduced integral fiber, hence Cartier. Thus $P$ is $\Q$-Cartier.
The ordinary restriction lemma applies to every $a\mathcal A+bP$,
for arbitrary integers $a,b$.

\begin{proposition}\label{prop:mixed-euler}
Every adapted limit satisfies
\begin{align}
 \chi(W,\OO(aA+bF))=P(a,b):={}&1+\frac1{24}\bigl(
 20a^4+80a^3b+96a^2b^2+32ab^3+2b^4\notag\\
 &+40a^3+120a^2b+96ab^2+16b^3\notag\\
 &+76a^2+152ab+46b^2+56a+56b\bigr).
 \label{eq:mixed-euler}
\end{align}
If $F$ is nef and $a,b\geq0$, this equals $h^0(W,aA+bF)$ and
all higher cohomology vanishes. Over the DVR at the toric mark,
the full nonnegative bigraded section algebra is degreewise free
and specializes, with its multiplication, to the complete algebra
of $(W,A,F)$. For example
\[
 P(1,0)=9,\qquad P(0,1)=6,\qquad P(1,1)=38,\qquad P(2,1)=136 .
\]
The last value bounds the span of the degree-nine products after
removing their exceptional factor (Section~\ref{sec:incidence-components}).
\end{proposition}
\begin{proof}
At both marks, Lemma~\ref{lem:ordinary-restriction} identifies the
Euler characteristic with that of the same generic fiber.
It suffices to compute $\chi(Y,aA+bH)$. This is a polynomial of
total degree at most four \tagref{0BEM}, with top part
$(aA+bH)^4/24$ given by \eqref{eq:intersections}. Its restriction
to $b=0$ was computed in Proposition~\ref{prop:eligible}. On the
other axis it is
\[
 q(b)=\frac{(b+1)(b+2)^2(b+3)}{12}.
\]
Indeed the blowup pushes its structure sheaf to $\OO_{Q^4}$;
sections of $bH$ are the quadric sections. For $b\geq0$, Kodaira
vanishing applies because $bH+A$ is ample, so these sections compute
the Euler polynomial. The quadric hypersurface sequence gives $q$.

Serre duality imposes $P(a,b)=P(-1-a,-b)$. These data determine
the polynomial uniquely. The difference of two solutions has degree
at most three; the symmetry kills its homogeneous cubic part.
The difference is then at most quadratic and vanishes on both axes,
so is $cab$. Its transform is $c(ab+b)$, forcing $c=0$.
The displayed polynomial satisfies these identities by expansion.

If $F$ is nef, so is $aA+bF$ for $a,b\geq0$.
Lemma~\ref{lem:toric-reflexive-cohomology} gives vanishing and
Lemma~\ref{lem:ordinary-restriction} gives freeness and base change
in every such degree. Divisorial multiplication is compatible with
ordinary restriction, so the direct sum is the asserted algebra.
No finite-generation or degree-one-generation assumption is used
in this degreewise assertion. Any fixed multiplication matrix
between these finite free modules has special rank at most generic
rank.
\end{proof}

We also need the center polynomial in its own polarization. With
$x=\OO_{Q^4}(1)$ put $u(m)=\chi(U^\vee(mx))$.
The tautological sequence, $U=U^\vee(-x)$, and the Grassmannian
duality interchanging the quotient bundle and $U^\vee$ give
\[
 u(m-1)+u(m)=4q(m).
\]
There is at most one polynomial solution, since the leading
coefficient on the left is twice the leading coefficient of $u$.
Substitution gives $u(m)=(m+1)(m+2)(m+3)(m+4)/6$.
The center sequence \eqref{eq:center-sequence} consequently yields
\begin{equation}\label{eq:center-euler}
 \chi(Z_\pm,\OO(mx))=q(m)-4u(m-4)+7q(m-4)
 =8m^2-10m+8.
\end{equation}
This identity is polynomial, not an inference from finitely many
sampled section dimensions.

\subsection{The horizontal exceptional divisor}
\begin{proposition}\label{prop:exceptional-flat}
If $4F$ is Cartier, the horizontal closure $\mathcal E$ of the actual
generic quadric exceptional divisor is effective Cartier, flat and
proper over a connected open subset retaining both marks. It restricts to
the actual exceptional divisor on $Y$ and to a possibly reducible
or nonreduced Cartier divisor $E_0$ in class $4F-A$ on $W$. Necessarily
\[
 \chi(E_0,\OO)=8,\qquad h^2(E_0,\OO)\geq7.
\]
Without the Cartier assumption, every adapted model still satisfies
\begin{equation}\label{eq:exceptional-cohomology}
 h^3(A-4F)\geq7,\quad h^3(4F-7A)\geq7,
 \quad h^1(4F-2A)\geq7,\quad h^1(6A-4F)\geq7.
\end{equation}
\end{proposition}
\begin{proof}
The horizontal closure is a prime Weil divisor. Its class differs
from $4P-\mathcal A$ only by a principal divisor and vertical
Cartier fibers; it is therefore $\Q$-Cartier. Ordinary restriction
gives $\OO(\mathcal E)|W=\OO_W(4F-A)$. If $4F$ is Cartier,
Lemma~\ref{lem:ordinary-restriction} lifts invertibility near $W$.
It already holds near the smooth mark by the determinantal presentation.
Remove the proper image of the noninvertibility locus. The effective
Weil divisor is now Cartier.

It contains no fiber component. If $s$ is its local equation and
$t$ is a base parameter, $s\bmod t$ is nonzero in the integral
fiber's local ring. If $ta=sb$, reduction modulo $t$ gives $b=tc$,
and cancellation gives $a=sc$. Thus $t$ is regular modulo $s$,
proving flatness of the divisor over the curve. It is proper as a
closed subscheme of $\mathcal Z$.

On every smooth member of $\Omega$, the exceptional divisor is a
$\PP^1$-bundle over its center. The two affine charts of $\PP^1$
give structure-sheaf pushforward $\OO$ and no higher direct images.
Its cohomology dimensions are therefore $(1,0,7,0)$ by
Proposition~\ref{prop:blowup}. This holds on the actual generic
member as well. The flat-sheaf cohomology argument in
Lemma~\ref{lem:ordinary-restriction} proves the stated Euler value
and inequality. On the generic Fano fiber the divisor sequence
gives $h^3(A-4H)=7$; using $H_-=2A-H$ gives
$h^3(4H-7A)=7$. Ordinary restriction yields the first two bounds
in \eqref{eq:exceptional-cohomology}, even without $4F$ Cartier.
The other two follow by the MCM duality lemma with $K_W=-A$.
\end{proof}

\subsection{Extending the contraction and locating its center}
\begin{proposition}\label{prop:nef-contraction}
Assume $F$ is nef and $2F$ is Cartier. After shrinking the connected
base while retaining both marks, there are a normal integral flat
projective $\mathcal V/S$, an $S$-ample line bundle $M$ on it, and
a projective birational map
\[
 g\colon\mathcal Z\longrightarrow\mathcal V,\qquad
 g_*\OO_{\mathcal Z}=\OO_{\mathcal V},\qquad
 g^*M=\OO_{\mathcal Z}(2P).
\]
On the marked smooth fiber, $g_s$ is the chosen blowup morphism
$\pi_\pm\colon Y_L\to G_\pm$, and $M_s=\OO_{G_\pm}(2)$. Its central map is a birational toric morphism
\[
 g_0\colon W\longrightarrow V_0
 =\Proj\bigoplus_{m\geq0}H^0(W,2mF).
\]
The scheme-theoretic image $\mathcal B$ of $\mathcal E$ is integral,
flat and projective over $S$, with the actual smooth center at $s$,
and
\begin{equation}\label{eq:double-center-euler}
 \chi(\mathcal B_t,M_t^m|\mathcal B_t)=32m^2-20m+8.
\end{equation}
Indeed $M_s=\OO_{Q^4}(2)$, so the polynomial $8m^2-10m+8$
of the same smooth center in its hyperplane polarization is evaluated
at $2m$ in \eqref{eq:double-center-euler}.
Its central support equals $g_0(|E_0|)$ and is pure of dimension two.
The divisor $E_0$ is exceptional for $g_0$, is torus invariant, and
is the unique effective divisor in its class. Finally $V_0$ is a
normal Gorenstein toric Fano fourfold with $\OO_{V_0}(-K)=M_0^2$.
\end{proposition}
\begin{proof}
Ordinary restriction and lifting invertibility make
$L=\OO_{\mathcal Z}(2P)$ invertible near both marked fibers.
Remove the proper image of its remaining noninvertibility locus.
On $W$, a nef Cartier divisor is generated: the integral support
character for each maximal cone belongs to the section polytope
and trivializes the line bundle on that chart. Thus $2F$ is generated,
and all $2mF$, $m\geq0$, have higher-cohomology vanishing. On $Y$,
$2H$ is generated, and $H^i(2mH)=0$ for $i>0$ by Kodaira vanishing.
The local restriction lemma gives all-degree section base change at
both marks, and $p_*L$ is finite free of rank $q(2)=20$ near them.
The evaluation map $p^*p_*L\to L$ is surjective on both fibers.
Remove the proper image of its coherent cokernel. This single
evaluation map now defines $f\colon\mathcal Z\to\PP_S(p_*L)$, with
$L=f^*\OO(1)$. No intersection of infinitely many open subsets
is used to arrange all-degree base change.

Take its Stein factorization \tagref{03H0}, with $g$ followed by
a finite map $\pi\colon\mathcal V\to\PP_S(p_*L)$, and put
$M=\pi^*\OO(1)$. This is relatively ample by \tagref{0892}.
On an affine open subset of the projective bundle the algebra defining
$\mathcal V$ consists of functions on an open subset of the normal integral scheme
$\mathcal Z$. It is a domain and is the intersection of normal
local rings inside their common fraction field, hence integrally
closed. Thus $\mathcal V$ is normal and integral. It dominates $S$,
so its local rings are torsion free over the base DVRs; this proves
flatness. The map $g$ is projective since $\mathcal Z/S$ is projective
and $\mathcal V/S$ is separated.

The projection formula gives equality of graded algebras
\[
 \bigoplus_{m\geq0}p_{\mathcal V*}M^m
 =\bigoplus_{m\geq0}p_*L^m.
\]
The left algebra recovers $\mathcal V$ by \tagref{0C6J}. At either
mark, base change of the right algebra is the full fiber section
algebra, compatibly with multiplication. Base change for Proj
\tagref{01O3} proves the asserted fiber identifications. This
establishes the needed residue-field compatibility; it is not assumed
as a general property of Stein factorization.

On the open subset around $s$ with the chosen determinantal presentation,
the relative blowup morphism followed by the embedding of the quadric
by $\OO(2)$ gives this Stein factorization. Thus $g$ restricts to the
chosen $\pi_\pm$ at $s$ and to $\pi_{\pm,\eta}$ at the generic point. In
particular, $g$ is birational. At zero the full ring is the semigroup
ring of lattice points in the cone over the polytope of $2F$.
The monoid is saturated. It is finitely generated: subtract integer
parts in an expression using integral cone generators, leaving
lattice points in a bounded parallelepiped. Its algebra is normal,
being the intersection of the facet valuation rings inside the
Laurent polynomial ring. The polytope is four-dimensional because
$F^4=2$. Large dilates contain pairs of lattice points differing
by each lattice basis vector, so the degree-zero fraction field
contains every character. Hence $g_0$ is birational and toric; its
target has the polytope's normal fan. This argument uses the full
section ring and requires no integer decomposition property.

The total exceptional divisor $\mathcal E$ is integral. It is the
Cartier scheme of a horizontal prime with multiplicity one; its
Cohen--Macaulay quotient is $S_1$, so generic reducedness implies
reducedness. Its proper scheme-theoretic image $\mathcal B$ is also
integral: the image kernel on every affine open subset meeting it is a
prime ideal, since functions restrict to a domain on the nonempty
inverse image in $\mathcal E$. The image dominates $S$, hence is
flat over its DVRs, and is projective. On the open subset with a determinantal presentation
it is the actual smooth center family. Euler invariance and
\eqref{eq:center-euler}, with $k=2m$, give
\eqref{eq:double-center-euler}.

The integral total center has dimension three. A base parameter is
nonzero, and every minimal prime of its principal ideal has height
one. The dimension formula for complex varieties makes each
irreducible component of a fiber two-dimensional
\tagref{0BBZ}, \tagref{02IJ}. Embedded components and nilpotents
are not excluded. Proper surjectivity of $\mathcal E\to\mathcal B$
on underlying spaces gives $|\mathcal B_0|=g_0(|E_0|)$, since any
preimage of a central point is central. Every prime component of
$E_0$ is consequently $g_0$-exceptional. This is a topological
image assertion at this stage.

For an effective exceptional divisor on a proper birational map
between normal varieties, a rational function whose poles are
bounded by that divisor has no pole at any codimension-one point
of the target. Normality makes it regular. Thus
$(g_0)_*\OO_W(E_0)=\OO_{V_0}$ and $h^0(W,E_0)=1$. The class
$4F-A$ has a torus-invariant representative, so the torus fixes
its unique effective member $E_0$.

The support function of $F$ is linear on the contracted fan and
its double is integral there. It defines an integral Weil divisor
$F_V$ on $V_0$ with $2F_V$ Cartier and bundle $M_0$; its double
pulls back to $2F$. Choose invariant representatives. For a character
$\chi^u$, the unique effective divisor has expression
$E_0=4F-A+\operatorname{div}(\chi^u)$. Pushing down, and using
exceptionality, gives
\[
 -K_{V_0}=4F_V+\operatorname{div}(\chi^u).
\]
This is Cartier with bundle $M_0^2$. Normal toric varieties are
Cohen--Macaulay by \cite[Theorem~1]{Hochster}, so $V_0$ is
Gorenstein; ampleness of $M_0$ makes it Fano.
\end{proof}

\subsection{The center ideal, including its scheme structure}
\begin{proposition}\label{prop:center-ideal}
Under the hypotheses of Proposition~\ref{prop:nef-contraction}, after
further shrinking retaining both marks, put $G=\OO_{\mathcal Z}(-\mathcal E)$.
Then
\begin{equation}\label{eq:center-ideal}
 I_{\mathcal B}=g_*G,\qquad
 \OO_{\mathcal B}=g_*\OO_{\mathcal E},\qquad
 I_{\mathcal B}\OO_{\mathcal Z}=G.
\end{equation}
Ordinary restriction identifies
\[
 I_{\mathcal B}/tI_{\mathcal B}=(g_0)_*\OO_W(-E_0)
 \ \subset\ \OO_{V_0},\qquad
 \OO_{\mathcal B_0}=(g_0)_*\OO_{E_0}.
\]
The total morphism $g$ is the normalization of the blowup in
$I_{\mathcal B}$. Separately, $g_0$ is the normalization of the
blowup in the displayed central ideal.
\end{proposition}
\begin{proof}
First $-E_0$ is $g_0$-ample. Indeed $F$ is ample relative to $h\colon W\to X_0$,
and $A=h^*(-K_{X_0})$, so $2F+2nA$ is ample for large $n$ by
\tagref{0892}. On a $g_0$-fiber, $2F=g_0^*M_0$ is trivial.
Hence $A$ is ample there, as is $A-4F=-E_0$. Fiberwise ampleness
implies relative ampleness locally on the target \tagref{0D2S}.
At the smooth mark $-E_Y$ is the relatively ample tautological
bundle of the ordinary blowup. Apply the same openness to $g$ at
all target points over both marks, and remove the proper image in
$S$ of the complementary closed subset. Thus $G$ is $g$-ample.

For the toric morphism $g_0$, the higher direct images of $G_0$
vanish by \cite[Theorem 5.2, differential degree zero]{FujinoMultip}.
Its structure-sheaf direct image is $\OO_{V_0}$ with no higher
direct images by Lemma 4.2 there. The relative-generation observation
in the proof of Theorem 5.3 gives
$g_0^*(g_0)_*G_0\to G_0$ surjective. These statements allow
nonsimplicial normal toric varieties.

At $s$ the assertions follow from the smooth codimension-two blowup.
Locally its ideal is a regular sequence $(a,b)$. Its two charts
have $u=b/a$ and $v=a/b$; the ideal line bundle is generated by $a$
and $b$ respectively. On their overlap a Laurent term $au^k$ extends
to the first chart if $k\geq0$, and equals $bv^{1-k}$ on the
second if $k<0$. Every Cech cocycle splits, so higher direct images
vanish. The argument without the factor $a$ treats $\OO$. The
two original ideal generators give relative generation. These
calculations apply after localizing the affine base charts.

Over the DVR at zero, the multiplication-by-$t$ sequence for $G$
gives an injection
\[
 (R^1g_*G)/t(R^1g_*G)\lhook\joinrel\longrightarrow R^1(g_0)_*G_0=0.
\]
Coherence and Nakayama show that $R^1g_*G$ vanishes along $V_0$.
The same calculation applies along $V_s$. Remove the proper image
of its support from $S$. Pushing forward the divisor sequence now
gives
\begin{equation}\label{eq:center-exact}
 0\longrightarrow g_*G\longrightarrow\OO_{\mathcal V}
 \longrightarrow g_*\OO_{\mathcal E}\longrightarrow0.
\end{equation}
The kernel is precisely the scheme-theoretic image ideal. The
quotient is curve-flat: multiplication by any local base parameter
is injective on $\OO_{\mathcal E}$ and remains injective under
the left-exact functor $g_*$. Thus restriction of
\eqref{eq:center-exact} is exact on the left. The preceding
multiplication sequence and $R^1g_*G=0$ identify its kernel with
$(g_0)_*G_0$. The central divisor sequence identifies its quotient
with $(g_0)_*\OO_{E_0}$. This proves image-ideal base change in
this situation, including any nonreduced or embedded center structure.

The adjunction $g^*g_*G\to G$ generates on both marked fibers.
Nakayama and removal of the proper image of its cokernel make it
surjective everywhere. This proves the last identity in
\eqref{eq:center-ideal}. The blowup universal property
\tagref{0806} gives
$q\colon\mathcal Z\to\Bl_{I_{\mathcal B}}\mathcal V$, pulling
back $\OO(1)$ to $G$. It is proper and birational. On any
$q$-fiber, $G$ is trivial but also ample, since that fiber lies in
a $g$-fiber. A positive-dimensional proper scheme cannot have an
ample trivial bundle. Thus $q$ has finite fibers and is finite
\tagref{02LS}. The blowup is integral because its Rees algebra
embeds in $\OO_{\mathcal V}[z]$. A finite birational map from
normal $\mathcal Z$ identifies it with the normalization: any
element of the fraction field integral over the base affine ring
is integral over the finite normal intermediate ring and belongs
to it. The same argument applied directly to $g_0$ gives the
central assertion. No assertion that normalization or ordinary
Rees powers commute with specialization is needed.
\end{proof}

In particular the central ideal has an exact monomial description.
For an affine cone $\tau$ of the fan of $V_0$, write
$E_0=\sum e_\rho D_\rho$ on $W$. Its monomial basis on $U_\tau$
is
\begin{equation}\label{eq:valuation-center-ideal}
 \left\{\chi^m:m\in\tau^\vee\cap M_{\rm lat},\quad
 \langle m,v_\rho\rangle\geq e_\rho
 \text{ for every $W$-ray in $\tau$}\right\}.
\end{equation}
Here $M_{\rm lat}$ denotes the character lattice, to distinguish it
from the ample bundle $M$. The inequalities test regularity on
all charts of the preimage subdivision. Their intersection is an
integrally closed ideal, as an intersection of divisorial valuation
ideals inside a normal ring. Its powers need not be integrally
closed; the normalized-blowup assertion retains this distinction.

\subsection{Saturated section subspaces and necessary pair equations}
Over a DVR with uniformizer $t$, a submodule $L\subset M$ is
\emph{saturated} if $M/L$ has no $t$-torsion. Thus $tx\in L$ and
$x\in M$ imply $x\in L$. For the section modules below a unit maximal
minor exhibits a direct summand. This allows a relation vanishing on
the special fiber to be divided by $t$ inside the prescribed submodule.
For example, the inclusion $tD\subset D$ over a DVR $D$ has rank one
on the generic fiber and induces the zero map modulo $t$. A unit minor
in the next lemma prevents this loss of rank for the geometric sections.
\begin{lemma}\label{lem:saturated-products}
Under the same nef and Cartier-double hypotheses, work over the
DVR at zero and let $e$ be the section of $\mathcal E$.
After a vertical principal adjustment, its class is $4P-\mathcal A$.
For each $k\geq1$ set
\[
 R_{4k}=H^0(\mathcal Z,4kP),\qquad
 L_k=e^kH^0(\mathcal Z,k\mathcal A)\subset R_{4k}.
\]
These are finite free, with full special-fiber base change, and
$R_{4k}/L_k$ is free. Products of $k$ elements of $L_1$ lie in
$L_k$. If a homogeneous constant-coefficient relation $f$ of degree
$k$ vanishes on a central basis of $L_1$, then its first-order
value on any compatible lifted basis belongs to $L_{k,0}$.
\end{lemma}
\begin{proof}
Freeness and base change follow from Proposition~\ref{prop:mixed-euler}.
Multiplication by $e^k$ is injective on central sections because
$E_0$ contains no component of integral $W$. Its matrix therefore
has a unit maximal minor; elementary row and column operations
make its image a direct summand. This proves quotient freeness.
The product assertion is immediate from the section product.
After passage to $D=\C[\epsilon]/(\epsilon^2)$, quotient freeness
gives
\[
 L_k\cap\epsilon R_{4k}=\epsilon L_k.
\]
The lifted relation lies in $L_k$ and reduces to zero, so its
first-order coefficient lies in $L_{k,0}$. This does not require
products of central elements of $L_1$ to span all of $L_{k,0}$.
On the toric fiber $L_{k,0}$ is exactly the monomial subspace whose
exceptional orders are at least $k e_\rho$ on each ray.
\end{proof}

For use in a finite pair presentation, take the full primitive ring
$R=\bigoplus_{j\geq0}H^0(\mathcal Z,jP)$ and the subspaces
\[
 K_j=eH^0(\mathcal Z,jP-\mathcal E)\subset R_j.
\]
For $j\geq4$, the inside divisor is
$\mathcal A+(j-4)P$; its sections are free with base change, and
central injectivity again makes $R_j/K_j$ free. When a particular
target certificate proves $H^0(W,jF-E_0)=0$ for $0\leq j<4$,
ordinary restriction injects the reduction of these section modules
into zero. Nakayama gives $K_j=0$ in those degrees. Under that
explicitly checked low-degree condition the whole quotient $R/K$
is degreewise flat and has the required central base change.
Thus a compatible allowed family supplies the full primitive ring,
the full center ideal and the saturated opposite section spaces
used in its necessary deformation chart. A finite chart must still
justify its own generators, relations, gauges and rank conditions;
these are target-specific certificate obligations. None of these
conclusions follows from a reduced support calculation alone.
\section{Complete finite domains for classes and modified models}
\label{sec:finite-domains}

We now explain the finite algorithms used in the remaining exclusions.
Finiteness is proved before any numerical table is used. Write $\Sigma$
for the original fan of $X_0$, $M=\Hom(N,\Z)$ for its character lattice,
$P_{X_0}$ for its anticanonical section polytope and $A_{X_0}=-K_{X_0}$. In this
section $M$ always denotes a lattice, not the line bundle of the
preceding section. For an old primitive ray $v_i$ set
\[
 c_i=A_{X_0}^3[V_{X_0}(v_i)]>0,\qquad
 \mathcal R=\partial(P_{X_0}^\vee)\cap N.
\]
The degree $c_i$ is integral even when the prime divisor $V_{X_0}(v_i)$
is not Cartier. It is the degree of an ample Cartier bundle on that
integral threefold. Equivalently it is the normalized volume of the
dual facet in its saturated affine lattice.

A new ray is called a surface, curve or point ray according to the
dimension of the orbit closure it maps onto in $X_0$. Its smallest
containing cone of the original fan has dimension two, three or four,
respectively. The \emph{roof} is the piecewise-linear support height
on the height-one slice of an original cone. Two general anticanonical
cuts of sufficiently high degree meet the surface strata and avoid
the curves and points. One general divisor meets each orbit curve in finitely many points. The top power $F^4$
can distinguish subdivisions over points.

We identify models by a lattice isomorphism carrying one fan onto
the other and the specified divisor to its partner up to the divisor of
a character. It induces an isomorphism of the polarized toric models.
In particular it identifies the exceptional class $4F-A$, its unique
effective representative whenever uniqueness has been proved, and the
corresponding valuation ideals. An equality of intersection numbers
alone would not justify this identification.

\subsection{Integral coefficients, classes and section domains}
\begin{proposition}\label{prop:finite-coefficients}
Every allowed family gives an adapted model whose rays belong to
$\mathcal R$, containing all old rays, and an effective invariant
integral divisor $F=\sum a_vD_v$ satisfying
\begin{equation}\label{eq:coefficient-domain}
\begin{gathered}
 a_v\in\Z_{\geq0},\quad
 \sum_i c_i a_{v_i}=20,\quad
 a_{v_i}\leq20/c_i,\\
 a_w\leq\max_{v_i\in\sigma}a_{v_i}\leq20
 \quad\text{for each selected new ray $w\in\sigma$}.
\end{gathered}
\end{equation}
For any fixed ray set and coefficients, there is at most one model
on which this divisor is relatively ample over $X_0$. It is computable
by exact rational linear algebra and includes nonsimplicial fans.
\end{proposition}
\begin{proof}
Integral effectivity and relative ampleness were established in
Section~\ref{sec:adapted-models}. Crepancy forces every new primitive
ray in an old cone to have height one for its anticanonical Cartier
datum, hence to lie on the corresponding facet of $P_{X_0}^\vee$.
The bounded set $\mathcal R$ is finite. Refinement preserves all
old rays. Projection formula gives
\[
 A^3F=A_{X_0}^3h_*F=\sum_i c_i a_{v_i}=20;
\]
exceptional primes push forward to zero as divisorial cycles.
This proves the old-ray bounds.

Let $\psi(v)=-a_v$ be the support function. Relative ampleness
makes it concave on each original cone: a sufficiently divisible
multiple is relatively generated, and its monomial trivializations
express the support function as the minimum of their linear functions.
If a new ray $w$ lies in $\sigma$, write
$w=\sum\lambda_i v_i$ with $\lambda_i\geq0$ over its old rays.
The height-one equation gives $\sum\lambda_i=1$. Consequently
$-a_w\geq-\sum\lambda_i a_{v_i}$, proving the last bound.

For the uniqueness and algorithm, on an old maximal cone form
\[
 Q_\sigma=\{u\in M_\mathbb R:
          \langle u,v\rangle\geq-a_v
          \text{ for each selected ray in $\sigma$}\}.
\]
Every vertex is the solution of four independent active equalities.
Solve all such four-ray systems and retain just those satisfying
every inequality. The resulting minimum of linear functions is the
concave support envelope. Its maximal linearity cones, obtained from
the active ray sets, give the unique relatively ample fan over
$\sigma$. These constructions agree on common faces: a nonnegative
expression for a vector in a face can use only rays in that face.
For a feasible vertex $u$ take the full set
$\{v\in\sigma:\langle u,v\rangle=-a_v\}$ of selected rays on its
supporting plane. It can contain more than the four rays used to find
$u$. Merge coincident planes with this full set to recover the fan.

An actual relatively ample model has exactly this fan. A further
subdivision with the same linear support would give a contracted
curve of degree zero, contrary to ampleness. Conversely the relative
Proj of the support-inequality algebra recovers its fan of linearity.
A selected inequality that is not a genuine divisor facet must
therefore be rejected; inserting a redundant ray is not an extra
model. Together with \eqref{eq:coefficient-domain}, this gives a
complete finite domain, though the direct product may be much too
large for a useful enumeration.
\end{proof}

For any invariant integral divisor $D=\sum a_iD_i$, its complete
section basis is
\begin{equation}\label{eq:weil-section-domain}
 P(a)\cap M,\qquad
 P(a)=\{m:\langle m,v_i\rangle\geq-a_i\text{ for all }i\}.
\end{equation}
Completeness of the fan makes the recession cone of $P(a)$ zero.
Solve every independent set of four active equalities and keep a
solution precisely when it satisfies all the inequalities. If the list
is empty, return the empty section basis: every nonempty bounded
polyhedron has a vertex, including a polyhedron of dimension below
four. Otherwise take each coordinate minimum and maximum over the
retained vertices.
The resulting integer box contains every section; interval slicing
is an equivalent smaller enumeration. There is also a useful complete
control: these characters are in bijection with all effective
coefficient vectors in the same integral class, by $m\mapsto a+Vm$.
The sign is fixed by this formula.

\begin{remark}\label{rem:translation-effectivity}
Canonical normalization need not preserve effectivity. One must not
apply the nonnegative coefficient bounds of
Proposition~\ref{prop:finite-coefficients} to an arbitrarily translated
class representative. Either retain all effective representatives,
translate their full new-ray bounds by the same character, or prove
effectivity of the chosen representative. In a frequent useful case
the old divisor has exactly six sections, including the zero character.
All six must survive on the modified model, so zero survives and all
its translated new coefficients are nonnegative. The individual
certificates record where this argument applies.
\end{remark}

\subsection{The \texorpdfstring{$\Q$}{Q}-Cartier branch and its torsion cosets}
For each surviving $\Q$-Cartier choice of Section~\ref{sec:uniform}
on the eighteen adapted targets, solving the four-row system for
$a_i-1$ gives an $\eta\in M_\Q$ satisfying
$a_i-1=\langle\eta,v_i\rangle$ on all old rays. The explicit
solutions modulo $M$ appear in the model table below. Thus these
choices all have a rationally principal difference from $A_{X_0}$.
Choose a representative $\eta$. After an integral character
translation the old coefficients of $F$ are
$a_i=1+\langle\eta,v_i\rangle$. Subtract this rational principal
divisor, so that the normalized old coefficients are one. For
$B_F=F-A$, in this normalization, let $h(v)$ be its support height.
Then
\begin{equation}\label{eq:torsion-height}
 h(v)=1-a_v+\langle\eta,v\rangle
       \in\langle\eta,v\rangle+\Z,\qquad h(v_i)=0.
\end{equation}
Every genuinely new ray has $h(v)>0$. Indeed the concave profile on
the height-one slice of its smallest old cone is nonnegative and
zero on the old vertices. If it were zero at the interior point
corresponding to that new ray, expressing that point as a convex
combination involving any other point would force the whole profile
to be zero. Its support would be pulled back on that cone and could
not be ample on its positive-dimensional exceptional fiber.

For example the v06-895 class has $\eta=(0,0,1/2,1/2)$ modulo $M$.
If $v_3+v_4$ is odd, the normalized height is a half-integer. Rational
intersection computations alone cannot recover this residue.
The translated sections are precisely the points of $P_{X_0}\cap(M+\eta)$
satisfying
\begin{equation}\label{eq:height-section}
 \langle p,v\rangle\geq h(v)-1
\end{equation}
at every new ray. At least six distinct points must survive
simultaneously. Fix $v$ and list the values $1+\langle p,v\rangle$ in decreasing
order, once per coset section $p$, including ties. Above the sixth
entry at most five points satisfy \eqref{eq:height-section}. Thus the
sixth entry bounds $h(v)$ from above. Within this bound keep the
positive heights of the residue in \eqref{eq:torsion-height}.
This argument retains torsion; it does not replace $F$ by a Cartier
root or assume that either section ring is generated in degree one.

\subsection{Surface intersection energy and strict upper profiles}\label{subsec:surface-comparison}
We first justify the use of two divisors from $|kA_{X_0}|$ in
Section~\ref{subsec:two-cuts}. Suppose two models $h_i\colon W_i\to X_0$
with $\Q$-Cartier divisors $D_i$ agree over the complement of a closed
subset $B\subset X_0$ of dimension at most one, and that the $D_i$
agree under this identification. Write $A_i=h_i^*A_{X_0}$.
Choose $k$ such that $kA_{X_0}$ is very ample. A general divisor
$H_1\in|kA_{X_0}|$ meets $B$ in finitely many points, and a second
general divisor $H_2$ avoids these points. Thus the inverse images
of $H_1\cap H_2$ on the two models are the same surface $S$, with
the same restrictions of $A_i$ and $D_i$. On either model,
\[
 k^2 A_i^3D_i=(A_i|_S)\cdot(D_i|_S),\qquad
 k^2 A_i^2D_i^2=(D_i|_S)^2 .
\]
Taking Cartier multiples of $D_i$ justifies the formulas also for
rational divisors. Both fourfold intersection numbers therefore
agree across the two models. The surface $S$ may be singular.

An old two-cone is simplicial. In its saturated rank-two lattice,
write its height-one segment as $(p_i,1)$; consecutive selected
positions have positive integral lengths $\ell_i=p_{i+1}-p_i$.
In the transverse toric surface, adjacent invariant curves intersect
with multiplicity $1/\ell_i$. The principal character of height one
gives the internal self-intersection
$-(1/\ell_{i-1}+1/\ell_i)$. Thus, for a support-height difference
profile $E$ with zero endpoints, its negative exceptional square is
\begin{equation}\label{eq:surface-energy}
 \sum_i\frac{(E_{i+1}-E_i)^2}{\ell_i}.
\end{equation}
One can obtain the adjacent multiplicity by taking the finite lattice
cover in which the two adjacent primitive rays are a basis: its
degree is $\ell_i$, and projection formula divides the transverse
intersection by that degree. Intersections of old pullback classes
with the exceptional classes vanish by projection formula.
Blocks over distinct surfaces are orthogonal after the two general
hyperplane cuts. Multiply \eqref{eq:surface-energy} by the positive
degree $d_\sigma=A_{X_0}^2[V_{X_0}(\sigma)]$ of each original surface and
sum. This accounts for all contributions; the two divisors defining $S$ miss the curve and point strata.

In the normalized $\Q$-Cartier branch the profile is $E=h$, and
the required intersections give
\[
 -A^2 B_F^2=4.
\]
Use the complete unit-spaced lattice positions $v_0,\ldots,v_n$
on each original segment, whether or not all their rays are extracted.
For any six proposed surviving sections define
\begin{equation}\label{eq:surface-cap}
 G_0=G_n=0,\qquad
 G_i=\min_{p\text{ in those six sections}}
                  (1+\langle p,v_i\rangle)\quad(0<i<n).
\end{equation}
The minimum of these affine functions is concave and nonnegative;
lowering its endpoints to zero preserves concavity. The section
inequalities, interpolated between actual rays, imply $0\leq h\leq G$.

\begin{lemma}\label{lem:strict-energy}
For concave profiles $0\leq h\leq G$ with zero endpoints,
\[
 \sum_i(\Delta G_i)^2-\sum_i(\Delta h_i)^2
 =\sum_i(\Delta q_i)^2+
 2\sum_{i=1}^{n-1}q_i(2h_i-h_{i-1}-h_{i+1})\geq0,
 \qquad q=G-h.
\]
Equality holds if and only if $G=h$.
\end{lemma}
\begin{proof}
Expand $\Delta G=\Delta h+\Delta q$ and sum by parts; the boundary
terms vanish since $q_0=q_n=0$. Concavity makes the second sum
nonnegative. The first vanishes only for a constant $q$, which must
be zero. For a sparse ray set, summing the unit-interval contributions
on each linear interval gives exactly \eqref{eq:surface-energy}.
\end{proof}

Hence a cap with weighted energy below four is impossible. If its
energy is four, equality forces every profile, and relative ampleness
makes the surface rays exactly its strict corners. A ray at a linear
point would give degree zero on the corresponding exceptional curve.
The test covers any number of curve and point extractions.

For a non-$\Q$-Cartier old pushforward the same argument applies
after subtracting the linear interpolation of its two old coefficients
on each segment. If those coefficients are $a_0,a_n$, put
\[
 \ell(i)=-\frac{(n-i)a_0+i a_n}{n},\qquad
 E_i=\psi_F(v_i)-\ell(i),\qquad
 G_i=\min_{m\text{ in six sections}}\langle m,v_i\rangle-\ell(i)
\]
at interior positions and set the endpoints to zero. Once again
$0\leq E\leq G$, and Lemma~\ref{lem:strict-energy} applies. The
old quadratic contribution is computed on an old-ray simplicial
reference; exceptional terms are orthogonal to its pullback on the surface $S$ of Section~\ref{subsec:surface-comparison}. It must be retained in the required energy. For
example the audited v06-896 classes give respectively required energies
$2/3,19/6,19/6,2/3$, rather than the uniform value four. The
target-specific calculation supplies that old contribution; the
$\Q$-Cartier normalization is not imposed on this other branch.

\subsection{Curve roofs, point changes and exact volume comparisons}\label{subsec:one-cut}
Section~\ref{subsec:surface-comparison} compared intersection numbers
by restricting to a surface cut out by two divisors. If the two models
and their $\Q$-Cartier divisors agree away from finitely many points of
$X_0$, a single general member $H\in|kA_{X_0}|$ already avoids that
set. Its inverse image $H'$ is the same threefold on both models. In
particular $kA_iD_i^3=(D_i|_{H'})^3$, so the cubic intersection $A_iD_i^3$
agrees as well. Deleting the inequalities for rays over points and
forming the resulting coherent model changes only those fibers.
We may therefore use that model to compute the cubic.

Suppose a surface configuration and six surviving sections have been
fixed. Construct its coherent support envelope on each old cone.
A proposed further ray must have height strictly greater than this
envelope: otherwise its inequality already follows from the retained
ones, and adding more inequalities cannot make it necessary. Its
allowable heights are finite by the coefficient or section bounds.
For every curve ray take its largest admissible height, impose all
these inequalities, and discard redundant ones. Denote the coherent
model by $V_{\max}$; no point ray is imposed.

\begin{proposition}\label{prop:maximal-curve-bound}
Fix the old and surface support data and complete allowable curve-height
lists. For every allowed modified model $W$, let $D_W$ be its relatively
ample rational Cartier divisor, and let $D_{\max}$ be the divisor on
the coherent maximal-curve model constructed above. Then
\[
 AD_W^3\geq AD_{\max}^3.
\]
If equality holds, their entire support roofs agree on every old
three-cone. All curve rays and their heights are then forced to be
those of $V_{\max}$. Point extractions remain possible, within their
finite height lists. This applies to arbitrary fixed integral old
coefficients with $D=F$, and to the normalized $\Q$-Cartier setting
with $D=B=F-A$.
\end{proposition}
\begin{proof}
Delete only the point inequalities from the actual model to obtain
$V_W$. The restriction to $H'$ at the start of Section~\ref{subsec:one-cut} preserves $AD_W^3$.
The maximal roof imposes all its curve inequalities with heights
at least as large. For sufficiently small positive rational $t$,
relative ampleness makes $A+tD$ ample on both coherent models, with
polytopes
\[
 P(t)=\{x:\langle x,v\rangle\geq-1+t h(v)
                          \text{ on every retained ray}\}.
\]
Thus $P_{\max}(t)\subset P_{V_W}(t)$. Their old and surface
support data agree: a roof restricted to a face uses only its rays.
The two-divisor calculation in Section~\ref{subsec:surface-comparison}
identifies $A^3D$ and $A^2D^2$ on the two models. Together with
$A^4=20$, these give equality of the volume coefficients through degree two. With volume normalized by $4!$, the difference is
\[
 4t^3\bigl(AD_W^3-AD_{\max}^3\bigr)
   +t^4\bigl(D_{V_W}^4-D_{\max}^4\bigr)\geq0.
\]
Divide by $t^3$ and let $t$ decrease to zero to prove the bound.

For strictness, suppose the roofs differ on an old three-cone
$\sigma$. In a vector-space complement to the direction of the
dual anticanonical edge, take the transverse three-dimensional
polyhedra with inequalities $\langle y,v\rangle\geq h(v)$ for
the rays in $\sigma$. They have the same recession cone and
nonempty interiors: a large multiple of a functional strictly
positive on the strongly convex cone satisfies every inequality
strictly. The maximal polyhedron is a proper subset of the other,
since their support infima differ. There is a bounded open
three-ball $U$ inside the latter and outside the former; perturb
a strictly violating point into the interior if necessary.

Choose a positive-length closed segment $J$ inside the relative
interior of the dual edge. All inequalities outside $\sigma$
have uniform positive slack there. For small $t$, the tube $J+tU$
therefore lies in $P_{V_W}(t)\setminus P_{\max}(t)$ and has
volume $ct^3$ for a constant $c>0$. The cubic difference is strictly
positive. Equality consequently forces the roofs to agree on all
old three-cones. Relative ampleness identifies their linearity fans
and disallows redundant subdivisions, giving precisely the asserted
curve rays and heights. Point rays are interior to old four-cones
and do not change these restrictions. The proof uses fixed old heights,
which may be nonzero: on the dual edge the anticanonical equalities
still have value $-1$, and scaling transversely gives exactly the
inequalities $\langle y,v\rangle\geq h(v)$ used above. Thus the
same strictness argument applies to the integral old-coefficient case.
\end{proof}

There is also a useful quartic bound. If $V$ omits only point
inequalities from a model $W$, their lower volume coefficients
agree and $P_W(t)\subset P_V(t)$. Hence $D_W^4\leq D_V^4$.
For a curve or point comparison, the reference can have a different
Cartier Picard rank; it is a device for bounding intersections,
not another assumed geometric fiber. Nonsimplicial cones and
walls of the height domain are retained throughout.

We record how the numerical invariants in these finite checks are
computed. For each height choice the supporting-plane algorithm in
Proposition~\ref{prop:finite-coefficients} gives all cones. At a
small rational $t>0$ its potential polytope vertices are
$p_\sigma+t u_\tau$, where $p_\sigma$ is the anticanonical vertex
and $u_\tau$ the local supporting character. Checking every ray
inequality, with strictness for the inactive ones, certifies the
common fan on a positive interval of $t$: each slack is affine
in $t$. Facets and their full vertex sets are checked by affine
rank, so a selected nonfacet is rejected.

Normalized volume is an exact sum of determinants of four-simplices.
One can use pulling triangulations, or subdivide every face using its
vertex barycenter and join facet pieces to the polytope barycenter.
Both use rational coordinates. They give the polynomial
\[
 (A+tD)^4=A^4+4tA^3D+6t^2A^2D^2+4t^3AD^3+t^4D^4.
\]
A separate evaluation at four distinct positive rational values,
together with the independently known constant $20$, verifies all
coefficients of a polynomial of degree at most four. Cartier rank
is computed from the full cone support equations modulo global
linear functions, not by subtracting four from the number of rays
on a nonsimplicial fan.

For a retained integral divisor, the exact local support characters
give its Cartier index as the least common multiple of their
denominators. Nefness is checked by testing every local support
character against every ray inequality globally. For a nonempty rational section polytope $P$ with $2P$ a lattice
polytope, the Ehrhart function is a quasipolynomial of degree
$\dim P\leq4$ and period dividing two \cite[Theorem~3.23]{BR}.
Thus its restriction to either parity has degree at most four.
Five distinct values in each parity determine it there, including
when $P$ lies in a proper affine subspace. This tests the complete section dimensions; it does not
prove generation in degree one.

In the orientation tables of \cite[\S6]{CA}, the first point list
uses the largest allowed height on every optional curve ray.
For a point ray $v$ let $r(v)$ be the roof so obtained in the
normalization with old heights $-a_i$. The printed heights are all
integers $h$ with
\[
 r(v)<h\leq \min_{u\in U}\langle u,v\rangle .
\]
Once a particular curve configuration is chosen, compute its roof
again. Dropping a curve inequality can lower the roof and admit
further point heights. Point choices used for a given curve
configuration are tested over that configuration's own roof.

\subsection{The common \texorpdfstring{$\Q$}{Q}-Cartier model cover} The ray inventories, section sets and support profiles for the twelve cosets are given in \cite[\S6]{CA}.

The twelve surviving cosets all have six sections and surface energy
four. Equality forces their strict surface corners. The coset
coordinates below use the original lattice of each record.
\begin{center}\small
\begin{tabular}{lccc}
\toprule
Target & $\eta\bmod M$ & Surface rays & Curve outcome\\
\midrule
v06-841 & $(\tfrac12,\tfrac12,\tfrac12,0)$ & 6 & separate 512-domain\\
v06-895 & $(0,0,\tfrac12,\tfrac12)$ & 4 & 4 forced\\
v06-896 & $(0,\tfrac12,\tfrac12,0)$ & 4 & 4 forced\\
v06-898 & $(0,\tfrac12,0,\tfrac12)$ & 4 & 4 forced\\
v07-102 & $(\tfrac12,\tfrac12,0,0)$ & 8 & 8 forced\\
v07-121 & $(\tfrac12,\tfrac12,0,0)$ & 8 & 6 forced\\
v07-211 & $(0,\tfrac12,\tfrac12,0)$ & 8 & 6 forced\\
v07-338 & $(0,\tfrac12,\tfrac12,0)$ & 8 & 8 forced\\
v07-425 & $(\tfrac12,0,\tfrac12,0)$ & 8 & 6 forced\\
v07-4023 & $(\tfrac12,\tfrac12,0,0)$ & 8 & separate 64-domain\\
v08-060 & $(\tfrac12,\tfrac12,0,0)$ & 8 & 8 forced\\
v08-075 & $(\tfrac12,\tfrac12,0,0)$ & 8 & 6 forced\\
\bottomrule
\end{tabular}
\end{center}
For these rows the normalized required volume is
\begin{equation}\label{eq:normalized-required-volume}
 (A+tB_F)^4=20-24t^2+6t^4.
\end{equation}
The maximal-curve lower cubic is zero in the ten forced rows;
Proposition~\ref{prop:maximal-curve-bound} forces their full curve
data. It is $-2$ for v07-4023, where the separate domain is needed.

Each of the ten equality rows has exactly two further point rays,
each with the single admissible height one. Number optional rays
from zero. A \emph{mask} for a subset $I$ is the integer
$\sum_{i\in I}2^i$. With two rays, $0,1,2,3$ select neither, the
first, the second and both, respectively. The four masks
all have Cartier rank two and the required intersections through
degree three; their $B_F^4$ values are respectively $8,6,6,4$.
Thus only masks 1 and 2 survive. In each row an explicit integral
lattice involution identifies those models with their actual
primitive Weil divisors, including torsion. The certificate checks
every cone and coefficient, rather than just numerical classes.

For v06-841 there are nine optional rays, one height each. All 512
subsets are covered: 240 fail the selected-facet test and 44 have
wrong Cartier rank. The 228 remaining full volume polynomials leave
only masks 13 and 21, which are integrally polarized-isomorphic.
For v07-4023 all 64 curve choices are covered: 28 have a selected
nonfacet, 35 have wrong cubic and one curve roof survives. Its eight
point choices leave masks 1 and 4, again integrally
polarized-isomorphic. These two exceptional finite domains are not
replaced by the maximal-curve equality argument.

For each fan solve the supporting equations on all maximal cones. The retained rationally Cartier representatives have nef primitive divisor of Cartier index two. The indices and the additional section counts for every model used in the pair arguments appear with its fan in \cite[\S6]{CA}.

The twelve surviving rationally Cartier cases each require one
polarized representative. The next sections apply the quadric and
center obstructions to these representatives and to the remaining
integral classes.
\section{Necessary charts for quadric--center pairs}
\label{sec:pair-charts}

In an ordinary presentation the quadric ring has six linear generators
and one quadratic relation. A weighted presentation can require
additional generators of degree two. In either case a necessary chart
records coefficients of relations, center generators and opposite
sections. Its equations express identities or rank conditions that
hold for every family of Definition~\ref{def:normal-toric} with this
model. After completing at the toric point and choosing bases, such
a family gives a morphism $\operatorname{Spec}\C[[t]]\to N$, where $N$
denotes the chart. We call such a morphism an arc induced by the family.
An arbitrary arc of $N$ satisfies the chosen equations and may require
further conditions to come from a quadric and its blowup center.
The linear rows below are differentials of the chosen equations. Their
common kernel bounds the tangent space. To deduce a statement about
an entire arc we use the homogeneous equations and
Lemmas~\ref{lem:positive}--\ref{lem:characters}.

\subsection{Lifting the complete presentations}
On the central model write
$S_F=\bigoplus_{j\ge0}H^0(W,\OO_W(jF))$. This ring contains every
section in each degree. Whether the linear sections generate it can
therefore distinguish a proposed limit from a smooth quadric. Let
$e$ denote the section with divisor $E_0=4F-A$, and write the two
distinguished subspaces as
\[
 Q_4=eH^0(W,A)\subset(S_F)_4,\qquad
 R_{\rm opp}=e^2H^0(W,2A-F)\subset(S_F)_7 .
\]
The degrees follow from $A+E_0=4F$ and $(2A-F)+2E_0=7F$.
The second space carries the six linear sections of the other quadric into
the ring for the chosen contraction. The identification with all six
special sections uses the count in Lemma~\ref{lem:actual-incidence}.
Now both $Q_4^2$ and $(S_F)_1R_{\rm opp}$ lie in $e^2H^0(W,2A)$,
which has dimension 45. The same containment in a free module of
rank 45 holds over the DVR. On v07-207 the quartic products span
only 41 dimensions. Adjoining the products with the opposite sections
raises this to 45, so a central minor of size 45 lifts to a unit.
This proves equality over the DVR and explains why we keep the
six-plane in each coordinate change. The four further product bounds
are given in Section~\ref{sec:incidence-components}.

Take the finite base change of Proposition~\ref{prop:local-complete},
choose one of the models of Proposition~\ref{prop:quadric-adapted}
and complete the new base at its marked toric fiber. Its completed
local ring is $D=\C[[t]]$. Let
$R=\bigoplus_{d\geq0}R_d$ be the full primitive section algebra.
In the cases used below, the center comparison of
Section~\ref{sec:flat-centers}, including its explicit low-degree
check, supplies a homogeneous ideal $K\subset R$ with both $R_d$
and $(R/K)_d$ finite free and compatible with reduction. Write the
special fiber $\bar R=R/tR$ and its center ideal
$\bar K=K/tK\subset\bar R$ (the quotient is flat). Their presentations are
\[
\begin{gathered}
 \bar R=S/J_0,\quad \bar R/\bar K=S/L_0,\quad
 S=\C[x_1,\ldots,x_n],\\
 J_0=(f_1,\ldots,f_r),\quad
 L_0=J_0+(q_1,\ldots,q_s),
\end{gathered}
\]
where the variable section degrees are positive and $J_0\subset L_0$.
Thus $\bar R_d=(R/tR)_d$ is the special degree-$d$ piece, while
$R_d$ is the free module over the DVR.
The generators, relations and center ideal in these presentations
are complete, as checked by the target's exact ring certificate.
The generators retain the full scheme structures. For a moving
subspace, \emph{graph coordinates} mean writing a basis with an
identity matrix in fixed pivot positions. This is possible over the
DVR whenever the corresponding central minor is nonzero. A
\emph{gauge} fixes a coefficient by an invertible change of variables
on the actual family followed by this normalization.

\begin{lemma}\label{lem:canonical-pair-lifts}
Choose homogeneous monomial complements $T_d$ and $U_d$ to
$(J_0)_d$ and $(L_0)_d$ in each degree used. Every actual family
admits a presentation whose lifted relations and ideal generators are
\[
 F_i=f_i+\sum_{m\in T_{\deg f_i}}c_{im}m,\qquad
 Q_j=q_j+\sum_{m\in U_{\deg q_j}}b_{jm}m,
\]
with all coefficients in $tD$. If a further geometric section module
is saturated in $R_e$, choose a basis $r_1,\ldots,r_k$ of its central
fiber and distinct pivot monomials $p_1,\ldots,p_k\in T_e$ such that
the coefficient of $p_j$ in the normal form of $r_i$ is $\delta_{ij}$.
Such a basis exists by row reduction. Fix homogeneous polynomial lifts
of the $r_i$. Its normalized basis in the moving quotient has the unique graph form
\[
 R_i=r_i+\sum_{m\in T_e\setminus\{p_1,\ldots,p_k\}}a_{im}m.
\]
Every coefficient in these displayed complements is allowed as an
ambient chart coordinate. The normalization imposes no condition on
the actual family.
\end{lemma}
\begin{proof}
Lift all central algebra generators to $R$. In each section degree,
the resulting polynomial map $S_D\to R$ is surjective by Nakayama:
its finite cokernel reduces to zero. Its kernel $J_D$ is degreewise
free with reduction $J_0$, since both the polynomial module and its
quotient are free over the DVR. Projection of $(J_D)_d$ onto
$(J_0)_d\otimes D$ along $T_d\otimes D$ is an isomorphism, as
its central determinant is nonzero. The inverse images of $f_i$
give exactly the displayed $F_i$. They generate $J_D$ degreewise
by Nakayama, because their central reductions generate $J_0$.

The inverse image $L_D$ of $K$ is the kernel of the polynomial
map to $R/K$. The same argument normalizes its $q_j$ along $U_d$;
together with the $F_i$ these generate $L_D$. In degree $e$,
the quotient identification makes $R_e$ free on $T_e$. The
vectors consisting of the chosen lifts of the $r_i$ together with the
nonpivot monomials give a basis of $R_e$: their reduction has unit
determinant. Projection of the saturated module onto the first $k$
coordinates in this basis is an isomorphism by reduction modulo $t$.
Pulling back the coordinate vectors gives the asserted graph. Changing
the lifts gives another coordinate chart; in particular, reducing a lift
by a moving relation changes its differential. All these operations use inverses of finite matrices whose
constant determinants are nonzero.
\end{proof}

\paragraph{Opposite-section lifts for the ordinary matrices.}
In M21, M25, M27 and M32 use the ordered polynomials
$R_0,\ldots,R_5$ in \cite[\S8]{CA}. They are the normal forms of
the factored central sections modulo the fixed central quadric, in
the chart's printed order. Hold these polynomials fixed while varying
the quadric and the graph coefficients. Indeed, if a factored lift
is $R_i+H_iq$, then on $q+\epsilon m=0$ it differs from $R_i$ by
$-\epsilon H_i m$ modulo $\epsilon^2$. Projection along the six
central pivots gives the change in graph coordinates. The choice
enters both the product derivatives and the normalization of controls.

The additional section modules in applications come from multiplication
by powers of the actual exceptional section, as in
Lemma~\ref{lem:saturated-products}. One useful variant does not
require nefness of the source class. Suppose an ordinary divisorial
sheaf on the total space has a known generic section dimension $k$
and exactly $k$ sections on $W$. Its global sections form a free
rank-$k$ module whose reduction injects into the special sections
by Lemma~\ref{lem:ordinary-restriction}. Equal dimensions make that
injection an isomorphism. Multiplication by an exceptional section
that remains nonzero on integral $W$ is then a split injection
between the corresponding free section modules, by a unit minor.
This supplies saturated opposite-quadric section spaces when their
central dimension is checked. No nefness of that opposite class
on the chosen model is assumed.

\subsection{Finite rank equations and their linearization}
Fix a finite degree bound $D_0$ containing every relation and product
identity used in a given certificate. Over the affine space of all
coefficients in Lemma~\ref{lem:canonical-pair-lifts}, form for each
$d\leq D_0$ the matrix of all monomial multiples of $F_i$ of degree
$d$, in the monomial basis of $(S_D)_d$. Choose columns whose
central values are a basis of $(J_0)_d$ and append the fixed
complement $T_d$. Invert the determinant of this square matrix.
Require the $T_d$ coordinates of every remaining ideal column to
vanish in that basis. These are regular equations on the open subset
and say precisely that the degree-$d$ quotient is free on $T_d$.
Use the same construction with $F_i,Q_j$ and $U_d$ for $L_D$.
Zero-dimensional ideal pieces require no pivot columns.

These finite inverses give regular quotient normal-form maps through
degree $D_0$. They do not assert that a central Gr\"obner basis
remains a Gr\"obner basis after deformation. The latter assertion
is not needed. An actual family satisfies every one of these rank
equations because its complete quotients are degreewise free, and
all inverted determinants have nonzero central values.

For a finite list of products of the normalized sections, form its
matrix in one of these quotient bases. If geometry places the products
in a saturated free submodule of rank $k$, impose all minors of
size $k+1$. When the central products span that module, invert a
chosen central $k$-minor. These are again necessary equations and
open conditions satisfied by every actual family. They apply to
the actual spaces from the mixed-Euler calculation, not merely to
the dimension of the span of products on a central toric ring.

\begin{lemma}\label{lem:rank-linearization}
For a matrix of central rank $k$ with a chosen invertible $k$-minor,
the differential of the rank-at-most-$k$ equations is the condition
that its derivative induce zero from the central kernel to the
central cokernel. In particular a central relation among product
columns gives its derivative modulo the central column span as a
genuine necessary linear equation of the finite chart.
\end{lemma}
\begin{proof}
Write the matrix, after row and column permutations, as
$\left(\begin{smallmatrix}A&B\\ C&E\end{smallmatrix}\right)$
with $A$ invertible. The rank equations are exactly
$E-CA^{-1}B=0$. Differentiating this Schur complement at the central
point is the induced map on its kernel and cokernel. Changes of
pivot basis give the same linear condition. For instance, at
$\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$ the kernel
is the second source line and the cokernel is the second target line.
The derivative of the determinant is the lower-right entry of the
perturbation, exactly the induced map between these lines.
\end{proof}

Likewise any certified syzygy among the $f_i$, or among the combined
$f_i,q_j$, is a central kernel vector in the appropriate degree.
Its derivative modulo $J_0$ or $L_0$ is therefore a differential
of an actual rank equation. If a computed tangent space uses a full
syzygy generating set, its largest section degree is included in
$D_0$. A smaller obstruction certificate may select fewer genuine
rows; it then bounds the tangent from above, which suffices. It
may not discard coefficient directions by restricting to a smaller
presentation chart without a justified normalization.

\subsection{Homogeneity and genuine coordinate changes}
Assign each variable its full torus character, including its section
degree. The central toric equations, monomial complements and selected
product columns are homogeneous. A coefficient of a monomial $m$ in
a lift of $g$ has character
\begin{equation}\label{eq:coefficient-character}
 \chi(m)-\chi(g).
\end{equation}
This convention describes the action on the coefficients of a
presentation after substituting scaled variables and dividing by the
weight factor of the central equation. In
Section~\ref{sec:early-formal} the parameter multiplying a correction
is assigned the opposite weight so that the entire equation is
homogeneous. Reversing all weights interchanges the two conventions.
For instance, with $\wt(z)=1$ and the linear variables of weight
zero, the coefficient of $z$ in the presentation $be-c^2+uz$
has substitution weight $1$. To make the polynomial homogeneous of
weight zero when variables and parameters are graded together, one
assigns $u$ weight $-1$.
With this action all matrices transform by diagonal row and column
scalings. Their rank equations are invariant. The pivot determinants
are homogeneous; after the indicated scalings their nonzero value at
the fixed central point gives weight zero. The completed chart is
therefore defined by homogeneous power series in the full coefficient
variables. Arbitrary formal arcs in it need not be equivariant.

The coordinate gauges used below are actual substitutions of the
weighted polynomial presentation, followed by the canonical
normalization above. For example
$x_j\mapsto x_j+h m$ is an automorphism when $m$ has the same
section degree and omits $x_j$, with inverse obtained by $h\mapsto-h$.
For $m=x_j$ it is multiplication by $1+h$, invertible formally at
$h=0$. Compositions with $h\in t\C[[t]]$ preserve the actual
family, its center and the distinguished section subspaces.
Canonical renormalization uses unit-determinant matrices, so its
coefficients are formal power series in the old coefficients and
the gauge parameters.

An invertible central gauge Jacobian solves the selected coefficient
conditions recursively to all orders by
Lemma~\ref{lem:gauge}. After imposing these homogeneous
gauges, Lemmas~\ref{lem:positive} and
\ref{lem:characters} apply to the remaining necessary chart.
Each application must exhibit the actual coordinate orbit and the
selected rows' membership in the linearized rank equations. A tangent
dimension or a weight list by itself does not prove that premise.

Two one-dimensional kernels illustrate the difference.
For v06-841 the kernel is the derivative of $z\mapsto z+hy$.
A coefficient with unit derivative in $h$ fixes this freedom to all
orders (Lemma~\ref{lem:gauge}). For v07-207 the surviving coefficient
is $u$ in \eqref{eq:v207-line}. Polynomial identities along the full
line verify the necessary equations for every $u$. The geometric
argument in Section~\ref{subsec:v207} then forces $u$ to be nonzero
on the generic fiber of any actual arc.

\subsection{A generic smooth quadric forces a nonzero discriminant}
We give one recurring final contradiction in explicit form. Suppose
the full primitive algebra has six degree-one generators
$x_1,\ldots,x_6$, two degree-two generators $z,y$, and three
degree-two relations. In a normalized family write them as
\[
 F_i=c_{iz}z+c_{iy}y+Q_i(x),\qquad 0\leq i\leq2.
\]
Other relations have degree at least three. Define
\begin{equation}\label{eq:quadric-discriminant}
 Q(x)=\det\begin{bmatrix}
 c_{0z}&c_{0y}&Q_0(x)\\
 c_{1z}&c_{1y}&Q_1(x)\\
 c_{2z}&c_{2y}&Q_2(x)
 \end{bmatrix},\qquad
 \mathcal D=\det\operatorname{Hess}_x Q.
\end{equation}
On the generic fiber $\mathcal D\ne0$. Indeed its complete
primitive section ring is the ring of a smooth quadric fourfold,
so it is generated in degree one. The $3\times2$ matrix of $z,y$
coefficients must have rank two; otherwise a degree-two generator
would survive modulo products of degree-one elements. The unique
relation combination eliminating both is its cofactor combination
$Q$, a nonzero multiple of the quadric's unique relation. The
six-variable Hessian is invertible because that quadric is smooth
in characteristic zero. Higher-degree relations do not change this
degree-two conclusion.

Let $g_z,g_y,g_j$ be the augmented variable characters and $d_i$
the characters of the three central quadratic equations. Formula
\eqref{eq:coefficient-character} shows that a coefficient of
$x_jx_k$ in $Q$ has character $\delta+g_j+g_k$, where
$\delta=g_z+g_y-d_0-d_1-d_2$. Therefore
\begin{equation}\label{eq:discriminant-character}
 \chi(\mathcal D)=6\delta+2\sum_{j=1}^6g_j.
\end{equation}
Its section-degree coordinate is zero. If the gauged necessary
chart's parameter characters cannot sum to this character, the
homogeneous parameter lemma forces $\mathcal D=0$ on every formal
arc. This contradicts smoothness of the quadric supplied by Proposition~\ref{prop:local-complete}. A linear
functional nonnegative on all parameter characters and negative
on \eqref{eq:discriminant-character} is a short sufficient
certificate for that nonmembership.

\paragraph{One procedure for the eighteen targets.}\label{guide:procedure}
Fix the fan of $X_0$ and one class $h_*F\in\Cl(X_0)$ satisfying \eqref{eq:uniform-domain} and the tests in Section~\ref{sec:uniform}.
For each oriented class the proof proceeds as follows.
\begin{enumerate}
\item Enumerate the allowed ray--height pairs as in
Section~\ref{sec:finite-domains}. For each mask keep the actual facets
of the halfspace intersection and its domains of linearity. Impose the
successive intersection and section tests at the stages where they are
necessary. Identify two models by giving a lattice isomorphism carrying their fans and divisor classes to one another. A class can have several surviving models.
\item For a surviving model, form its complete primitive ring, the
homogeneous ideal of the scheme center, and the space of opposite
sections. Fix the listed monomial complements in each degree.
Lift the quotient and the six-dimensional opposite space by
Lemma~\ref{lem:canonical-pair-lifts}. Before imposing gauges the
coefficient inventory includes all the listed characters, of either sign.
\item There are two sources of equations. A represented syzygy
of the base and center generators gives a quotient equation.
For a product map $M$ of prescribed rank, take a central relation
$c\in\ker M_0$ and project $(dM)c$ to $\operatorname{coker}M_0$.
This is the derivative of a necessary minor, by
Lemma~\ref{lem:rank-linearization}. Compute $dM$ by the product rule
in the moving quotient, including the derivative of its defining
relations. The opposite sections enter these multiplication maps.
For example, preserving the ranks of the center quotients alone does
not impose the required rank of $Q^2+A_1 R_{\rm opp}$.
The monic Gr\"obner basis used to represent the ideal need not be
reduced. Counts of strict critical-pair reductions include pairs whose
induced syzygy on the original generators is zero. For example, the
ordinary v08-076 chart uses 23 elements (14 after reduction); 13 of its
253 pairs induce the zero syzygy. A row count that lists gauges
separately as a subcount includes them in the total.
Each selected product row records the map, relation and projection
used to obtain it.
\item Apply invertible polynomial coordinate changes and express the equations again in the chosen monomial bases (Lemma~\ref{lem:gauge}). A nonzero minor of their infinitesimal
action on the gauge coordinates permits formal inversion. The
independent rows in a character block then give an \emph{upper}
bound on the tangent space of the sliced necessary chart. An exact
kernel of a selected matrix still requires an arc, an auxiliary family,
or further equations to decide which directions lift.
\item Keep the character grading in formal elimination.
An invertible minor solves for its pivot coordinates by homogeneous
power series. If the remaining parameters cannot supply a character
belonging to a required coefficient, that coefficient vanishes at all
orders. If a remaining positive parameter can be nonzero, the indicated
rescaling and case split lead to a new pair. Repeat the chart test at
that pair. Where the proof needs equality with an auxiliary family,
it supplies a family in the necessary scheme and an invertible
Jacobian on the remaining parameters. Finally compare the resulting
generic ring or scheme center with the quadric contraction of the
generic fiber.
\end{enumerate}

The same center Hilbert polynomial is required of every candidate
that reaches this calculation. It does not distinguish the branches
in the tables. At v07-243, for instance, the first positive block
leaves a plane; the later product equations and the component of the
limiting center are essential to the argument. The eighteen subsequent
proofs identify the surviving parameters and the geometric contradiction
in each case.

\paragraph{Reading the linear systems.}
In the normalized graph $g_i+\sum_m b_{im}m$ the tangent direction
indexed by $g_i@m$ has character $\chi(m)-\chi(g_i)$. The corresponding
dual coordinate has the negative character. When using coefficient
weights for a whole chart, take the displayed spatial cocharacter and
the monomial-minus-generator convention throughout; reversing to the
dual action reverses all signs. The sign selection in a first-stage
matrix restricts the tangent calculation. The full coefficient chart
still enters homogeneous elimination and the valuation argument of
Lemma~\ref{lem:rescaling}. The five product ranks, the ordered column
convention and the opposite-plane basis changes are recorded in
\cite[\S1, \S\S7--8]{CA}.

A pair row is the derivative of a syzygy of the equations of the pair.
In the first stage one distinguishes base syzygies from syzygies of the
full center. In an ordinary chart the latter are the rows labeled S in
\cite[\S8]{CA}. A block counted by a positive-rank minor carries at
least one equation. The block dictionaries in \cite[\S7]{CA} count every
character occurring among the selected columns. For v06-895, v06-896, v06-898,
v07-243, v07-207 and rationally Cartier v07-211 the respective numbers
of character classes are $32,32,33,34,31,31$, of which $31,31,32,32,30,30$
carry a positive-rank minor. A strict pair of a stated ordered
Gr\"obner basis is indexed by two distinct members $i<j$, including
pairs with relatively prime leaders. Reduce their $S$-polynomial to
zero with leaders strictly below the least common multiple. Thus a
basis of $b$ members has $\binom b2$ such tests. Perform the base tests
separately where indicated. The ranks use the selected rows in the stated degree range. The specific bases and monomial orders for the families appear alongside their equations in \cite[\S7]{CA}.
\subsection{Three consequences for the contraction}
The following observations record the implications shared by several
branches in Section~\ref{sec:adapted-targets}.

\begin{lemma}\label{lem:line-rescaling}
Consider a normalized, torus-equivariant presentation as in
Section~\ref{sec:pair-charts}. Suppose that all positive coordinates
have weight one, one of them is $u$, and the others are homogeneous
series in $u$ and nonpositive coordinates $c$, without linear terms.
Suppose the coordinate action on coefficients is induced by graded
changes of variables and of the equation and section bases. Along any
arc centered at the origin with $u\ne0$ in its fraction field, the
rescaled presentation has residue $(u,c)=(1,0)$ with every other
positive coordinate zero. If the special quotients there have the
generic Hilbert functions, the rescaled graded quotients are flat.
\end{lemma}
\begin{proof}
Each positive series is $u\Psi(u,c)$ with $\Psi$ in the maximal
ideal: each monomial of weight one contains $u$, and there is no
linear term. Evaluate on the arc first. Acting over the fraction
field by $u^{-1}$ multiplies a coefficient of weight $w$ by $u^{-w}$.
This sends $u$ to one, sends the other positive coordinates to elements
of the maximal ideal, and preserves integrality and zero residue for
each nonpositive coordinate. The substitution is invertible on the
generic fiber. In each degree the resulting quotient is a finite
module over a DVR; equality of its rank and its special dimension
implies freeness. This works for any positive valuation of $u$.
\end{proof}

\begin{lemma}\label{lem:ordinary-singularity}
Suppose an actual arc has been put in an ordinary six-variable
quadric chart.
\begin{enumerate}
\item If the central quadric omits $x_i$, and a functional on block
characters is negative on the coefficients of every $x_ix_j$,
then full column rank in every negative block forces the generic
quadric to be singular.
\item Suppose a coordinate point lies on the generic center. If the
differentials of its local defining equations on an affine chart of
$\PP^5$ span a space of dimension less than three there (including the
quadric equation), the generic center cannot be a smooth surface.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case formal elimination leaves only parameters of
nonnegative weight. Lemma~\ref{lem:characters} makes every coefficient
of negative weight zero in the completed local ring. The generic
quadric therefore omits $x_i$. At the $i$th coordinate point
all its terms and all first partials vanish. This locates a singular
point of the generic quadric in the normalized coordinates. Changing the sign of the functional gives the positive-weight
version. In the second case the Zariski tangent space in the smooth
affine fivefold has dimension greater than two.
\end{proof}

\begin{lemma}[Rescaling a formal pair]\label{lem:rescaling}
Suppose the graph coordinates of a graded pair over a complete DVR are homogeneous formal series in positive functions $p_i$ of weights $d_i>0$ and functions $c_j$ of weights at most zero, all in the maximal ideal. If a positive function is nonzero, after ramification put $n=\min_{p_i\ne0}\operatorname{ord}(p_i)/d_i\in\Z$. Applying the inverse cocharacter with exponent $n$ gives integral coefficients. Their residues in positive weight are the pure polynomial expressions in the normalized residues of the $p_i$; at least one such parameter is nonzero. Homogeneous equations still hold. If the residue pair has the generic Hilbert functions, the transformed pair is degreewise flat.
\end{lemma}
\begin{proof}
For a term $p^\alpha c^\beta$ of weight $w$, the valuation is at least $n\sum d_i\alpha_i\ge nw$, with strict inequality if any $c_j$ occurs. Divide by $\tau^{nw}$. At a fixed positive weight there are finitely many pure monomials, and the evaluated series converges before division by this fixed power. Nonpositive graph entries have zero residue. This calculation also applies to the graph coordinates of the opposite plane. Homogeneous relations can be divided by their weight powers before taking residues. The generic coordinate change is invertible. In each degree equality of special dimension and generic rank rules out DVR torsion; taking a Veronese and localizing gives the projective flat pair. If every positive function vanishes, the positive entries vanish by homogeneity and the unrescaled pair is handled in its own chart.
\end{proof}
\section{Transporting obstructions between pair neighborhoods}
\label{sec:incidence-components}

Some exclusions compare several special pairs. A connecting curve by
itself cannot rule out an additional deformation branch at an endpoint.
For example the horizontal axis in $xy=0$ reaches the origin, where
the vertical axis contributes a second tangent direction. This explains
why we need a tangent bound at the point reached by a pencil.
We first construct one finite-type scheme containing all the relevant
charts, and then give the local-ring arguments that exclude additional
branches and nilpotent structure. These arguments do not identify that
scheme with a moduli space of Fano varieties.

\subsection{The intrinsic ordinary and weighted pair schemes}
Let $S=\C[a,b,c,d,e,f]$ with all variables of degree one. Over
$\PP(S_2)$, whose points are nonzero quadrics up to scalar, let
$\mathcal A_d$ have fiber $(S/(q))_d$. Multiplication by a nonzero
quadric is injective in every degree, so these are vector bundles.
Their ranks in degrees $2,4,7$ are $20,105,540$. Over this base form
the relative Grassmann bundles of nine-planes $Q\subset\mathcal A_4$
and six-planes $R\subset\mathcal A_7$. The ambient dimension is
\[
 20+9(105-9)+6(540-6)=4088.
\]
For subspaces $U\subset\mathcal A_i$ and $V\subset\mathcal A_j$,
write $UV$ for the image of multiplication in $\mathcal A_{i+j}$.
Thus $Q^2$ below denotes a span of products.
Define a locally closed scheme $N$ by the following rank conditions,
with their determinantal scheme structures:
\begin{enumerate}
\item through degree 16 the quotient $\mathcal A/(Q)$ has the
Hilbert function of
\begin{equation}\label{eq:incidence-center-series}
 \frac{1-s^2-9s^4+16s^5-7s^6}{(1-s)^6};
\end{equation}
\item $H=Q^2+\mathcal A_1R\subset\mathcal A_8$ has rank 45;
\item $H\mathcal A_2,H^2,H\mathcal A_1,QH$ have ranks
$300,381,136,149$ in degrees $10,16,9,12$, respectively.
\end{enumerate}
To see the geometric meaning of the five ranks, write $F$ for the
quadric class and $e_E$ for the exceptional section, so $A=4F-E$.
After removing exceptional factors, the quartics $Q$ give $H^0(A)$
and the opposite sections give $H^0(7F-2E)=H^0(2A-F)$. In the next
table the last two columns describe the containing module after
dividing by the indicated power of $e_E$.
\[
\begin{array}{c|c|c|c}
\text{products}&\text{exceptional factor}&\text{divisor}&h^0\\ \hline
Q^2+\mathcal A_1R & e_E^2&2A&45\\
H\mathcal A_2 & e_E^2 &2A+2F&300\\
H^2 & e_E^4&4A&381\\
H\mathcal A_1&e_E^2&2A+F&136\\
QH&e_E^3&3A&149
\end{array}
\]
The dimensions follow from Proposition~\ref{prop:mixed-euler}.
Lemma~\ref{lem:saturated-products} supplies saturated inclusions;
each chart checks separately that the central products attain the bounds.
Here a fixed-rank condition means that all larger minors vanish and
the locus where a maximal required minor is nonzero is retained.
For the first condition use the multiplication maps
$Q\otimes\mathcal A_{d-4}\to\mathcal A_d$. After the second condition,
$H$ is an image subbundle, so the four subsequent maps are maps of
vector bundles. Thus the construction uses only finitely many maps
and minors and is valid over nonreduced bases.

\begin{lemma}\label{lem:actual-incidence}
An actual family with the ordinary quadric presentation, the opposite
six-plane of Section~\ref{sec:pair-charts}, and the central product ranks
in the table gives an arc of $N$. The same assertion holds in the weighted presentation on the indicated regular-sequence locus.
\end{lemma}
\begin{proof}
For the section series on the smooth quadric $G=\Gr(2,4)$, let $U$
be its tautological subbundle and $V$ its rank-two quotient bundle.
Grassmannian duality identifies the cohomology of $V(m)$ with that
of $U^\vee(m)$. In the tautological sequence
\[
 0\longrightarrow U^\vee(m-1)\longrightarrow\OO_G(m)^4
 \longrightarrow V(m)\longrightarrow0
\]
the first term for $m=0$ is the acyclic bundle $U$ of
Proposition~\ref{prop:blowup}. The higher cohomology of $\OO_G(m)$
vanishes for $m\ge0$ by the quadric hypersurface sequence.
Induction therefore gives $H^i(G,U^\vee(m))=0$ for $i>0$ and $m\ge0$.
Thus $h^0=u(m)=4\binom{m+4}{4}$ by the Euler polynomial in
Section~\ref{sec:flat-centers}. There are no negative-degree sections:
$U^\vee(-1)=U$ is acyclic, and multiplication by a nonzero
hyperplane section injects each lower twist into the next.
The section series of $U^\vee$ is consequently $4/(1-s)^5$.
Using \eqref{eq:center-sequence} and $H^1(\OO_G(j))=0$ for all $j$
in the ideal sequence gives the center series
$(1-s^2)/(1-s)^6-16s^4/(1-s)^5+7s^4(1-s^2)/(1-s)^6$,
as in \eqref{eq:incidence-center-series}. On the actual family the restriction kernel and its quotient are free in each relevant degree. At the central point the nine quartics generate the kernel through degree sixteen, as one checks by the central initial ideal. Nakayama gives the same generation over the DVR.

For $k\geq1,b\geq0$ the map given by $e^k$ on $H^0(k\mathcal A+bP)$ is injective after reduction, since $W$ is integral and the exceptional section is nonzero. Proposition~\ref{prop:mixed-euler} gives base change and freeness; a maximal minor is thus a unit and the quotient is free. For the opposite class use the separate count
$h^0(W,2A-F)=6$ in \cite[\S6]{CA} for each of the 93 section models.
Indeed $M=H^0(\mathcal Z,2\mathcal A-P)$ over the local DVR is
finite torsion-free of rank six: on the generic fiber the other quadric
has six hyperplane sections. By Lemma~\ref{lem:ordinary-restriction}
and the exact sequence for multiplication by a uniformizer,
$M/tM$ injects into $H^0(W,2A-F)$. The count makes this map an
isomorphism. Multiplication by $e^2$ stays injective on integral $W$,
so a maximal minor into the free degree-seven module is a unit. This
gives the saturated six-plane of Section~\ref{sec:pair-charts}.
In a rescaled presentation its unit projection minor transports the
plane. Since the opposite class is $2\mathcal A-P$, multiplication by $\mathcal A_1$ puts its image in $e^2H^0(2\mathcal A)$. The five inclusions in the table give the upper ranks on the whole family. Equality at the special point supplies the respective unit minors and gives the claimed arc.
\end{proof}

Choosing the usual graph coordinates for $q,Q,R$, together with
central unit minors, recovers the full 4,088-coefficient rank chart
of Section~\ref{sec:pair-charts}. Different choices of image bases
only change its local presentation. The represented pair relations used on this ordinary chart have
degree at most 16, so their selected linear rows are equations on $N$.
The larger weighted charts for v07-198 and v07-4023 impose their own
quotient-rank conditions through degrees 17 and 18, respectively. No coefficient is
discarded when passing between these charts.

The weighted version uses $S[z]$, $\deg z=2$. On the open subset
$U\subset\Gr(2,S_2\oplus\C z)$ of regular-sequence pencils $B$,
put $\mathcal A=S[z]/(B)$. The Koszul resolution gives
\[
 \operatorname{Hilb}(\mathcal A,s)
 =\frac{(1-s^2)^2}{(1-s)^6(1-s^2)}
 =\frac{1-s^2}{(1-s)^6}.
\]
Each graded piece is a vector bundle: its presentation has constant
fiber rank on the reduced smooth base $U$, so the larger minors
vanish and local elimination at a maximal unit minor makes its
cokernel free. Form the same Grassmann bundles and impose the same
three rank conditions. This gives $N_w$, now in ambient dimension
\[
 2(22-2)+9(105-9)+6(540-6)=4108.
\]
Actual weighted arcs under consideration have a central regular
sequence and all the required ranks. They therefore lie in $N_w$.

\begin{lemma}\label{lem:weighted-incidence-bundle}
Over the open subset $U_z=\{B\in U:B\to\C z\text{ is surjective}\}$,
the restriction of $N_w$ is the total space of a rank-20 vector bundle over $N$.
There is a closed subscheme $W_w\subset N_w$ which on this open subset
expresses that the eliminated ordinary quadric has rank at most four.
\end{lemma}
\begin{proof}
The projection kernel is a nonzero ordinary quadratic line $\C q$.
The other relation is uniquely $z-h$, with $h\in S_2/\C q$.
Conversely these data give $B=\langle q,z-h\rangle$. This identifies
the open subset $U_z$ with the rank-20 quotient bundle over $\PP(S_2)$.
Substitution $z=h$ identifies its entire quotient algebra with
$S/(q)$, over the base and after every base change. It also identifies
the two Grassmann bundles and all the rank maps defining $N_w,N$.
This proves the asserted vector-bundle description, including scheme
structure.

For a local pencil basis write the relations as $h_0+b_0z$ and
$h_1+b_1z$, where $h_i\in S_2$. Put
\[
 q_{\rm el}=b_0h_1-b_1h_0.
\]
A change of pencil basis multiplies this by its determinant. Hence
the ideals of the $5\times5$ minors of its symmetric matrix glue
to a closed subscheme $W_w$. On $U_z$,
$q_{\rm el}$ is a unit multiple of $q$ locally and defines exactly
the stated rank condition. Where both $b_i$ vanish, these equations
are still retained with their full scheme structure.
\end{proof}

The ordinary scheme has the analogous closed subscheme
$W\subset N$ defined by the $5\times5$ minors of $q$. The natural
$\operatorname{GL}(6)$ action preserves both $N$ and $W$.
If $r$ genuine coordinate controls have an invertible Jacobian on
$r$ selected gauge functions at a point, the same implicit recursion
as in Lemma~\ref{lem:gauge} gives
\begin{equation}\label{eq:intrinsic-gauge-product}
 \widehat{\OO}_{N,p}
 \simeq \widehat{\OO}_{\text{gauge slice},p}[[h_1,\ldots,h_r]].
\end{equation}
Indeed apply the selected substitutions in their fixed order to a
point of the slice. Conversely, for any formal point of $N$, solve
uniquely, degree by degree, for the control parameters that set its
gauge functions to zero. The action and the graph renormalizations
are regular near the identity. This gives inverse maps on formal
points, hence the displayed isomorphism. Only these $r$ controls
are used; no freeness of the entire group action is asserted.
This argument is on the intrinsic scheme, not on an arbitrary
oversized coefficient space with some necessary equations omitted.

\subsection{Transfer along an irreducible curve}
\begin{lemma}\label{lem:component-transfer}
Let $X$ be a finite-type complex scheme, $W\subset X$ a closed
subscheme, and $p_0,p_1$ closed points joined by a morphism from an
irreducible curve. Suppose $\OO_{X,p_0}$ is regular of dimension $d$,
$W$ contains an open neighborhood of $p_0$ in $X$, and
$\dim_\C T_{p_1}X\leq d$. Then $\OO_{X,p_1}$ is regular of
dimension $d$ and $W$ contains an open neighborhood of $p_1$.
Consequently every formal arc at $p_1$ factors through $W$.
\end{lemma}
\begin{proof}
A regular local ring is a domain, so exactly one irreducible
component $C$ of $X$ contains $p_0$. Give it its reduced structure.
Its dimension is $d$, since the local dimension of a finite-type
integral complex scheme at a closed point equals its dimension.
Remove the other finitely many components near $p_0$. The inverse
image of this neighborhood is a nonempty open subset of the connecting curve and hence dense. Since $C$ is closed, the entire curve image lies
in $C$, including $p_1$.

The ideal of $W$ vanishes on a nonempty open subset of the integral
$C$, hence in its function field and in every local ring of $C$.
Thus $C\subset W$ scheme-theoretically. At $p_1$,
\[
 d=\dim\OO_{C,p_1}\leq\dim\OO_{X,p_1}
 \leq\dim_\C T_{p_1}X\leq d.
\]
Equality makes $\OO_{X,p_1}$ regular, hence a domain. The ideal of
$C$ in this local ring is a minimal prime and is therefore zero.
The ideal of $W$ vanishes there as well, and its finite generating
set vanishes on some neighborhood of $p_1$. This also proves the
formal assertion. The facts used are \tagref{00NP}, \tagref{00OS}
and the definition of regularity in \tagref{00KU}.
\end{proof}

In applications, regularity and the vanishing of the minors at
$p_0$ are often first proved in the completion. This suffices:
Noetherian local completion preserves dimension and regularity and
is faithfully flat \tagref{07NV}, \tagref{07NY}, \tagref{00MC}.
Thus each minor already vanishes in the local ring, and their finite
number gives an open neighborhood on which all vanish. The lemma
rules out additional local components and infinitesimal thickenings;
the curve alone would not do so.

\subsection{A quadratic equation and two transverse arcs}
The next argument handles a singular endpoint for which the tangent
bound exceeds the known component dimension by one.

\begin{lemma}\label{lem:quadratic-component-filling}
Let $X$ be a finite-type complex scheme, $p$ a closed point and
$W\subset X$ a closed subscheme. Suppose
\[
 \widehat{\OO}_{X,p}=A/J,\qquad A=\C[[z_1,\ldots,z_n]],
\]
and $f\in J$ has full lowest homogeneous term $cuv$, with
$c\ne0$ and $u,v$ independent linear coordinates. Suppose reduced
integral closed subschemes $D_1,D_2\subset W$ have dimension $n-1$
and contain $p$. They may be equal. Assume there are arcs
$\gamma_i\colon \Spec\C[[s]]\to D_i$ centered at $p$ such that the
linear coefficient of $\gamma_1^*u$, respectively $\gamma_2^*v$,
is nonzero. Then $J=(f)$ is radical, and $W$ contains an open
neighborhood of $p$ in $X$.
\end{lemma}
\begin{proof}
Let $K_i$ be the kernel of the surjection
$A\to\widehat{\OO}_{D_i,p}$. The local domain $\OO_{D_i,p}$
is essentially of finite type over $\C$, hence universally catenary.
Ratliff's theorem and the definition of formal catenarity imply that
its completion is equidimensional. Its dimension is $n-1$.
For these statements see \tagref{0ECE}, \tagref{00NM},
\tagref{0AW6}, \tagref{0AW2} and \tagref{07NV}; exactness of
completion giving the surjection is \tagref{00MA}.

The complete regular local ring $A$ is catenary of dimension $n$,
so every minimal prime of $K_i$ has height one. It is also a UFD
\tagref{032C}, \tagref{0AG0}. Therefore the intersection
\[
 K=\sqrt{K_1}\cap\sqrt{K_2}=(g)
\]
is generated by a nonzero square-free product $g$ of prime elements:
membership in each of finitely many distinct principal prime ideals
is equivalent to divisibility by their product. Since $D_i\subset X$,
we have $J\subset K$, so $f=gh$ for some $h\in A$.

Both arcs kill $g$. Indeed their kernels are radical, contain $K_i$,
and hence contain $\sqrt{K_i}$ and $K$. Orders of nonzero products
add in $A$ because its associated graded ring is a polynomial domain.
Thus $g$ has order one or two. If its order were one, its initial
linear form would divide $cuv$ and would be a nonzero multiple of
$u$ or $v$. Substitution in the corresponding arc would then give
a nonzero linear coefficient in $s$, a contradiction. So $g$ has
order two and $h$ is a unit. It follows that
\[
 (f)\subset J\subset K=(g)=(f).
\]
This proves both $J=(f)$ and its radicality. No assumption on the
number or reducedness of the formal branches of $D_i$ was made.

Every local equation of $W$, lifted to $A$, belongs to both $K_i$,
hence to $K=J$. It vanishes in $\widehat{\OO}_{X,p}$. Faithful
flatness of completion makes it zero in $\OO_{X,p}$, and finite
generation gives the claimed open neighborhood.
\end{proof}

The conclusion does not assert $f=uv$ or two distinct components:
higher terms may join the branches. It excludes all extra components,
embedded structure and nilpotents in the necessary germ using the
full quadratic initial form, the divisorial component dimensions and
both arc tests. The resulting formal identities persist after
coefficient-field extension and impose no bound on ramification.

\subsection{Persistence of an embedded point}
Here $H^0_{\mathfrak m}(R)=\C\sigma$ detects a length-one ideal
supported at the closed point of the special center. The vanishing of
$H^1_{\mathfrak m}(R)$ lifts its generator compatibly through every
infinitesimal thickening. The lifted ideal is free of rank one over
the DVR. Its support can move, but its annihilator gives an associated
prime with one-dimensional quotient. In the applications the completed
total center is reduced and equidimensional of dimension three.
\begin{lemma}\label{lem:embedded-point-persistence}
Let $R$ be a complete Noetherian local $\C$-algebra with residue field
$\C$ and maximal ideal $\mathfrak m$, satisfying
$H^0_{\mathfrak m}(R)=\C\sigma\ne0$ and
$H^1_{\mathfrak m}(R)=0$. If $B$ is a complete Noetherian local
$\C[[\tau]]$-algebra, flat over $\C[[\tau]]$, with $B/\tau B=R$,
then $B$ has an associated prime $P$ with $B/P\simeq\C[[\tau]]$.
In particular $B$ cannot be reduced and equidimensional of dimension
greater than one.
\end{lemma}
\begin{proof}
Put $B_j=B/\tau^{j+1}B$ and
$N_j=H^0_{\mathfrak n}(B_j)$, where $\mathfrak n$ is the maximal
ideal of $B$. Flatness gives
\[
 0\longrightarrow R\xrightarrow{\tau^j}B_j
   \longrightarrow B_{j-1}\longrightarrow0.
\]
The local-cohomology sequence gives
$0\to\C\sigma\to N_j\to N_{j-1}\to0$.
Choose compatible lifts $s_j$ of $\sigma$. Then $\tau^js_j\ne0$,
so $\C[\tau]/(\tau^{j+1})s_j$ is free of rank one. Its dimension
$j+1$ equals that of $N_j$, hence it is all of $N_j$.

The ring $B$ is also $\tau$-adically complete. Compatible lifts from
$B_j$ form a maximal-ideal Cauchy sequence; each ideal
$\tau^{j+1}B$ is closed, since its finite quotient is separated by
Krull intersection. This proves surjectivity onto $\varprojlim B_j$;
injectivity follows from $\tau^jB\subset\mathfrak n^j$.
Thus $\varprojlim N_j=\C[[\tau]]s$ embeds as an ideal in $B$ and is
free of rank one over $\C[[\tau]]$. Multiplication induces an algebra
surjection $B\to\operatorname{End}_{\C[[\tau]]}(\C[[\tau]]s)
=\C[[\tau]]$, restricting to the identity on the base. Its kernel
$P=\operatorname{Ann}(s)$ is prime and associated to $B$.
In a reduced Noetherian ring associated primes are minimal (embed
in the finite product of the fraction fields of the minimal-prime
quotients). Equidimensionality of dimension greater than one then
contradicts $\dim B/P=1$. The inverse-limit ideal need not be
$H^0_{\mathfrak n}(B)$: the point is allowed to move.
\end{proof}
\section{Case analysis for the remaining eighteen targets}\label{sec:adapted-targets}

For each toric fourfold that remains, we first list the possible
classes $h_*F\in\Cl(X_0)$ by Section~\ref{sec:uniform}. For each
chosen class, Section~\ref{sec:finite-domains} supplies the possible
fans of $W$. The corresponding section rings and center ideals must
satisfy the equations of Section~\ref{sec:pair-charts}. The $\Q$-Cartier and
non-$\Q$-Cartier alternatives concern the pushforward to the original
fan, not Cartierness on its modified model. The two alternatives
exhaust all primitive limits supplied by an allowed family.

Section~\ref{sec:uniform} supplies all possible old coefficients for
these eighteen fans. In the tables below $v_i$ run through the old
normals in lexicographic order. The ordered rays, normalized vectors and complementary classes are given in \cite[\S\S5--6]{CA}. To check a row with normalized coefficients
$a$ and six-set $U$, its displayed effective vector is
$a+(\langle u,v_i\rangle)_i$ for the specified $u\in U$; its six
characters are $U-u$, including zero. For such a representative $b$
choose any old opposite section $q$. Each section $m$ of $kD$ has
$m+kq\in 2kP$, so a box enumeration with the inequalities of $kb$
checks the first and doubled section counts printed here.
Rational Cartierness is checked by solving the system with values
$b_i$ on the rays of each old maximal cone. In each surviving
rationally Cartier row the calculation gives $a_i=1+\langle\eta,v_i\rangle$
for a single rational character $\eta$, up to the indicated integral
translation. This identifies its coset in the common model table.
Among the 60 ordered possibilities there are twelve such cosets and
48 non-$\Q$-Cartier orientations. The class numbers are labels for the
explicit coefficient vectors printed below and in \cite[\S6]{CA}.

\paragraph{A worked example: following one contraction on v07-207.}\label{guide:worked}
A family with this toric fiber supplies the complementary classes
68188 and 68915 on $X_0$. Choose the quadric contraction whose
hyperplane class pushes forward to 68188. Its limit $F$ on $W$
must satisfy $F^4=H_\eta^4=2$. After the cubic intersection fixes
the curve rays, the four choices of point rays give $F^4=4,2,2,0$.
The two survivors are serials 1 and 2 in the table below.
The involution \eqref{eq:v207-involution} carries the fan and
integral divisor class of one survivor to the other, so the proof
can use 68188-1. On that model the primitive section ring is
\[
 \C[a,b,c,d,e,f,z]/(be-c^2,af-cd),\qquad \deg z=2.
\]
The 21 quadratic monomials in $a,\ldots,f$ satisfy two independent
relations. Their span has dimension 19, while the degree-two piece
has dimension 20. Thus $G_2$ of this special ring is the line spanned by $[z]$.
On the generic smooth quadric $G_2$ must vanish. The calculation
has to determine whether an arc can supply that missing product.

The center and the six sections from the opposite contraction impose
the product ranks of Section~\ref{sec:pair-charts}. On the positive
slice the linear equations leave one coefficient, $u$ in $be-c^2+uz$.
Equation~\eqref{eq:v207-line} exhibits the entire line with its center
and opposite sections. On an arc induced by the family, every other positive
coefficient belongs to $(u)$ by homogeneous elimination. If $u$ were
identically zero, $z$ would still be missing from the products on the
generic fiber. Thus $u$ is nonzero over the fraction field.
Lemma~\ref{lem:line-rescaling} gives a presentation with $u=1$ at
the special point and the same generic pair. Eliminating $z=c^2-be$
gives
\[
 \C[a,b,c,d,e,f,z]/(be-c^2+z,af-cd)
 \simeq \C[a,b,c,d,e,f]/(af-cd).
\]
The substitution sends the center ideal and the opposite six-plane
to their images in this ordinary quadric ring.

The quadric alone admits the smoothing $af-cd+tbe=0$. For $t\ne0$
its partial derivatives pair $a$ with $f$, $c$ with $d$ and $b$ with
$e$, so their only common zero on the affine cone is the origin.
Can such a smoothing carry the required center and opposite sections?
M23 is the chart at the pair that answers this question. After invertible coordinate changes,
all 189 negative-weight blocks have full column rank.
Lemma~\ref{lem:characters} expresses the solved coefficients as
homogeneous series in parameters of nonnegative weight. For example
the coefficient of $ae$ has weight $-1-2-(-1)=-2$.
The coefficients of $be,ce,de,e^2,ef$ also have negative weight.
They all vanish to every order. The generic equation consequently
omits $e$; it and all its partial derivatives vanish at
$[0:0:0:0:1:0]$. This contradicts smoothness of the generic quadric.
Section~\ref{subsec:v207} and \cite[\S7.10 and \S8, M23]{CA} give
the section representatives and matrices for each step.

\paragraph{Dependence of the component arguments.}
Section~\ref{subsec:v895} first constructs a regular neighborhood on
which the quadric has rank at most four. In Section~\ref{subsec:v896}
a pencil in the same incidence scheme connects that neighborhood to
old101 by \eqref{eq:v896-comparison-curve}. The incidence locus inherited
from v06-895 has dimension 69, and the tangent bound at old101 is
also 69. Lemma~\ref{lem:component-transfer} gives regularity there
and carries the rank bound to a neighborhood of old101.
At old001, the point $(u,v,w)=(0,0,1)$ of \eqref{eq:v896-old-positive-family},
the quadratic initial form $-z_2z_{10}$ in \eqref{eq:v896-old001-quadratic}
singles out two tangent hyperplanes. The axes in \eqref{eq:v896-old001-axes} lead to old101 and to the endpoint
$p_e$ (M15). The regular neighborhoods at those endpoints and the
two transverse axis tangents, together with that full initial form,
place the entire germ in the rank locus by
Lemma~\ref{lem:quadratic-component-filling}.
Section~\ref{subsec:v898} uses old101 and $p_e$ on its two parameter
planes and applies the same lemma to its own quadratic equation;
its boundary also meets old001. The endpoint $p$ (M34) instead enters
the transfer to the weighted endpoint $p_0$ within Section~\ref{subsec:v896}.

The notation $A$ denotes the anticanonical class (or its pullback);
$F$ denotes a primitive limit of one of the quadric classes. In a
section-ring presentation $Q$ denotes the space of quartic center
equations, $R$ the space of opposite sections, and $H$ their
degree-eight product space as in Section~\ref{sec:incidence-components}. In
particular, $H$ in a multiplication table is a vector space.

For the 93 model occurrences used below to present section algebras, the entries in \cite[\S6]{CA} give the following checks on $W$. The divisor $F$ is nef of Cartier index one or two. Both $2F$ and $4F$ are therefore Cartier. Counting lattice points gives $h^0(jF-E_0)=0$ for $0\leq j\leq3$ and $h^0(2A-F)=6$. For $j<0$ there are no sections either: multiplication by a nonzero section of $(-j)F$ embeds the section space in that of $-E_0$. These are the hypotheses used for contraction, the restriction ideal and the saturation of the opposite six-plane.

\paragraph{From a complementary pair to its obstruction.}
A family supplies one unordered pair of old classes. Take its row in the table. Bold type marks
the orientation used in the proof; $q$ denotes a self-complementary
rationally Cartier class. Section~\ref{sec:uniform} gives the six-set
test, and \cite[\S\S5--6]{CA} gives the vectors and the fan data.
The third column lists the serial numbers of all 93 fan occurrences
used for section-algebra calculations, including both orientations
when both are used for these calculations. Serials start at zero for each target.
A reader following v07-207 finds \textbf{68188} alongside 68915,
then serials 1 and 2 for the chosen side. M23 in \cite[\S8]{CA}
labels the later ordinary chart on the chosen representative.
A dash means that the obstruction precedes the section algebra.
In particular, a serial is neither an old class number nor the index
$j$ of a model up to a polarized identification. For v07-102 the
last integer in the integral occurrence label is $j$.
Of the 496 printed fan occurrences, 109 pass the intersection and
model tests. Six of these, $j=4,8,12$ and their partners for v07-102,
fail the section counts. Ten are the two models in each of the unused
orientations 96571 (v07-198), 68915 (v07-207), 13505 (v07-4023),
545216 (v07-323) and 2040981 (v08-111). In each case choose the other
contraction before adapting the family. This accounts for
$109-6-10=93$ occurrences.
The linked subsection gives the ray and intersection tests, polarized
identifications, primitive ring, center and obstruction for that row.
The same target order in \cite[\S7]{CA} gives the first-stage equations
and the identifiers of the subsequent matrices in \cite[\S8]{CA}.
To read the table by obstruction, see Section~\ref{subsec:v207}
for a singular quadric, Section~\ref{subsec:v211} for a singular
center, Section~\ref{subsec:v243} for failure of purity, Section~\ref{subsec:v76} for failure of generation, and
Section~\ref{subsec:v898} for a persistent embedded point. The
component comparison starts in Section~\ref{subsec:v895}.
\begingroup\small
\begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.252\linewidth} >{\raggedright\arraybackslash}p{.178\linewidth} >{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule Target & Complementary classes & Model serials & Obstruction \\ \midrule
\endhead
\hyperref[subsec:v895]{v06-895} & \textbf{q} & 1, 2 & rank-four quadric\\
\hyperref[subsec:v243]{v07-243} & \textbf{16255}\,/\,\allowbreak{}16276 & 1, 2 & curve in the center\\
\hyperref[subsec:v896]{v06-896} & \textbf{q} & 173, 174 & quadric rank or component\\
 & \textbf{189}\,/\,\allowbreak{}193 & --- & too few doubled sections\\
 & \textbf{190}\,/\,\allowbreak{}192 & --- & curve intersection\\
\hyperref[subsec:v898]{v06-898} & \textbf{q} & 17, 18 & quadratic initial form and component filling\\
 & \textbf{1551}\,/\,\allowbreak{}1555 & 0, 1 & embedded point\\
\hyperref[subsec:v841]{v06-841} & \textbf{q} & 8, 9 & coordinate change and generation\\
 & \textbf{258}\,/\,\allowbreak{}415 & 0, 1 & embedded point\\
\hyperref[subsec:v102]{v07-102} & \textbf{q} & 17, 18 & singular quadric\\
 & \textbf{44404}\,/\,\allowbreak{}49974 & 0--3, 9--11, 13--15 & section counts, generation, square-zero section or embedded point\\
\hyperref[subsec:v75]{v08-075} & \textbf{q} & 5, 6 & singular quadric\\
 & \textbf{19300}\,/\,\allowbreak{}19734 & 1, 2 & generation\\
\hyperref[subsec:v121]{v07-121} & \textbf{q} & 5, 6 & singular quadric\\
 & 72986\,/\,\allowbreak{}\textbf{73198} & 1, 2 & generation\\
\hyperref[subsec:v198]{v07-198} & \textbf{95699}\,/\,\allowbreak{}96571 & 1, 2 & generation\\
 & \textbf{96045}\,/\,\allowbreak{}96225 & 7, 11 & embedded point\\
\hyperref[subsec:v207]{v07-207} & \textbf{68188}\,/\,\allowbreak{}68915 & 1, 2 & singular quadric\\
\hyperref[subsec:v4023]{v07-4023} & \textbf{q} & 1, 4 & coordinate change and generation\\
 & \textbf{13478}\,/\,\allowbreak{}13505 & 9, 10 & generation\\
 & \textbf{17465}\,/\,\allowbreak{}17469 & 19, 23 & embedded point\\
\hyperref[subsec:v211]{v07-211} & \textbf{q} & 9, 10 & singular center\\
 & \textbf{140147}\,/\,\allowbreak{}141653 & 1, 2, 5, 6 & generation\\
\hyperref[subsec:v338]{v07-338} & \textbf{q} & 89, 90 & singular center\\
 & \textbf{204077}\,/\,\allowbreak{}204117 & 1, 2, 15, 86, 87 & generation on $W_0$ and $W_2$, embedded point on $W_1$\\
\hyperref[subsec:v323]{v07-323} & 545216\,/\,\allowbreak{}\textbf{545491} & 9, 10 & singular center\\
 & \textbf{1548029}\,/\,\allowbreak{}1561985 & 1, 2 & generation\\
\hyperref[subsec:v425]{v07-425} & \textbf{q} & 1, 2 & singular quadric\\
\hyperref[subsec:v60]{v08-060} & \textbf{q} & 57, 58 & singular quadric\\
 & \textbf{60374}\,/\,\allowbreak{}61555 & 10, 13, 14, 17, 18, 21, 34, 37, 38, 41, 42, 45 & generation on $M_0$, embedded point on $M_1$\\
 & \textbf{147756}\,/\,\allowbreak{}150648 & 1, 2, 5, 6 & singular center\\
\hyperref[subsec:v76]{v08-076} & \textbf{22745009}\,/\,\allowbreak{}23712097 & 0, 1 & singular quadric\\
 & \textbf{23176558}\,/\,\allowbreak{}23280548 & 2, 3 & generation\\
 & \textbf{23743514}\,/\,\allowbreak{}22713592 & 4, 5 & generation\\
\hyperref[subsec:v111]{v08-111} & \textbf{2038878}\,/\,\allowbreak{}2040981 & 1, 2 & singular quadric\\
 & \textbf{4726942}\,/\,\allowbreak{}4707558 & 9, 10 & generation\\
\bottomrule\end{longtable}\endgroup
\subsection{The target v06-895: a full formal discriminant obstruction}
\label{subsec:v895}

The intersection and section counts leave one
polarized model up to isomorphism. Its complete center ideal forces
three successive changes of presentation of every generic pair.
At the last limiting pair, a 35-parameter auxiliary family fills the
entire necessary formal slice and has singular quadric everywhere.
Formal inversion then makes singularity an identity on that slice.
We give the flatness and formal arguments explicitly; the substantial
finite linear algebra is specified by exact certificates.
The model and equation tables are in \cite[\S6, \S7.1 and \S8, M00--M03]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(0,0,\tfrac12,\tfrac12)\bmod M$.
This is the sole surviving class on the original fan.

For the $\Q$-Cartier branch, the surface, curve and point cover in
Section~\ref{sec:finite-domains} leaves exactly point masks 1 and 2.
The integral lattice involution $(x,y,z,w)\mapsto(x,y,w,z)$ identifies
them, including the integral divisor $F$. We use mask 1. It is nef,
$2F$ is Cartier, and Proposition~\ref{prop:nef-contraction} supplies
the actual contracted pair. The full primitive central ring is
\begin{equation}\label{eq:v895-ring}
 R^{(0)}=\C[a,b,c,d,e,f,z]/(ae-bd,bf-c^2),
 \quad \deg(a,\ldots,f)=1,\quad\deg z=2.
\end{equation}
Here are its augmented lattice generators, with the degree last:
\[
\begin{array}{c|rrrrr}
a&-3&-2&-2&-2&1\\ b&-2&-2&-2&-2&1\\
c&-1&-1&-1&-1&1\\ d&-1&0&-1&-1&1\\
e&0&0&-1&-1&1\\ f&0&0&0&0&1\\ z&-2&-1&-2&-1&2.
\end{array}
\]
For completeness, the ring assertion follows without assuming
degree-one generation. With secondary weights $(3,2,1,1,3,2)$,
the two quadratic leaders are the coprime squarefree monomials
$ae,bf$. Their initial ideal is radical, so the quotient omitting
$z$ is reduced. After inverting $b$, eliminate $d=ae/b$ and
$f=c^2/b$ to obtain the domain $\C[b,b^{-1},a,c,e]$.
A minimal prime containing $b$ would contain $c$ and either $a$ or
$e$, hence have height at least three, impossible for an ideal with
two generators. The quotient is therefore a domain; adjoining $z$
gives dimension five. The displayed exponent group has rank five
and a unit maximal minor. The monomial map to the full section ring
is consequently injective. Its source Hilbert series is
\[
 \frac{(1-t^2)^2}{(1-t)^6(1-t^2)}
 =\frac{1-t^2}{(1-t)^6},
\]
equal to the full toric Hilbert series already checked in the model
cover. Equality in every degree proves surjectivity. This also proves
that $\C[a,\ldots,f]/(ae-bd,c^2-bf)$ is a domain, a fact used below.

The unique exceptional section has character $-(4,2,4,3)$.
Writing the sixteen model rays as $v_i$ and the integral coefficients
of $F$ as $f_i$, its divisor coefficients and the generator orders are
\[
 e_i=4f_i-1-\langle(4,2,4,3),v_i\rangle,\qquad
 B_{ij}=\langle m_j,v_i\rangle+n_jf_i.
\]
All are nonnegative. Among all 105 degree-four base characters,
$-(4,2,4,3)$ is the unique one whose associated section of $4F$
has order at least one on every model ray; this verifies the asserted
unique effective divisor of class $4F-A$. The actual full valuation ideal is generated by
the nine quartics
\begin{equation}\label{eq:v895-original-center}
 Q^{(0)}=(z^2,d^2z,cez,cdz,bez,bdz,adz,adf^2,a^2z).
\end{equation}
Its complete opposite space is
\begin{equation}\label{eq:v895-original-opposite}
 R^{(0)}_{\mathrm{opp}}
 =z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle.
\end{equation}
To verify completeness of the ideal, a componentwise minimal standard
monomial $x^u$ with $Bu\geq e$ has
\[
 u_j\leq\max_{i:B_{ij}>0}\left\lceil e_i/B_{ij}\right\rceil.
\]
Indeed, removing an occupied variable must violate one of those
inequalities. Here the resulting caps are $(4,4,4,8,6,4,2)$.
Avoiding $ae,bf$ leaves exactly
$(7+4)(5+4)\cdot5\cdot9\cdot3=13,365$ standard candidates.
There are thirteen minimal feasible ones. Besides the nine displayed
quartics, they are $c^2d^2f,ac^2df,c^4d^2,ac^4d$, which equal
$adf^2$ times $e,b,be,b^2$, respectively. Every feasible monomial
has a minimal feasible divisor, so this proves generation in all
degrees. There are no ideal sections below degree four. The complete
six-dimensional degree-seven opposite space is checked by the same
valuation inequalities. Proposition~\ref{prop:center-ideal} therefore
identifies the actual schematic center, including its nilpotents.
See \cite[\S6, v06-895]{CA}.

\subsubsection{The necessary equations and their certified linear rows}
At the original point use all $2\cdot20+9\cdot96+6(540-6)=4,108$
coefficient coordinates from Section~\ref{sec:pair-charts}. After
eliminating $z$ there are $20+9\cdot96+6(540-6)=4,088$.
The opposite six-plane is saturated: its actual generic class is
$2A-F$, the other quadric class, and both the generic and central
section dimensions are six. All signs of coefficient weights remain
in the charts. Quotient rank conditions are imposed through degree
sixteen. In addition put $H=Q^2+R_{\mathrm{opp}}\langle a,\ldots,f\rangle$,
using the same fixed 45 pivot columns each time. The five product
conditions are
\begin{center}
\begin{tabular}{lrrr}
\toprule
Space & Degree & Source columns & Rank\\ \midrule
$H$ & 8 & 81 & 45\\
$H R_2$ & 10 & 900 & 300\\
$H^2$ & 16 & 1,035 & 381\\
$H R_1$ & 9 & 270 & 136\\
$QH$ & 12 & 405 & 149\\ \bottomrule
\end{tabular}
\end{center}
Here $R_i$ denotes the base ring's degree-$i$ component. The containing
geometric modules are, respectively,
\[
 e_E^2H^0(2A),\quad e_E^2H^0(2A+2F),\quad
 e_E^4H^0(4A),\quad e_E^2H^0(2A+F),\quad e_E^3H^0(3A).
\]
Their dimensions follow from \eqref{eq:mixed-euler} and their saturated
inclusions from Lemma~\ref{lem:saturated-products}. The central ranks
attain these bounds, so chosen pivot minors are units. No assertion
about specialization of ordinary ideal powers is used.

The complete finite linear information needed below is as follows.
The first two rows count only positive columns, retaining all other
coordinates as unsolved parameters. The last two count every column.
The row total includes the gauges in the preceding column.
\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
Central point & Columns & Character blocks & Gauges & Independent rows\\
\midrule
Original point & 50 & 32 & 0 & 49\\
After $z$ elimination & 1,201 & 174 & 8 & 1,200\\
After adding $a^4$ & 4,088 & 356 & 33 & 4,052\\
After replacing $ce$ by $ce-df$ & 4,088 & 73 & 34 & 4,053\\
\bottomrule
\end{tabular}
\end{center}
At the original point, block 18 consists of column 1 alone
(zero-based), the coefficient $\beta$ of $z$ in $bf-c^2+\beta z$.
All 49 rows vanish on this column. The other 31 character blocks
supply rank 49. Every row is either a genuine linear coordinate gauge or the
derivative of a quotient/product rank equation. For a product
relation $P_i-\sum\mu_jP_j=hq$, that derivative includes
$-h\,\delta q$ and is projected to the cokernel of the entire central
product span. The represented pair relations have maximum degrees
$11,11,16,16$ at the four points; complete bases have $16,18,25,25$
members. These are the polynomial lists used for the syzygy
representations. The first list has 15 reduced basis elements; the list includes the redundant leading monomial $c^4d^3$. Their critical-pair representations have strict leading
bounds. This makes all the selected relations genuine equations of
the finite charts, by Section~\ref{sec:pair-charts}.

See \cite[\S7.1 and \S8, M00--M03]{CA}.
The last independent row set consists of 34 gauges, 748 pair rows
and 3,271 product rows.  These are exact finite certificates, not rank
estimates from numerical parameter samples.

\subsubsection{Three forced actual limiting pairs}
First give $z$ auxiliary weight one and the six degree-one variables
weight zero. The original point has fifty positive coefficient
coordinates, all of weight one. Its 49 certified independent rows
solve every one except $\beta$, the coefficient of $z$ in $bf-c^2$.
By Lemma~\ref{lem:characters}, every other positive coefficient is
$\beta\Psi(\beta,v)$ with $\Psi(0,0)=0$, where $v$ includes every
nonpositive coordinate. There is no linear $\beta$ correction.
On an arc induced by the family, $\beta\ne0$ generically: otherwise both quadrics
omit $z$, so the generic ring has an independent degree-two generator,
contradicting the actual smooth quadric's degree-one generation.
The coordinate action with parameter $\beta^{-1}$ makes $\beta=1$
and every other coefficient specialize to zero. Thus the new
central equations are $q=ae-bd$ and $bf-c^2+z$, with the same
quartics and opposite sections. Put $Z=c^2-bf$ and eliminate $z=Z$.

The flatness assertion here is all-degree. Both the original and new
pair ideals have a monic basis consisting of the two quadrics, the
nine quartics in \eqref{eq:v895-original-center}, and
\[
 c^2d^2f,\quad ac^2df,\quad c^4d^3,\quad c^4d^2,\quad ac^4d.
\]
For section degree, secondary weights $(3,2,1,1,3,2,0)$ and exponent
lexicographic order, their initial ideals agree. See \cite[\S7.1 and \S8, M00--M03]{CA}.
Thus every special graded dimension is unchanged. Each actual
extended graded quotient has generic rank equal to its special
dimension, so its finite module over the complete DVR is free.
Its Proj is flat and projective, with the generic pair preserved.

At this second point use variable weights $(1,1,1,0,0,1)$.
The eight genuine coordinate gauges and 1,192 other rows leave one
positive parameter $\delta$, the coefficient of $a^4$ in $adf^2$.
All other positive coordinates have weights one or two. For the full
character grading
\[
 a=(2,1,-1),\ b=(2,0,0),\ c=(1,0,0),\
 d=(0,1,0),\ e=(0,0,1),\ f=(0,0,0),
\]
the $\delta$ character is $(6,2,-3)$, and no coefficient has twice
that character. Consequently each other positive coordinate of
weight $r$ is $\delta^r\Psi$, with $\Psi(0)=0$: pure linear terms
are absent by the tangent matrix and pure quadratic terms by the
full character inventory. If $\delta$ were zero on an actual arc,
the quadric would have a zero $4\times4$ block on $a,b,c,f$.
The bilinear form on $\langle a,b,c,f\rangle$ pairs this
four-space only with $\langle d,e\rangle$. The resulting map into
a two-dimensional dual has kernel of dimension at least two, and
every vector in that kernel lies in the radical of the whole form. Rescaling by $\delta^{-1}$
therefore forces the sole central change $adf^2\mapsto adf^2+a^4$.

To prove flatness of this next limit, set
\[
 \mathcal A=\C[a,b,c,d,e,f]/(q),\quad
 J=(d^2,ce,cd,be,bd,ad,a^2),\quad P_\lambda=adf^2+\lambda a^4.
\]
Both $\mathcal A$ and $\mathcal A/(Z)$ are domains, and $P_\lambda$
is nonzero modulo $Z$ for every $\lambda$: after inverting $b$ its
image is $a^2ec^4/b^3+\lambda a^4$. Also $P_\lambda\in J$.
Reducing an expression $Zh=rP_\lambda+Z^2u+Zj$ modulo $Z$
forces $r\in(Z)$; canceling $Z$ gives
\[
 ((Z^2,ZJ,P_\lambda):Z)=(Z,J).
\]
Hence the exact sequence
\begin{equation}\label{eq:v895-colon-pencil}
 0\longrightarrow\mathcal A/(Z,J)(-2)
 \longrightarrow\mathcal A/(Z^2,ZJ,P_\lambda)
 \longrightarrow\mathcal A/(Z,P_\lambda)\longrightarrow0
\end{equation}
has fixed left term and a right complete intersection of degrees
$2,2,4$ in six variables. Its Hilbert function is constant in every
degree. The actual rescaled center is therefore degreewise free
over the DVR, as above.

At the third point the full certified tangent bound has 36 free
coordinates. For variable weights $(4,4,5,0,0,6)$, only one is
positive: $\gamma$, of weight one, whose direction replaces $ceZ$
by $(ce-\gamma df)Z$. All other 35 free coordinates are retained
and nonpositive. The complete coefficient inventory has 26 positions
of its character, six of twice its character, and none of higher
positive multiples. The possible quadratic pure corrections must
therefore be determined, not discarded.

Use the exact pencil
\[
 J_\gamma=(d^2,ce-\gamma df,cd,be,bd,ad,a^2),\qquad
 \mathcal A/(Z^2,ZJ_\gamma,adf^2+a^4).
\]
Its colon sequence is \eqref{eq:v895-colon-pencil} with $J_\gamma$
in place of $J$. The left quotient has the monic parameter basis
\[
 ae-bd,\ bf-c^2,\ d^2,\ ce-\gamma df,\ cd,\ be,\ bd,\ ad,\ a^2
\]
with parameter-independent leaders $ae,bf,d^2,ce,cd,be,bd,ad,a^2$.

Thus the full Hilbert function is constant. The five product ranks
and fixed $H$ basis hold at $\gamma=0,1$ by exact all-column
certificates; the weight-one torus action identifies every
$\gamma\ne0$ fiber with $\gamma=1$. The pencil is therefore an
arc in the same necessary chart. Its gauge coordinates and all
free coordinates except $\gamma$ vanish. Formal uniqueness makes
it the solution with those other coordinates zero. In particular,
all six possible pure quadratic corrections are zero.

For an actual arc, every positive coefficient of weight $r$ is now
$\gamma^r(c+\Psi)$, where $\Psi(0)=0$ and $c$ is the pencil's
coefficient. Again $\gamma\ne0$ generically, since otherwise the
quadric has the same zero $4\times4$ block. Rescaling by
$\gamma^{-1}$ reaches the final pair
\begin{equation}\label{eq:v895-final-pair}
\begin{gathered}
 q=ae-bd,\quad Z=c^2-bf,\quad P_0=adf^2+a^4,\\
 Q=(Z^2,d^2Z,(ce-df)Z,cdZ,beZ,bdZ,adZ,P_0,a^2Z),\\
 R_{\mathrm{opp}}=Z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle
 \quad\text{in }\mathcal A.
\end{gathered}
\end{equation}
The pencil's all-degree Hilbert equality proves flatness of this
actual limit as well. At each rescaling, division removes only a
fixed power of the selected parameter from a convergent formal
series. Every remaining term still vanishes at the origin; substitution
into the DVR converges. No selected parameter is assumed to be a
uniformizer. Nonpositive parameters remain present, and each change
is an invertible graded change over the actual generic field. In
particular the generic quadric is still smooth.

\subsubsection{A product-space lemma}
The following elementary argument allows a full formal family to be
checked without expanding powers in 35 parameters. In the graded
domain $\mathcal A=k[a,\ldots,f]/(q)$, let
$V\subset\mathcal A_2$, $C\subset\mathcal A_3$ and
$W=V^2+\mathcal A_1C\subset V\mathcal A_2$. Suppose a nonzero
$S\in V$ has domain quotient $\mathcal A/(S)$, and suppose
\begin{equation}\label{eq:v895-space-flags}
\begin{gathered}
 \dim(V,W,V\mathcal A_1,V\mathcal A_2,
 W\mathcal A_1,W\mathcal A_2,VW,W^2)
 =(8,37,32,81,104,220,112,269),\\
 W\cap S\mathcal A_2=SV,\qquad VW\cap S\mathcal A_4=SW.
\end{gathered}
\end{equation}
Here $V^2\subset W$, and $PV\subset VW$, $PW\subset W^2$ whenever $P\in W$. For $P\in W$ nonzero modulo $S$, put
$Q=SV+\langle P\rangle$, $R_{\mathrm{opp}}=S^2C$ and
$H=Q^2+\mathcal A_1R_{\mathrm{opp}}$. Then
\begin{equation}\label{eq:v895-product-ranks}
 \dim(H,H\mathcal A_2,H^2,H\mathcal A_1,QH)
 =(45,300,381,136,149).
\end{equation}
Here is a proof of all five assertions. Expand
\[
 H=S^2W+SPV+\langle P^2\rangle
\]
and filter by divisibility by $S$. In the domain $\mathcal A/(S)$,
any power of $P$ is a nonzerodivisor. A term $P^jh$ is divisible
by $S$ only if $h$ is. The successive dimensions for $H$ are
$37,8-1,1$, giving 45; the only middle overlap is $S^2P$,
already in $S^2W$. For $H\mathcal A_1$, the middle overlap is
$S^2P\mathcal A_1$ of dimension six, and the last level contributes
all six degree-one forms. The sum is $104+(32-6)+6=136$.
For $H\mathcal A_2$, after removing the common factor $S$, the middle overlap is $SP\mathcal A_2$, of dimension twenty. Indeed reduction modulo $S$ forces the second multiplier to be divisible by $S$, and $P\in W$, $S\in V$ give the reverse inclusion.
The final level contributes nineteen, since its unique divisible
direction is $SP^2$, already in $SPV\mathcal A_2$.
This gives $220+(81-20)+19=300$.

Similarly
\[
 QH=S^3VW+S^2PW+SP^2V+\langle P^3\rangle.
\]
The successive contributions are $112,37-8,8-1,1$: use the first
intersection in \eqref{eq:v895-space-flags} and $PV\subset VW$
to absorb the second-level overlap. Thus the sum is 149.
Finally
\[
 H^2=S^4W^2+S^3PVW+S^2P^2W+SP^3V+\langle P^4\rangle.
\]
The two flags, with $PW\subset W^2$ and $PV\subset VW$, give
$269+(112-37)+(37-8)+(8-1)+1=381$. Divisibility in the domain
accounts for every possible cancellation between filtration levels.

\subsubsection{An exact 35-parameter family filling the full slice}
At \eqref{eq:v895-final-pair}, the last row of the tangent table and
Lemma~\ref{lem:characters} give the complete gauged necessary ring
\begin{equation}\label{eq:v895-necessary-ring}
 \mathcal D=\C[[z_1,\ldots,z_{35}]]/I.
\end{equation}
This initially gives only an upper bound. Every other coefficient is
a unique formal series in the stated 35 coordinate functions; all
unselected equations remain in $I$. The free functions are three
positive ones $u,v,w$ for the functional $-(x_1+9x_2+8x_3)$ on residual characters and 32 negative ones $n_0,\ldots,n_{31}$.
The 34 gauges come from genuine linear substitutions and unit
diagonal scalings; no nonpositive coefficient has been omitted.

We construct a formal family in this entire necessary slice. The
complete polynomial formulas used in the construction are printed in
Section~\ref{subsubsec:v895-formulas}. First use parameters $u,v,w$
and write
\[
 \alpha=(v-w)/2-u^2/4,\qquad Z_w=c^2-bf-wf^2/2.
\]
The eight module quadrics are $Z_w,D,E,C_q,B_q,L,M,N$;
in particular $D=d^2+\alpha e^2$ and $E=ce-df+uef/2$.
The nine forms
\[
 q,-Z_w,D,E,C_q,B_q,L,M,N
\]
are monic for section degree, secondary spatial weights
$(8,5,2,1,0,0)$, then exponent lexicographic order, treating parameters
as coefficients. Their parameter-independent leaders are
\[
 ae,bf,d^2,ce,cd,be,bd,ad,a^2.
\] Buchberger reduction gives zero for every critical pair in the indicated order. Hence the standard monomials form a basis over the parameter ring, also after specialization. 

Introduce $\xi$ and the polynomial coordinate automorphism
\[
\begin{aligned}
 T(a)&=a-\xi(\alpha e+ud/2),& T(b)&=b+\xi(d-ue/2),\\
 T(c)&=c+\xi e/2,& T(d,e,f)&=(d,e,f).
\end{aligned}
\]
Its inverse reverses the added terms. Direct expansion gives
$T(q)=q-\xi D$, $T(D)=D$ and
\[
 S=T(Z_w)-\xi T(E)=Z_w-\xi^2e^2/4.
\]
Work in the fixed quadric ring $\mathcal A$ over these parameters
and set
\[
 V=\langle S,T(D),T(E),T(C_q),T(B_q),T(L),T(M),T(N)\rangle.
\]
The six displayed cubics $C_i^+$ in
Section~\ref{subsubsec:v895-formulas} receive the corrections
\[
\begin{gathered}
 (\ell_0,\ell_1,\ell_2,\ell_3)=
 (0,c+uf/2,-\alpha e,-uc/2-(v-w)f/2),\\
 \ell_4=((u^2-v)/2-w)c+(uv/4-uw)f,\qquad
 \ell_5=-2\alpha b.
\end{gathered}
\]
Put, using normal form $ae=bd$,
\begin{equation}\label{eq:v895-four-parameter-spaces}
\begin{gathered}
 C_i=\operatorname{NF}_q T(C_i^++\xi D\ell_i),\quad
 C=\langle C_0,\ldots,C_5\rangle,\\
 W=V^2+\mathcal A_1C,\qquad P=T(N)^2+fC_1.
\end{gathered}
\end{equation}
The ideals $(q,V)$ and $T(q,Z_w,D,E,C_q,B_q,L,M,N)$ agree by
an invertible triangular change of generators. Hence the complete
module quotient $\mathcal A/(V)$ is degreewise free. The six
cubics belong to $(V)$, by explicit polynomial memberships, so
$W\subset V\mathcal A_2$. Also $P\in W$, and at the central
point $P=adf^2+a^4$.

The seven module computations over $B=\Q[u,v,w,\xi]$ are as follows.
The ambient columns are indexed by generators; the rows are spatial
standard monomials modulo $ae-bd$.
\[
\begin{array}{l|rrrrrrr}
 &W&V\mathcal A_1&V\mathcal A_2&W\mathcal A_1&W\mathcal A_2&VW&W^2\\ \hline
 \text{generators}&72&48&160&222&740&296&703\\
 \text{ambient rows}&105&50&105&196&336&336&825\\
 \text{distinct pivot positions}&37&32&81&104&220&112&269
\end{array}
\]
Use the polynomials of Appendix~\ref{app:formulas}. Reduce modulo
$ae=bd$ with weights $(8,5,2,1,0,0)$ and lexicographic tie-break.
For $W$ take the 36 symmetric products of the eight quadrics and
the 36 products of a variable with a cubic. For later columns involving
$W$ use its 37 basis elements. Compute the image module with position
over term. In each column of its module Gr\"obner basis the entry in
the leading position is a unit of $B$, and there is exactly one basis
column for each position counted above. In pivot order the corresponding
square submatrix is triangular with unit diagonal after normalization.
The basis spans the image over $B$ and this minor stays invertible
after arbitrary specialization. Thus the last row gives the ranks of
the seven spaces at every parameter value.

Let $h_i$ denote the 26 central quartic directions below. In the central $W$ take the first independent products $V_iV_j$ ($i\leq j$), followed by $x_iC_j$, in lexicographic index order. Express each $h_i$ in this basis and apply the same rational coefficients to the moving products to obtain $H_i\in W$. Any lift in $W$ gives the same first derivative of $t_iH_i$ at the origin. The rank argument below uses only membership of $P'$ in $W$ and its central value. Introduce 26
parameters $t_i$ and five more parameters $s_N,s_E,s_C,s_M,s_D$.
Replace
\begin{equation}\label{eq:v895-full-family}
\begin{aligned}
 P'&=P+\sum_i t_iH_i,\\
 S'&=S+s_NT(N)+s_ET(E)+s_CT(C_q)+s_MT(M)+s_DT(D),\\
 Q'&=S'V+\langle P'\rangle,\qquad
 R'_{\mathrm{opp}}=S'^2C.
\end{aligned}
\end{equation}
The coefficient ring is the power-series ring $\mathcal B$ in
these $4+26+5=35$ independent parameters. We verify that the whole
family satisfies the necessary equations, before using its tangent map.

First $\mathcal A_{\mathcal B}/(S')$ is degreewise free and a
domain. Centrally and over $\operatorname{Frac}(\mathcal B)$, the
two quadrics $q,S'$ are a regular sequence, since $q$ is irreducible
and $S'$ is nonzero modulo $q$. Their Hilbert functions agree. In
each degree a finite module has generic rank $r$ and central dimension
$r$, so Nakayama gives a surjection $\mathcal B^r$ onto it. The
kernel is a rank-zero submodule of a free module over the domain
$\mathcal B$, hence is zero. Degreewise freeness follows. The
associated graded ring for the parameter maximal ideal is consequently
the polynomial extension of the central domain
$\C[a,\ldots,f]/(q,Z)$. In each finite graded piece, separation
gives a finite initial order to every nonzero element. Products of
initial forms are nonzero, proving the domain assertion, also for
finite sums of spatial degrees.

The central class of $P'$ modulo $S'$ is nonzero. Degreewise
freeness makes it nonzero over the fraction field as well. Since
$P'\in W\subset(V)$, cancellation gives
\begin{equation}\label{eq:v895-full-colon}
\begin{gathered}
 ((S'V,P'):S')=(V),\\
 0\longrightarrow\mathcal A_{\mathcal B}/(V)(-2)
 \longrightarrow\mathcal A_{\mathcal B}/(S'V,P')
 \longrightarrow\mathcal A_{\mathcal B}/(S',P')
 \longrightarrow0.
\end{gathered}
\end{equation}
The left term is free in every degree by the monic module calculation.
The right term has the central and generic complete-intersection
Hilbert function of degrees $2,2,4$; the same rank argument makes
it degreewise free. Splitting each finite free quotient proves
all-degree flatness of the center in \eqref{eq:v895-full-family}.

Next the two flags in \eqref{eq:v895-space-flags} persist with
$S'$ in place of $S$. The intersection $W\cap S'\mathcal A_2$
contains $S'V$, so the union rank is at most $37+20-8=49$.
Its central 49-minor is a unit. The other union has rank at most
$112+105-37=180$ because its intersection contains $S'W$;
its central 180-minor is a unit. Thus the intersections are exactly
$S'V$ and $S'W$. The seven other ranks are unchanged. Applying the
product-space lemma over the fraction field proves all five required
upper bounds; their minors vanish over the domain $\mathcal B$,
while their central pivot minors are units. The whole formal family
therefore belongs to the full finite necessary chart.

Normalize its center and opposite planes by the fixed unit graph
minors and apply the 34 genuine coordinate controls to set the gauge
functions to zero. Lemma~\ref{lem:gauge} works over a multivariate
formal base: at each total degree solve the same invertible scalar
Jacobian for each parameter monomial. These coordinate substitutions
preserve the pair, its product ranks and the rank four of its quadric.
They define a homomorphism $\mathcal D\to\mathcal B$.

To compute the tangent map, work over $\Q[\epsilon]/(\epsilon^2)$,
vary one parameter in \eqref{eq:v895-full-family}, and normalize each
moving plane by its fixed pivot columns. If $b$ is the resulting graph
derivative, $U$ the matrix of the 34 coordinate derivatives, and $G$
restriction to the 34 gauge entries, solve
\[
 (GU)h=-Gb,\qquad b_{\mathrm{slice}}=b+Uh.
\]
Take the pivot controls of the gauge matrix, reading the positive sector
before the nonpositive sector and the substitutions in chart order.
They give 34 independent columns among the 36 coordinate substitutions.
The following counts refer to the vectors before the gauge correction.
\[
\begin{array}{c|rrrrrrrrr}
 &u&v&w&\xi&s_N&s_E&s_C&s_M&s_D\\\hline
 |\operatorname{supp} b|&22&40&48&13&20&39&20&20&20
\end{array}
\]
Only $s_C$ requires a
nonzero adjustment, the substitution $c\mapsto c-\epsilon d/2$;
its corrected vector has two nonzero graph entries. The raw entries
and this correction are printed in \cite[\S7.1]{CA}. Reading the
free coordinates of $b_{\mathrm{slice}}$ gives the following map.
The 26 quartic parameters have
identity on their own free coordinates and zero on the other nine.
The other nine images, with all unlisted coordinates zero, are
\begin{center}
\begin{tabular}{ll}
\toprule
Parameter direction & Free-coordinate image\\ \midrule
$u,v,w$ & $u,v,w$, respectively\\
$\xi$ & $n_{11}$\\
$s_N$ & $-2n_5$\\
$s_E$ & $-2n_{11}+2n_{12}$\\
$s_C$ & $n_{13}/2$\\
$s_M$ & $-2n_{22}$\\
$s_D$ & $-2n_{28}$\\ \bottomrule
\end{tabular}
\end{center}
With row and column orders
\[
\begin{gathered}
 (u,v,w,\xi,s_N,s_E,s_C,s_M,s_D),\\
 (v,w,u,n_5,n_{11},n_{12},n_{13},n_{22},n_{28}),
\end{gathered}
\]
the determinant is 8. The correspondence between these coordinates and the kernel vectors in M02 and M03 is given in \cite[\S7.1]{CA}. Thus the full 35-dimensional Jacobian
is invertible.

The composite
\[
 \C[[z_1,\ldots,z_{35}]]\longrightarrow\mathcal D
 \longrightarrow\mathcal B
\]
is an isomorphism: recursively invert its power series one ordinary
total degree at a time using that invertible Jacobian. Its kernel is
zero, hence the ideal $I$ in \eqref{eq:v895-necessary-ring} is zero
and $\mathcal D\to\mathcal B$ is itself an isomorphism. The quadric
Hessian determinant pulls back to zero, since the auxiliary quadric
has rank four even after gauges. Therefore it is identically zero
on the entire necessary formal slice.

We will also need the stronger rank statement for comparison with
other targets. Each $5\times5$ minor pulls back to zero under the
same formal isomorphism, since the whole auxiliary family has
rank-four quadric. All these minors therefore vanish identically
on the slice. The 34 genuine controls split off as in
\eqref{eq:intrinsic-gauge-product} and preserve this rank condition.
Consequently, at the final pair \eqref{eq:v895-final-pair}, the
intrinsic scheme $N$ of Section~\ref{sec:incidence-components} has
completed local ring $\C[[z_1,\ldots,z_{69}]]$. It is regular of
dimension 69, and its closed rank-at-most-four locus $W$ contains
an open neighborhood of that pair. This uses faithful flatness of
completion as explained after Lemma~\ref{lem:component-transfer}.

\begin{targetconclusion}\label{prop:v895-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v06-895.
\end{targetconclusion}
\begin{proof}
The uniform comparison forces the single old class above. The complete $\Q$-Cartier model cover reduces it
to the polarized model considered here. Every arc induced by the family reaches
\eqref{eq:v895-final-pair} by the three proved flat normalizations,
with its smooth generic quadric preserved. The full necessary formal
slice has identically zero Hessian determinant by the preceding
isomorphism. An actual arc through it must therefore have singular
generic quadric, a contradiction. All formal identities remain valid
after coefficient-field extension and under arbitrary ramification.
\end{proof}

\subsection{The target v07-243: a forced open curve in a surface fiber}
\label{subsec:v243}

The class and intersection tests force one polarized model. Its full center
ideal and necessary equations then force an actual flat limit with a
nonempty open curve. An integral surface family over a DVR cannot have
such a special fiber. The numerical and formal reductions are needed
to show that every hypothetical family reaches this limit.
The model and equation tables are in \cite[\S6, \S7.2 and \S8, M04--M06]{CA}.

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
16255 & $(0,0,0,1,1,1,1,1,2,1)$ & 16276 & 32\\
16276 & $(0,0,0,1,1,2,0,0,2,2)$ & 16255 & 34\\
\bottomrule\end{tabular}\end{center}

Choose the adapted model of 16255. On the surface its old energy is
$5/3$ and the maximum additional energy is $7/3$, forcing its four
strict corners. The maximal curve roof has $AF^3=8$ in this orientation \cite[\S6, v07-243]{CA}.
Equality in Proposition~\ref{prop:maximal-curve-bound} forces all
six curve rays and their heights.

Exactly two possible point rays remain,
$p=(0,0,-1,1)$ and $q=(0,0,1,-1)$, each with coefficient zero.
For the choices neither, $q$, $p$, both, the exact fourth powers are
$4,2,2,0$. Only the middle choices survive. Swapping the last two
lattice coordinates identifies their fans and integral divisor classes. The representative
\texttt{v07-000000243-nq-16255-1} has 21 rays, Cartier Picard rank
two, nef $F$ and Cartier index exactly two. All maximal-cone support
characters are global section vertices, which proves nefness.
See \cite[\S6, v07-243]{CA}.
The finite checks cover all 152 remaining curve/point coefficient
domains, all four point choices and the integral polarized isomorphism.

\subsubsection{Its own full ring and schematic center}
The full primitive section ring is
\begin{equation}\label{eq:v243-ring}
 R=\C[a,b,c,d,e,f,z]/(b^2-ae,cd-af),\qquad
 \deg(a,\ldots,f)=1,\quad\deg z=2.
\end{equation}
The augmented generator characters are
\[
\begin{array}{c|rrrrr}
a&-3&-3&-2&-2&1\\ b&-2&-2&-1&-1&1\\
c&-2&-1&-1&-1&1\\ d&-1&-2&-1&-1&1\\
e&-1&-1&0&0&1\\ f&0&0&0&0&1\\ z&-2&-2&0&-1&2.
\end{array}
\]
The full polytope has six vertices
\[
\begin{gathered}
 (-3,-3,-2,-2),\ (-2,-1,-1,-1),\ (-1,-2,-1,-1),\\
 (-1,-1,0,-1/2),\ (-1,-1,0,0),\ (0,0,0,0).
\end{gathered}
\]
The cone/ray check proves that these are all vertices and gives
denominator two. Exact counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
Five values in each parity determine the Ehrhart
quasipolynomial of degree at most four; they give $(k+1)(k+2)^2(k+3)/12$ in every degree.
The proposed ring is the domain \eqref{eq:v895-ring} under the
renaming $(a,b,c,d,e,f)_{\rm old}=(c,a,b,f,d,e)$.
The exponent map has a unit maximal minor, so the dimension argument
used there proves injectivity into the full toric ring. The coprime
leaders $b^2,cd$ give the same Hilbert series $(1-t^2)/(1-t)^6$;
therefore the map is surjective in all degrees. In particular the
extra degree-two generator has not been discarded. See \cite[\S7.2 and \S8, M04--M06]{CA}.

The unique exceptional section has character $-(4,4,1,2)$. Its
orders on the 21 model rays and the orders of the seven generators
are, as before,
$e_i=4f_i-1-\langle(4,4,1,2),v_i\rangle$ and
$B_{ij}=\langle m_j,v_i\rangle+n_jf_i$.
The complete valuation ideal and opposite section space are
\begin{equation}\label{eq:v243-center}
\begin{gathered}
 Q=(z^2,dfz,cfz,bfz,be^2f,bdz,bcz,afz,adz),\\
 R_{\mathrm{opp}}=z^2\langle bdf,bcf,af^2,aef,adf,abf\rangle.
\end{gathered}
\end{equation}
Here is the all-degree generation check. With reductions $b^2\to ae$
and $cd\to af$, a minimal feasible standard exponent has caps
$(4,6,2,6,5,6,2)$ by the deletion inequality used for v06-895. The
standard box contains $5\cdot2\cdot(7+2)\cdot6\cdot7\cdot3
=11,340$ monomials. Two enumerations find 9,136 feasible monomials
and eleven minima. The nine quartics are minima; the other two are
$ae^3f=(be^2f)b$ and $acez=(bcz)b$.
Thus every feasible standard monomial is generated by those quartics.
The same own-ray calculation proves exceptional-section uniqueness,
absence of ideal sections below degree four, and the complete
six-dimensional opposite space. Proposition~\ref{prop:center-ideal}
identifies this full ideal with the actual schematic center, via its
even Veronese. Its nilpotents and embedded structure are retained.

\subsubsection{Every actual pair reaches the joint point}
Each chart has all 4,108 coefficients: forty for the two quadrics,
864 for the nine center quartics and 3,204 for the opposite graph.
Use the quotient conditions through degree sixteen and the five
product maps described for v06-895, with the same ranks
$45,300,381,136,149$. Their saturated containing section modules
are the same mixed classes. For the four representatives of the parameter supports, including
the origin, the center bases for the spatial order used below have
thirteen members. Their 78 unordered critical pairs have section
degree at most nine. The original first-stage chart uses the order in
\cite[\S7.2]{CA}: its combined basis has 19 members and 171 unordered
pairs. For example, members 2 and 18 are the monomials $z^2$ and
$b^5cd$. Their least common multiple has section degree eleven and
their S-polynomial is zero. The cutoff for this chart is sixteen.
All moving-base terms and full product-span projections occur in
the certified linear equations.

At the original point use weight one for $z$ and zero for the other
variables. There are fifty positive coordinates, all of weight one.
Thirty-two exact blocks of determinant $\pm1$ give rank 48 and
leave exactly the directions
\[
 u:\ \delta Q_4=f^2z,\qquad v:\ \delta Q_4=efz.
\]
The other 4,058 coordinates remain present. The complete auxiliary
plane keeps \eqref{eq:v243-ring} and every entry of
\eqref{eq:v243-center}, except
\begin{equation}\label{eq:v243-plane}
 Q_4=be^2f+uf^2z+vefz.
\end{equation}
To prove that this is a complete flat plane, rather than sampled
fibers, its parameter characters are
\[
 \chi_u=(2,2,1,0),\quad\chi_v=(1,1,1,0).
\]
The integral cocharacters $(1,0,-1,0)$ and $(-1,0,2,0)$ pair with
them as the identity matrix. Thus every point over every extension
field is in exactly one of the four support-pattern orbits represented
by $(0,0),(1,0),(0,1),(1,1)$; no extraction of roots is needed.
At all four representatives, own monic bases have the same initial
ideal, and full product certificates give the five ranks and unit
pivots. The exact action on the full equations and opposite sections
transports these assertions to each orbit, including the generic point.
In each degree the finite module over $\C[u,v]$ has generic rank
equal to every closed-fiber dimension. At each local ring Nakayama
gives a free surjection of that rank whose kernel is a rank-zero
submodule of a free module over a domain, hence zero. This proves
degreewise local freeness. Upper product minors vanish on the dense
torus and hence on the reduced plane, while the lower ranks hold
everywhere. These are complete necessary-chart solutions.

For an actual arc, homogeneous implicit elimination expresses the
48 dependent positive coefficients as series of order at least two
in $u,v$ and all nonpositive coordinates $c$. If $u=v=0$ identically,
all positive coefficients vanish; both base quadrics then omit $z$,
contradicting degree-one generation of the generic quadric
ring. Put $n=\min(\operatorname{ord}u,\operatorname{ord}v)<\infty$
and scale by $\tau^{-n}$ for this weight action. A monomial
$u^pv^qc^\alpha$ in a dependent coefficient has $p+q\geq1$.
If $p+q\geq2$ its valuation exceeds $n$; otherwise its order-at-least-two
property supplies a $c$ factor and again its valuation exceeds $n$.
All errors therefore vanish after division by $\tau^n$. The limit
is a nonzero point of \eqref{eq:v243-plane}, hence one of its three
normalized representatives. Every special Hilbert function agrees
in all degrees, proving flatness of each actual new limit by the
DVR torsion criterion. Its generic pair is preserved.

The complete positive information at the three points is
\begin{center}\small
\begin{tabular}{crrrrrl}
\toprule
Point & Positive & Nonpositive & Blocks & Rows & Gauges & Free columns\\
\midrule
$(1,0)$&491&3,617&100&490&11&426\\
$(0,1)$&901&3,207&117&901&12&none\\
$(1,1)$&1,355&2,753&30&1,353&14&1040,1043\\ \bottomrule
\end{tabular}
\end{center}
In each row the total includes the gauges. The respective spatial weights on $(a,b,c,d,e,f,z)$ are
\[
 (0,1,0,1,2,1,4),\quad(0,1,0,1,2,1,3),\quad(0,1,1,1,2,2,3).
\]
Each preparation reconstructs all 58 genuine graded coordinate
controls and 986 normalization identities; their full image ranks
are $52,52,53$. The listed positive gauges are independent actual
controls, with invertible normalization Jacobians. They integrate
to linear changes of the degree-one variables and degree-two
changes of $z$. Thus Lemma~\ref{lem:gauge} applies without deleting
nonpositive directions. See \cite[\S7.2 and \S8, M04--M06]{CA}.
In the joint row, the displayed columns need not be the raw RREF
free columns: the certified kernel projects as the identity onto
1040 and 1043, which proves that their complement is an invertible
implicit-coordinate choice.

At $(0,1)$ every positive coefficient is zero to all orders by
Lemma~\ref{lem:positive}. The two base-$z$ coefficients have weights
one and two, so this contradicts the generic quadric ring.
At $(1,0)$ the only positive parameter is $v$, the coefficient of
$efz$, of weight one. The exact line $u=1$ in
\eqref{eq:v243-plane} varies only this free coordinate and has zero
gauges. Formal uniqueness therefore makes every other positive
coefficient of weight $k$ a series whose monomials are $v^pc^\alpha$
with $p\geq k$ and $|\alpha|\geq1$. Again $v$ cannot be identically
zero, since both base-$z$ coefficients are positive. Scaling by its
valuation makes every dependent coefficient vanish centrally and
leaves a nonzero $v$ residue, which is normalized to one by the
residual integral cocharacter. The all-degree Hilbert identities
prove actual flatness. Every remaining family has therefore reached
the joint point $(u,v)=(1,1)$, retaining its actual smooth generic
quadric and integral generic surface center.

\subsubsection{The complete shifted plane and the purity contradiction}
At the joint point the last chart row has two positive free functions
of weight one. Their exact integration is particularly explicit.
Over $\C[t,s]$ put
\begin{equation}\label{eq:v243-shifted-plane}
\begin{gathered}
 h=tf^2+sef,\quad S=z+h,\quad T=z-h,\quad L=e+f,\\
 V=(df,cf,bf,bd,bc,af,ad),\qquad
 C=(bdf,bcf,af^2,aef,adf,abf),\\
 Q_0=ST,\quad (Q_1,Q_2,Q_3,Q_5,Q_6,Q_7,Q_8)=SV,\\
 Q_4=fbe^2+fLT,\qquad R_{\mathrm{opp}}=S^2C.
\end{gathered}
\end{equation}
The base remains $b^2-ae=cd-af=0$. These are full center equations,
not equations for its reduced support.

Here is the uniform all-degree certificate. Order spatial monomials
by section degree, then negative of weights $(0,1,1,1,2,2,3)$,
then weights $(1,3,3,3,1,1,0)$ and exponent lexicographic order.
Parameters are coefficients. This is a well-order since only
finitely many monomials have a fixed positive section degree.
The two base equations and nine quartics in
\eqref{eq:v243-shifted-plane}, together with the following two
polynomials, form a monic basis:
\[
\begin{aligned}
 G_{11}={}&2sf^3z-2tsf^5+2sef^2z-2s^2ef^4-2tsef^4\\
          &-2s^2e^2f^3-2tbf^4-2sbef^3-2tbef^3+ae^3f,\\
 G_{12}={}&acez+tacef^2+sace^2f.
\end{aligned}
\]
All thirteen have the same spatial leaders as at $t=s=0$.
See \cite[\S7.2 and \S8, M04--M06]{CA}. Monic division works over
$\Q[t,s]$ and under every specialization, so the standard monomials
give a free basis in every section degree. To compute the five ranks over $\Q[t,s]$, write the products in these spatial standard monomials modulo the base equations. Take a module Gr\"obner basis with position over term in each of the five resulting free modules. The pivots are distinct spatial positions with constant nonzero coefficients; their counts are $45,300,381,136,149$. Division therefore gives these ranks after every specialization. Here $t$ and $s$ have the same torus character: the ratio $t:s$ can vary on their common nonzero stratum. The polynomial-ring calculation covers this ratio.

All fifty changing graph coefficients have positive weight equal
to their parameter degree, and all fourteen gauges are zero. The
free coefficients 1040 and 1043 are exactly $2t,2s$, with determinant
four. The full derivatives agree with twice the two certified kernel
vectors. Consequently formal uniqueness identifies the entire
closed positive slice with this polynomial plane, with no residual
equations or hidden nilpotent structure on that slice. This does
not omit the 2,753 nonpositive coordinates of the full chart.

For an arbitrary actual arc retain those coordinates $c$, and let
$t,s$ be half its two free coefficients. If $P_j(t,s)$ is a displayed
coefficient of weight $k_j>0$, its full formal solution satisfies
\[
 \Phi_j(t,s,0)=P_j(t,s).
\]
Each monomial $t^ps^qc^\alpha$ in $\Phi_j-P_j$ has
$|\alpha|\geq1$ and $p+q\geq k_j$. Both free functions cannot
vanish identically: that would set both positive base-$z$
coefficients to zero and leave an independent degree-two generator
in the actual generic base ring. Hence
$n=\min(\operatorname{ord}t,\operatorname{ord}s)$ is finite.
Scale by $\tau^{-n}$ for the joint weights. The transformed error
has valuation at least
\[
 n(p+q-k_j)+|\alpha|\geq1.
\]
This bound tends to infinity with ordinary monomial degree, proving
convergence as well as central vanishing. All nonpositive coordinates
also vanish centrally. The actual special pair is exactly
\eqref{eq:v243-shifted-plane} at some $(t_0,s_0)\ne(0,0)$.
Uniform Hilbert equality proves the new graded quotients free over
the complete DVR in every degree. Relative Proj is flat and
projective. The generic pair is unchanged by the invertible graded
scaling.

The total center is integral: every nonempty affine chart injects
into its nonzero generic localization by flatness, and that
localization is a domain because the generic center is an
integral surface. The generic fiber is dense and its nonempty open subsets
intersect, proving irreducibility as well. The center is of finite
type and surjective over the complete DVR. By
\tagref{0B2J}, Lemma 33.19.2, its special support is pure of dimension
two. This theorem applies to a valuation-ring base and requires no
finite-type-over-$\C$ condition on that complete DVR.

We can detect the failure of purity on a single open subset of the
rescaled special center. On the affine chart $f=1$, invert $S$. Now
$h=t_0+s_0e$. The equations $ST,Sdf,Scf,Sbf$ kill $T,d,c,b$,
and $cd-af$ kills $a$. Every remaining equation then vanishes.
Thus the full localized ideal is exactly
\[
 (a,b,c,d,z-(t_0+s_0e)),
\]
and $S$ becomes $2(t_0+s_0e)$. This open subset is
\[
 \Spec\C[e,1/(t_0+s_0e)],
\]
a nonempty affine curve $U$ of dimension one. Choose an irreducible
component $C$ meeting $U$. The nonempty open subset $C\cap U$ of the integral
variety $C_{\mathrm{red}}$ has dimension $\dim C=2$ and is closed as
a subset of $U$. Thus $\dim U\geq2$, a contradiction.

\begin{targetconclusion}\label{prop:v243-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-243.
\end{targetconclusion}
\begin{proof}
The original-fan comparison excludes the $\Q$-Cartier
pushforward branch. Complementarity and the complete model cover
force the model above in every other case. The full center and
necessary charts force the actual nonzero shifted limit, whose
open curve contradicts pure surface support. All nonpositive
parameters, extension fields and arbitrary ramification are retained
in the preceding arguments.
\end{proof}
\subsection{The target v06-896: six limits and full component obstructions}
\label{subsec:v896}

The numerical conditions first eliminate the non-$\Q$-Cartier
pushforward case. In the other case there is one polarized model
up to isomorphism. Its actual pair reaches one of six limits. Two
are excluded by comparison with the rank-four locus in Section~\ref{subsec:v895}; one uses
Lemma~\ref{lem:quadratic-component-filling} at the intersection of the two components. The other three lead to
an ordinary and a weighted endpoint. Their full formal neighborhoods
supply the remaining contradictions.
The model and equation tables are in \cite[\S6, \S7.3, M34, and \S8, M07--M18]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(0,\tfrac12,\tfrac12,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
189 & $(0,0,0,0,0,5)$ & 193 & 30\\
190 & $(0,0,0,0,1,4)$ & 192 & 38\\
192 & $(0,0,0,0,3,2)$ & 190 & 38\\
193 & $(0,0,0,0,4,1)$ & 189 & 30\\
\bottomrule\end{tabular}\end{center}

\begin{equation}\label{eq:v896-old-classes}
 D(j)=jD_4+(5-j)D_5,\qquad j=0,1,3,4 .
\end{equation}
The four values of $j$ correspond to the rows in order.

Here $D_0,\ldots,D_5$ denote the invariant prime divisors of the old rays.
For the surface calculation let $C=D_0-D_1$ on either old-ray
simplicial reference. The numerical calculation uses $[D(j)]=[A]+(2-j)[C]$ in
$\Cl(X_0)\otimes\Q$. For example the coefficient vector of $D(1)-A-C$ is
$(-2,0,-1,-1,0,3)$. On the six ordered old normals it is the vector
of pairings with $(1,1/4,1/4,1/2)$. These normals span $N_\Q$,
so this character is unique and the class has order four. The divisor for the integral section counts and
complementarity below is the integral divisor in
\eqref{eq:v896-old-classes}.
The prime degrees give $A^3C=0$. In the original fan the cones
dual to $(0,1,0,0)$ and $(0,0,1,0)$ have ray sets
$\{0,1,2,4,5\}$ and $\{0,1,3,4,5\}$. Their common quadrilateral
face has diagonals $\{0,5\}$ and $\{1,4\}$. On the simplicial
refinement containing the first diagonal, $D_1D_4=0$ because no cone
contains both rays. Choosing the other diagonal gives $D_0D_5=0$.
In the rational divisor class group,
$20D_0=A+12C$, $20D_1=A-8C$, $5D_4=A-3C$ and $5D_5=A+2C$,
as one checks by the old ray matrix. The respective products give
\[
 A^2-11AC+24C^2=0,\qquad A^2+14AC+24C^2=0.
\]
Multiplication by $A^2$, using $A^4=20$, gives $A^2C^2=-5/6$
on either refinement. Consequently the
non-$\Q$-Cartier form of the surface-energy identity is
\[
 4=\frac56(2-j)^2+
 \sum_\sigma d_\sigma\sum_k(\Delta E_{\sigma,k})^2.
\]
The differences run along the full unit-step chains. The upper
profiles from the six section characters have energies
$2/3,19/6,19/6,2/3$ for $j=0,1,3,4$, exactly the required values.
Equality and relative ampleness force precisely their strict corners.
For the two classes needed below these are
\[
\begin{array}{c|c|c}
j&\text{surface ray}&\text{coefficient in }F\\ \hline
0&(0,-1,-1,3)&1\\
1&(0,-1,-1,-1)&0\\
1&(1,-1,-1,3)&2\\
1&(0,-1,1,-1)&0\\
1&(0,1,-1,-1)&0.
\end{array}
\]
There are no other surface rays. See \cite[\S6, v06-896]{CA}.

We explain the local intersection accounting used to finish these
two classes. Fix the old and surface support data and their coherent
reference $(W_0,F_0)$. Group possible curve rays by their original
invariant curve centers. Let $(W_i,F_i)$ make only the changes at
the $i$th center, and let $(W,F)$ use a combination of these choices.
Apply the one-divisor comparison of Section~\ref{subsec:one-cut}. On a common projective refinement choose a general member of $|kA_{X_0}|$
avoiding the finitely many intersection points of the original curves.
On its inverse image the corrections $F_i-F_0$ have disjoint supports,
and their sum is $F-F_0$. All mixed products of different corrections
vanish. Expanding the cube and dividing by $k$ gives
\begin{equation}\label{eq:v896-local-intersections}
 AF^3=AF_0^3+\sum_i(AF_i^3-AF_0^3).
\end{equation}
Point extractions are invisible on this hyperplane. Once curves are
fixed, the analogous corrections over distinct fixed points are
disjoint on the whole fourfold; expanding the fourth power gives
$F^4=F_0^4+\sum_i(F_i^4-F_0^4)$. No morphism between the models
and the reference is assumed: all comparisons take place on the
common refinement. A nonfacet curve inequality cannot become an
extraction by changes at another center, since the fan over the
generic point of its original curve is unchanged by those changes.
Local Cartier ranks alone are not exclusion tests.

All remaining coefficients lie between the lower bounds supplied
by effectivity and the six sections, and the strict upper bound
from the coherent surface support. In the complete boundary inventory
each admissible coefficient is unique. Enumerating each center's
choices, applying \eqref{eq:v896-local-intersections}, and reconstructing
the surviving combined fans gives
\[
\begin{array}{c|rrrr}
j&\text{raw curve subsets}&\text{local cases}&\text{local fans}
 &AF^3=8\text{ combinations}\\ \hline
0&4096&36&22&2\\
1&256&68&20&0.
\end{array}
\]
For $j=1$ (class 190, orientation 4 in the appendix), the maximal
curve roof admits four point heights. All 256 curve subsets already
fail the facet or cubic test. Section~\ref{subsec:one-cut} shows that
a change over points preserves $AF^3$, so none of these four heights
can restore the required cubic. The two
$j=0$ curve configurations have 64 possible point subsets in total.
The fourth-power and final Cartier-rank tests leave precisely
\texttt{v896-nq-189-1-0} and \texttt{v896-nq-189-1-1}. Reconstructing
their section polytopes from all independent four-ray systems and
counting every point in the exact degree-two boxes gives
$h^0(W,2F)=19$ for both, whereas the actual primitive class requires
at least 20. See \cite[\S6, v06-896]{CA}.

Finally the character $(-1,0,0,0)$ gives $A\sim2D_4+3D_5$ in
the integral class group. Hence $2A-D(j)\sim D(4-j)$, with the
exact principal vector given by $(-2,0,0,0)$. The actual two classes
are complementary by Section~\ref{sec:adapted-models}. Excluding
$j=0,1$ also excludes $j=4,3$, respectively, even when the two
adapted models differ. In particular the two local class-192 models
($j=3$) have $h^0(2F)=20$ and are excluded here by the absence of
their complementary $j=1$ class. This closes the entire non-$\Q$-Cartier case.

In the $\Q$-Cartier case the complete common model cover leaves
point masks 1 and 2. The integral involution
$(x,y,z,w)\mapsto(x,z,y,w)$ identifies their fans and their actual
primitive divisors. Use mask 1. It has 15 rays, nef $F$ and Cartier
index two, so the full contraction and center conclusions of
Section~\ref{sec:flat-centers} apply.

\subsubsection{The complete base ring and center}
The full primitive ring is
\begin{equation}\label{eq:v896-original-ring}
 R^{(0)}=\C[a,b,c,d,e,f,z]/(ae-bd,bf-c^2),
 \quad \deg(a,\ldots,f)=1,\quad\deg z=2.
\end{equation}
Its augmented generator characters are
\[
\begin{array}{c|rrrrr}
a&-3&-2&-2&1&1\\ b&-2&-2&-2&0&1\\
c&-1&-1&-1&0&1\\ d&-1&-1&-1&1&1\\
e&0&-1&-1&0&1\\ f&0&0&0&0&1\\ z&-2&-2&-1&1&2.
\end{array}
\]
For all degrees the presentation follows from the proved v06-895 ring
under the unimodular ray map
\[
 M=\begin{pmatrix}1&1&0&0\\0&0&1&0\\0&0&0&1\\0&1&0&0\end{pmatrix}.
\]
This identifies the rays, cones and primitive coefficients of the
contracted bases $V_0$. The two modifications $W$ have their own
exceptional rays and center data;
there is no character shift. The new generator characters satisfy
$M^tm_{\rm new}=m_{\rm old}$. This is an integral polarized
identification of the full section algebras, not a comparison only
in small degrees.

Put $\ell=(4,4,3,-2)$. For the model rays $v_i$, primitive
coefficients $f_i$ and augmented generators $(m_j,n_j)$, set
\[
 e_i=4f_i-1-\langle\ell,v_i\rangle,\qquad
 B_{ij}=\langle m_j,v_i\rangle+n_jf_i.
\]
These are nonnegative integers; $e_i=0$ on the six base rays.
Among degree-four sections, $-\ell$ is the unique character with
positive order on every model ray, proving uniqueness of the effective
exceptional divisor. The entire valuation ideal is generated by
\begin{equation}\label{eq:v896-original-center}
 Q^{(0)}=(z^2,dez,d^2z,cdz,bez,bdz,adz,adf^2,a^2z).
\end{equation}
Its complete opposite space is
\begin{equation}\label{eq:v896-original-opposite}
 R^{(0)}_{\rm opp}=z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle.
\end{equation}
To check all-degree generation, use the standard reductions
$ae\mapsto bd$, $bf\mapsto c^2$, which preserve every valuation.
The deletion bound used for v06-895 gives exponent caps
$(4,3,6,4,8,2,2)$. The disjoint standard box has
$(9+4)(3+3)\cdot7\cdot5\cdot3=8190$ monomials, of which 6303
satisfy all valuation inequalities. Exactly fourteen are componentwise
minimal. Besides the nine quartics they are
\[
\begin{array}{ll}
c^2ez=(bez)f,&c^2d^2f=(adf^2)e,\\
ac^2df=(adf^2)b,&c^4d^2=(adf^2)be,\\
ac^4d=(adf^2)b^2.&
\end{array}
\]
Every feasible standard monomial has a minimal feasible standard
divisor, proving generation in every degree. The same own-ray
calculation proves no ideal sections occur below degree four and
checks the full six-dimensional opposite space. See \cite[\S7.3, M34, and \S8, M07--M18]{CA}.
By Proposition~\ref{prop:center-ideal}, the even Veronese sheafifies
to the actual full center ideal, retaining embedded and nilpotent
structure. The monic center basis gives Hilbert series
\eqref{eq:incidence-center-series}.

\subsubsection{Positive slices and their finite certificates}
We keep every coefficient of $N$ or $N_w$. All five product ranks
are $45,300,381,136,149$, and all quotient conditions are imposed
through degree 16. The necessary positive calculations used in the
first reductions are
\begin{center}\small
\begin{tabular}{lrrrrl}
\toprule
Point & Full & Positive & Blocks & Rows & Free functions\\ \midrule
Original weighted &4108&50&31&48&$\beta,\gamma$\\
Ordinary $\gamma=0$ &4088&1336&180&1333&$u,v,w$\\
Ordinary $\gamma=1$ &4088&1336&40&1335&$v$\\
Weighted $\gamma=1$ &4108&740&129&738&$\beta,\nu$\\
Weighted $\gamma=\nu=1$ &4108&1227&18&1226&$t$\\ \bottomrule
\end{tabular}
\end{center}
Rows include the selected genuine gauges; all nonpositive coefficients
remain as parameters in formal elimination. The original calculation
has no gauges, the two ordinary rows have nine each, and the last two
rows have twelve and eight. The maximum represented relation degrees
are $11,10,10,11,11$. See \cite[\S7.3, M34, and \S8, M07--M18]{CA}.
Thus the rows are necessary equations on the intrinsic schemes;
they are not just ranks of an unrelated linear system.

At the original point give $z$ weight one and the other variables
weight zero. All fifty positive coefficients have weight one. The
two free directions integrate to the plane
\begin{equation}\label{eq:v896-beta-gamma-plane}
\begin{gathered}
 F_0=ae-bd,\quad F_1=bf-c^2+\beta z,\\
 Q=(z^2,dez,d^2z,cdz,bez,bdz,adz,adf^2+\gamma dfz,a^2z),\\
 R_{\rm opp}=z^2\langle bd^2,adf+\gamma dz,ad^2,acd,abd,a^2d\rangle.
\end{gathered}
\end{equation}
The spatial cocharacters
$(1,0,0,0,-1,0,1)$ and $(-1,0,0,0,1,0,0)$ act on
$(\beta,\gamma)$ with identity weight matrix. There are exactly
four zero/nonzero orbits, represented over every coefficient field by
\[
 (0,0),\quad(1,0),\quad(0,1),\quad(1,1).
\]
In the order $(\beta,\gamma,\nu)$ used in \cite[\S7.3, family (53)]{CA},
these are the rows $000,100,010,110$, all on $\nu=0$. Each printed
monic Gr\"obner basis of the combined ideal has 16 elements and
$\binom{16}{2}=120$ unordered critical pairs. Each contains $c^4d^2$.
Adjoining its multiple $c^4d^3$ gives the 17-element convention with
$\binom{17}{2}=136$ pairs. The extra monomial belongs to the ideal and
its leading monomial is divisible by $c^4d^2$, so the initial ideal
is unchanged. All four representatives have the same full Hilbert
series and the five required product ranks. Consequently each finite graded
quotient over $\C[\beta,\gamma]$ is locally free: locally lift a
fiber basis to a free module of the same generic rank; its kernel
has rank zero inside a free module over a domain, so is zero.
All larger product minors vanish on the reduced parameter plane,
and maximal rank minors give local splittings. The entire plane
therefore satisfies the necessary scheme equations.

Formal uniqueness identifies the pure positive slice with this plane:
after subtracting the second linear $\gamma$ entry in the opposite
space, the other positive coefficients have weight one, order at
least two, and vanish when the nonpositive coordinates vanish.
On an arc induced by the family, $\beta,\gamma$ cannot both be zero, because then
both base quadrics omit $z$ and the full generic ring is not generated
in degree one. Minimum-valuation rescaling, justified below, therefore
reaches one of the three nonzero orbit representatives. When
$\beta=1$, eliminating $z=Z=c^2-bf$ gives an ordinary pair.

At $\beta=0,\gamma=1$ use spatial weights $(1,0,1,1,0,2,3)$.
The fourth table row integrates to a complete $(\beta,\nu)$ plane:
keep $\gamma=1$ in \eqref{eq:v896-beta-gamma-plane} and change
only $Q_4$ to $(b+\nu c)ez$. The spatial cocharacters
\[
 (1,0,0,1,0,0,1),\qquad(-2,-2,-1,-1,-1,0,-2)
\]
act independently on $\beta,\nu$. The four orbit representatives
have complete own bases and the same full Hilbert series and product
ranks. The preceding reduced-base argument proves this entire plane
lies in $N_w$. The free functions cannot both vanish on an actual
arc, by the same degree-two-generation contradiction.

At $\beta=1,\gamma=1$, the ordinary table row has just $v$ of
positive weight for $(0,0,1,0,0,2)$. The preceding plane after
elimination integrates its full positive line with $\nu=-v$.
If $v=0$ on an actual arc, homogeneity makes the quadric depend
only on $a,b,d,e$, so it is singular. Thus rescaling reaches
$\nu=1$. We have reduced to the old ordinary pair
$(\beta,\gamma)=(1,0)$ and the two shifted pairs
$(\beta,\gamma,\nu)=(0,1,1),(1,1,1)$.

For the old ordinary pair use the same spatial weights. The free
parameters have characters
\[
 \chi(u)=(1,-1,0),\quad\chi(v)=(-1,0,0),\quad
 \chi(w)=(0,0,-1)
\]
and weights $1,1,2$. A coefficient of character $(x,y,z)$ has at
most the pure monomial $u^{-y}v^{-x-y}w^{-z}$. Of the 1336 positive
positions, 343 allow such a monomial and 993 allow none; there are
37 distinct monomials. The necessary second-order calculations give
\[
\begin{array}{c|r|l}
\text{monomial}&\text{product column}&\text{nonzero residual}\\ \hline
uv&70&dfZ^3\\
vw&19&-cd^2fZ^2.
\end{array}
\]
The full character blocks have 32 and 14 columns. The selected
inhomogeneous equations force the $uv$ corrections
$\delta Q_1=efZ$, $\delta Q_2=dfZ$ and
$\delta R_0=-dZ^3$; all other corrections, and all $vw$
corrections, are zero. The residuals are taken modulo the entire
central product span after moving-base correction. Every first-order
membership lift and all 36 remaining product relations are checked.
Independence of the three characters means no higher pure monomial
can have either residual character. Hence the pure defining ideal
contains $uv,vw$.

Conversely the complete family over $\C[u,v,w]/(uv,vw)$ is
\begin{equation}\label{eq:v896-old-positive-family}
\begin{gathered}
 q=ae-bd,\quad Z=c^2-bf,\\
 Q=(Z^2,(de-uce-wdf)Z,d^2Z,cdZ,(be-vce)Z,bdZ,adZ,adf^2,a^2Z),\\
 R_{\rm opp}=Z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle.
\end{gathered}
\end{equation}
The cocharacters $(-1,0,0,-1,0,0)$, $(-3,-2,-1,-1,0,0)$ and
$(1,0,0,0,-1,0)$ act independently on $u,v,w$. There are just
five orbits: the origin and $100,010,001,101$. Their complete own
bases and product certificates give the same full Hilbert function
and ranks. The parameter ring is reduced, since
$(uv,vw)=(v)\cap(u,w)$. Constant-rank matrices therefore give
local freeness and all the necessary scheme conditions on this
entire union. Formal uniqueness gives the reverse inclusion in the
pure defining ideal: the pure slice is exactly $(uv,vw)$.
For an actual arc, not all three parameters vanish, since otherwise
its quadric again contains only $a,b,d,e$. Rescaling, with a quadratic
ramification if necessary for the weight of $w$, reaches one of
the four nonzero representatives. Together with the two shifted
pairs there are exactly six limiting cases to exclude.

\subsubsection{Why these rescalings preserve every actual pair}
Apply Lemma~\ref{lem:rescaling} to the displayed weights. On the obstructed chart division of the two equations by their weights gives $uv=vw=0$ on the residue. Its support belongs to one of the strata above. Each central base and center has the Hilbert function of the generic pair, so the rescaled pair is a flat model of that same generic pair.

\subsubsection{The full tangent bounds used at the six limits}
The next table records full-coefficient upper bounds. Every column
occurs once in the character blocks. The independent rows include
the stated genuine coordinate gauges; their other rows are actual
center or product differentials. Restoring the control directions
therefore gives the final column, by
\eqref{eq:intrinsic-gauge-product}. For old $101$ the sliced
nullity is $4088-4053=35$. Restoring 34 independent coordinate
directions gives the full tangent upper bound $35+34=69$.
\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
Point & Columns & Blocks & Rows & Gauges & Full bound\\ \midrule
Old $101$ &4088&25&4053&34&69\\
Old $100$ &4088&159&4052&33&69\\
Old $001$ &4088&153&4051&33&70\\
New endpoint of $001$ &4088&17&4053&34&69\\
Old $010$ &4088&81&4049&33&72\\
Final weighted endpoint &4108&25&4070&54&92\\ \bottomrule
\end{tabular}
\end{center}
The respective maximum represented relation degrees are
$11,11,10,11,10,14$, all within the common cutoff. At the weighted
point the coordinate inventory includes all 58 graded replacements,
including all 22 possible degree-two replacements of $z$. Its
986 normalization identities give coordinate-image rank 54.
At the ordinary points all 36 linear replacements are included.

Only upper bounds from necessary rows are used; no unexamined reverse
tangent assertion is a premise.

\subsubsection{Old101 and old100: transfer from v06-895}
Work in $\mathcal A=\C[a,b,c,d,e,f]/(q)$, $q=ae-bd$, and
put $Z=c^2-bf$. Consider
\begin{equation}\label{eq:v896-comparison-curve}
\begin{gathered}
 V_\lambda=\langle Z,d^2,ce+\lambda de-df,cd,be,bd,ad,a^2\rangle,\\
 C=\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle,\qquad
 W_\lambda=V_\lambda^2+\mathcal A_1C,\\
 P_\lambda=adf^2+(1-\lambda)a^4,\quad
 Q_\lambda=ZV_\lambda+\langle P_\lambda\rangle,\quad
 R_\lambda=Z^2C.
\end{gathered}
\end{equation}
At zero this is exactly the final v06-895 pair
\eqref{eq:v895-final-pair}. At one it is old101 after $c\mapsto-c$,
permuting the generators and changing the signs of $cdZ$ and
$acdZ^2$. These identify the full embedded pairs and opposite planes.

The polynomial coordinate automorphism $c\mapsto c+\lambda d$
preserves $q$ and carries $V_0$ to $V_\lambda$ by triangular unit
basis changes: $Z$ changes by $2\lambda cd+\lambda^2d^2$, and
$cd$ by $\lambda d^2$. It preserves $C$, since only $acd$ changes,
by $\lambda ad^2$. Thus every multiplication-space dimension in
\eqref{eq:v895-space-flags} is unchanged. Also $P_\lambda\in W_\lambda$,
and it is nonzero modulo $Z$ for every $\lambda$: its values at
$(1,0,0,0,0,0)$ and $(1,0,0,1,0,1)$ are $1-\lambda$ and
$2-\lambda$. The fixed quotient $\mathcal A/(Z)$ is a domain.
The colon sequence therefore gives
\[
 0\longrightarrow\mathcal A/(V_\lambda)(-2)
 \longrightarrow\mathcal A/(ZV_\lambda,P_\lambda)
 \longrightarrow\mathcal A/(Z,P_\lambda)\longrightarrow0.
\]
The left Hilbert function is constant by the automorphism and the
right is that of a complete intersection of degrees $2,2,4$.
This proves the full center Hilbert function at every closed and
generic point. The finite graded modules over $\C[\lambda]$ are
free by the DVR torsion criterion, or the structure theorem over
this PID. The nine- and six-planes also have constant rank.

The inclusions $ZV_\lambda\subset W_\lambda\cap Z\mathcal A_2$
and $ZW_\lambda\subset V_\lambda W_\lambda\cap Z\mathcal A_4$
give the union bounds 49 and 180. Their central minors are nonzero,
so the flags hold over $\C(\lambda)$. The product-space argument
of v06-895 gives all five generic rank bounds. Thus all larger minors
vanish polynomially in $\lambda$. In fact the ranks hold on the whole pencil. The torus fixes $\lambda$.
Form coefficient matrices in the standard monomials of $\mathcal A$ over
$\Q[\lambda]$ and echelonize their column modules as in \cite[\S7.3,
family (55)]{CA}. For $Q,R,H=Q^2+\mathcal A_1R,H\mathcal A_1,QH,
H\mathcal A_2,H^2$, respectively, the distinct pivot positions number
$9,6,45,136,149,300,381$. The pivot entries are nonzero rational
multiples of powers of $\lambda-1$. The corresponding triangular minors
give these ranks away from $1$. At $1$ the original specialized products
give the same ranks. In particular the two endpoints belong to one
irreducible curve in the intrinsic scheme $N$.

The v06-895 endpoint is regular of dimension 69 with a whole
neighborhood in $W$, the quadric rank-at-most-four locus. Old101
has full tangent dimension at most 69. Lemma~\ref{lem:component-transfer}
makes its entire neighborhood regular of dimension 69 and contained
in $W$. It cannot support an actual arc with smooth generic quadric.

Next restrict \eqref{eq:v896-old-positive-family} to
$(u,v,w)=(1,0,\lambda)$. This entire line lies in $N$ by the
complete pure-family calculation. Its endpoints are old100 and
old101. The former has tangent bound 69 and the latter is already
regular of dimension 69 in $W$. The same lemma excludes old100,
including all its nonpositive and ramified arcs.

\subsubsection{Old001: the quadratic equation and its two axes}
At old001 the selected full equations give a presentation of the
gauged completion and its genuine control product
\begin{equation}\label{eq:v896-old001-germ}
 \mathcal D=\C[[z_1,\ldots,z_{37}]]/J_0,\qquad
 \widehat{\OO}_{N,001}=\mathcal D[[h_1,\ldots,h_{33}]].
\end{equation}
One actual product-rank residual, column 70 and monomial $bc^5e^2$,
has character $(-2,1)$. No free coordinate has this character, so
its implicit expression $f\in J_0$ has no linear term. Of all
703 quadratic monomials in the 37 free functions, exactly six
have that character:
\[
 z_1z_{10},\ z_1z_{11},\ z_2z_{10},\ z_2z_{11},\ z_8z_{21},\ z_9z_{21}.
\]
For each pair insert its two first-order vectors into the graph
equations. The coefficient in the chosen bidegree is $LD+c$, where
$D$ consists of the 65 unknown second-order corrections of the
combined character, $L$ is the selected invertible linear block,
and $c$ comes from the first-order vectors. Solve $LD=-c$, verify
the 58 lower polynomial identities, and substitute into product 70 of
map 0. For $z_2z_{10}$ the remainder modulo $ae-bd$ is
$-bce^2(c^2-bf)^2$; the other five remainders vanish.
The coefficient of $bc^5e^2$ is therefore $(0,0,-1,0,0,0)$ in the
displayed order. The six solves account for the 390 selected rows
and the six tests of 58 identities for the 348 identities. Therefore the \emph{full} quadratic
initial form, including all free directions, is
\begin{equation}\label{eq:v896-old001-quadratic}
 f=-z_2z_{10}+\text{terms of ordinary degree at least three}.
\end{equation}
Restoring the independent controls introduces no $h$ terms in this
equation. It is a relation of the actual necessary scheme, not of
an enlarged test ideal. The row and its residual are printed in \cite[\S7.3, M13]{CA}.

Only the two axes $t=0$ and $u=0$ of the following formulas are used:
\begin{equation}\label{eq:v896-old001-axes}
\begin{gathered}
 L=d(e-f)-uce,\qquad
 V=\langle Z,L,d^2,cd,be,bd,ad,a(a+tb)\rangle,\\
 C=\langle bd^2,d(af+tb(f-e)),ad^2,(a+tb)cd,
                    (a+tb)bd,(a^2-t^2b^2)d\rangle,\\
 P=adf^2+tc^2d(f-e),\qquad Q=ZV+\langle P\rangle,
 \qquad R_{\rm opp}=Z^2C.
\end{gathered}
\end{equation}
The $u$ axis has $z_{10}=u$ and every other free/control function
zero; its value at one is old101. The $t$ axis has $z_2=t$ and
every other free/control function zero; its value at one is a new
endpoint $p_e$. The respective spatial cocharacters
\[
 (-1,0,0,-1,0,0),\qquad(-2,-1,0,0,1,1)
\]
give the parameter weight one, including the displayed quadratic
$t^2$ term. Each axis has just two coordinate orbits. Its endpoints
have own complete monic bases, strict pairs, full Hilbert series and
all five product ranks. The reduced-line argument proves both whole
axes lie in $N$. There is no assertion here about the full $(u,t)$
plane.

We prove that $p_e$ is regular of dimension 69 in $W$. Its full
gauged tangent bound is 35 by the table. The sixteen complete
polynomials $S,V_0,\ldots,V_7,C_0,\ldots,C_5,P$ are printed in
Section~\ref{subsubsec:v896-formulas}. In the ring
\[
 \mathcal A=\C[[u,v,w,x]][a,b,c,d,e,f]/(ae-bd)
\]
put $V=\langle V_i\rangle$, $C=\langle C_i\rangle$ and
$W_e=V^2+\mathcal A_1C$. The family is
\[
 Q=SV+\langle P\rangle,\qquad R_{\rm opp}=S^2C.
\]
At the origin these are exactly \eqref{eq:v896-old001-axes} with
$u=0,t=1$. The module ideal $(q,V)$ has a monic ten-member basis
over the whole polynomial parameter ring. Its spatial order is
degree, then $(1,1,0,-1,-1,-1)$, then $(3,2,1,1,3,2)$, then lex.
There are finitely many monomials in each spatial degree, so this
is a well-order despite the intermediate negative weights. All 45
strict critical pairs give degreewise freeness of $\mathcal A/(V)$.
The eight membership identities give $S,P\in(V)$ and
$C\subset V\mathcal A_1$; directly $S=V_0-xV_2$.

The full polynomial space ranks are
\[
\begin{array}{c|rrrrrrr}
\text{space}&W_e&V\mathcal A_1&V\mathcal A_2&W_e\mathcal A_1&
W_e\mathcal A_2&VW_e&W_e^2\\ \hline
\text{rank}&37&32&81&104&220&112&269.
\end{array}
\]
Over $\Q[u,v,w,x]$ form the product matrices of the displayed generators in the spatial standard monomials modulo $q$. With position over term their module Gröbner bases have constant leading coefficients and the ranks shown; reducing $P$ by the $W_e$ basis gives zero. The same bases work after specialization.

The central quotient by $q,Z$ is the domain already proved for
v06-895. Central and generic $q,S$ are regular sequences with the
same Hilbert function. The finite-degree Nakayama and rank argument
used there makes $\mathcal A/(S)$ degreewise free. Its parameter-adic
associated graded ring is the polynomial extension of that central
domain. Separation then proves it is a domain. Centrally, evaluating
at $a=d=f=1$, $b=c=e=0$ kills $q,S$ and gives $P=1$. Thus $P$
is nonzero modulo $S$, also generically. Cancellation gives
\[
 ((SV,P):S)=(V),\qquad
 0\longrightarrow\mathcal A/(V)(-2)
 \longrightarrow\mathcal A/(SV,P)
 \longrightarrow\mathcal A/(S,P)\longrightarrow0.
\]
The right quotient is degreewise free by the same complete-intersection
argument, now in degrees $2,2,4$. Splitting degreewise proves the
full center Hilbert condition. The inclusions
$SV\subset W_e\cap S\mathcal A_2$ and
$SW_e\subset VW_e\cap S\mathcal A_4$, together with the central
unit minors of ranks 49 and 180, give exactly the two flags required
in \eqref{eq:v895-space-flags}. The product-space lemma therefore
gives all five ranks on the whole formal base.

Enlarge this family by replacing
\[
 S\longmapsto S'=S+\sum_{i=0}^7s_iV_i,
 \qquad P\longmapsto P'=P+\sum_{j=1}^{37}t_j\widetilde w_j,
\]
where $\widetilde w_j$ are the moving products selected by taking the first independent central products of $V_iV_j$ ($i\le j$), followed by $x_iC_j$ in index order. The module, domain, colon and central-minor arguments apply over the enlarged formal base. In M15 the 45 elementary directions have rank 31 in the slice. The four module derivatives are the unit vectors for $(z_{18},z_6,z_7,z_8)$; the 49 derivatives span all 35 directions. A signed minor in the printed row and column orders has determinant $128$ \cite[\S7.3, M15]{CA}.

Restrict to those 31 elementary parameters and the four module
parameters, and formally impose the 34 genuine coordinate gauges.
A surjection $\C[[z_1,\ldots,z_{35}]]\to\mathcal D_e$ onto
the full necessary slice, followed by this 35-parameter family,
has invertible linear term. Formal inversion makes the composite
an isomorphism and forces its kernel to be zero. Hence the slice
is a power-series ring. The auxiliary quadric is always $ae-bd$
before invertible coordinates, so every five-by-five minor vanishes
identically on the slice. Restoring the 34 controls gives a regular
69-dimensional neighborhood contained in $W$.

Both nonzero endpoints of the two axes are now regular of dimension
69 in $W$. Their unique reduced algebraic components, also of
dimension 69, lie in $W$ and contain the entire respective axes,
including old001. Apply Lemma~\ref{lem:quadratic-component-filling}
to \eqref{eq:v896-old001-germ}, with ambient dimension $37+33=70$
and equation \eqref{eq:v896-old001-quadratic}. The $t$ axis tests
$z_2$ and the $u$ axis tests $z_{10}$, each with nonzero linear
coefficient. It follows that the full germ is the reduced hypersurface
defined by $f$ and lies in $W$. This excludes old001, including all
additional formal branches and embedded structure.

\subsubsection{The other three cases reach two final endpoints}
At old010 the full gauged bound leaves 39 free functions. Use spatial
weights
\[
 (-1,0,0,-3,-2,0).
\]
Only free column 1683 is positive, of weight one. Call it $h$.
Its entire line changes just
\[
 Q_7\longmapsto adf^2-hdfZ,\qquad
 R_1\longmapsto adfZ^2-hdZ^3
\]
in the old010 pair. All nonzero $h$ lie in one coordinate orbit;
the complete zero and one certificates give the full Hilbert series
and product ranks. Thus the entire line lies in $N$. At $h=1$ the
sign change $(a,b,c,d,e,f)\mapsto(-a,b,-c,-d,e,f)$ identifies it,
up to generator units, with the shifted ordinary pair
\[
\begin{gathered}
 Q=(Z^2,deZ,d^2Z,cdZ,(b+c)eZ,bdZ,adZ,adf^2+dfZ,a^2Z),\\
 R_{\rm opp}=Z^2\langle bd^2,adf+dZ,ad^2,acd,abd,a^2d\rangle.
\end{gathered}
\]
If $h=0$ on an actual arc, all positive coefficients vanish to
every order. All ten monomials on $\langle a,b,c,f\rangle$ have
positive coefficient weight in $q$. Thus its restriction to this
four-space is zero. A six-variable symmetric matrix with that
zero $4\times4$ block has kernel dimension at least two, so rank
at most four. This contradicts the generic smooth quadric. Hence
$h\ne0$, and the rescaling argument reaches the shifted pair.

At that pair use weights $(0,0,0,-1,-1,0)$. Its full chart has
1227 positive columns and 2861 nonpositive columns. Two exact
blocks on 921 and 306 columns give 920 and 306 independent rows,
including eight genuine gauges. Free column 787 is $k$, of weight
one. The entire line adds $ka^4$ only to $Q_7=adf^2+dfZ$.
Every nonzero $k$ is in one coordinate orbit, and its complete
endpoints give the same all-degree and product conditions. If
$k=0$ on an actual arc, the same four-space is isotropic and the
quadric has rank at most four. Thus rescaling $k$ reaches the
fixed ordinary endpoint $p$ with $k=1$.

At the shifted weighted pair use $(1,1,1,0,0,1,2)$. The last row
of the positive table leaves only $t$, of weight one, adding $ta^4$
to $Q_7=adf^2+dfz$. The whole line is certified by its two coordinate
orbits and complete endpoints. If $t=0$ on an actual arc, all
positive coefficients vanish. The first base relation omits $z$.
If the second also omits $z$, degree-one generation fails; otherwise
eliminate $z$ generically using the second relation. The remaining
quadric has the same isotropic four-space and rank at most four.
Both alternatives contradict the actual generic ring. Thus rescaling
reaches the fixed weighted endpoint $p_0$ with $t=1$.
These arguments keep every nonpositive coefficient. 

Both final endpoints have the unified presentation
\begin{equation}\label{eq:v896-final-pairs}
\begin{gathered}
 F_0=ae-bd,\qquad F_1=bf-c^2+\beta z,\\
 Q=(z^2,dez,d^2z,cdz,(b+c)ez,bdz,adz,adf^2+dfz+a^4,a^2z),\\
 R_{\rm opp}=z^2\langle bd^2,adf+dz,ad^2,acd,abd,a^2d\rangle,
 \qquad \beta\in\{0,1\}.
\end{gathered}
\end{equation}
For $\beta=1$ eliminate $z=Z$ to obtain $p$; $\beta=0$ is $p_0$.
In these coordinates one can distinguish the center at $p$ from the
center at $p_e$ used in M15. At $x=[1:0:0:0:0:0]$, both $ae-bd$ and
$Z=c^2-bf$ vanish. The quartics at $p_e$ in
\eqref{eq:v896-old001-axes} span $ZV+\langle adf^2+c^2d(f-e)\rangle$,
so they all vanish at $x$. Thus $x$ lies on the center at $p_e$.
It lies outside the center at $p$, since the quartic $adf^2+dfZ+a^4$
takes the value one at $x$. The M34 certificate concerns
$p$ and the family \eqref{eq:v896-joint-module}--\eqref{eq:v896-joint-family}.

The full $\beta$ axis lies in $N_w$: spatial weights
$(1,0,0,3,2,0,1)$ give $\beta$ weight one and preserve all other
polynomial spans, so there are two coordinate orbits. Both endpoints
have complete certificates, giving all-degree freeness and ranks on
the entire reduced line. In particular this connects the endpoints
in the same intrinsic scheme.

We also transfer an upper bound to $p$. Tangent dimension is upper
semicontinuous on the finite-type scheme $N$, since it is the
nullity of a finite Jacobian matrix. Along the $h$ line an open
neighborhood of zero has tangent dimension at most 72, the old010
bound. This open subset meets the punctured orbit; coordinate invariance
therefore gives the same bound at every nonzero $h$. Apply this
again along the $k$ line. Thus $\dim T_pN\leq72$. At $p$ the
35 independent genuine coordinate directions have selected gauge
determinant $-32768$ in the ordered coordinates of M34. Its full gauged slice consequently has embedding
dimension at most $72-35=37$.

\subsubsection{A complete family filling the ordinary endpoint}
We now give the all-order family that attains this bound. All products
below denote spans in the graded pieces of
$\mathcal A=\mathcal B[a,b,c,d,e,f]/(ae-bd)$, where $\mathcal B$
is the formal parameter ring specified below. Put
\begin{equation}\label{eq:v896-joint-module}
\begin{gathered}
 T=c^2-bf-re^2/2,\quad
 V=\langle T,de,d^2,cd,(b+c)e,bd,ad,a^2\rangle,\\
 L=T+u(b+c)e+vde+wd^2,\\
 C=\langle bd^2,d(af+L),ad^2,acd,abd,a^2d\rangle,\\
 J_1=\langle a,b,c,d,e\rangle,\quad J_2=J_1\mathcal A_1,
 \quad E=V^2+(ad)J_2.
\end{gathered}
\end{equation}
Let $U$ vary near $T$ in the displayed eight-dimensional space $V$,
and $P'$ near $a^4$ in $E$. With one more parameter $t$, define
\begin{equation}\label{eq:v896-joint-family}
\begin{gathered}
 S=U-tdf/2,\qquad P=fC_1+P',\qquad Q=SV+\langle P\rangle,\\
 R_i=S^2C_i\quad(i\ne1),\qquad
 R_1=S^2C_1+(t/2)dSP.
\end{gathered}
\end{equation}
The cubic index starts at zero. There are 49 raw parameters:
$r,u,v,w$, eight coefficients of $U-T$ in $V$, 36 coefficients
of $P'-a^4$ in a polynomial basis of $E$, and $t$.
These are complete formulas in all parameters, including mixed terms.
Their origin is $p$.

We verify the entire necessary scheme conditions before using the
tangent map. The module $(q,V)$ has a ten-member monic basis with
45 strict pairs, for spatial degree, weights $(0,0,0,-1,-1,0)$,
weights $(3,2,1,1,3,2)$ and lexicographic order. Parameters are
coefficients. Hence $\mathcal A/(V)$ is free in every degree.
The full polynomial certificates give
\begin{equation}\label{eq:v896-joint-space-ranks}
\begin{array}{c|rrrrrrr}
\text{space}&V\mathcal A_1&V\mathcal A_2&E&E\mathcal A_1&
E\mathcal A_2&VE&E^2\\ \hline
\text{rank}&32&81&36&103&219&105&248.
\end{array}
\end{equation}
The seven spaces in this table depend only on $r$. Reduce the displayed products over $\Q[r]$ in the module on spatial standard monomials, using position over term, and then extend scalars to $\Q[r,u,v,w]$. Their module Gröbner bases have constant pivot coefficients and give the seven ranks above. The overlap inclusions are as follows.

The five cubics $C_i$ for $i\ne1$ span exactly $adJ_1$, using
$ae=bd$. For $x\in J_1$, $dx\in V$ and
$xC_1=adfx+(dx)L\in E$. Thus
\[
 V^2+\mathcal A_1C=E\oplus\langle fC_1\rangle:
\]
the coefficient of $adf^2$ is zero on $E$ and one on $fC_1$.
In particular $C\subset V\mathcal A_1$ and $P\in(V)$.

The center-flatness argument does not require $S\in V$. The
central quotient by $q,Z$ is a domain. The central and generic
$q,S$ are regular sequences with the same graded dimensions, so
the finite-degree Nakayama and rank argument makes $\mathcal A/(S)$
free. Its associated graded for the parameter ideal is a polynomial
extension of that central domain; separation makes $\mathcal A/(S)$+a domain. The central class of $P$ modulo $S$ is nonzero: at
$a=1$, with all other spatial variables zero, it is one. It remains
nonzero generically. Since $P\in(V)$, cancellation yields
\[
 ((SV,P):S)=(V),\qquad
 0\longrightarrow\mathcal A/(V)(-2)
 \longrightarrow\mathcal A/(SV,P)
 \longrightarrow\mathcal A/(S,P)\longrightarrow0.
\]
The last term is degreewise free by its central and generic
complete-intersection dimensions $2,2,4$. Splitting the sequence
in each degree proves the full center Hilbert condition. The
nine center rows and six opposite rows have unit central minors.

For products put $H=Q^2+\mathcal A_1R$. For $x\in J_1$, the
facts $xC_1\in E$ and $dx\in V$ put $xR_1$ in
$S^2E+SPV$. The remaining variable satisfies the exact identity
\[
 fR_1=S^2(fC_1-P)+SPU.
\]
Together with the other opposite rows and $Q^2$, this proves
\begin{equation}\label{eq:v896-joint-H}
 H=S^2E+SPV+\langle P^2\rangle.
\end{equation}
Over the fraction field of $\mathcal B$, replace $P$ by
\[
 p=P+(2/t)SL=adf^2+P'+(2/t)UL\in adf^2+E.
\]
Both $Q$ and $H$ are unchanged, since $L\in V$ and $LV,L^2$
lie in $V^2\subset E$. This use of $t^{-1}$ proves upper bounds
over the fraction field; their minors will then vanish over the
entire formal base, including $t=0$.

Here are all overlaps needed for those bounds. For $i=1,2$,
\[
 SJ_i\subset V\mathcal A_i,\qquad pJ_i\subset E\mathcal A_i,
 \qquad p\in V\mathcal A_2.
\]
For the first use $dJ_1\subset V$, and for the second use
$adfJ_1\subset E$ and $adJ_2\subset E$. Also
\begin{equation}\label{eq:v896-bd-overlap}
 Sbd\in E,\qquad pbd\in VE.
\end{equation}
The first follows from $dfbd=adef$; for the second use
\[
 adf^2bd=(cd)(adcf)-T(ad^2f)-(r/2)(de)(adef).
\]
Every right factor belongs to $adJ_2$ and every left factor to $V$.
Let $K$ be the space spanned by $ad(J_1^2)$, $bdT$ and
$bd((b+c)e)$. Its first part has dimension 14: the 15 monomials
of $J_1^2$ have just the relation $ae-bd$. The additional pivots
$bc^2d,b^2de$ give a constant $16\times16$ minor one. Thus
\[
 \dim K=16,\qquad K\subset E,\quad SK\subset VE,
 \quad pK\subset E^2.
\]
For $adxy$ with $x,y\in J_1$, the nontrivial products are
\[
 df(adxy)=(dx)(adfy),\qquad
 adf^2(adxy)=(adfx)(adfy).
\]
For the other two generators use \eqref{eq:v896-bd-overlap}
and $V^2E\subset E^2$. These are explicit polynomial inclusions,
not assumed equalities of colon spaces.

Multiplication by nonzero $S,p$ is injective in the domain
$\mathcal A$ over the fraction field. Expanding
$H=S^2E+SpV+\langle p^2\rangle$ and subtracting only the
exhibited intersections gives
\[
\begin{array}{c|l}
\text{space}&\text{upper bound}\\ \hline
H&36+8+1=45\\
H\mathcal A_1&103+32-5+6=136\\
H\mathcal A_2&219+81-19+20-1=300\\
QH&105+36-1+8+1=149\\
H^2&248+105-16+36-1+8+1=381.
\end{array}
\]
For $H\mathcal A_i$ the first overlap contains $S^2pJ_i$,
of dimensions 5 and 19; in degree two the last overlap additionally
contains $Sp^2$. The remaining expansions are
\[
\begin{aligned}
 QH&=S^3VE+S^2pE+Sp^2V+\langle p^3\rangle,\\
 H^2&=S^4E^2+S^3pVE+S^2p^2E+Sp^3V+\langle p^4\rangle.
\end{aligned}
\]
Their indicated overlaps contain $S^3pbd$, respectively $S^4pK$
and then $S^3p^2bd$. Additional overlaps could only decrease
the rank. All larger minors vanish over the fraction field and
hence over $\mathcal B$. At the origin all five ranks attain
these bounds, so their central rank minors are units. This proves
the full family \eqref{eq:v896-joint-family} lies in $N$.

Finally its normalized tangent image has rank 37. In the exact
full-coordinate calculation, quartic variations have rank 26,
$S$ variations rank seven, and their joint image rank 32. The
four module parameters raise it to 36, and $t$ raises it to 37.
In M34 the joint minor of the 35 orbit rows followed by 37 family rows has determinant $16384$. Its gauge corner has determinant $-32768$, so the Schur complement has determinant $-1/2$. The graph coordinates, basis of quartic variations and every nonzero entry of the vectors are given in \cite[\S7.3, M34]{CA}. This single family therefore attains the bound.

Restrict to that 37-dimensional formal plane and impose the 35
genuine gauges by formal coordinate inversion. The full slice has
embedding dimension at most 37, while the selected 37 coordinates
pull back with invertible Jacobian. They therefore generate its
maximal ideal, and the resulting surjection from their power-series
ring followed by the family map is an isomorphism. Its kernel is
zero. The slice is regular of dimension 37; restoring the 35 controls
gives a regular 72-dimensional neighborhood in $N$. All its
five-by-five quadric minors vanish, because the whole auxiliary
family has quadric $ae-bd$ before coordinate changes. Faithful
completion descends their vanishing to an algebraic neighborhood.
This excludes the ordinary endpoint $p$ for every arc induced by the family.

\subsubsection{The weighted endpoint and the whole-target conclusion}
At $\beta=1$ in \eqref{eq:v896-final-pairs},
Lemma~\ref{lem:weighted-incidence-bundle} identifies $N_w$ locally
with $N$ times affine 20-space. The point is therefore regular of
dimension $72+20=92$, in the closed locus $W_w$ of eliminated
quadric rank at most four. The entire $\beta$ axis connects it
to $p_0$. The full weighted tangent bound at $p_0$ is 92.
Lemma~\ref{lem:component-transfer} makes its whole local ring
regular of dimension 92 and contained in $W_w$, including its
complete scheme structure.

On an actual generic weighted pair some $z$ coefficient is nonzero,
because the full generic ring is generated in degree one. The
eliminated $q_{\rm el}$ of Lemma~\ref{lem:weighted-incidence-bundle}
is then a nonzero scalar multiple of the preserved smooth quadric,
of rank six. The formal identity defining $W_w$ forces rank at
most four, a contradiction. At $\beta=0$ the central $q_{\rm el}$
is zero; it is precisely its full formal equations, rather than only
its central value, that give this contradiction.

\begin{targetconclusion}\label{prop:v896-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v06-896.
\end{targetconclusion}
\begin{proof}
The complete integral class cover and complementary relation exclude
the non-$\Q$-Cartier pushforward branch. The common $\Q$-Cartier
cover leaves two integrally polarized isomorphic masks. For their
representative, the full ring and center force the exhaustive
six-case normalization. Old101 and old100 are excluded by transfer
from v06-895. Old001 is excluded by its full quadratic equation and
the two divisorial component axes. Old010 and the shifted ordinary
case reach the excluded ordinary endpoint; the shifted weighted
case reaches the excluded weighted endpoint. All transformations
preserve the generic pair, and all formal equations include
every nonpositive coefficient and arbitrary ramification. This
exhausts every allowed family with this original toric fiber.
\end{proof}

\subsection{The target v06-898: an embedded point and a quadratic germ}
\label{subsec:v898}

On one model the center has an embedded point, to which
Lemma~\ref{lem:embedded-point-persistence} applies. On the
$\Q$-Cartier branch the linear equations on the positive-weight
coefficients have rank 49. We follow the remaining direction to
a family whose limiting pairs meet the rank-deficient quadric
locus studied in Section~\ref{subsec:v896}.

The model and equation tables are in \cite[\S6, \S7.4 and \S8, M19]{CA}.

The seven original rays, in the order used throughout this subsection,
are the first seven rows of the table below. Their cones are the cones
over the faces of their convex hull. The old invariant prime degrees
are $(1,1,1,5,4,4,4)$.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(0,\tfrac12,0,\tfrac12)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
1551 & $(0,0,0,0,1,0,4)$ & 1555 & 27\\
1555 & $(0,0,0,0,1,4,0)$ & 1551 & 27\\
\bottomrule\end{tabular}\end{center}

They are complementary integrally, not just numerically. All six
old sections must survive upstairs. They include zero in these
presentations, so the new-ray coefficients are nonnegative by
Remark~\ref{rem:translation-effectivity}.

The old contribution to \eqref{eq:surface-energy} is four for each
class. The exceptional energy is consequently zero, and there is no
surface extraction: any additional ray on a linear support piece has
relative degree zero, contrary to relative ampleness. Impose all
admissible curve inequalities at their greatest heights. For fixed
old coefficients the proof of Proposition~\ref{prop:maximal-curve-bound}
applies without change to $A+tF$: old and surface data agree, hence so
do volume coefficients through degree two. A strict difference of roofs
on a three-cone gives a positive cubic difference by the same transverse
open-ball argument. This does not require a comparison morphism or
nefness of $F$ before the roof is determined.

For both classes the maximal roof has $AF^3=8$, equal to the required
value, so its four curve rays and their coefficients are forced.
The complete boundary and coefficient algorithms of
Section~\ref{sec:finite-domains} then leave three possible point rays
per class, each with one coefficient. All eight subsets are tested.
In lexicographic order, with absence first, the results are
\[
\begin{array}{c|rrrrrrrr}
\text{class}&0&1&2&3&4&5&6&7\\ \hline
1551&52/15&14/5&8/3&2&10/3&8/3&-&-\\
1555&52/15&14/5&10/3&8/3&8/3&2&-&-
\end{array}
\]
where a dash means that a selected ray is not a facet, and a number
is $F^4$. The only survivors have $F^4=2$ and Cartier Picard rank two.
See \cite[\S6, v06-898]{CA}. Rank is tested only after all point
choices; it is not an intermediate exclusion.

The two surviving polarized models are isomorphic under
\[
 (x,y,z,w)\longmapsto(x,y,-y-z-w,w).
\]
The integral determinant is $-1$ and the thirteen-ray permutation is
\[
 (2,1,0,3,4,6,5,8,7,10,9,11,12).
\]
The principal shift is zero.
Every cone and integral coefficient is matched in the certificate.
Use the class-1551 representative.
For the $\Q$-Cartier branch, the common complete model cover leaves
masks 1 and 2, polarized isomorphic by the same coordinate involution
on the original target. We use mask 1. Its primitive divisor is nef
and its double is Cartier. The non-$\Q$-Cartier representative has
nef Cartier primitive divisor. These conclusions follow from integral
local support characters and all global support inequalities on the
listed fans; thus the hypotheses of Proposition~\ref{prop:nef-contraction}
hold separately in both cases.

\subsubsection{The two full section rings and schematic centers}
Here are all rays, primitive coefficients and exceptional orders for
the two representatives. The first seven rays are common; the remaining
rows are separate lists.
\[
\begin{array}{rrrr|rr|rr}
&&v&& f_{\rm q}&E_{\rm q}&f_{\rm n}&E_{\rm n}\\ \hline
-1&-1&-1&-1&0&12&0&16\\
-1&-1&-1&3 &2&8 &0&8\\
-1&-1&3&-1 &0&8 &0&4\\
-1&3&-1&-1 &2&0 &0&0\\
0&-1&-1&3  &2&4 &1&4\\
1&-1&-1&-1 &0&4 &0&0\\
1&-1&3&-1  &0&0 &4&4
\end{array}
\qquad
\begin{array}{rrrr|rr}
&&v&&f_{\rm q}&E_{\rm q}\\ \hline
-1&-1&-1&1&0&6\\
-1&-1&1&1&0&4\\
-1&1&-1&-1&0&2\\
-1&1&1&-1&0&0\\
0&-1&-1&1&0&2\\
0&-1&1&1&0&0\\
0&0&-1&1&1&1\\
0&0&0&1&1&0\\
0&0&-1&0&0&0
\end{array}
\]
\[
\begin{array}{rrrr|rr}
&&v&&f_{\rm n}&E_{\rm n}\\ \hline
0&-1&-1&2&0&2\\
0&-1&2&0&1&1\\
0&0&-1&1&0&0\\
0&0&0&1&1&1\\
0&-1&1&0&0&0\\
0&0&1&0&1&0
\end{array}
\]
Write the two full primitive section rings as
\[
 A_{\rm q}=\C[a,b,c,d,e,f,z]/(ae-bd,bf-c^2),\quad \deg z=2,
 \qquad
 A_{\rm n}=\C[a,b,c,d,e,f]/(be-c^2),
\]
with all other variables of degree one. Their augmented character
vectors, in the displayed variable order, are
\[
\begin{array}{c|rrrr|r|rrrr|r}
 &\multicolumn{5}{c|}{A_{\rm q}}&\multicolumn{5}{c}{A_{\rm n}}\\
a&-3&-2&0&-1&1&-4&-2&-1&-1&1\\
b&-2&-1&0&-1&1&-3&-1&-1&-1&1\\
c&-1&-1&0&-1&1&-2&-1&-1&-1&1\\
d&-1&-1&0&0&1&-2&-1&-1&0&1\\
e&0&0&0&0&1&-1&-1&-1&-1&1\\
f&0&-1&0&-1&1&0&0&0&0&1\\
z&-2&-3&-1&-2&2&\multicolumn{5}{c}{\text{absent}}
\end{array}
\]
For $A_{\rm q}$, the full-ring proof in Section~\ref{subsec:v895}
transports under the unimodular ray map
\[
 M=\begin{pmatrix}1&1&1&1\\0&-1&-1&-1\\0&0&1&0\\0&1&0&0\end{pmatrix},
 \qquad m_{\rm new}=M^{-t}m_{\rm old}+n(0,-1,0,-1)
\]
in degree $n$. This formula matches every augmented generator and
the integral divisor; the degree-dependent shift is essential.
For $A_{\rm n}$ the six sections span their full polytope and their
differences have lattice index one. There is exactly one quadratic
collision, $be=c^2$. Its irreducible binomial generates the prime kernel
of height one. The quotient is a polynomial extension of
$\C[s^2,st,t^2]$, whose semigroup is saturated in the even-sum lattice.
It is therefore normal; the unit lattice index identifies it with
every lattice point of the section cone. This proves the full-ring
assertion in all degrees for both representatives.

For the canonical shifts $\kappa_{\rm q}=(4,5,1,3)$ and
$\kappa_{\rm n}=(8,4,3,2)$, the table satisfies
$E_i=4f_i-1-\langle\kappa,v_i\rangle$. The generator orders are
$B_{ij}=\langle m_j,v_i\rangle+n_jf_i$. All 112, respectively 78,
entries are nonnegative, and the unique degree-four character with
positive order on every model ray is $-\kappa$. Thus this is the unique
effective divisor $E$ in class $4F-A$.
Its full valuation ideals and the degree-seven opposite spaces are
\begin{align}
 Q_{\rm q}&=(z^2,dfz,d^2z,cdz,bez,bdz,adz,adf^2,a^2z),
 \label{eq:v898-q-center}\\
 R_{\rm q}&=z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle,\nonumber\\
 Q_{\rm n}&=(b^2df,adef,ade^2,ad^2f,acdf,abdf,a^2f^2,a^2df,a^3f),
 \label{eq:v898-n-center}\\
 R_{\rm n}&=\langle a^2d^2e^2f,a^3def^2,a^3d^2f^2,
                    a^3cdf^2,a^3bdf^2,a^4df^2\rangle.\nonumber
\end{align}

Here is a finite all-degree check, as opposed to a Hilbert-function
sample. Reduce by $ae\mapsto bd,bf\mapsto c^2$, or by $be\mapsto c^2$,
respectively. A componentwise-minimal feasible standard monomial obeys
$m_j\leq\max_{E_i>0,B_{ij}>0}\lceil E_i/B_{ij}\rceil$: deleting an
occupied variable must violate an inequality. The two cap vectors are
\[
 (4,4,8,6,4,6,2),\qquad(4,4,8,4,4,4).
\]
The raw boxes have 165,375 and 28,125 tuples; there are 18,711 and
10,125 standard monomials and fourteen and thirteen minimal feasible
ones. Beyond the nine quartics their factorizations are
\[
\begin{array}{ll}
A_{\rm q}:&
c^2ez=(bez)f,\quad c^2d^2f=(adf^2)e,\quad
c^4d^2=(adf^2)be,\\
&ac^2df=(adf^2)b,\quad ac^4d=(adf^2)b^2;\\[2pt]
A_{\rm n}:&
c^4df=(b^2df)e^2,\quad bc^2df=(b^2df)e,\\
&ac^2de=(ade^2)b,\quad ac^4d=(ade^2)b^2.
\end{array}
\]
Every feasible monomial has a minimal feasible divisor, proving
generation in all degrees. The complete initial ideals give
$(1+3s+5s^2+7s^3)/(1-s)^3$ for both centers. The certificates check
all base critical pairs and 65,536, respectively 16,384,
inclusion-exclusion subsets. The full degree-seven opposite spaces
have dimension six. Quartic products span 42 dimensions; adjoining
degree-one times the opposite space gives 45.
See \cite[\S7.4 and \S8, M19]{CA}.
The contraction and full-ideal comparison in
Section~\ref{sec:flat-centers} identify these entire ideals with the
actual central schemes. All generators have even degree, so using the
Cartier even Veronese in the first case gives exactly the same ideal
sheaf, including embedded structure.

In the non-$\Q$-Cartier center, the chart $f=1$ at
$[0:0:0:0:0:1]$ has completed local ring
\[
 R=\C[[a,b,c,d,e]]/(be-c^2,b^2d,a^2,abd,acd,ad^2,ade).
\]
This follows directly from \eqref{eq:v898-n-center}; the discarded
generators are multiples of $a^2$ or $ade$. The element $\sigma=ad$
is killed by every variable and is nonzero: the degree-two ideal
is spanned by $be-c^2,a^2$ and contains no $ad$ term. Completion
preserves that degree-two statement. Write $S=\C[[b,c,d,e]]$.
There is the exact module decomposition
\[
 R/(\sigma)=S/(be-c^2,b^2d)\ \oplus\
                aS/(be-c^2,d).
\]
Both summands are two-dimensional complete intersections. The
power-series ring modulo $be-c^2$ is a domain, as follows from its
even-monomial parametrization, and $b^2d$ is nonzero in it.
Consequently the quotient has depth two. The ideal $(b,c,d,e)$
has maximal-ideal radical, since $a^2=0$. Depth and local cohomology
\tagref{0AVZ}, followed by the exact sequence for $(\sigma)$,
give precisely $H^0_{\mathfrak m}(R)=\C ad$ and
$H^1_{\mathfrak m}(R)=0$. A finite-length module has no higher
local cohomology, as is also immediate from its Cech complex.

For an actual family, the generic center is geometrically integral
by Section~\ref{sec:flat-centers}. After completing the base, each
nonempty affine ring of the flat total center injects into its
generic domain, so the total center is integral. Its local ring $D$
at this special point is an excellent local domain, essentially of
finite type over $\C[[\tau]]$ \tagref{07QW}, \tagref{07QU}.
Since $D$ is excellent, its completion map is flat with geometrically
regular fibers. Reducedness thus ascends from $D$ to its maximal-ideal
completion $B$ by \tagref{0C21}.
It is equidimensional by universal catenarity and
\tagref{0AW6}, with the definition in \tagref{0AW2}.
Completion is flat and exact on finite modules, so
$B/\tau B=R$ and $\tau$ remains a nonzerodivisor.
Thus $\dim B=3$. Lemma~\ref{lem:embedded-point-persistence}
contradicts these facts. This excludes the whole non-$\Q$-Cartier
branch, allowing arbitrary ramification and without assuming that
the completion of a domain is a domain.

\subsubsection{Every remaining actual pair reaches one ordinary pair}
For \eqref{eq:v898-q-center}, use auxiliary weight one on $z$ and
zero on $a,\ldots,f$. The full necessary chart has 4,108 entries:
50 positive and 4,058 nonpositive. Its own seventeen-member represented
basis has 136 strict critical pairs, of maximum degree eleven.
The complete derivative calculation uses the differentiated center syzygies, all 2,691 central products and both moving-base corrections.
There are 776 positive rows of rank 49. Thirty-two square character
blocks have determinant $\pm1$, leaving just
$\beta=\operatorname{coefficient}(z,bf-c^2+\cdots)$.
See \cite[\S7.4 and \S8, M19]{CA}.

The implicit functions for the other positive entries are
$\Phi_j(\beta,\eta)$ of weight one and ordinary order at least two;
all nonpositive variables $\eta$ remain. Each monomial contains
$\beta$, and $\Phi_j(\beta,0)=0$. The complete closed positive axis is
\[
 F_0=ae-bd,\quad F_1=bf-c^2+\beta z,
 \quad Q=Q_{\rm q},\quad R=R_{\rm q}.
\]
Scaling $z$ gives exactly two orbits, $\beta=0,1$. At $\beta=1$,
all 136 strict pairs and the full leading ideal agree with the
origin. The product verification gives 2,691 normal-form identities,
2,691 memberships and 1,011 unit leaders, proving all five ranks.
Hence the center Hilbert function agrees in every degree, and the
axis is degreewise flat: a finite module over the local domain
$\C[\beta]_{\mathfrak m}$ with fiber dimension equal to generic rank
is free, by a minimal surjection and torsion-freeness of its kernel.
Larger rank minors vanish on the reduced line and all required
lower-rank minors cover it. This proves the assertion for the
whole axis, not a finite-order truncation.

On an arc induced by the family, $\beta$ cannot vanish identically: otherwise both
quadrics omit $z$, leaving an independent degree-two generator,
contrary to the smooth generic quadric's full section ring.
Put $n=\operatorname{ord}_\tau\beta>0$ and rescale $z$ by
$\tau^{-n}$, dividing each generator by its original weight factor.
Every nonpositive coefficient stays in the maximal ideal.
A monomial $\beta^p\eta^\alpha$ in $\Phi_j$ has valuation greater
than $n$: either $p\geq2$, or $\alpha\ne0$.
The convergent substituted series divided by the fixed $\tau^n$
therefore still has positive valuation. Normalize the nonzero residue
of $\beta/\tau^n$ to one.

These operations are invertible on the generic pair.
The new special pair has the same full Hilbert function as the
generic one, so each finite graded DVR module is free.
Relative Proj is consequently flat and projective. Eliminating
$z=Z=c^2-bf$ at $\beta=1$ gives the ordinary pair $p$
\begin{equation}\label{eq:v898-ordinary-pair}
\begin{split}
 q&=ae-bd,\qquad Z=c^2-bf,\\
 Q&=(Z^2,dfZ,d^2Z,cdZ,beZ,bdZ,adZ,adf^2,a^2Z),\\
 R&=Z^2\langle bd^2,adf,ad^2,acd,abd,a^2d\rangle .
\end{split}
\end{equation}
Its generic quadric remains smooth. All generic base/center
and opposite data are preserved; no auxiliary deformation has
replaced the hypothetical family.

\subsubsection{A complete quadratic equation and two components}
At $p$, all 4,088 ordinary coefficients are retained. Its own
eighteen-member represented basis has 153 strict relations of
degree at most twelve, inside the common degree-sixteen chart.
The effective variable characters are
\[
 a:(2,1,-1),\quad b:(2,0,0),\quad c:(1,0,0),\quad
 d:(0,1,0),\quad e:(0,0,1),\quad f:(0,0,0).
\]
All 36 infinitesimal linear substitutions are normalized on all
sixteen rows (576 identities); their image has rank 32 and 25
nonzero block Jacobians. The genuine coordinate action therefore
splits off 32 formal variables by \eqref{eq:intrinsic-gauge-product}.
The full coefficient domain has 615 character blocks. The 4,050
independent selected rows consist of 32 gauge, 743 center and
3,275 product rows. Their exact square minors and complete coverage
give
\[
 \widehat{\OO}_{N,p}
  =\C[[s_1,\ldots,s_{38},h_1,\ldots,h_{32}]]/J,
\]
where the $h$ are genuine coordinate directions and $J$ is extended
from the $s$ variables. At this stage no reverse tangent inequality
or minimality of this presentation is assumed.

Take product column 70 in $Q^2+A_1R$ and its residual coefficient at
$bc^5e^2$, after projecting off the full moving product span.
Its character is $(1,-2,2)$, which occurs among none of the 38 free
linear functions. The original coefficient block has nineteen
columns and full rank. The equation therefore has zero constant
and linear parts after homogeneous implicit substitution.
Among all 741 quadratic monomials in the free functions, only
$s_2s_{13}$ has that character. The second-order equations determine
all nineteen forced coefficients, and
places them in the complete 4,088-coordinate domain, including
moving-base and moving-span terms. Its residual is
\[
 bce^2Z^2=bc^5e^2-2b^2c^3e^2f+b^3ce^2f^2.
\]
Thus some $g\in J$ has complete initial form $s_2s_{13}$.
It is independent of the $h$ under the genuine splitting.
See \cite[\S7.4 and \S8, M19]{CA}. No exact
factorization of $g$, reducedness, or principalness of $J$ is being
assumed.

We now give actual components in the rank-four locus. Over the
reduced ring $B=\C[\delta,r,k]/(rk)$ set
\begin{equation}\label{eq:v898-boundary-family}
\begin{split}
 L&=d(f-\delta e)-rce,\\
 V&=\langle Z,L,d^2,cd,be,bd,ad,a(a+kb)\rangle,\\
 C&=\langle bd^2,d(af+kb(f-\delta e)),ad^2,(a+kb)cd,\\
  &\hspace{42mm}(a+kb)bd,(a^2-k^2b^2)d\rangle,\\
 P&=adf^2+kc^2d(f-\delta e),\qquad Q=ZV+\langle P\rangle,
 \qquad R=Z^2C .
\end{split}
\end{equation}
The quadric stays $q=ae-bd$. The coordinate characters recorded for the three columns are
$\delta:(0,0,1),r:(1,-1,1),k:(0,-1,1)$.
When the parameters are assigned weights so that the universal
polynomials are homogeneous, their weights are the negatives of these
characters. For the column convention the integral dual cocharacters are $(0,1,1),(1,0,0),(-1,-1,0)$.
Consequently there are exactly six support orbits,
\[
 000,\quad100,\quad010,\quad001,\quad110,\quad101.
\]
For $\delta\ne0$, \eqref{eq:v898-boundary-family} is exactly
the complete v06-896 axis union \eqref{eq:v896-old001-axes},
after $u=-r/\delta$, $t=k/\delta$, $a\mapsto a/\delta$,
$e\mapsto\delta e$. The ten generator rows, including $q$, are
multiplied by powers of $\delta$
$(0,0,0,0,0,-1,0,1,1,2)$, with the additional sign on row 2;
the opposite rows use $(0,1,1,1,1,2)$.
All sixteen Laurent identities are checked exactly. This uses only
the complete two-axis family already proved, not its earlier larger
unneeded deformation family.

The origin is \eqref{eq:v898-ordinary-pair}. The remaining boundary
points $010$ and $001$ have complete represented bases of nineteen
and eighteen members, with 171 and 153 strict pairs.
After removing redundant leading monomials the two initial ideals
have respectively 14 and 15 minimal generators, as in the shorter
bases printed in \cite[\S7.4]{CA}. Summing
$(-1)^{|U|}s^{\deg\operatorname{lcm}(U)}$ over their $2^{14}=16{,}384$
and $2^{15}=32{,}768$ subsets (empty lcm equal to one) gives in each
case $1-s^2-9s^4+16s^5-7s^6$ over the denominator $(1-s)^6$.
Each comparison also evaluated the original ordinary center's initial
ideal, with 15 minimal generators. Those additional $32{,}768$
subsets account for the combined totals $49{,}152$ and $65{,}536$.
At each point 2,691 normal-form identities, 2,691 memberships and
1,011 echelon identities prove every product rank. 

These six orbits exhaust the reduced base. In each center degree,
the finite polynomial presentation has constant fiber rank.
All larger minors vanish at every closed point and hence in $B$;
the expected nonzero minors cover $\Spec B$. Local elimination
makes its cokernel locally free. This proves degreewise flatness
over both entire parameter planes. The same argument makes $Q,R$
subbundles and establishes all five product ranks. The intrinsic
Grassmannian construction glues graph charts, so this is a morphism
$\Spec B\to N$.

On the plane $k=0$, the point $(1,1,0)$ corresponds to the v06-896
old101 orbit, with its already proved regular 69-dimensional
neighborhood contained in $W$. On $r=0$, the point $(1,0,1)$ is
the v06-896 endpoint whose full 35-parameter inverse gave the same
regular dimension and rank identity. The unique reduced component
through each regular point is integral of dimension 69 and contained
in $W$: its rank minors vanish on a nonempty open subset.
An open neighborhood meeting no other component pulls back to a
nonempty open subset of the corresponding irreducible parameter
plane. Closedness then puts the whole plane in that component,
including the origin $p$. The factorization is scheme-theoretic
because the plane is reduced.

Along its $r$ axis the only first variation is $dfZ\mapsto dfZ-rceZ$.
Along its $k$ axis the first variations are
\[
\begin{split}
 adf^2&\longmapsto adf^2+kc^2df,\qquad
 a^2Z\longmapsto a^2Z+kabZ,\\
 (R_1,R_3,R_4)&\longmapsto
 (R_1,R_3,R_4)+kZ^2(bdf,bcd,b^2d),
\end{split}
\]
with every other first variation zero. Their full normalized
coordinate vectors are respectively $s_{13}$ and $s_2$, with all
genuine gauge coordinates zero. Higher normalization cannot change
these linear derivatives.

Apply Lemma~\ref{lem:quadratic-component-filling} to the 70-variable
presentation, the two integral 69-dimensional components, the
equation with initial form $s_2s_{13}$ and these two transverse arcs.
It proves $J=(g)$ radical and the entire formal neighborhood
contained in $W$. The components need not be distinct or have
integral completions. Extra components and embedded structure are
excluded by the lemma, not presumed absent. Faithful flatness of
completion makes all five-by-five quadric minors vanish on the
algebraic local ring, hence on a neighborhood of $p$.
The actual arc above would therefore have generic quadric rank at
most four, contradicting its smooth rank-six generic quadric.

\begin{targetconclusion}\label{prop:v898-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v06-898.
\end{targetconclusion}
\begin{proof}
The exhaustive integral class and modified-model cover has two
branches. The non-$\Q$-Cartier branch contradicts
Lemma~\ref{lem:embedded-point-persistence}. The $\Q$-Cartier branch
forces an actual arc through \eqref{eq:v898-ordinary-pair}, whose
entire necessary germ has quadric rank at most four. Both
contradictions preserve the generic pair, allow arbitrary
ramification, and begin with the original unpolarized family.
\end{proof}
\subsection{The target v06-841: a genuine positive coordinate direction}
\label{subsec:v841}

There are again two primitive-pushforward branches. One has an ordinary
quadric base and a persistent embedded point. The other has two
degree-two generators and five base equations; its obstruction requires
that full presentation.
The model and equation tables are in \cite[\S6, \S7.5]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,\tfrac12,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
258 & $(0,2,0,0,2,2,2)$ & 415 & 32\\
415 & $(0,4,0,0,0,4,1)$ & 258 & 32\\
\bottomrule\end{tabular}\end{center}

All six sections of each must survive. The old surface energy is
$4/3$ and the upper profile has additional energy $8/3$.
The strict energy comparison forces exactly one surface ray:
$(-1,-1,0,3)$ with coefficient zero for class 258, and
$(-1,-1,0,1)$ with coefficient zero for class 415.
Zero among the surviving sections makes every new coefficient
nonnegative after the same translation.

The fixed-old-height cubic comparison proved in Section~\ref{subsec:v898}
forces the maximal curve roof in each case: it has $AF^3=8$,
equal to the required value, and exactly four curve rays.
Each class then has two possible point rays with one coefficient
each. The four subsets have fourth intersections
\[
 10/3,\quad 8/3,\quad8/3,\quad2.
\]
Only the last has the required fourth intersection, and its Cartier
Picard rank is two. See \cite[\S6, v06-841]{CA}. No rank test is imposed before all extractions.
The two models are polarized isomorphic under
\[
 (x,y,z,w)\longmapsto(x,y,z,-x-3y-3z-w).
\]
The fourteen-ray permutation is
\[
 (1,0,2,3,5,4,6,7,8,9,11,10,12,13).
\]
Write $g\colon W_{258}\to W_{415}$ for this ray map and $w=g(v)$.
In the convention $P_F=\{m:\langle m,w\rangle\ge-f_w\}$,
\[
 f^{415}_{w}-f^{258}_{v}=\langle(0,1,1,1),w\rangle.
\]
The stored support heights $h=-f$ have the opposite difference and
the recorded character $(0,-1,-1,-1)$.
Both the character and every cone are checked. We use class 258.

For the $\Q$-Cartier branch, the common cover forces the coset
$\eta=(1/2,1/2,1/2,0)$ and the six surface rays
\[
\begin{gathered}
 (-1,-1,1,-1),\quad(-1,-1,1,2),\quad
 (-1,1,-1,-1),\\
 (-1,1,-1,2),\quad(0,-1,0,-1),\quad(0,-1,0,4),
\end{gathered}
\]
all of height $1/2$. To make its exceptional finite domain explicit,
the only optional curve or point rays above that reference roof are
\[
\begin{array}{c|rrrr|c|c|c}
\text{bit}&\multicolumn{4}{c|}{v}&
\operatorname{codim}&h_{\rm ref}&h\\ \hline
0&0&-1&1&-1&3&1/3&1\\
1&0&-1&1&0 &4&1/3&1\\
2&0&-1&1&1 &3&1/3&1\\
3&0&0&0&-1 &4&1/3&1\\
4&0&0&0&1  &4&1/3&1\\
5&1&-1&1&-1&3&1/6&1/2\\
6&1&-1&1&0 &3&1/6&1/2\\
7&1&0&0&-1 &3&0&1/2\\
8&1&0&0&0  &3&0&1/2
\end{array}
\]
All other crepant rays have no allowed height strictly above the
reference. Equality would give a redundant inequality, incompatible
with relative ampleness and its fan of linearity.
The table uses the roof before any optional curve rays are inserted.
For comparison, impose the largest allowed curve heights as in the
first point list of \cite[\S6]{CA}. At $-e_4$ the relative roof is
$2/3$. Indeed the three rays $(0,-1,1,-1)$, $(-1,1,-1,-1)$ and
$(1,0,0,-1)$ sum to $-3e_4$, with heights $1,1/2,1/2$.
The linear form $(-1/6,0,1/3,-2/3)$ majorizes the imposed heights
in that cone and attains $2/3$ at $-e_4$. The involution gives the
same roof at $e_4$. The section cap is one at both rays. In the
appendix normalization the roof and unique allowed height are
$-1/3$ and zero, respectively.

For the joint curve and point table above there are 512 subsets. Reconstruct every coherent fan by solving
all independent four-ray systems and retaining precisely the support
planes majorizing all selected heights. Seventy distinct local
subsets require 27,850 systems. The common rational chamber
$0<\epsilon\leq3/10$ is checked by all slacks for $A+\epsilon B_F$.
Exactly 240 subsets have a selected nonfacet and 44 have wrong
Cartier rank. The 228 remaining complete volume polynomials leave
only masks $13=2^0+2^2+2^3$ and $21=2^0+2^2+2^4$. Both
select the curve rays at bits 0 and 2 and one of the point rays at
bits 3 and 4. Their intersection numbers are
$A^3B_F=0,A^2B_F^2=-4,AB_F^3=0,B_F^4=6$.
Their separate facet-center calculation verifies 912 values,
four for each polynomial, in addition to its known constant 20.
The same lattice involution identifies the two masks, now preserving
their integral coefficients exactly. Choose mask 13.
See \cite[\S6, v06-841]{CA}. Both chosen primitive divisors
are nef by all cone/ray slack tests. The first branch is Cartier;
mask 13 has Cartier index two. Thus the actual-center construction
applies in both branches.

\subsubsection{Divisorial orders and full rings}
The complete ray/coefficient/exceptional-order data are
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&E_{\rm q}&f_{\rm n}&E_{\rm n}\\ \hline
-1&-1&0&-1&0&10&0&4\\
-1&-1&0&5 &0&4 &2&6\\
-1&-1&2&-1&1&8 &0&4\\
-1&3&-2&-1&1&0 &0&0\\
1&-1&0&-1 &1&4 &2&6\\
1&-1&0&3  &1&0 &2&2\\
2&-1&1&-1 &2&0 &2&3
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&E_{\rm q}\\ \hline
-1&-1&1&-1&0&7\\
-1&-1&1&2&0&4\\
-1&1&-1&-1&0&3\\
-1&1&-1&2&0&0\\
0&-1&0&-1&0&5\\
0&-1&0&4&0&0\\
0&-1&1&-1&0&2\\
0&-1&1&1&0&0\\
0&0&0&-1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm n}&E_{\rm n}\\ \hline
-1&-1&0&3&0&0\\
0&-1&1&-1&0&1\\
1&-1&1&0&1&1\\
1&0&0&-1&1&1\\
1&0&0&0&1&0\\
0&-1&1&0&0&0\\
0&0&0&-1&0&0
\end{array}
\]
Use variables $a,\ldots,f$ of degree one and $z,y$ of degree two.
The full rings are
\begin{align}
 A_{\rm q}&=\C[a,b,c,d,e,f,z,y]/
       (ac-b^2,af-be,bf-ce,ze-ad^2,zf-bd^2),\label{eq:v841-ring}\\
 A_{\rm n}&=\C[a,b,c,d,e,f]/(bd-c^2).\nonumber
\end{align}
The generator characters in the original four-dimensional lattice are
\[
\begin{array}{c|rrrr|r|rrrr|r}
 &\multicolumn{5}{c|}{A_{\rm q}}&\multicolumn{5}{c}{A_{\rm n}}\\
a&-1&-2&-2&0&1&-1&-2&-2&-1&1\\
b&-1&-1&-1&0&1&-1&-1&-1&0&1\\
c&-1&0&0&0&1&-1&0&0&0&1\\
d&-1&0&1&0&1&-1&1&1&0&1\\
e&0&-1&-1&0&1&-1&1&2&0&1\\
f&0&0&0&0&1&0&0&0&0&1\\
z&-3&-1&1&0&2&\multicolumn{5}{c}{\text{absent}}\\
y&-3&-4&-3&-1&2&\multicolumn{5}{c}{\text{absent}}
\end{array}
\]
For $A_{\rm n}$ the six sections span the full polytope, have
difference-lattice index one, and the only quadratic collision is
$bd=c^2$. The normal even-monomial-ring proof used in
Section~\ref{subsec:v898} gives the entire section ring.

Here is a complete semigroup and ideal proof for $A_{\rm q}$.
All generators except $y$ have last lattice coordinate zero, whereas
$y$ has that coordinate $-1$. The section cone therefore splits
as the ray through $y$ plus the four-dimensional cone $C_0$ on
$a,b,c,d,e,f,z$ in that hyperplane. Its extreme rays are
$a,c,d,e,f,z$, with $b$ between $a,c$. Give the seven generators
heights $(2,49,26,28,21,11,4)$. In coordinates
$(\deg,x,y,z)$ the complete upper planes and active sets are
\[
\begin{array}{c|rrrr}
\text{active indices}&\multicolumn{4}{c}{\text{plane}}\\ \hline
0,1,3,4&68&-28&115&-68\\
0,1,3,6&101&5&115&-68\\
1,2,3,5&11&-15&-25&2\\
1,2,3,6&101&75&-25&2\\
1,3,4,5&11&-28&1&-11
\end{array}
\]
Checking all 35 four-ray subsets gives just these upper planes;
each listed determinant has absolute value one. The upper hull
projects onto the entire positive-degree section, so these
unimodular cones cover $C_0$. Every lattice point is an integral
nonnegative combination of the listed generators. A lattice point
in the full cone has integral $y$ coefficient, equal to the negative
of its last coordinate; subtraction reduces to $C_0$.
This proves generation in all degrees.

For lexicographic priority $z>b>c>f>e>d>a$, the six rules are
\[
 b^2\mapsto ac,\quad be\mapsto af,\quad bf\mapsto ce,\quad
 ze\mapsto ad^2,\quad zf\mapsto bd^2,\quad ce^2\mapsto af^2 .
\]
All fifteen critical pairs reduce strictly to zero. The last rule
comes from the cubic $G=f(be-af)-e(bf-ce)=ce^2-af^2$ in this
lexicographic order.
No leader contains $a$, so multiplication by $a$ is injective.
After inverting $a$, eliminate $c=b^2/a,f=be/a$; the quotient is
\[
 \C[a,a^{-1},b,d,e,z]/(ze-ad^2),
\]
a domain, since the coefficients $e,-ad^2$ of this primitive
linear polynomial in $z$ are relatively prime. The original
quotient embeds in it and is a domain of dimension four.
The prime kernel of the rank-four semigroup map has the same
height, so the five equations generate that kernel. The free
$y$ factor proves \eqref{eq:v841-ring} as a full-ring assertion.

The standard monomials in $b,c,e,f,z$, separated into
$z=b=0$, $z=0,b=1$, and $z>0$, have generating function
\[
 \frac{1-s^3}{(1-s)^3}+\frac{s}{1-s}
 +\frac{s^2(1+s)}{(1-s)(1-s^2)}
 =\frac{(1+s)^2}{(1-s)^2}.
\]
Including the free $a,d,y$ gives
$(1-s^2)/(1-s)^6$, the full quadric Hilbert series.
See \cite[\S7.5]{CA}.
The auxiliary quadric smoothing in that report is not used to
infer a compatible fourfold degeneration.

\subsubsection{Complete schematic centers}
The canonical shifts are $\kappa_{\rm q}=(5,5,3,1)$ and
$\kappa_{\rm n}=(3,1,0,1)$. The preceding table satisfies
$E_i=4f_i-1-\langle\kappa,v_i\rangle$; the generator orders are
$\langle m_j,v_i\rangle+n_jf_i$. The model certificates check
all 128 and 84 orders and the unique exceptional character $-\kappa$.
The entire valuation ideals and degree-seven opposite spaces are
\begin{align}
 Q_{\rm q}&=(y^2,zy,dey,d^2y,cdy,c^2y,bdy,ady,a^2z),
       \label{eq:v841-q-center}\\
 R_{\rm q}&=\langle dzy^2,czy^2,bzy^2,bd^2y^2,azy^2,ad^2y^2\rangle,
       \nonumber\\
 Q_{\rm n}&=(b^2ef,aef^2,ae^2f,adef,ad^2f,acef,abef,abe^2,a^2be),
       \label{eq:v841-n-center}\\
 R_{\rm n}&=\langle ab^2e^2f^2,a^2c^2e^2f,a^2be^2f^2,
                   a^2be^3f,a^2bce^2f,a^2b^2e^2f\rangle.\nonumber
\end{align}
Use the six rules above or $bd\mapsto c^2$. The minimal-feasible
monomial bound, proved by deleting each occupied variable, gives caps
\[
 (7,8,10,10,10,8,5,2),\qquad(3,3,6,3,3,3).
\]
For the first box, all standard monomials lie in four disjoint strata:
$z>0,e=f=0,b\leq1$; $z=0,b=1,e=f=0$; $z=b=c=0$;
and $z=b=0,c>0,e\leq1$. Their sizes are respectively
29,040, 2,904, 26,136 and 47,520, totaling 105,600.
This replaces scanning the 15,524,784-tuple raw box without
discarding any standard monomial. The ordinary box has 7,168
tuples and 3,136 standard ones. There are fourteen and fifteen
minimal feasible monomials. The extra ones factor as
\[
\begin{array}{ll}
A_{\rm q}:&
acf^2y=(c^2y)e^2,\quad a^2f^4y=(c^2y)e^4,\\
&a^2cd^2e=(a^2z)f^2,\quad a^2bd^2=(a^2z)f,\quad
a^3d^2=(a^2z)e;\\[2pt]
A_{\rm n}:&
c^4ef=(b^2ef)d^2,\quad bc^2ef=(b^2ef)d,\\
&ac^2e^2=(abe^2)d,\quad ac^2df=(ad^2f)b,\quad
ac^4f=(ad^2f)b^2,\quad a^2c^2e=(a^2be)d .
\end{array}
\]
Every feasible standard monomial has a minimal feasible divisor;
thus the nine quartics generate in all degrees. Closure under
base critical pairs has sixteen and fifteen monomial members;
all 96 and 15 mixed pairs are checked. Their initial ideals have
twenty and sixteen minimal generators. Inclusion-exclusion over
1,048,576 and 65,536 subsets gives the full center series
$(1+3s+5s^2+7s^3)/(1-s)^3$ in both cases.
The complete opposite spaces have dimension six; quartic products
have rank 42 and adjoining degree-one times the opposite space
gives 45.  All generators have even degree, so their
even Veronese and the full-ideal comparison identify precisely the
actual center schemes, with all nilpotents and embedded structure.

\subsubsection{The ordinary branch has a persistent embedded point}
At $a=1$, the completed local center at $[1:0:0:0:0:0]$ is
\[
 R=\C[[b,c,d,e,f]]/(bd-c^2,be,ef^2,e^2f,def,d^2f,cef).
\]
Direct substitution into \eqref{eq:v841-n-center} gives this entire
ideal: its discarded terms $b^2ef,bef,be^2$ are multiples of $be$.
The element $\sigma=ef$ is killed by all five variables and is
nonzero, since the degree-two ideal is spanned by $bd-c^2,be$.
The quotient by $\sigma$ is
\[
 R'=\C[[b,c,d,e,f]]/(bd-c^2,be,ef,d^2f).
\]
Put $T=\C[[b,c,d]]/(bd-c^2)$, a two-dimensional Cohen--Macaulay
domain by the even-monomial parametrization. Normal power series
give an exact sequence of $R'$-modules
\[
 0\longrightarrow e(T/(b))[[e]]\oplus f(T/(d^2))[[f]]
 \longrightarrow R'\longrightarrow T\longrightarrow0.
\]
Indeed mixed $e,f$ terms vanish, positive $e$ coefficients are
in $T/(b)$, positive $f$ coefficients are in $T/(d^2)$, and their
intersection is zero. Both $b,d^2$ are nonzerodivisors in $T$,
so both kernel summands and the quotient have depth two.
The depth lemma gives depth $R'=2$; its dimension is two.
The local-cohomology sequence for
$0\to\C\sigma\to R\to R'\to0$ gives
$H^0_{\mathfrak m}(R)=\C\sigma$ and $H^1_{\mathfrak m}(R)=0$.
This argument includes every nonreduced component.

An actual family has geometrically integral generic center.
After base completion its total center is integral by flatness.
At this point the total local ring is an excellent domain, and
its completion is reduced and equidimensional of dimension three,
by exactly the source hypotheses checked in Section~\ref{subsec:v898}.
Lemma~\ref{lem:embedded-point-persistence} instead gives an associated
prime with one-dimensional quotient. The contradiction excludes
this entire branch and its polarized complement.

\subsubsection{The weighted branch has only a coordinate direction}
Use the five central base generators in the order
\[
 F_0=b^2-ac,\quad F_1=be-af,\quad F_2=bf-ce,\quad
 F_3=ze-ad^2,\quad F_4=zf-bd^2 .
\]
Normalize lifts using the full base and center complements as in
Section~\ref{sec:pair-charts}. Here their dimensions give the full
coefficient counts
\[
 3\cdot20+2\cdot50=160,\qquad9\cdot96=864,\qquad
 6(540-6)=3204,\qquad\text{total }4228.
\]
The first count reflects three quadrics and two cubics.
For the coefficient calculation use the order of \cite[\S7.5]{CA}.
Compare weighted degree first and break ties lexicographically with
$a>b>c>d>e>f>z>y$ (the secondary weight is zero).
The appendix prints $(-F_0,-F_1,F_2,F_3,F_4)$, with respective
leading monomials $ac,af,bf,ad^2,bd^2$.
The overlap $d^2F_2+fF_4=f^2z-cd^2e$ has both terms standard
for these five leaders. Thus two orders are used for different purposes. The presentation
order above supplies the extra cubic $ce^2-af^2$. For the derivatives
the five displayed leaders instead require the quartic
\[
 H=cd^2e-f^2z=-d^2F_2-fF_4,\qquad cd^2e\longmapsto f^2z .
\]
In a division using $H$, substitute this expression in the original
five relations. Its moving correction is $-d^2\delta F_2-f\delta F_4$.
For example, $z\mapsto z+\epsilon y$ fixes the cubic $G$ above
and gives $\delta H=-f^2y$. This class survives in the quotient
$\C[f,y]$ obtained by setting $a,b,c,d,e,z$ to zero.
Degreewise Nakayama, the actual
flat primitive algebra and the full central presentation prove
that the five normalized lifts generate its entire relation ideal.
The nine center lifts and the saturated opposite six-plane are
normalized by their unit central projections. The degree-six
exceptional-square section $zy^2$ does not invalidate saturation
of the complete degree-seven module.

Impose the necessary quotient ranks through degree sixteen and
the five saturated product bounds $45,300,381,136,149$.
The matrix inverses use the full base equations, and the
selected product columns move in all subsequent maps.
These are equations satisfied by every actual family; their
sufficiency for an arbitrary deformation is not asserted.
For auxiliary weight $w(y)=1$, all other variable weights zero,
63 coefficients have positive weight one: 27 pair/base positions
and 36 opposite positions. All 4,165 nonpositive positions remain.
Homogeneous central columns make the inverted minor construction
and the completed equations homogeneous.

In the term order of \cite[\S7.5]{CA}, the printed center basis
has 32 elements of weighted degree at most fourteen. For the five
base equations and the full center, differentiation gives respectively
37 and 40 nonzero syzygy rows on the positive columns. If $P_*$ is
the selected linear combination of basis products in a central relation
$P-P_*=\sum q_iF_i$, the derivative modulo the base is
\[
 \delta P-\delta P_*-\sum q_i\,\delta F_i,
\]
projected off the entire central product span.
Among the 2,691 central product columns there are 1,680 dependencies.
They give 1,702 nonzero coefficient rows. A selection of twelve
base-syzygy rows and fifty rows of the first product map has rank 62
on the 63 positive columns. Only relation 78 among the selected
product relations uses $H$. There $P_{78}=f(bd^2y^2)$ reduces by
$bf\mapsto ce$ to $P_{19}=(dey)(cdy)=cd^2ey^2$. Both divisions
then use $y^2H$, which cancels in the difference.

Their full kernel is exactly the normalized derivative of
$z\mapsto z+hy$. In particular it sends $F_3$ to $F_3+hey$ and
$F_4$ to $F_4+hfy$. Set
$\lambda=\operatorname{coefficient}(ey,F_3)$, positive column 4.
Adding $\lambda=0$ gives 33 square character blocks covering
all 63 columns, each with determinant $\pm1$; the largest size
is nine. All original rows annihilate the coordinate derivative,
on which $\lambda$ takes the value one. See \cite[\S7.5]{CA}.

On the actual complete-DVR family, keep $a,\ldots,f,y$ fixed,
substitute $z\mapsto z+hy$ and renormalize every presentation row
by its unit complement projection. The resulting coefficient
$G(\tau,h)=\lambda$ has $G(0,0)=0$ and
$\partial G/\partial h(0,0)=1$.
Solving successively in powers of $\tau$ gives a unique
$h\in\tau\C[[\tau]]$ for which $\lambda=0$.
This is an invertible graded coordinate change of the actual
family, even if its original first derivative vanishes.

The homogeneous positive-elimination lemma now makes all positive
coefficients identically zero. Indeed the selected gauged linear
part is invertible, and every higher positive-weight monomial
contains a positive coefficient; no collection of nonpositive
parameters can supply its weight. This argument allows nilpotents
and arbitrarily high first nonzero orders.
Every $y$-containing correction to any of the five $F_i$ has
positive coefficient weight. The full generic presentation
therefore becomes
\[
 R_K=\bigl(K[a,b,c,d,e,f,z]/(F_0,\ldots,F_4)\bigr)[y],
 \qquad\deg y=2 .
\]
The factor in parentheses has degree-zero piece $K$.
Thus $K y$ is an independent degree-two summand outside all
products of degree-one sections. This contradicts surjectivity
of $\Sym^2(R_K)_1\to(R_K)_2$ for the smooth generic quadric.
The contradiction concerns generic generation, not its specialization.

\begin{targetconclusion}\label{prop:v841-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v06-841.
\end{targetconclusion}
\begin{proof}
The two exhaustive integral-pushforward branches have just been
excluded. Their model isomorphisms preserve the primitive
divisor classes, including the stated principal shift.
The center construction, coordinate normalization and all-order
contradictions apply to the original unpolarized family and its
generic pair, with arbitrary ramification permitted.
\end{proof}
\subsection{The target v07-102: five integral models and one further branch}
\label{subsec:v102}

This target illustrates why the full scheme center and the full primitive
section ring are both needed. Its non-$\Q$-Cartier branch has five
remaining adapted models. Three are excluded by generation in degree one
on the generic quadric, one by a square-zero section on its
generic center, and one by Lemma~\ref{lem:embedded-point-persistence}.
The $\Q$-Cartier branch has a separate discriminant obstruction.
The model and equation tables are in \cite[\S6, \S7.6]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,0,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
44404 & $(0,0,1,2,2,4,4,3,0)$ & 49974 & 32\\
49974 & $(0,0,2,0,0,2,2,6,0)$ & 44404 & 32\\
\bottomrule\end{tabular}\end{center}

For the complementary pair choose class 44404 before forming its adapted model.

The old surface energy is $4/3$, and the six-section upper profile
permits exactly $8/3$ more. Strictness in Lemma~\ref{lem:strict-energy}
therefore forces all surface data. For the chosen orientation the four
new rays, with coefficients of $F$, are
\[
\begin{array}{rrrr|r}
-1&-1&1&-1&0\\-1&-1&1&1&0\\
-1&3&2&-1&3\\-1&3&2&3&3.
\end{array}
\]
The coherent thirteen-ray reference has $AF^3=38/3$ and
$F^4=179/18$. Its maximal admissible curve roof only gives $AF^3\geq6$;
this does not force the actual roof, whose required value is eight.
We therefore keep all curve choices.

There are eighteen optional curve rays, each with one coefficient.
At original curve center $(0,5)$ they are
\[
\begin{array}{c|rrrr|r}
\text{bit}&\multicolumn{4}{c|}{v}&f_v\\ \hline
0&-1&0&0&-1&0\\1&-1&0&1&-1&0\\
2&-1&1&0&-1&1\\3&-1&1&1&-1&1\\
4&-1&1&2&-1&1\\5&-1&2&1&-1&2\\
6&-1&2&2&-1&2\\7&-1&2&3&-1&2
\end{array}
\]
The integral involution
\begin{equation}\label{eq:v102-involution}
 M(x,y,z,w)=(x,y,z,-3x+y-2z-w)
\end{equation}
has determinant $-1$ and gives the same list at center $(0,6)$.
At $(2,5)$ the single ray is $(0,1,1,-1)$ with coefficient one;
its image $(0,1,1,0)$ is the single ray at $(2,6)$.
The original and reference fans and all coefficients are preserved,
with zero principal shift.

The complete local mask domains have sizes $256,256,2,2$.
To test a mask, intersect the fixed and selected support halfspaces
on the three-dimensional span of the old cone. Every vertex is a
feasible intersection of three independent planes. The equality face
of a selected interior ray is bounded, since that ray is positive on
every nonzero recession direction. The ray is an actual support-fan
ray exactly when this face has affine dimension two. This gives a
complete facet test, including nonsimple vertices. An injective
three-coordinate projection is used only to solve linear systems;
no lattice volume is computed in that projected lattice.
Testing all 516 masks gives the following counts.
The retained sizes are $36,36,2,2$.

For a retained large-center mask $q$, let $L(q)$ be the decrease in
$AF^3$ from changing that center alone. The complete table is
\[
\begin{array}{c|c@{\qquad}c|c}
q&L(q)&q&L(q)\\ \hline
0&0&1&158/105\\
2,132&25/21&3,133&29/15\\
4&17/15&5&40/21\\
6,21,35&2&7&7/3\\
8&7/24&10,140&29/24\\
12&7/6&16,136,160&1/3\\
17,161&8/5&20,34&4/3\\
24,168&11/24&32&7/27\\
33&11/7&40&5/12\\
48&8/15&49&5/3\\
56&7/12&64&2/45\\
96&4/15&128&2/21\\
129&23/15&192&1/9
\end{array}
\]
The two small-center losses are zero and one. Restricting to a
general ample hyperplane makes distinct curve-center corrections
disjoint, so these losses add. Consequently the four masks
$(a,b,c,d)$ must satisfy
\begin{equation}\label{eq:v102-cubic-budget}
 L(a)+L(b)+c+d=14/3,\qquad c,d\in\{0,1\}.
\end{equation}
The displayed table gives respectively $1,20,12$ solutions for
$c+d=0,1,2$, hence 33 tuples. All $36^2\cdot4=5,184$ tuples were
also checked directly. Each of the 38 single-center models has four
direct volume checks; no intermediate Picard-rank filter is imposed.
Rebuilding the 33 combined fans gives the first four coefficients
$(20,80,96,32)$ of $(A+\epsilon F)^4$ and Cartier Picard rank two.
Point extractions remain to be considered.

For every interior crepant point ray test every integer coefficient
between zero and the effective upper bound, against the six section
inequalities and the strict support roof. Nonempty domains have one
coefficient and lie over fixed points $0,5,6$. The 99 occurrences are the 33 curve configurations at each of the three fixed points. For every occurrence enumerate all subsets of its optional ray--height pairs, including the unique empty choice when there are none. Solve each independent system of four equalities, check every inequality, and retain a chosen ray only when its equality face has dimension three. Combine the admissible choices at the three fixed points and test the fourth intersection as follows.

For clarity, the local fourth-power calculation needs no nefness
assumption on an intermediate model. Let $P_0$ be the fixed local
support polyhedron and $P$ its intersection with chosen interior-ray
halfspaces. Their removed difference is bounded: each interior normal
is strictly positive on the recession cone. Near the old anticanonical
vertex write $p=p_\sigma+\epsilon m$. All other original-cone
inequalities have positive constant slack on this bounded difference
and are inactive for small positive $\epsilon$. The change in global
normalized volume is therefore exactly
\[
 -\epsilon^4\,4!\operatorname{vol}_{M}(P_0\setminus P).
\]
One can compute it by truncating both local polyhedra beyond every
removed cap, with the same truncating facet. Facet pyramids in the
original lattice then give the volume difference. For example, the changes
$-277/300,-623/600$ also agree with direct global volume evaluations.
Different point centers are disjoint, so their fourth changes add.

All 14,204 combinations of the retained local lists are tested against
\[
 F_{\rm curve}^4+\delta_0+\delta_5+\delta_6=2.
\]
Exactly sixteen survive. Full global reconstruction checks all rays,
nonsimplicial cones, nef inequalities, Cartier indices and the required
intersection tuple $(20,20,16,8,2)$. The involution \eqref{eq:v102-involution} pairs their indices as
\[
 (0,1),\ (2,5),\ (3,9),\ (4,15),\ (6,7),\ (8,13),\ (10,11),\ (12,14).
\]
Every ray, coefficient and maximal cone is matched. Representatives and
their exact necessary section counts are
\[
\begin{array}{c|c|r|rrrr}
j&(a,b,c,d)&\operatorname{ind}(F)&
h^0(F)&h^0(2F)&h^0(3F)&h^0(4F)\\ \hline
0&(7,7,0,0)&2&6&20&50&105\\
2&(7,20,1,0)&2&6&20&50&105\\
3&(7,34,1,0)&2&6&20&50&105\\
4&(7,136,1,1)&4&6&20&49&104\\
6&(20,20,1,1)&2&6&20&50&105\\
8&(21,49,1,0)&6&6&19&49&103\\
10&(34,34,1,1)&2&6&20&50&105\\
12&(35,49,1,0)&6&6&19&49&103
\end{array}
\]
In the integral model list of \cite[\S6]{CA}, $j$ is the last integer in the occurrence label $\texttt{44404-}j$. The listed rays, maximal cones and support numbers specify the representative. See \cite[\S6, v07-102]{CA}. Exact box and interval counts agree;
all eight models also have $h^0(A+F)=38$.
The primitive semicontinuity bounds exclude $4,8,12$ and their partners.
Thus only $0,2,3,6,10$ remain up to the polarized involution.
Every family in this branch supplies the pair $\{44404,49974\}$,
hence a contraction on the enumerated 44404 side. Excluding its five
representatives exhausts the families realizing the pair.

\subsubsection{Full primitive rings and full center ideals}
For each of these five models the primitive polytope has denominator
two. Complete lattice counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
By the rational Ehrhart theorem already used in the common cover,
five values on each parity determine its degree-at-most-four
quasipolynomial. Thus the full Hilbert series is $(1-t^2)/(1-t)^6$.
This argument does not assume generation in degree one.

Give $a,b,c,d,e,f$ degree one and $z,y$ degree two. Write
$A_j$ for the full primitive ring of representative $j$. All have
the first three equations $b^2-ac,be-af,bf-ce$, and their last two are
\[
\begin{array}{c|cc|c}
\text{type}&F_3&F_4&\text{models}\\ \hline
0&ze-ab^2&zf-b^3&0\\
2&ze-ay&zf-by&2,3\\
6&za-d^2e&zb-d^2f&6,10.
\end{array}
\]
Here is an all-degree verification of these presentations. In the original
Kreuzer--Skarke section lattice $M$, with its given coordinate order, the degree-one augmented generators are obtained by adjoining
last coordinate one to
\[
\begin{array}{c|rrrr}
a&-1&-2&1&0\\b&-1&-1&0&0\\c&-1&0&-1&0\\
d&0&-1&0&0\\e&0&-1&1&0\\f&0&0&0&0.
\end{array}
\]
The two additional characters, of degree two, are
\[
\begin{array}{c|rrrr|rrrr}
\text{type}&\multicolumn{4}{c|}{z}&\multicolumn{4}{c}{y}\\ \hline
0&-3&-3&0&0&-1&-2&0&1\\
2&-4&-1&-2&-1&-3&0&-2&-1\\
6&1&-1&0&0&0&-1&0&1.
\end{array}
\]
All normalized generators lie in the actual primitive polytope and
include every vertex. Give the vectors in the displayed order $a,b,c,d,e,f,z,y$ the lifting
heights $(1,227,33,97,15,7,91,83)$ for types 0 and 2, and
$(41,225,6,100,40,84,1,86)$ for type 6.
For each independent five-vector subset solve $\ell(g_i)=h_i$ on the subset.
Retain it when $\ell(g_j)\geq h_j$ for all eight vectors.
In each type this gives five upper cones, all simplicial and unimodular. All 56 possible bases per type are tested. To see coverage,
maximize lifting height among nonnegative representations of a fixed
point of the section cone. Positive section degrees make this feasible
set bounded, and the maximum is attained on an upper face. The five
cones consequently cover the entire cone. Unimodularity makes every
lattice point a nonnegative integral sum of the eight generators.
The five bases for each lifting are listed in \cite[\S7.6]{CA}.

For lexicographic order $z,y,b,c,f,e,d,a$, add $ce^2-af^2$ to the
five displayed equations, and for type 6 also add $zce-d^2f^2$.
These belong to the original ideal by
\[
\begin{split}
ce^2-af^2&=f(be-af)-e(bf-ce),\\
zce-d^2f^2&=f(zb-d^2f)-z(bf-ce).
\end{split}
\]
All $15+15+21$ critical pairs reduce strictly to zero. The signed
least-common-multiple numerator is $(1-t^2)^3$, over six degree-one
and two degree-two variables. Its Hilbert series is therefore the
complete primitive series just established. The surjection onto the
whole semigroup ring is an isomorphism in every degree.
The coordinate transports from models $2$ to $3$ and $6$ to $10$,
acting on row vectors $(m,k)$, are respectively
\[
\begin{pmatrix}
1&0&0&0&0\\0&0&1&0&0\\0&1&0&0&0\\
0&-3&3&1&0\\0&-1&1&0&1
\end{pmatrix},\qquad
\begin{pmatrix}
1&0&0&0&0\\0&0&1&0&0\\0&1&0&0&0\\
0&0&0&1&0\\0&-1&1&0&1
\end{pmatrix}.
\]
Both are integral, degree-preserving and unimodular. They identify
the bases; the centers are computed separately.

The unique section of $4F-A$ gives the effective exceptional divisor
$E$. If the saved support heights are $h_i=-f_i$, its coefficients
are $e_i=\langle m_E,v_i\rangle-4h_i-1$. The complete degree-four
point sets determine $m_E$ uniquely. The full image faces show pure
surface support, with respectively $4,7,7,5,5$ components; this
does not discard embedded structure. For an augmented ring generator
$g_r=(m_r,k_r)$ put $B_{ir}=\langle m_r,v_i\rangle-k_rh_i$.
The full valuation ideal is
\[
 K_j=\langle x^u:B u\geq e\rangle\subset A_j.
\]
If $u$ is a componentwise minimal feasible standard monomial, deleting
an occupied coordinate violates some inequality with $B_{ir},e_i>0$.
Hence $u_r\leq\max_i\lceil e_i/B_{ir}\rceil$ on these positive entries.
Reduction preserves augmented character and all valuations, and every
divisor of a standard monomial is standard. This bounds generators in
\emph{all} degrees by the standard part of a finite box.

The resulting complete counts are
\[
\begin{array}{c|r|r|r|r}
j&\text{raw box size}&\text{standard box}&\text{feasible}&\text{minimal}\\ \hline
0&3184272&49140&39893&15\\
2&1783600&36400&30222&14\\
3&1188000&23595&18037&16\\
6&3175200&43740&33457&20\\
10&1707552&30624&23150&18.
\end{array}
\]
The raw boxes are not materialized. Independent standard-form
enumerations agree, and every higher-degree minimum has a recorded
nonnegative character factorization by one of the following nine
quartics. In the order $Q_0,\ldots,Q_8$ they are
\begin{align*}
 Q^{(0)}&=(y^2,zy,d^2y,cey,c^2z,bdy,afy,acy,aby),\\
 Q^{(2)}&=(ac^3,yd^2,yfa,yca,yce,yba,ybd,zca,zy),\\
 Q^{(3)}&=(bca^2,yd^2,yfa,yca,yce,ybd,ybc,zbc,zy),\\
 Q^{(6)}&=(c^3e,yfa,yfd,yfe,yf^2,yca,yce,y^2,zy),\\
 Q^{(10)}&=(cfa^2,yfd,yfe,yf^2,yce,ycf,ybc,y^2,zy).
\end{align*}
For example the six higher minima in model 0 satisfy
\[
\begin{array}{lll}
abc^3=(c^2z)f,&a^2c^3=(c^2z)e,&ac^4e=(c^2z)f^2,\\
a^3c^2f^2=(c^2z)e^3,&a^4cf^4=(c^2z)e^5,&a^5f^6=(c^2z)e^7.
\end{array}\] Equality of augmented exponents proves
each factorization in the established semigroup algebra. The even
Veronese and Proposition~\ref{prop:center-ideal} identify these entire
ideals with the actual scheme centers.

The six opposite sections, in order $R_0,\ldots,R_5$, are
\begin{align*}
R^{(0)}&=\langle a^2cy^2,acdy^2,acey^2,abcy^2,zcy^2,zby^2\rangle,\\
R^{(2)}&=\langle y^2ca^2,y^2cda,y^2cea,y^2bca,zyc^2a,zybca\rangle,\\
R^{(3)}&=\langle y^2cda,y^2cfa,y^2c^2a,y^2bca,zyc^2a,zybca\rangle,\\
R^{(6)}&=\langle y^2f^2a,y^2f^2d,y^2f^2e,y^2cfa,y^2cfe,y^2c^2e\rangle,\\
R^{(10)}&=\langle y^2f^2d,y^2f^3,y^2cfa,y^2cfe,y^2cf^2,y^2c^2e\rangle.
\end{align*}
They are the entire valuation section spaces in degree seven.
Let $M$ be the free rank-six module of opposite sections over the
base DVR, with uniformizer $\tau$. Ordinary restriction
(Lemma~\ref{lem:ordinary-restriction}) and the exact sequence for
multiplication by $\tau$ give an injection
\[
 M/\tau M\lhook\joinrel\longrightarrow H^0(W,\OO_W(2A-F)).
\]
Both sides have dimension six. Thus the reduced map is an
isomorphism, and the kernel of restriction from $M$ is $\tau M$.
All six sections lift.
Their products with degree-one sections complete the 41 independent
quartic pair products to the required 45-dimensional space $H$.

\subsubsection{The necessary charts and the three generation obstructions}
For each model use the complete chart of Section~\ref{sec:pair-charts}:
there are $3\cdot20+2\cdot50=160$ base, $9\cdot96=864$ center,
and $6(540-6)=3204$ opposite coefficients, altogether 4,228.
Every completed family has a normalized presentation here by
Lemma~\ref{lem:canonical-pair-lifts}. Flat base and center rank conditions
are imposed through degree sixteen, and through degree
eighteen for the certificate chosen for model 10. For each model the original-generator syzygies, their projections and the selected rows are printed in \cite[\S7.6]{CA}. Base and center syzygies are reduced in their respective quotients. The product conditions have 81, 900 and
1035 columns with ranks $45,300,381$, in degrees $8,10,16$.
For model 2 also use the 270 and 405 columns of $A_1H$ and $QH$,
with ranks $136,149$. Every derivative includes the moving-base
correction and projects off the entire central product span.

The following exact positive-block certificates use only these
necessary equations and genuine coordinate gauges. Coefficient weights
are tail weight minus central-generator weight throughout.
\[
\begin{array}{c|c|r|r|r|c}
j&\text{variable weight}&\text{positive coefficients}&\text{blocks}&
\text{gauges}&|\det|\\ \hline
0&w(y)=1&63&32&1&1,2\\
6&w(y)=1&63&40&1&1,2\\
3&(1,0,0,-1,-1,0,0,1)&1514&446&17&1,2,3
\end{array}
\]
Unlisted variable weights are zero. The last row uses variable order
$(z,y,b,c,f,e,d,a)$. All 4,228 coefficient positions,
including the nonpositive ones, are retained. See \cite[\S7.6]{CA}.
The row sources and coordinate derivatives use the conventions given there.

For models 0 and 6 the sole positive coordinate direction is
$z\mapsto z+hy$. The coefficient gauges are respectively the
$ey$ and $ay$ coefficients in $F_3$, with derivative one in $h$.
For model 3 the seventeen controls replace a variable by itself plus
a same-degree monomial omitting that variable. They are elementary
polynomial automorphisms; their gauge Jacobian blocks have determinants
in $\{-1,1,2,3\}$. Lemma~\ref{lem:gauge} chooses the parameters along
every actual completed arc and renormalizes its generators. The
checked positive square blocks then give Lemma~\ref{lem:positive}:
all positive coefficients vanish at every order.

For 0 and 6 every lifted base equation consequently omits $y$.
The actual generic primitive ring is thus a polynomial extension
$K[a,b,c,d,e,f,z]/(F_0,\ldots,F_4)[y]$, with $\deg y=2$.
For 3, the coefficients of $z$ in the three quadratic relations
have positive weights $1,1,2$ and vanish; the two cubic equations
cannot give a degree-two relation. In each case the degree-two
class of the indicated variable remains independent of products of
degree-one sections. This contradicts the actual generic smooth
quadric's section ring $K[x_0,\ldots,x_5]/(q)$, which is generated in
degree one. The polarized partners $1,7,9$ are excluded as well.

\subsubsection{Model 10: a square in the actual restriction kernel}
For model 10 use $w(y)=-1$ and all other variable weights zero.
The complete positive domain has 3,624 coefficients in 956 blocks.
Its 3,605 selected necessary rows comprise 651 pair, 2,952 coupling,
and two rows from $\Sym^2H$ in degree sixteen. Both are labeled
\texttt{P.2.1025} in \cite[\S7.6]{CA}. With zero-based indexing,
column 1025 pairs pivot 41 with itself. Pivot 41 of map 0 is column 45,
the first product $aR_0$ after the 45 quartic pairs. Thus both rows
differentiate the column $(aR_0)^2$ using the rank bound
$\dim H^2\leq381$ from the preceding subsection. Among the 22 printed substitutions there
are three repeated images, from $ac=b^2$, $af=be$ and $bf=ce$ in the base.
The nineteen independent controls are
$y\mapsto y+hm$, where $m$ ranges over all nineteen standard degree-two
base monomials other than $y$. These omit $y$ and are automorphisms.
The selected gauges are coefficients of $Q_1$; all gauge Jacobians
have determinant one. Appending them gives square blocks with
absolute determinant one or two. 

After the genuine coordinate normalizations, Lemma~\ref{lem:positive}
kills every positive coefficient. In particular the normalized
generator has the literal form $Q_7=y^2$: its 96 possible complement
terms contain at most one $y$, giving 84 coefficients of weight two
and twelve of weight one, all zero.

This implies a contradiction on the \emph{generic center}.
Let $M$ be the line bundle on the contracted base with pullback
$\OO(2P)$. Proposition~\ref{prop:center-ideal} and projection formula
identify $K_{2r}$ with the kernel of restriction of $M^r$ sections to
the actual center. Since the central ideal has no degree-two sections,
ordinary restriction and Nakayama give $K_2=0$ on the completed family.
The new coordinate $y$ is a member of a free degree-two standard basis,
so its restriction to the generic center is nonzero. Its square is
zero there because $Q_7=y^2\in K_4$. Choose a trivializing open subset of $M$ on which the restricted
section is nonzero. There it is a nonzero function whose square
vanishes. This contradicts reducedness of the smooth generic center. This argument uses a geometric
restriction kernel, not a possibly unsaturated coordinate quotient.
It excludes model 10 and its polarized partner 11.

\subsubsection{Model 2: an exact rescaling and a persistent embedded point}
The complete necessary tangent calculation for model 2 has 1,204
character blocks. There are 82 degree-preserving candidate substitutions.
The kernel of the selected necessary rows has dimension 107, and the
coordinate substitutions span a 70-dimensional subspace. Seventy coefficient gauges have genuine controls:
each is an elementary same-degree substitution omitting its own
variable, or multiplication of a variable by $1+h$. Their Jacobian
blocks have determinants $-1,1,2,6$. After these actual changes of
coordinates, 37 coefficient functions form a dual basis on the
kernel after imposing the gauges. Equality with the actual tangent space is
unnecessary: Lemma~\ref{lem:characters} expresses every coefficient
as a homogeneous formal series in these functions, with any further
equations retained.

For $w(z)=w(y)=1$ and all other variable weights zero, their support is
one coordinate $g$ of weight one, two $h_A,h_B$ of weight minus one,
and 34 coordinates $q$ of weight zero. The full characters are
\[
\begin{split}
\chi(g)&=(-2,1,-2,-1;0),\\
\chi(h_A)&=(-1,-1,1,1;0),\qquad
\chi(h_B)=(0,0,1,1;0).
\end{split}
\]
In the coefficient dictionary of \cite[\S7.6, model 2]{CA}, $g$
is the $fz^3$ coefficient of the sixth opposite section
($R_5$, column 3697, numbered from zero). Normalize its kernel
vector to have entry $+1$ there. On the central fiber $fz=by$, hence
$fz^3=bz^2y$. Replacing this complement vector by $bz^2y$ has
unit change-of-basis determinant over the DVR since the two reduce to
the same vector. The complete support check finds exactly eleven
coefficient positions with character $k\chi(g)$ for $k>0$, all with
$k=1$, and none with $k\geq2$. See \cite[\S7.6]{CA}.

On any completed family $g$ is nonzero in the fraction field.
Otherwise every positive coefficient vanishes, and neither $z$ nor
$y$ can occur in a quadratic base relation, contradicting generation
in degree one on the generic quadric. Write the completed DVR as
$V=\C[[\tau]]$. For a coefficient $x$ of weight $w$ its homogeneous
series has terms $g^a h^b q^c$ with $a-|b|=w$. The generic graded
coordinate action with parameter $g^{-1}$ transforms it to
\begin{equation}\label{eq:v102-rescaling}
 g^{-w}x=\sum_{a,b,c}\lambda_{a,b,c}(gh)^bq^c.
\end{equation}
This is a well-defined formal series in $H=(gh_A,gh_B)$ and $q$:
for fixed $b,c$ the old exponent is uniquely $a=w+|b|$, and each
bounded new degree has finitely many terms. These new parameters
lie in the maximal ideal of $V$. Thus every transformed coefficient
extends over $V$, for any order of vanishing of $g$. Its residue is
determined by the eleven linear pure-$g$ terms just checked.

On the pure-$g$ family the equations $ze=ay$ and $zf=by$ persist.
In appendix order the six opposite increments per unit $g$ are
\[
 (ez^2y,\ dzy^2,\ ezy^2,\ fz^2y,\ cz^2y,\ fz^3).
\]
Those two equations identify them term by term with the increments in
the following special presentation at $g=1$:
\begin{align*}
 F&=(b^2-ac-z,\ be-af,\ bf-ce-y,\ ze-ay,\ zf-by),\\
 Q&=(ac^3+zc^2,\ yd^2,\ yfa,\ yca,\ yce+y^2,\\
   &\hspace{21mm}yba,\ ybd,\ zca+z^2,\ zy),\\
 R&=\langle y^2ca^2+zy^2a,\ y^2cda+zy^2d,\ y^2cea+y^3a,\\
   &\hspace{14mm}y^2bca+zy^2b,\ zyc^2a+z^2yc,\ zybca+z^2yb\rangle.
\end{align*}
Eliminating $z=b^2-ac$ and $y=bf-ce$ leaves the ordinary quadric
$be-af=0$. The generic pair is preserved by the graded coordinate
change, even though these special equations describe a singular pair.

The special point is flat in all degrees for the required comparison.
For the order (section degree, fourth character, lexicographic tuple),
the six-element base and twenty-element pair bases have exactly the
old monic leading terms. This is a well-order because each positive
section degree contains finitely many monomials. Reduce critical pairs in the base and center ideals separately and express each basis in the original generators.
All 2,691 product columns lie in the selected spans of ranks
$45,300,381,136,149$, with 1,011 unit-triangular selected leaders.
The character shifts in these identities are nonnegative
pure-$g$ shifts. 
The same initial ideals give the complete special Hilbert functions.
The preserved generic pair has those functions too. Each
graded quotient over the DVR is finite, with special dimension equal
to generic rank, and is therefore free. Taking relative $\Proj$
(or its even Veronese) produces a flat projective family of centers
with the preserved generic center.

On the chart $c=1$, eliminate $a=b^2-z$ and $e=bf-y$, and write
$q=fz-by$. The other base equations become $q,bq,q$, and the nine
center equations become, in their order,
\[
\begin{gathered}
b^2,\ yd^2,\ yfb^2-f(yz),\ yb^2-yz,\ ybf,\\
yb^3-b(yz),\ ybd,\ zb^2,\ yz.
\end{gathered}
\]
Their full ideal is exactly
\[
 (fz-by,b^2,yz,ybf,ybd,yd^2).
\]
These generators are $F_1,Q_0,Q_8,Q_4,Q_6,Q_1$, respectively.
The displayed formulas prove the other containment, without saturation
or approximation.
At their common origin the completed special ring is
\[
 R=\C[[b,f,y,z,d]]/(fz-by,b^2,yz,ybf,ybd,yd^2).
\]
The element $\sigma=by$ is nonzero: the homogeneous degree-two
relations do not contain it. Every variable kills it; in particular
$by^2=f(yz)-y(fz-by)=0$. Set $T=\C[[f,y,z,d]]$. Monomial normal forms
give the module decomposition
\[
 R/(\sigma)=T/(fz,yz,yd^2)\ \oplus\ bT/(y,fz).
\]
The first summand has the explicit free resolution
\[
0\longrightarrow T^2
\xrightarrow{\left(\begin{smallmatrix}y&0\\-f&d^2\\0&-z\end{smallmatrix}\right)}
T^3\xrightarrow{(fz,yz,yd^2)}T\longrightarrow T/(fz,yz,yd^2)
\longrightarrow0.
\]
Indeed, reducing a relation modulo $y$, then modulo $z$, expresses it
as a combination of those two columns; the first and third rows
also prove injectivity on the left. Two depth-lemma applications give
depth at least two. Its minimal primes $(f,y),(y,z),(z,d)$ have height
two, and the second summand is a codimension-two complete intersection.
Since $b^2=0$, the extended $T$-maximal ideal has radical the full
maximal ideal. Local cohomology and
$0\to\C\sigma\to R\to R/(\sigma)\to0$ now give
\[
 \dim R=2,\qquad H^0_{\mathfrak m}(R)=\C\sigma,
 \qquad H^1_{\mathfrak m}(R)=0.
\]

The generic center is geometrically integral. Near the marked
candidate it is smooth, and proper flat semicontinuity gives generic
$h^0(\OO)=1$; after field extension smoothness and connectedness imply
integrality. Each affine algebra of the normalized flat family injects
into its generic domain, so the total center is integral. At the
displayed point its local ring is an excellent local domain of dimension
three. Its completion is reduced and equidimensional, as justified
in Section~\ref{subsec:v898}; it need not be a domain. Lemma
\ref{lem:embedded-point-persistence} would give it an associated prime
with one-dimensional quotient, a contradiction. Model 2 and its
polarized partner 5 are excluded. This completes the integral branch.

\subsubsection{The separate \texorpdfstring{$\Q$}{Q}-Cartier branch}
The common cover in Section~\ref{sec:finite-domains} leaves masks 1 and
2, with a checked integral polarized isomorphism. Use mask 1, which has
26 rays and nef primitive $F$ of Cartier index two. These mask indices
are independent of the preceding integral-model indices.
Its full primitive algebra is
\[
 A_{\rm q}=\C[a,b,c,d,e,f,z]/(bd-ae,af-ce),
 \qquad\deg(a,b,c,d,e,f,z)=(1,1,1,1,1,1,2).
\]
Here is a direct check of fullness. A term order with relatively prime
leaders $bd,af$ gives a squarefree initial ideal, hence a reduced
quotient. After inverting $a$ one eliminates $e=bd/a$ and
$f=bcd/a^2$, obtaining a domain. A prime over the two equations
containing $a$ contains one of $b,d$ and one of $c,e$, and has height
at least three. By the height bound for a two-generated ideal
\tagref{0BBZ}, it cannot be minimal. There is therefore one minimal
prime, and the reduced quotient is a domain of dimension five.
For reproducibility the augmented characters $(m,d)$, in order
$a,b,c,d,e,f,z$, are
\[
\begin{array}{rrrr|r}
-2&-1&0&0&1\\-2&0&-1&0&1\\-1&-1&0&0&1\\
-1&-1&1&0&1\\-1&0&0&0&1\\0&0&0&0&1\\-5&0&-2&-1&2
\end{array}
\]

The seven augmented character vectors have rank five and their 21
maximal minors have gcd one. The map to the semigroup subalgebra has
prime kernel of height zero and is injective. Its Hilbert series is
$(1-t^2)/(1-t)^6$, equal to the full section series: the denominator-two
polytope has the same ten counts displayed above. The inclusion is
therefore surjective in every degree.

Its own complete center and opposite section systems are
\begin{align*}
 Q_{\rm q}&=(z^2,e^2z,dez,cfz,cez,aez,adz,ab^2e,a^2z),\\
 R_{\rm q}&=\langle ce^2z^2,ae^2z^2,adez^2,acez^2,abez^2,a^2ez^2\rangle.
\end{align*}
The all-degree exponent bound is $(10,4,12,10,10,12,2)$ in variable order $a,b,c,d,e,f,z$.
The standard monomials avoid $bd$ and $af$. The two disjoint choices
$(a=0)$ or $(a>0,f=0)$, and $(b=0)$ or $(b>0,d=0)$, give
$(13+10)(11+4)13\cdot11\cdot3=148,005$ standard box elements.
Of these, 126,379 satisfy all exceptional valuation inequalities and
seventeen are componentwise minimal. With $P=ab^2e$, the eight higher
ones factor as
\[
\begin{array}{llll}
b^2ce^2=Pf,&a^2be^2=Pd,&abce^3=Pdf,&a^3e^3=Pd^2,\\
bc^2e^4=Pdf^2,&a^2ce^4=Pd^2f,&ac^2e^5=Pd^2f^2,&c^3e^6=Pd^2f^3.
\end{array}
\]
The full center ideal follows, with its even-Veronese scheme
interpretation. The exceptional-square dimensions in degrees
zero through eight are $0,0,0,0,0,0,1,6,45$; in particular degree
six does not vanish. 

The first-stage table and parameter line in \cite[\S7.6]{CA} use zero secondary weight. Both that first-stage basis and the basis in the order below have nineteen members. Use the monomial order given successively by section degree, the dot
product with $(2,3,1,3,1,2,0)$ and lexicographic order on
$(a,b,c,d,e,f,z)$, taking the greatest monomial as leader. The
spatial characters of these seven variables, in the same order, are
\[
\begin{array}{c|rrrrrrr}
 & a&b&c&d&e&f&z\\ \hline
 m_1&-2&-2&-1&-1&-1&0&-5\\
 m_2&-1&0&-1&-1&0&0&0\\
 m_3&0&-1&0&1&0&0&-2\\
 m_4&0&0&0&0&0&0&-1
\end{array}
\]
The section degree is the last coordinate of the augmented character.
Give $z$ weight one and every degree-one variable weight zero.
The necessary chart has 4,108 coefficients, of which 50 are positive
and 4,058 nonpositive. Its nineteen-element complete pair basis has
171 strict critical-pair representations, maximal relation degree
thirteen, and literal representations of all eleven original generators.
All five product maps are used, with ranks $45,300,381,136,149$.
Thirty square blocks, reconstructed from the syzygies and
all 2,691 product columns, cover 49 positive variables. The sole
positive kernel coordinate is $\alpha$, the coefficient of $z$ in
$F_0=bd-ae$. All positive coordinates have weight one.

Homogeneous implicit elimination expresses the other positive
coordinates $u$ as series $\Phi(\alpha,v)$ of order at least two,
where every $v$ has nonpositive weight. Every monomial contains
$\alpha$, so $u=\alpha\Psi$ with $\Psi$ in the maximal ideal.
On an actual family $\alpha\ne0$ generically: otherwise all positive
coefficients vanish and $z$ remains an independent degree-two
generator. Rescale a coefficient of weight $w$ by $\alpha^{-w}$.
Then $\alpha$ becomes one, $u$ becomes $\Psi$, and all nonpositive
coordinates extend with residue zero. This is a graded generic
coordinate substitution for any order of vanishing of $\alpha$.
The exact special base is
\[
 bd-ae+z=0,\qquad af-ce=0,
\]
with the same $Q_{\rm q},R_{\rm q}$. Old and new complete monic
Gr\"obner bases have the same initial ideal, with 171 strict
critical-pair checks on each side and all nineteen memberships.
All five product ranks agree. Special and actual generic Hilbert
functions coincide in every degree, so the extended degreewise finite
DVR quotients are free. The resulting flat projective pair preserves
the generic quadric and center.

Eliminate $z=Z=ae-bd$. The new ordinary pair is $q=af-ce$ with
$Q_{\rm q}[Z/z],R_{\rm q}[Z/z]$. We use the substituted polynomials
as lifts of the opposite generators and determine their pivots after
central reduction by $q$. In the moving quotient the two choices
of lifts differ by multiples of the variation of $q$, as in
Lemma~\ref{lem:canonical-pair-lifts}. The monomial order is the
restriction of the order above to $a,\ldots,f$. The residual character
of a spatial character $m$ is
$p(m)=(m_1-2m_4,m_2+m_4,m_3-2m_4)$; the functional below is
$p_2-p_1$. Its represented Gr\"obner basis has 22 members (18 after reduction) and 231 strict critical pairs, with all original
generators split off by scalar representations; maximal relation degree
is thirteen. Use the full ordinary 4,088-coefficient chart through
degree sixteen and weights
\[
 (w(a),w(b),w(c),w(d),w(e),w(f))=(1,2,0,0,1,0).
\]
It retains 918 positive and 3,170 nonpositive coefficients.
The 153 positive blocks have 918 selected rows: ten gauge, 196 pair
and 712 product rows. Their determinant distribution is
\[
\begin{array}{c|rrrrr}
\det&-2&-1&1&2&4\\ \hline
\text{blocks}&2&30&117&2&2.
\end{array}
\]
The largest block has 32 columns. The ten gauges are realized by
elementary linear changes of coordinates; their eight Jacobian blocks
have determinants $-1,1,2$. The full eleven positive linear controls
have rank ten, and the chosen ten normalize precisely these gauges.
All full-polynomial product derivatives include the variation of $q$.
See \cite[\S7.6 and \S8, M20]{CA}.

Lemmas~\ref{lem:gauge} and \ref{lem:positive} now kill every positive
coefficient on any normalized actual arc. The coefficients of
$ab,b^2,bc,bd,be,bf$ in $q$ have weights $2,3,1,1,2,1$, respectively;
all vanish identically. The generic quadric consequently omits
$b$ and is singular at $[0:1:0:0:0:0]$. Its required smoothness gives
the contradiction for both $\Q$-Cartier masks.

\begin{targetconclusion}\label{prop:v102-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-102.
\end{targetconclusion}
\begin{proof}
In the non-$\Q$-Cartier branch both complementary classes occur, so
the oriented cover is exhaustive. Representatives $4,8,12$ fail
necessary section bounds; $0,6,3$ fail generic generation in degree
one; 10 forces a square-zero nonzero generic section; and 2 violates
the embedded-point persistence lemma. The eight explicit polarized
pairings cover all sixteen models. The separate $\Q$-Cartier cover and
singular-quadric contradiction exclude the other branch. All
normalizations preserve the generic pair and allow arbitrary
ramification, so the argument applies to the original full definition.
\end{proof}
\subsection{The target v08-075: a quadric missing one variable}
\label{subsec:v75}

The two integral-pushforward branches have different full weighted
section rings. The non-$\Q$-Cartier branch cannot lose its degree-two
generator. The other branch reduces, preserving the actual generic
pair, to an ordinary quadric whose formal deformations remain singular.
The model and equation tables are in \cite[\S6, \S7.7 and \S8, M21]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,0,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
19300 & $(0,0,0,2,2,1,0,0,1,2)$ & 19734 & 25\\
19734 & $(0,0,0,0,0,1,2,2,1,2)$ & 19300 & 31\\
\bottomrule\end{tabular}\end{center}

Every hypothetical family in this branch has both complementary
classes. Choose the actual quadric contraction whose pushforward is
19300 \emph{before} constructing its adapted model. No assertion that
the two separately adapted models coincide is required.
The old surface energy is $8/3$, and the maximum exceptional correction
is $4/3$. Equality in Lemma~\ref{lem:strict-energy} forces the complete
surface profile. The only nonzero profiles, at old centers $(6,8)$
and $(7,8)$, have lattice length three, dual degree one and gains
$(0,1/3,2/3,0)$. Their two extracted rays are
$(1,-1,1,-1)$ and $(1,-1,1,1)$, with coefficient zero.
The other fifteen profiles are zero. The twelve-ray reference has
Cartier rank three and $(AF^3,F^4)=(10,6)$.

The maximal admissible curve roof has $AF^3=8$, the required value.
The strict fixed-old-height comparison in
Proposition~\ref{prop:maximal-curve-bound} therefore forces that roof.
Its two added rays are $(-1,0,0,-1),(-1,0,0,0)$, again with coefficient
zero. This comparison requires neither a morphism between the compared
models nor nefness on the intermediate references. For orientation
19734 the corresponding lower bound is six and is inconclusive;
the choice of 19300 is why that calculation is unnecessary here.

The complete remaining boundary inventory leaves only two point rays,
$(0,0,0,-1)$ and $(0,0,0,1)$, each with coefficient zero. The other
intervals are empty. In subset order neither, second, first, both,
the fourth intersections are $4,2,2,0$. Only the middle two have the
required intersection and Cartier rank two. They are polarized
isomorphic under the unimodular involution
\begin{equation}\label{eq:v75-involution}
 (x,y,z,w)\longmapsto(x,y,z,x-y-2z-w),
\end{equation}
with zero principal shift. Choose the model with $(0,0,0,1)$.
It has fifteen rays, twenty maximal cones, nef $F$ of Cartier index
two, and intersection tuple $(20,20,16,8,2)$.
See \cite[\S6, v08-075]{CA}.
The support characters and the sections of the first two multiples determine nefness and the Cartier
index on the final models, as required for
Proposition~\ref{prop:nef-contraction}.

For the $\Q$-Cartier branch, the common model cover gives just masks
1 and 2, identified by an integral polarized isomorphism. Its chosen
mask-1 model has 25 rays and 28 maximal cones, with $F$ nef of Cartier
index two. Its contracted polarized base is transported from the
full $\Q$-Cartier base in Section~\ref{subsec:v102} by
\[
 M=\begin{pmatrix}
 1&1&0&0\\1&0&0&0\\1&0&1&0\\1&0&0&1
 \end{pmatrix},\qquad u=0.
\]
In the original Kreuzer--Skarke coordinates this is a column-vector
map from the v07-102 contracted fan to the v08-075 contracted fan,
$N_{102}\to N_{75}$. Thus a section character $m$ of the former has
character $M^{-\mathsf T}m$ on the latter.
The integral transport includes the degree-two generator.

\subsubsection{Full rings and the two scheme centers}
The full primitive rings, with $\deg(a,\ldots,f)=1$ and $\deg z=2$, are
\begin{align}
 A_{\rm q}&=\C[a,b,c,d,e,f,z]/(bd-ae,af-ce),\label{eq:v75-rings}\\
 A_{\rm n}&=\C[a,b,c,d,e,f,z]/(af-be,ce-d^2).\nonumber
\end{align}
Their own augmented characters are
\[
\begin{array}{c|rrrrr|rrrrr}
&\multicolumn{5}{c|}{A_{\rm q}}&\multicolumn{5}{c}{A_{\rm n}}\\ \hline
a&-1&-1&0&0&1&-1&-2&1&0&1\\
b&0&-1&-1&0&1&-1&-1&0&0&1\\
c&-1&0&0&0&1&0&-1&-1&0&1\\
d&-1&-1&1&0&1&0&-1&0&0&1\\
e&0&-1&0&0&1&0&-1&1&0&1\\
f&0&0&0&0&1&0&0&0&0&1\\
z&0&-2&-2&-1&2&-1&-2&0&1&2
\end{array}
\]
The first full-ring assertion follows by the stated polarized transport.
For the second, the coprime squarefree leaders $af,ce$ give a reduced
complete intersection. After inverting $e$, eliminate
$b=af/e,c=d^2/e$, obtaining a polynomial Laurent domain. A prime
containing $e$ and both relations must contain $d$ and either $a$ or
$f$, hence has height at least three. A minimal prime of this
two-generator ideal has height at most two, so none disappears on
inverting $e$. Reducedness now proves that the original quotient is
a domain, of dimension five. The augmented vectors $a,b,c,d,z$ have
determinant $-1$. Thus its monomial map to the full section algebra
is injective, since its image also has dimension five.

To prove surjectivity in every degree, the exact section polytope has
denominator two. Independent interval and box counts in degrees zero
through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The Ehrhart quasipolynomial has degree at most four and period dividing
two. For even $k$ the values at $0,2,4,6,8$ determine its polynomial;
for odd $k$ use $1,3,5,7,9$. On both progressions the result is
$(k+1)(k+2)^2(k+3)/12$, the coefficient of
$(1-t^2)/(1-t)^6$. The coprime-leader complete intersection has that
same full Hilbert series; hence the injective map is onto in every
degree. Odd non-Cartier degrees are included. The lattice-point inequalities on the two models are given in \cite[\S6]{CA}.

For clarity, the model divisor data are printed in full. The
first ten rows are shared original rays; $f$ denotes the coefficient
of $F$ and $e$ that of its effective exceptional divisor $E$.
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&e_{\rm q}&f_{\rm n}&e_{\rm n}\\ \hline
-1&-1&-1&-1&0&6&0&4\\
-1&-1&-1&3&0&2&0&8\\
-1&-1&1&-1&0&2&0&4\\
-1&1&-1&-1&1&4&2&4\\
-1&1&-1&1&1&2&2&6\\
-1&1&0&-1&1&2&1&0\\
1&-1&-1&-1&1&8&0&0\\
1&-1&-1&5&1&2&0&6\\
1&-1&2&-1&1&2&1&4\\
1&1&1&-1&2&2&2&0
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&e_{\rm q}\\ \hline
-1&0&-1&-1&0&3\\
-1&0&-1&2&0&0\\
0&-1&-1&-1&0&5\\
0&-1&-1&4&0&0\\
0&1&0&-1&1&1\\
0&1&0&0&1&0\\
1&0&0&-1&1&3\\
1&0&0&2&1&0\\
-1&0&0&-1&0&1\\
-1&0&0&0&0&0\\
0&-1&1&-1&0&1\\
0&-1&1&0&0&0\\
1&0&1&-1&1&1\\
1&0&1&0&1&0\\
0&0&0&-1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm n}&e_{\rm n}\\ \hline
1&-1&1&-1&0&0\\
1&-1&1&1&0&2\\
-1&0&0&-1&0&0\\
-1&0&0&0&0&1\\
0&0&0&1&0&0
\end{array}
\]
These give the full scheme-center ideals and opposite spaces
\begin{align*}
 Q_{\rm q}&=(z^2,efz,dfz,cfz,cez,b^2ce,aez,adz,acz),\\
 R_{\rm q}&=\langle cefz^2,ce^2z^2,cdez^2,c^2ez^2,bcez^2,acez^2\rangle,\\
 Q_{\rm n}&=(z^2,d^2z,bfz,bez,bdz,b^2z,acz,ac^3,abz),\\
 R_{\rm n}&=\langle bd^2z^2,b^2ez^2,b^2dz^2,ac^2z^2,abcz^2,ab^2z^2\rangle.
\end{align*}
Here $Q=\bigoplus_{k\geq0}H^0(W,kF-E)$ and
$R=H^0(W,7F-2E)$. Proposition~\ref{prop:center-ideal}, using the
Cartier double, identifies the sheafification of $Q$ with the actual
central center, including its embedded and nonreduced structure.

Here is the finite all-degree generation check. Compute the generator
orders $B_{ij}=\langle m_j,v_i\rangle+\deg(m_j)f_i$ from the tables.
A componentwise-minimal feasible standard monomial $x^r$ satisfies
$Br\geq e$. Deleting any occupied variable violates some inequality,
so its exponent is at most
$\max_{i:e_i>0,B_{ij}>0}\lceil e_i/B_{ij}\rceil$.
The complete bounds and counts are
\[
\begin{array}{c|c|r|r|r}
&\text{caps in }a,b,c,d,e,f,z&\text{raw}&\text{standard}&\text{minimal}\\ \hline
\rm q&(8,4,6,6,6,8,2)&416745&27489&14\\
\rm n&(4,4,4,8,2,4,2)&50625&8505&15
\end{array}
\]
Besides the nine quartics, the higher minimal monomials factor as follows:
\[
\begin{array}{c|c|c}
&\text{higher monomial}&\text{quartic times factor}\\ \hline
\rm q&c^3e^5&b^2ce(d^2f^2)\\
&bc^2e^3&b^2ce(df)\\
&ac^2e^4&b^2ce(d^2f)\\
&abce^2&b^2ce(d)\\
&a^2ce^3&b^2ce(d^2)\\ \hline
\rm n&bd^6&ac^3(e^2f)\\
&bcd^4&ac^3(ef)\\
&bc^2d^2&ac^3(f)\\
&ad^6&ac^3(e^3)\\
&acd^4&ac^3(e^2)\\
&ac^2d^2&ac^3(e)
\end{array}
\]
Thus the full ideals are generated in degree four. Closure under the
two base rules gives respectively 14 and 18 monomial members; all
28 and 36 mixed critical pairs reduce. The resulting full initial
ideals have 16 and 17 minimal generators. Inclusion-exclusion over
their complete least-common-multiple subsets gives in both cases
\[
 \operatorname{Hilb}(A/Q,t)=\frac{1+3t+5t^2+7t^3}{(1-t)^3}.
\] In each branch $Q^2$ has degree-eight
rank 41; adding $A_1R$ raises it to 45. These opposite spaces
must therefore be retained in every subsequent chart.

\subsubsection{The complete weighted charts}
Use section degree, secondary weights $(2,3,1,3,1,2,0)$ for the
$\rm q$ branch and $(3,1,2,1,2,3,0)$ for the $\rm n$ branch, and then
lexicographic exponents. The graph complements have dimensions
$\dim T_2=20$, $\dim U_4=96$ and $\dim T_7=540$.
Section~\ref{sec:pair-charts} therefore gives
$2\cdot20+9\cdot96+6(540-6)=4108$ coefficients in each full chart.
Degreewise graded Nakayama lifts all seven base generators, both
relations and all nine center quartics from the special fiber;
freeness of the actual quotients gives the corresponding assertion
for relation modules. The six opposite sections have a unit central
minor. Thus every actual family belongs to this full chart.

Give $z$ auxiliary weight one and all other variables weight zero.
There are 50 positive coefficients, all of weight one, and all 4058
nonpositive coefficients remain present. For the rationally Cartier center we use here the secondary order of the parameter line in \cite[\S7.7]{CA}; the first-stage list with secondary weight zero has 17 members. The represented center bases
have 16 and 20 members, with 120 and 190 strict critical pairs of
maximum degrees 12 and 13. All original-generator syzygies therefore
give necessary rows within the degree-16 chart. Their positive
derivatives vanish. The remaining product conditions use the five maps
\[
\begin{array}{c|c|r|r}
\text{degree}&\text{products}&\text{columns}&\text{rank}\\ \hline
8&Q^2+A_1R&81&45\\
10&H T_2&900&300\\
16&H^2&1035&381\\
9&A_1H&270&136\\
12&QH&405&149
\end{array}
\]
where $H$ is the moving 45-dimensional degree-eight span. Their
actual containing saturated modules are those of
Lemma~\ref{lem:saturated-products}; central unit minors give the
necessary upper-rank equations. All 2691 products and 1680 duplicate
relations are retained. For a relation $P_i-P_j=h_0F_0+h_1F_1$,
differentiate and subtract $h_0\delta F_0+h_1\delta F_1$, then
project off the entire central span. This allows both base quadrics
to move.

The exact positive certificates have the following sizes:
\[
\begin{array}{c|r|r|r|r|c}
&\text{rows}&\text{rank}&\text{square blocks}&\text{largest}&\text{determinants}\\ \hline
\rm q&771&49&30&8&-1,1\\
\rm n&789&50&33&4&-1,1,2
\end{array}
\]
 See \cite[\S7.7 and \S8, M21]{CA}.

For $A_{\rm n}$, Lemma~\ref{lem:positive} kills every positive
coefficient to all orders. In particular both lifted quadrics omit
$z$. Their full generic algebra is then
\[
 \bigl(K[a,b,c,d,e,f]/(F_0,F_1)\bigr)[z],\qquad \deg z=2.
\]
Its degree-two element $z$ lies outside the products of degree-one
elements, contradicting the smooth generic quadric algebra.
This uses generic degree-one generation only; no such property was
specialized to the toric fiber. The whole non-$\Q$-Cartier branch is
excluded.

\subsubsection{An exact normalization of every remaining actual family}
For $A_{\rm q}$ the sole positive kernel is the coefficient $\alpha$
of $z$ in $F_0=bd-ae$. The other 49 positive entries are homogeneous
implicit series $\Phi_j(\alpha,c)$ of weight one and ordinary order
at least two; $c$ includes all 4058 nonpositive entries. Every monomial
of a $\Phi_j$ contains $\alpha$.
The complete auxiliary line is
\[
 F_0=bd-ae+\alpha z,\qquad F_1=af-ce,
 \qquad Q=Q_{\rm q},\quad R=R_{\rm q}.
\]
Rescaling $z$ and renormalizing each generator by its original
$z$-weight gives exactly two strata, $\alpha=0$ and $\alpha\ne0$,
over every coefficient field. At one, a full center basis consists
of $F_0,F_1$, the nine quartics and the five additional monomials
\[
 abce^2,\quad a^2ce^3,\quad bc^2e^3,\quad ac^2e^4,\quad c^3e^5.
\]
All 120 strict pairs reduce, and the full leading ideal is unchanged
from zero. The base leaders remain coprime. Both full Hilbert functions
are therefore constant. The five product ranks are likewise unchanged:
2691 normal-form and 2691 span identities, with 1011 selected unit
leaders, certify them.  Each graded module over
$\C[\alpha]$ is locally free: its generic rank equals each special
dimension, so a local Nakayama surjection from a free module of that
rank has a rank-zero submodule as kernel and hence zero kernel.
Thus the entire line is flat in every degree and satisfies the
necessary conditions. No claim that this auxiliary line comes from
$Y_L$ is made.

Now take an actual remaining family over $B=\C[[\tau]]$.
If $\alpha=0$, every positive coefficient is zero and the preceding
free-degree-two-generator contradiction applies. Otherwise set
$n=\operatorname{ord}_\tau\alpha>0$. Substitute
$z\mapsto\tau^{-n}z$ generically and divide each generator by its
original $z$-weight multiplier. A coefficient of weight $w$ is
multiplied by $\tau^{-nw}$. Every nonpositive coefficient stays in
the maximal ideal. For a monomial $\alpha^p c^u$ of $\Phi_j$,
$p\geq1$; if $p=1$, ordinary order at least two forces a $c$ factor.
In either case its valuation exceeds $n$. Hence
$\tau^{-n}\Phi_j$ is still integral with zero residue; the formal
series converge after this fixed division. A constant rescaling
makes the residue of $\tau^{-n}\alpha$ equal one.

These changes are invertible over the fraction field and preserve
the actual generic base and center. The new special fiber is exactly
the verified nonzero-stratum pair. Its all-degree Hilbert functions
equal those of the generic pair, so each finite graded DVR
module is free by the structure theorem. Relative Proj is flat and
projective. Eliminating $z$ at the special point yields the full pair
\begin{equation}\label{eq:v75-ordinary}
\begin{gathered}
 q=af-ce,\qquad Z=ae-bd,\\
 Q=(Z^2,efZ,dfZ,cfZ,ceZ,b^2ce,aeZ,adZ,acZ),\\
 R=\langle cefZ^2,ce^2Z^2,cdeZ^2,c^2eZ^2,bceZ^2,aceZ^2\rangle.
\end{gathered}
\end{equation}
The generic quadric is still the actual smooth quadric. In particular,
replacing the original family by an unrelated local smoothing has
not entered the argument.

\subsubsection{The ordinary full chart forces a missing variable}
M21 holds fixed the six central normal forms of the opposite sections
in \eqref{eq:v75-ordinary}, in the order printed in \cite[\S8, M21]{CA}.
The full center basis of \eqref{eq:v75-ordinary} has fifteen
members and 105 strict pairs, of maximum degree twelve. The ordinary
graph has $20+9\cdot96+6\cdot534=4088$ coefficients. Its three-character
grading is
\[
\begin{array}{c|rrr}
a&1&0&0\\b&0&0&1\\c&0&1&0\\
d&2&-1&-1\\e&1&-1&0\\f&0&0&0
\end{array}
\]
so that $q$ has character $(1,0,0)$ and $Z$ has character $(2,-1,0)$.
All graphs and necessary rank equations are homogeneous. The full
domain splits into 559 character blocks, largest size 34.

The 36 actual linear substitutions $x_i\mapsto x_i+h x_j$, followed
by graph normalization, have image rank 32. Their 576 normalization
identities and 23 square control Jacobians have been checked, with
determinants in $\{-2,-1,1,2,3\}$. Selecting those 32 genuine controls,
Lemma~\ref{lem:gauge} solves for an invertible coordinate change making
the chosen coefficient gauges zero on every arc. The gauges are
homogeneous and preserve quadric rank. This is a spatial change of
coordinates, not an arbitrary quotient of a tangent space.

All 559 blocks are covered by independent necessary rows:
\[
\begin{array}{c|rrr|r}
\text{quantity}&\text{gauge}&\text{center syzygies}&\text{product}&\text{total}\\ \hline
\text{rows}&32&745&3274&4051.
\end{array}
\]
The product derivatives keep the moving-quadric correction and the
whole product span. The separately replayed square minors establish
an upper bound of $4088-4051=37$ for the gauged tangent dimension.
Every tangent vector satisfies the selected rows. A vector in their
kernel can still encounter further equations. See \cite[\S7.7 and \S8, M21]{CA}.

Apply $\lambda(x,y,z)=x+2z$ to the character lattice. The spatial
weights of $(a,b,c,d,e,f)$ become $(1,2,0,0,1,0)$ and $w(q)=1$.
There are 177 positive blocks, containing 1315 coefficients, and
every one has full column rank after the genuine gauges. Equivalently
all 37 free coordinates of the selected system have nonpositive weight.
The unit central minors inverted to define the chart have weight zero,
so its localization and completion remain homogeneous.
Lemma~\ref{lem:positive} now kills every positive coefficient in the
completed defining ideal itself, including nilpotent structure.

In particular, the coefficient weights of all terms involving $b$ are
\[
\begin{array}{c|rrrrrr}
\text{term}&ab&b^2&bc&bd&be&bf\\ \hline
\text{weight}&2&3&1&1&2&1.
\end{array}
\]
The central equation omits $b$. Lemma~\ref{lem:ordinary-singularity}(1) now forces the generic quadric to be singular.

\begin{targetconclusion}\label{prop:v75-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v08-075.
\end{targetconclusion}
\begin{proof}
The two pushforward branches exhaust the primitive limits of every
allowed family. The complementary-class orientation and complete
model cover reduce the non-$\Q$-Cartier branch to $A_{\rm n}$, already
excluded by generic degree-one generation. The other branch reduces
to \eqref{eq:v75-ordinary} with its generic pair preserved,
and the missing-variable argument excludes it. Both conclusions hold
after arbitrary ramification and with arbitrarily high first nonzero
order of the original arc. The reductions in the preceding chapters
start from the unpolarized flat proper connected-curve definition
and retain both marked fibers before completion.
\end{proof}

\subsection{The target v07-121: the complete negative-weight obstruction}
\label{subsec:v121}

Here the non-$\Q$-Cartier branch again has no positive deformation
direction capable of eliminating its degree-two generator. The other
branch reaches an ordinary pair with a different character grading.
After genuine coordinate changes, all negative coefficients vanish;
the generic quadric consequently misses one variable.
The model and equation tables are in \cite[\S6, \S7.8 and \S8, M22]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,0,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
72986 & $(0,0,0,4,4,6,6,0,0)$ & 73198 & 31\\
73198 & $(0,0,0,0,0,2,2,8,0)$ & 72986 & 28\\
\bottomrule\end{tabular}\end{center}

Choose the necessarily occurring class 73198 before forming its
adapted model. Both classes have old quadratic energy $12/5$ and
maximum exceptional surface correction $8/5$. Equality forces every
profile. Only centers $(5,7)$ and $(6,7)$ are nonzero, each of lattice
length five and face degree one. For the chosen orientation the gains
are $(0,1/5,2/5,3/5,4/5,0)$. Its extracted surface rays are
$(-1,3,3,-1),(-1,3,3,1)$, each with coefficient six. All other
fourteen profiles vanish. The reference has eleven rays, Cartier
rank four and $(AF^3,F^4)=(38/3,179/18)$.

The complete remaining coefficient domains have 170 boundary intervals.
The raw subset counts $2^{47}$ and $2^{41}$ need not be scanned.
The maximal admissible curve roofs have respectively 20 and 16
possible curve rays; exact reconstruction uses 19,931 and 17,706
vertex systems. Their cubic bounds are six and eight. The first
is inconclusive and is not used. In the chosen orientation, equality
with the required eight forces the entire curve roof by
Proposition~\ref{prop:maximal-curve-bound}. Its actual curve rays are
\[
\begin{array}{rrrr|r}
\multicolumn{4}{c|}{v}&f_v\\ \hline
-1&1&0&-1&0\\-1&1&0&5&0\\
-1&2&0&-1&1\\-1&2&0&6&1\\
-1&2&2&-1&3\\-1&2&2&2&3
\end{array}
\]
Among all 27 original point domains, only $(0,0,0,-1)$ and
$(0,0,0,1)$ remain, each with coefficient zero. All four subsets
give actual fans, with fourth powers $4,2,2,0$ in the order neither,
second, first, both. The middle two survive and have Cartier rank two.
Nine local patterns, 2,926 vertex systems and sixteen point-volume
checks verify this complete point calculation; sixteen further
direct volumes verify the reference/curve calculation.
The two survivors are polarized isomorphic under
\begin{equation}\label{eq:v121-involution}
 (x,y,z,w)\longmapsto(x,y,z,-3x+y-2z-w),
\end{equation}
with determinant $-1$ and zero principal shift. Choose the model
with $(0,0,0,1)$. It has eighteen rays, twenty cones and nef $F$ of
Cartier index two, with tuple $(20,20,16,8,2)$. The complete support
test checks 5,140 vertex systems and 772 first/double section box
points, agreeing with 118 slices. No separately adapted model for
72986 is identified or silently excluded. The actual family permits
our prior choice of its other contraction.

The $\Q$-Cartier branch is covered separately by
Section~\ref{sec:finite-domains}: its coset is
$(1/2,1/2,0,0)$, with eight forced surface rays and six forced curve
rays. The two surviving point masks are polarized isomorphic.
Choose mask one, with 24 rays and 23 cones. Its primitive divisor
is also nef of Cartier index two. The coordinates below coincide
with the full base representative; no unrecorded rational translation
or identification merely by numerical invariants is made.

\subsubsection{Own full rings and scheme centers}
With six degree-one variables and $\deg z=2$, the full rings are
\begin{align}
 A_{\rm q}&=\C[a,b,c,d,e,f,z]/(ae-cd,bf-d^2),\label{eq:v121-rings}\\
 A_{\rm n}&=\C[a,b,c,d,e,f,z]/(be-c^2,af-ce).\nonumber
\end{align}
Their own augmented characters are
\[
\begin{array}{c|rrrrr|rrrrr}
&\multicolumn{5}{c|}{A_{\rm q}}&\multicolumn{5}{c}{A_{\rm n}}\\ \hline
a&-2&-1&0&0&1&-3&-2&-1&0&1\\
b&-2&0&-1&0&1&-3&-1&-2&0&1\\
c&-1&-1&0&0&1&-2&-1&-1&0&1\\
d&-1&0&0&0&1&-1&-1&-1&0&1\\
e&0&0&0&0&1&-1&-1&0&0&1\\
f&0&0&1&0&1&0&0&0&0&1\\
z&-5&0&-2&-1&2&-3&-2&-2&1&2
\end{array}
\]
Here is a full-ring proof for both presentations. The coprime squarefree
leaders are $ae,bf$ in the first case, and $be,af$ in the second.
The first order uses secondary weights $(3,3,1,1,3,3,0)$; the second
uses section degree followed by lexicographic order. The single
critical pair reduces to zero, and the squarefree initial ideal proves
reducedness. For $A_{\rm q}$, invert $b$, eliminate $f=d^2/b$, and
retain the irreducible determinant equation $ae-cd$. A prime containing
$b$ and both relations contains $d$ and one of $a,e$, so has height
at least three. None is minimal over a two-generator ideal. For
$A_{\rm n}$, invert $f$, eliminate $a=ce/f$, and retain the irreducible
equation $be-c^2$. A prime containing $f$ and both relations contains
$c$ and either $b$ or $e$, again giving height at least three.
Thus both reduced quotients embed in their domain localizations and
are domains of dimension five.

In both character tables the augmented rows $a,b,c,d,z$ have unit
determinant. The monomial maps to the full section rings are therefore
injective. The full degree-zero-through-nine section counts are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The established denominator-two polytopes give Ehrhart period dividing
two and degree at most four. Five counts on each parity determine the
full function, equal to the coefficients of $(1-t^2)/(1-t)^6$.
This is also the series of each displayed complete intersection.
The injective maps are onto in every degree, including odd reflexive
degrees. See \cite[\S7.8 and \S8, M22]{CA}.

The complete original model data, including every exceptional ray, are
as follows. The first nine rows are the shared original rays.
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&e_{\rm q}&f_{\rm n}&e_{\rm n}\\ \hline
-1&-1&1&-1&0&6&0&4\\
-1&-1&1&1&0&4&0&6\\
-1&-1&2&-1&0&4&0&0\\
-1&1&-1&-1&1&12&0&4\\
-1&1&-1&7&1&4&0&12\\
-1&3&-1&-1&2&14&2&4\\
-1&3&-1&9&2&4&2&14\\
-1&3&4&-1&2&4&8&8\\
1&-1&-1&-1&1&0&0&0
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm q}&e_{\rm q}\\ \hline
-1&0&0&-1&0&7\\-1&0&0&4&0&2\\
-1&2&-1&-1&1&11\\-1&2&-1&8&1&2\\
0&-1&0&-1&0&1\\0&-1&0&0&0&0\\
0&1&-1&-1&1&5\\0&1&-1&4&1&0\\
-1&1&0&-1&0&6\\-1&1&0&5&0&0\\
-1&1&2&-1&0&2\\-1&1&2&1&0&0\\
0&1&1&-1&1&1\\0&1&1&0&1&0\\
0&0&0&-1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{\rm n}&e_{\rm n}\\ \hline
-1&3&3&-1&6&4\\-1&3&3&1&6&6\\
-1&1&0&-1&0&0\\-1&1&0&5&0&6\\
-1&2&0&-1&1&0\\-1&2&0&6&1&7\\
-1&2&2&-1&3&0\\-1&2&2&2&3&3\\
0&0&0&1&0&0
\end{array}
\]
Here $f_v$ and $e_v$ are the coefficients of $F$ and its actual
effective exceptional specialization $E$. For the displayed columns
the canonical shift convention is $e_v=4f_v-1-\langle\kappa,v\rangle$,
with $\kappa_{\rm q}=(7,1,2,1)$ and $\kappa_{\rm n}=(6,4,4,-1)$. The full center ideals and
opposite spaces are
\begin{align*}
 Q_{\rm q}&=(z^2,dfz,d^2z,cez,cdz,afz,adz,ab^2d,a^2z),\\
 R_{\rm q}&=\langle cd^2z^2,adfz^2,ad^2z^2,acdz^2,abdz^2,a^2dz^2\rangle,\\
 Q_{\rm n}&=(z^2,d^2z,cfz,cez,cdz,c^2z,bfz,b^3f,acz),\\
 R_{\rm n}&=\langle c^2fz^2,c^2ez^2,c^2dz^2,c^3z^2,bcfz^2,b^2fz^2\rangle.
\end{align*}
They mean the complete ideal $\bigoplus_k H^0(W,kF-E)$ and the
complete space $H^0(W,7F-2E)$, not just their supports.
Proposition~\ref{prop:center-ideal} applies since both primitive
divisors are nef with Cartier double.

Compute all generator orders from these rays and characters.
The complete minimal-feasible-standard-monomial bound, proved by
deleting an occupied variable as in Section~\ref{subsec:v75}, gives
\[
\begin{array}{c|c|r|r|r}
&\text{caps in }a,b,c,d,e,f,z&\text{raw}&\text{standard}&\text{minimal}\\ \hline
\rm q&(14,6,12,7,12,14,2)&6388200&176904&14\\
\rm n&(8,4,7,14,3,7,2)&518400&46080&15
\end{array}
\]
Only the standard subsets are enumerated, in two opposite variable
orders with exact domain counts. No large raw box is allocated.
Besides the nine quartics the higher minimal monomials have the
following full-character identities:
\[
\begin{array}{c|c|c}
&\text{higher monomial}&\text{quartic times factor}\\ \hline
\rm q&cd^6&ab^2d(ef^2)\\
&bcd^4&ab^2d(ef)\\
&b^2cd^2&ab^2d(e)\\
&ad^5&ab^2d(f^2)\\
&abd^3&ab^2d(f)\\ \hline
\rm n&c^6f&b^3f(e^3)\\
&c^7&b^3f(ae^2)\\
&bc^4f&b^3f(e^2)\\
&bc^5&b^3f(ae)\\
&b^2c^2f&b^3f(e)\\
&b^2c^3&b^3f(a)
\end{array}
\]
Every feasible standard monomial has a minimal feasible divisor, so
these identities prove generation in every degree. Closure under the
base rules gives 14 and 15 monomial members; all 28 and 30 mixed
critical pairs reduce. The full initial ideals have 16 and 17 minimal
generators. Exact least-common-multiple Hilbert numerators give
\[
 \operatorname{Hilb}(A/Q,t)=\frac{1+3t+5t^2+7t^3}{(1-t)^3}
\]
in both cases. Their own degree-seven opposite spaces have dimension
six, and $Q^2+A_1R$ has degree-eight rank 45, with $Q^2$ alone of rank
41. All embedded and nonreduced center structure is retained.

\subsubsection{Full weighted charts and the first exclusion}
Both complete charts have $2\cdot20+9\cdot96+6\cdot534=4108$
coefficients. Give $z$ auxiliary weight one and the other variables
weight zero. There are fifty positive coefficients, all of weight
one, and all 4058 nonpositive coefficients remain. Actual graded
freeness, graded Nakayama and the unit opposite projection give
every actual family such a full presentation.

The necessary syzygy and product certificates have sizes
\[
\begin{array}{c|rrrrrr}
&\text{basis}&\text{strict pairs}&\text{rows}&\text{rank}&\text{blocks}&\text{largest}\\ \hline
\rm q&16&120&816&49&32&7\\
\rm n&17&136&927&50&33&5
\end{array}
\]
The separate base critical pair is also checked. The maximum syzygy
degree is eleven in each case. The five product maps have column
counts $81,900,1035,270,405$ and ranks $45,300,381,136,149$, as in
the preceding subsection. All 2691 products and 1680 relations per
model are retained, including both moving-base corrections and
projection off the entire central product span.  Every selected row
is homogeneous in the full character lattice; a positive row has
no untested nonpositive column. The exact block determinants are
$\pm1$ for the first branch and in $\{-1,1,2\}$ for the second.
 The common necessary-chart proof
explains why these rows constrain every actual family.

In the integral branch Lemma~\ref{lem:positive} makes all positive
coefficients vanish identically. Both lifted quadratic relations
therefore omit $z$. They give the entire degree-two relation space
by its central unit minor and freeness. Degree-one products also
have zero $z$ coordinate, so the class of $z$ survives outside their
span in generic degree two. This contradicts degree-one generation
of the smooth generic quadric section algebra. This excludes
the whole chosen orientation and hence the non-$\Q$-Cartier branch.

\subsubsection{A complete parameter line and exact ordinary reduction}
In the other branch the sole positive kernel is
$\delta(bf-d^2)=z$. Use its coefficient $u$. The full auxiliary line is
\begin{equation}\label{eq:v121-line}
 ae-cd=0,\qquad bf-d^2+uz=0,\qquad Q=Q_{\rm q},\quad R=R_{\rm q}.
\end{equation}
Over the coefficient ring $\C[u]$, with section degree first and
secondary weights $(3,3,1,1,3,3,0)$ followed by lexicographic order,
the complete monic center basis consists of the two displayed base
equations, the nine quartics, and
\[
 b^2cd^2,\quad abd^3,\quad bcd^4,\quad ad^5,\quad cd^6.
\]
All sixteen original-generator representations and all 120 strict
critical-pair identities hold over $\Q[u]$. The base pair uses just
the two base equations. The 7815 encoded terms have nonnegative
parameter powers, at most two, and every leader has constant
coefficient one. Monic division over $\C[u]$ therefore proves
freeness in every section degree of both base and center quotients.
It is not an extrapolation from the value $u=1$.

All 2691 product normal forms and 2691 span identities are polynomial
identities over that same coefficient ring. The 1011 selected monic
leaders give unit triangular minors, proving all five product ranks
on the entire line. The opposite six-plane remains normalized.
 Thus the whole line satisfies the
necessary scheme, including its complete Hilbert conditions.

Keep all nonpositive coefficients $c$. The homogeneous implicit
theorem solves the other 49 positive coordinates as
$\Phi_j(u,c)$ of weight one and ordinary order at least two.
Every monomial contains $u$. If $u$ vanished on an actual arc,
all positive entries would vanish and the free-degree-two-generator
contradiction would apply. Hence $n=\operatorname{ord}_\tau(u)$ is
finite and positive. The same valuation calculation as in
Section~\ref{subsec:v75}, substituting $z\mapsto\tau^{-n}z$ and
renormalizing by each original $z$-weight, keeps all coefficients
integral: nonpositive entries still vanish, and each higher positive
entry has valuation greater than $n$ before division. A constant
rescaling changes the nonzero residue to one. The transformations
are invertible on the generic pair.

The new special and actual generic Hilbert functions agree in every
degree by the full monic calculation. The resulting graded DVR modules
are therefore free, since torsion would increase their special
dimensions. Relative Proj is flat and projective. The coefficient
of $z$ is a unit, so the relation solves for $z$ over the DVR.
At the special point this substitution is $z\mapsto L=d^2-bf$.
Applying it to the base equations, the center ideal and the opposite
six-plane gives the complete ordinary pair
\begin{equation}\label{eq:v121-ordinary}
\begin{gathered}
 q=ae-cd,\qquad L=d^2-bf,\\
 Q=(L^2,dfL,d^2L,ceL,cdL,afL,adL,ab^2d,a^2L),\\
 R=\langle cd^2L^2,adfL^2,ad^2L^2,acdL^2,abdL^2,a^2dL^2\rangle.
\end{gathered}
\end{equation}
Every substitution is an identity of full ideals and spaces, with
no radical operation. The generic quadric and center remain the
actual smooth contracted pair. The residual augmented character
lattice is the integral quotient by $(-3,0,-2,-1,0)$, using its
unit fourth coordinate; section degree is retained.

\subsubsection{All negative coefficients vanish in the ordinary chart}
The ordinary chart has all $20+9\cdot96+6\cdot534=4088$ coordinates.
For ordinary degree followed by lexicographic order, its center basis
has eighteen represented members (fifteen in a reduced basis) and 153 strict pairs, of degree at most eleven.
Thus all represented syzygies lie in the necessary degree-16 chart.
Its own residual spatial characters are
\[
\begin{array}{c|rrr}
a&-2&-1&0\\b&-2&0&-1\\c&-1&-1&0\\
d&-1&0&0\\e&0&0&0\\f&0&0&1
\end{array}
\]
The entire domain splits into 639 blocks, of size at most 32.
All 36 genuine linear coordinate controls and 576 graph-normalization
identities are checked. Their image has rank 31. The 25 selected
square gauge Jacobians have determinants in $\{-2,-1,1,2,4\}$.
Elementary substitutions and diagonal scalings by $1+h$ are invertible,
and all graph normalizations use unit minors. Lemma~\ref{lem:gauge}
therefore puts every actual formal arc into this homogeneous slice,
preserving its quadric rank.

The independent necessary rows comprise
\[
\begin{array}{c|rrr|r}
\text{quantity}&\text{gauge}&\text{center syzygies}&\text{product}&\text{total}\\ \hline
\text{rows}&31&745&3273&4049
\end{array}
\]
All products, echelon memberships and moving-quadric corrections are
reconstructed. Full-character checks verify that entries outside
each stated block really vanish. The separate minor replays therefore
bound the gauged tangent dimension by 39. Further equations can
restrict the directions in the kernel of the selected necessary rows.
See \cite[\S7.8 and \S8, M22]{CA}.

Apply $(0,-1,1)$ to the spatial characters. The variable weights are
$(1,-1,1,0,0,1)$ and $w(q)=1$. All 204 negative-weight blocks have
full column rank. The remaining upper dimensions are
\[
\begin{array}{c|rrrrrr}
\text{weight}&0&1&2&3&4&5\\ \hline
\text{upper dimension}&4&8&8&9&7&3
\end{array}
\]
 The equations and genuine gauges are homogeneous;
the inverted central minors have weight zero. Apply
Lemma~\ref{lem:positive} with the grading negated, or equivalently
Lemma~\ref{lem:characters} with the 39 nonnegative upper parameters.
Every negative coefficient vanishes in the completed defining ring
itself. Weight-zero parameters, residual equations and nilpotents
do not alter this all-order conclusion.

All quadratic terms involving $b$ have negative coefficient weight:
\[
\begin{array}{c|rrrrrr}
\text{term}&ab&b^2&bc&bd&be&bf\\ \hline
\text{weight}&-1&-3&-1&-2&-2&-1
\end{array}
\]
The central equation omits $b$. Lemma~\ref{lem:ordinary-singularity}(1) now forces the generic quadric to be singular.

\begin{targetconclusion}\label{prop:v121-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-121.
\end{targetconclusion}
\begin{proof}
The complete integral cover permits orientation to class 73198 and
reduces that branch to the full pair excluded by generic degree-one
generation. The complete $\Q$-Cartier cover reduces its branch to
the weighted pair above. Its universal parameter-line calculation
and valuation normalization preserve every generic pair and
lead to \eqref{eq:v121-ordinary}, where the negative-weight argument
contradicts generic smoothness. All ramification and all first nonzero
orders of arcs are permitted. The initial geometric reductions retain
both marked fibers and start from an arbitrary unpolarized flat proper
family over a connected smooth curve.
\end{proof}

\subsection{The target v07-198: an embedded point and a removable direction}
\label{subsec:v198}

This target has two necessary oriented models. The Cartier model is
excluded by the full scheme structure of its center. The other model
has two degree-two generators. Its only positive tangent direction is
an actual coordinate change; after removing it, one of these generators
cannot disappear in the actual generic smooth-quadric algebra.
The model and equation tables are in \cite[\S6, \S7.9]{CA}.

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
95699 & $(0,0,0,0,0,0,0,3,3,2,2)$ & 96571 & 32\\
96045 & $(0,0,0,0,0,0,1,0,4,0,4)$ & 96225 & 28\\
96225 & $(0,0,0,0,0,0,1,4,0,4,0)$ & 96045 & 28\\
96571 & $(0,0,0,0,0,0,2,1,1,2,2)$ & 95699 & 32\\
\bottomrule\end{tabular}\end{center}

In the displayed order the old surface energies are
$2,12/5,12/5,2$. Their maximum exceptional corrections are
$2,8/5,8/5,2$. Equality with four forces all profiles, extracting
respectively four, one, one, four surface rays. The four coherent
reference models use 2,262 vertex systems. The complete remaining
domains have 72 boundary intervals. Their curve domains have
$6,5,5,6$ rays, and their maximal roofs give cubic bounds $6,8,8,6$,
checked with 6,646 vertex systems. For classes 96045 and 96225,
equality in Proposition~\ref{prop:maximal-curve-bound} forces the
four actual curve rays. The bound six does not settle the other pair.

Here is the additional complete cubic argument for 95699 and 96571.
Each has six optional curve rays with one coefficient each. Group
them by their original invariant curve centers. The four groups have
respectively two, two, one, one optional rays. Each of the first two
groups has changes in $AF^3$
\[
 0,\quad-20/9,\quad-17/36,\quad\text{redundant},
\]
in subset order $00,01,10,11$; each of the other two has changes
$0,-1$. The reference value is $112/9$, so the required change is
$-40/9$. Among the $3\cdot3\cdot2\cdot2=36$ valid local
combinations, only $(-20/9,-20/9,0,0)$ has this sum.
To check this directly, multiply by 36: the two first
entries lie in $\{0,-80,-17\}$ and the last sum in
$\{0,-36,-72\}$. Only $-80-80+0=-160$ occurs.

For clarity, this addition is an intersection identity, not a gluing
assumption. As in Section~\ref{subsec:one-cut}, on a common projective refinement choose a general
member of $|kA_{X_0}|$ avoiding all torus fixed points where different
invariant curves meet. The divisor differences supported over the
distinct curve centers are disjoint on its inverse image. Expanding
their sum cubically gives
\[
 AF^3=AF_0^3+\sum_i(AF_i^3-AF_0^3).
\]
Point changes do not meet that hypersurface. A locally redundant ray
cannot become genuine through modifications at other centers.
No morphism to the chosen reference or intermediate Cartier-rank
condition is assumed. The local calculations check 24 subsets,
23,476 vertex systems and eighty direct volumes. The surviving
combined fans are then reconstructed globally.

Each forced curve configuration leaves two optional point rays with
one coefficient each. All four subsets per class give actual models.
The complete fourth-power test is
\[
\begin{array}{c|rrrr|c}
\text{class}&\multicolumn{4}{c|}{F^4\text{ in subset order}}&\text{surviving masks}\\ \hline
95699&4&2&2&0&1,2\\
96045&10/3&8/3&8/3&2&3\\
96225&10/3&8/3&8/3&2&3\\
96571&4&2&2&0&1,2
\end{array}
\]
All six survivors have eighteen rays, Cartier rank two and tuple
$(20,20,16,8,2)$. There are 176 direct volume checks altogether.
The single involution
\begin{equation}\label{eq:v198-involution}
 (x,y,z,w)\longmapsto(x,y,z,2x-y-w)
\end{equation}
has determinant $-1$ and zero principal shift. It identifies masks
one and two within class 95699, likewise within 96571, and identifies
96045-3 with 96225-3. These maps are checked on every ray, cone and
coefficient. Choose the contraction orientation 95699 or 96045
\emph{before} adapting the family. There remain the representatives
95699-1 and 96045-3. This does not assert that all six models form two
polarized isomorphism classes. Their divisors $F$ are nef, of Cartier
indices two and one respectively.
See \cite[\S6, v07-198]{CA}.

\subsubsection{The full rings and full scheme ideals}
Use subscripts 1 and 2 for these two representatives. Their full
primitive rings are
\begin{align}
 A_1&=\C[a,b,c,d,e,f,z,w]/(cf-de,bf-d^2,be-cd,a^2d-ez,a^2b-cz),
 \label{eq:v198-rings}\\
 A_2&=\C[a,b,c,d,e,f]/(bf-c^2).\nonumber
\end{align}
The first six variables have degree one and $z,w$ have degree two.
Their own augmented characters are
\[
\begin{array}{c|rrrrr|rrrrr}
&\multicolumn{5}{c|}{A_1}&\multicolumn{5}{c}{A_2}\\ \hline
a&-3&0&-1&0&1&-2&-1&-1&-1&1\\
b&-2&0&0&0&1&-1&-1&0&-1&1\\
c&-2&1&0&0&1&0&-1&0&-1&1\\
d&-1&0&0&0&1&0&0&0&-1&1\\
e&-1&1&0&0&1&0&0&0&0&1\\
f&0&0&0&0&1&1&-1&0&-1&1\\
z&-6&-1&-2&0&2&\multicolumn{5}{c}{\text{absent}}\\
w&-4&0&-1&1&2&\multicolumn{5}{c}{\text{absent}}
\end{array}
\]
All original model rays, with the coefficients of $F$ and its actual
exceptional divisor $E$, are printed next. The first eleven are shared:
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_1&e_1&f_2&e_2\\ \hline
-1&-1&-1&-1&0&8&0&7\\-1&-1&-1&0&0&9&0&4\\
-1&-1&3&-1&0&0&0&3\\-1&-1&3&0&0&1&0&0\\
-1&0&-1&-1&0&8&0&5\\-1&0&3&-1&0&0&0&1\\
0&2&-1&-1&0&0&1&3\\1&-1&-1&-1&3&4&0&3\\
1&-1&-1&4&3&9&4&4\\1&0&-1&-1&2&0&0&1\\
1&0&-1&3&2&4&4&5
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_1&e_1\\ \hline
0&-1&-1&-1&1&4\\0&-1&-1&2&1&7\\
0&-1&1&-1&1&0\\0&-1&1&2&1&3\\
0&0&-1&-1&0&0\\0&0&-1&1&0&2\\
0&0&0&1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_2&e_2\\ \hline
1&-1&-1&0&0&0\\0&0&-1&1&1&1\\
0&1&-1&-1&0&1\\0&1&0&-1&0&0\\
0&1&0&0&1&1\\0&0&-1&0&0&0\\
0&0&0&1&1&0
\end{array}
\]
The canonical shifts are $\kappa_1=(8,0,2,-1)$ and $\kappa_2=(2,2,1,3)$;
every entry satisfies $e_v=4f_v-1-\langle\kappa_i,v\rangle$.
The complete degree-four section sets contain exactly one character
$-u_i$ with all orders at least one. Proposition~\ref{prop:center-ideal}
therefore identifies these with the actual exceptional sections.

Here is why \eqref{eq:v198-rings} gives full rings in every degree.
All primitive extremal generators of the five-dimensional section
cones occur in the character table. Their heights are at most two.
Subtracting integer parts in a simplicial subcone leaves a lattice
point of height strictly less than ten. Complete section enumeration
through degree nine agrees with the monomial images of the printed
generators, so those generators generate every section. The counts are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The proven polytope denominators two and one give Ehrhart degree at most four in this ambient lattice
and period dividing two. Five values in each parity determine the
entire function, equal to the quadric polynomial. The five binomials
for $A_1$, ordered as printed, are a Gr\"obner basis for section
degree followed by lexicographic order. All ten critical pairs reduce
to zero. Its initial Hilbert numerator is $(1-t^2)^3$; that of
$A_2$ is $1-t^2$. Both presented rings therefore have series
$(1-t^2)/(1-t)^6$. The surjections to the full section rings are
isomorphisms degree by degree. The index-one ring is also the normal
quadratic Veronese ring with three polynomial variables adjoined.
For $A_1$ only eighteen of the twenty degree-two sections are products
of first sections. No generation property is presumed to specialize.

The complete center ideals and opposite spaces are
\begin{align*}
 Q_1&=(w^2,zw,f^2z,b^2w,afw,aew,adw,abw,a^2w),\\
 R_1&=\langle fzw^2,ezw^2,dzw^2,bzw^2,azw^2,a^2fw^2\rangle,\\
 Q_2&=(b^2de,adf^2,adef,ad^2e,ace^2,acde,abde,a^2de,a^2ce),\\
 R_2&=\langle a^2d^2ef^2,a^2cde^2f,a^2cd^2e^2,a^2c^2de^2,
                  a^2bcde^2,a^3cde^2\rangle.
\end{align*}
For completeness, the finite generator bounds from the full ray
orders give
\[
\begin{array}{c|c|r|r|r}
i&\text{caps in variable order}&\text{raw box}&\text{standard box}&\text{minimal}\\ \hline
1&(9,9,9,9,9,7,3,2)&9600000&78720&22\\
2&(3,3,5,7,3,7)&24576&8448&13
\end{array}
\]
A minimal feasible monomial cannot exceed
$\max_{v:B_{vj}>0}\lceil e_v/B_{vj}\rceil$ in coordinate $j$:
otherwise subtracting that variable preserves every inequality.
Only branches divisible by a base leader are pruned. The raw
9.6-million box is never allocated or scanned in full. Opposite-order
enumeration and exact initial-ideal recursion check the entire
standard boxes and all minimal exponents.

Besides the nine quartics, the thirteen additional minimal monomials
for $Q_1$ have these factorizations in its ring:
\[
\begin{array}{c|c}
e^2fz^2&a^2c(f^2z)\\e^4z^3&a^4c^2(f^2z)\\
defz&c(f^2z)\\de^3z^2&a^2c^2(f^2z)\\
d^2fz&b(f^2z)\\d^2e^2z&c^2(f^2z)\\
d^3ez&bc(f^2z)\\d^4w&f^2(b^2w)\\
d^4z&b^2(f^2z)\\cd^3w&ef(b^2w)\\
c^2d^2w&e^2(b^2w)\\bd^2w&f(b^2w)\\
bcdw&e(b^2w)
\end{array}
\qquad
\begin{array}{c|c}
\multicolumn{2}{c}{\text{the four additional monomials for }Q_2}\\
c^4de&f^2(b^2de)\\bc^2de&f(b^2de)\\
ac^2df&b(adf^2)\\ac^4d&b^2(adf^2)
\end{array}
\]
Equality of augmented characters verifies each factorization. Thus
the nine quartics generate the full valuation ideal in all degrees.
The mixed completions have respectively 125 and thirteen checked
critical pairs, with initial bases of 27 and fourteen minimal
generators. Both center quotients have series
$(1+3t+5t^2+7t^3)/(1-t)^3$. In each model $Q_i^2$ has degree-eight
rank 42 and $Q_i^2+(A_i)_1R_i$ spans all 45 sections.
These statements concern the whole ideal, including embedded
structure. 

\subsubsection{The Cartier model: a persistent embedded point}
On $e=1$, all nine quartics give exactly the ideal in
\begin{equation}\label{eq:v198-local-center}
 R=\C[a,b,c,d,f]/(bf-c^2,b^2d,adf,ad^2,ac,abd,a^2d).
\end{equation}
Every omitted generator is a literal multiple of a displayed one;
each displayed monomial occurs among the dehomogenized quartics.
Put $\sigma=ad$. Every degree-two element of the homogeneous
ideal is a scalar combination of its quadrics. None contains $ad$,
so its class is nonzero. All five variables kill it, with witnesses
$a^2d,abd,d(ac),ad^2,adf$. After localization and completion at the
origin it still spans a length-one submodule.

The quotient by $\sigma$ is
\[
 R'=\C[a,b,c,d,f]/(bf-c^2,ac,ad,b^2d).
\]
Write $T=\C[b,c,d,f]/(bf-c^2)$ and $J=a(c,d)+(b^2d)\subset T[a]$.
Comparison of coefficients in $a$, using $b^2d\in(c,d)$, proves
$(J:a)=(c,d)$. Hence multiplication by $a$ gives the exact sequence
\[
 0\longrightarrow\C[a,b,f]/(bf)\xrightarrow{\ a\ }R'
 \longrightarrow\C[b,c,d,f]/(bf-c^2,b^2d)\longrightarrow0.
\]
Both end modules have dimension and depth two at the origin. On the
right, $bf-c^2$ is irreducible and $b^2d$ is nonzero in its domain
quotient, giving a complete intersection. The depth lemma yields
$\operatorname{depth} R'\geq2$. The sequence
$0\to\C\sigma\to R\to R'\to0$ therefore gives
$H^0_{\mathfrak m}(R)=\C\sigma$ and $H^1_{\mathfrak m}(R)=0$,
also after completion.

Propositions~\ref{prop:nef-contraction} and~\ref{prop:center-ideal}
supply the actual flat integral surface center over the completed
curve DVR. Its generic fiber is geometrically integral, so finite
ramification and completion of the base preserve that property;
flatness embeds every affine total ring into the generic domain.
The local total ring is an excellent domain of dimension three.
Lemma~\ref{lem:embedded-point-persistence} lifts the length-one
submodule through every infinitesimal order, producing an associated
prime of the completed total ring with quotient the base DVR.
That quotient has dimension one, contradicting reducedness and
equidimensionality of this completion, whose minimal components have
dimension three. The completion need not be a domain. This excludes
96045-3 for arbitrary formal arcs, including ramified ones.

\subsubsection{The weighted model: remove the genuine coordinate direction}
Give $w$ auxiliary weight one and every other variable, including $z$,
weight zero. Use the full chart of Section~\ref{sec:pair-charts}.
It has $3\cdot20+2\cdot50=160$ base coefficients, $9\cdot96=864$
center coefficients and $6(540-6)=3204$ opposite coefficients:
4,228 altogether. Exactly 63 have positive weight, all one; all
4,165 nonpositive coefficients remain in the chart.

Impose the base and center quotient ranks through degree seventeen.
The represented combined basis has thirty members and 435 strict
critical pairs, with ten additional strict base pairs. Their maximum
syzygy degree is seventeen, so every used identity is imposed.
Differentiation gives eighty nonzero pair rows. Impose also the five product maps, with degrees,
column counts and required ranks
\[
\begin{array}{c|r|r|r}
\text{map}&\text{degree}&\text{columns}&\text{rank}\\ \hline
Q^2+(A_1)_1R&8&81&45\\
H(A_1)_2&10&900&300\\
H^2&16&1035&381\\
(A_1)_1H&9&270&136\\
QH&12&405&149
\end{array}
\]
Here $H$ is the full first span, not a chosen subspace. The containing
modules are $e^2H^0(2A)$, $e^2H^0(2A+2F)$, $e^4H^0(4A)$,
$e^2H^0(2A+F)$ and $e^3H^0(3A)$ respectively. Mixed section base
change and central unit minors make these actual necessary rank
conditions; flatness of powers of $Q$ is not assumed.

Subtract the moving-base terms in all 1,680 relations among the
2,691 products. The product maps give 1,407 nonzero coefficient rows.
Together with the base syzygies the selected rows have rank 62 on
63 columns.
Thirty-five disjoint character minors of size at most seven, all
with determinant $\pm1$, prove rank 62. The vector below annihilates
every row and therefore spans the kernel of the selected necessary rows:
\begin{align*}
 \delta(a^2d-ez)&=-ew,&\delta(a^2b-cz)&=-cw,\\
 \delta(f^2z)&=f^2w,&
 \delta(R_0,R_1,R_2,R_3,R_4)&=(f,e,d,b,a)w^3.
\end{align*}
All other entries vanish; the full character is $(2,1,1,1,0)$.
This is a bound on a full necessary chart, not a claim of unobstructedness.
See \cite[\S7.9]{CA}.

Make the invertible graded change
\begin{equation}\label{eq:v198-gauge}
 z\longmapsto z+hw,\qquad z\longmapsto z-hw\quad\text{for its inverse}.
\end{equation}
It adds $-hew,-hcw$ to the cubic relations and $hf^2w$ to the third
quartic. The second quartic becomes $zw+hw^2$; subtract $h$ times
the first quartic to restore its graph normalization. The first five
opposite sections acquire $h(f,e,d,b,a)w^3$; the sixth is unchanged.
See \cite[\S7.9]{CA}. The coefficient $\ell$ of $ew$ in
the fourth base relation has derivative $-1$ in $h$.

On any actual arc, graph renormalization uses matrices with central
unit determinants. Lemma~\ref{lem:gauge} therefore supplies a formal
$h$ making $\ell=0$ identically. This homogeneous slice has no positive
tangent direction. Lemma~\ref{lem:positive} makes every positive
coefficient vanish to all orders while retaining the whole nonpositive
domain. In particular the three quadratic base relations omit $w$.
Their central unit minor keeps them independent and spanning the
whole quadratic relation space. The two cubic relations add no
degree-two relation. Every product of degree-one sections has zero
$w$ coordinate, and so does every quadratic relation; the nonzero
class of $w$ remains outside their span over the actual generic field.
That contradicts degree-one generation of its smooth-quadric section
ring. The change of presentation preserves the actual algebra, so
undoing it cannot remove the contradiction.

\begin{targetconclusion}\label{prop:v198-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-198.
\end{targetconclusion}
\begin{proof}
The original-fan comparison excludes the $\Q$-Cartier
pushforward case. In the other case the complete oriented cover gives
95699-1 or 96045-3. The embedded-point argument excludes the second;
the all-order coordinate and generation argument excludes the first.
The common reductions retain the arbitrary connected two-marked
family throughout. No generic isomorphism to the marked $Y_L$ is used.
\end{proof}
\subsection{The target v07-207: a persistent quadric vertex}
\label{subsec:v207}

For the model constructed below, products of linear sections span
a subspace of dimension 19 in a degree-two space of dimension 20. On a smooth generic quadric, products of linear
sections must span the whole degree-two piece. The weighted calculation has rank 49 on 50
positive coordinates. Equation~\eqref{eq:v207-line} realizes the
remaining parameter by a family. Rescaling this parameter gives a
quadric in $\PP^5$ with a marked center. After linear changes of
coordinates, its equation omits $e$ throughout the formal family,
so its generic fiber is singular (see the \hyperref[guide:worked]{worked example}).

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
68188 & $(0,0,2,0,0,0,2,2,1,1,1)$ & 68915 & 32\\
68915 & $(0,0,2,0,1,1,1,1,1,1,1)$ & 68188 & 32\\
\bottomrule\end{tabular}\end{center}

Use the adapted model for the first orientation, 68188.

Both classes have old quadratic energy two and maximum exceptional
energy two. Equality forces exactly the surface rays
$(-1,-1,1,-1)$ and $(-1,-1,1,1)$, of coefficient zero, over centers
$(0,2)$ and $(1,2)$. Their gains are one. The support-function calculation gives all
23 dual face degrees and the full upper profiles. Each coherent
reference uses 381 vertex systems; their cubics are $54/5,32/3$ and
fourth powers $168/25,59/9$. Their intermediate ranks four and three
are not exclusion tests.

All 42 remaining coefficient intervals are reconstructed. Each class
has six possible curve rays. The maximal admissible roofs use 1,381
vertex systems each and both have cubic eight. Equality in
Proposition~\ref{prop:maximal-curve-bound} therefore forces the whole
curve roof, with four actual curve rays for 68188 and six for 68915.
In the chosen first orientation these are
\[
\begin{array}{rrrr|r}
\multicolumn{4}{c|}{v}&f_v\\ \hline
0&0&1&-1&1\\0&0&1&0&1\\
0&1&-1&-1&0\\0&1&-1&0&0
\end{array}
\]
Among all eight original point-center domains across the two classes,
only $(0,0,0,\pm1)$ remain, each with coefficient zero and reference
support $-1/2$. All four subsets per class are actual models, with
fourth powers $4,2,2,0$. Precisely the two single-point choices survive
in each class. All four have Cartier rank two and tuple
$(20,20,16,8,2)$; the first pair has eighteen rays, the second twenty.
There are 48 independent direct-volume checks across the reference,
curve and point stages.

The polarized involution
\begin{equation}\label{eq:v207-involution}
 (x,y,z,w)\longmapsto(x,y,z,x-2y-z-w)
\end{equation}
has determinant $-1$ and zero principal shift, and interchanges the
two survivors within each class: it takes $(0,0,0,1)$ to
$(0,0,0,-1)$ and conversely. Every ray, cone and coefficient is
checked. Choose the actual contraction with pushforward 68188 before
adapting the family, then choose the $+e_4$ point ray. This leaves
68188-1. It does not identify the separately adapted complementary
models. All four full polytopes are checked using 12,218 vertex
systems, 144 section slices and 672 complete-box tests. Their divisors
are nef of exact Cartier index two, with first/double counts $6,20$.
Only nineteen double sections are first-section products. See \cite[\S6, v07-207]{CA}.

\subsubsection{The full primitive ring and center}
The full section ring and augmented characters are
\begin{equation}\label{eq:v207-ring}
 A_0=\C[a,b,c,d,e,f,z]/(be-c^2,af-cd),\qquad\deg z=2,
\end{equation}
\[
\begin{array}{c|rrrrr}
a&-2&0&-1&0&1\\b&-2&1&-1&0&1\\
c&-1&0&-1&0&1\\d&-1&0&0&0&1\\
e&0&-1&-1&0&1\\f&0&0&0&0&1\\
z&-2&0&-1&1&2
\end{array}
\]
The full corresponding model, including all exceptional rays, has coefficients
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_v&e_v\\ \hline
-1&-1&-1&-1&0&4\\-1&-1&-1&3&0&8\\
-1&-1&3&-1&2&4\\-1&1&-1&-1&0&4\\
0&-1&-1&-1&0&0\\0&-1&-1&4&0&5\\
0&-1&1&-1&2&4\\0&-1&1&2&2&7\\
1&0&-1&-1&1&0\\1&0&-1&3&1&4\\
1&2&-1&-1&1&0\\-1&-1&1&-1&0&0\\
-1&-1&1&1&0&2\\0&0&1&-1&1&0\\
0&0&1&0&1&1\\0&1&-1&-1&0&0\\
0&1&-1&0&0&1\\0&0&0&1&0&0
\end{array}
\]
The canonical shift is $\kappa=(4,0,2,-1)$ and $e_v=4f_v-1-\langle\kappa,v\rangle$.
The complete fourth-degree section calculation makes $-\kappa$ the unique
exceptional character, so these are the actual orders required by
Proposition~\ref{prop:center-ideal}.

To justify the full ring, every primitive extremal section-cone
generator appears in the character table, at height at most two.
Write a lattice point in a simplicial subcone as a nonnegative
linear combination of at most five of these generators. Subtract the
integer part of each coefficient times its generator. The remainder
is integral, and its height is strictly less than $5\cdot2=10$. The complete sections through
degree nine equal the monomial images of these generators. Hence they
generate the entire section ring. The denominator-two Ehrhart count
in those degrees is
\[
 1,6,20,50,105,196,336,540,825,1210;
\]
five values of each parity determine the full quadric Hilbert function.
The two printed binomials have coprime leaders $be,af$ for section
degree followed by lexicographic order. Their critical pair reduces,
and their initial numerator is $(1-t^2)^2$. Thus the surjection from
\eqref{eq:v207-ring} has equal source and target Hilbert functions,
and is an isomorphism in every degree. The augmented rows $a,b,c,d,z$
also have unit determinant; the lattice is the full augmented lattice.

The entire center ideal and opposite space in this ring are
\begin{align*}
 Q_0&=(z^2,d^2z,cfz,cdz,bfz,bdz,adz,ade^2,a^2z),\\
 R_0&=\langle cd^2z^2,bd^2z^2,adez^2,ad^2z^2,acdz^2,a^2dz^2\rangle.
\end{align*}
The complete coordinate caps for minimal feasible exponents are
$(7,4,7,8,4,4,2)$. The raw box has 216,000 points, with 23,328
standard monomials and fourteen minimal feasible ones. Besides the
nine quartics, their five factorizations are
\[
\begin{array}{c|c}
cd^2e^2&f(ade^2)\\c^3d^2e&bf(ade^2)\\
c^5d^2&b^2f(ade^2)\\ac^2de&b(ade^2)\\ac^4d&b^2(ade^2)
\end{array}
\]
The cap proof and complete standard-box enumeration use every original
ray order, as in the preceding subsection. Opposite-order enumeration
checks every minimal monomial and factorization. All 28 mixed critical
pairs reduce; the full initial ideal has sixteen minimal generators.
Its Hilbert numerator gives center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. The nine quartics therefore generate the
full scheme ideal in every degree. The degree-eight rank of $Q_0^2$
is 41, and $Q_0^2+(A_0)_1R_0$ spans all 45 sections. All embedded
and nonreduced structure is retained. 

\subsubsection{The full positive chart and its universal line}
Give $z$ auxiliary weight one, the other variables weight zero.
The full chart has $2\cdot20+9\cdot96+6\cdot534=4108$ coefficients.
Its fifty positive coefficients all have weight one; all 4,058
nonpositive coefficients remain. Sixteen represented combined basis
members have 120 strict critical pairs, with the separate base pair
and maximum syzygy degree eleven. The five complete product maps have column counts
$81,900,1035,270,405$ and ranks $45,300,381,136,149$.
Differentiate the 1,680 dependencies among the 2,691 products, including both moving-base corrections. Their 808 necessary
rows have rank 49 on the fifty positive columns, certified by 30
nonempty disjoint character minors of size at most six and determinant $\pm1$.
The remaining block contributes the empty minor of determinant one. The sole kernel is $\delta(be-c^2)=z$; call that coefficient $u$.
See \cite[\S7.10 and \S8, M23]{CA}.

Over the coefficient ring $\C[u]$, the full auxiliary line is
\begin{equation}\label{eq:v207-line}
 be-c^2+uz=0,\qquad af-cd=0,\qquad Q=Q_0,\quad R=R_0.
\end{equation}
For section degree followed by lexicographic order in $a,b,c,d,e,f,z$,
a complete monic center basis consists of the two equations, the nine
quartics, and
\[
 ac^2de,\quad cd^2e^2,\quad ac^4d,\quad c^3d^2e,\quad c^5d^2.
\]
All sixteen representations and 120 strict critical-pair identities
hold over $\Q[u]$, with the base pair using only the base equations.
All 8,282 encoded terms have nonnegative parameter exponents at most
two. There is no division by $u$ and no inference from sampled values.
The leaders are the complete original initial ideal; monic division
proves freeness in every section degree for both base and center.

All 2,691 exact product normal forms and 2,691 span identities hold
over this entire coefficient ring. The five ranks above have 1,011
distinct unit leaders altogether. These give the lower bounds, while
the span identities give the upper bounds, including at $u=0$.
Thus every finite rank condition holds on the whole line. In the
completed closed positive slice, homogeneous implicit elimination
solves the other 49 positive coordinates in $u$ with ordinary order
at least two; weight one forces each such expression to be zero.
The universal identities show that no residual equation restricts $u$.
This closed slice is exactly $\C[[u]]$. See \cite[\S7.10 and \S8, M23]{CA}.

\subsubsection{Every arc induced by the family reaches the same ordinary pair}
Let the actual base be $\C[[\tau]]$. With all nonpositive coordinates
$c$ retained, every other positive coordinate is a homogeneous
weight-one series in $u,c$ of ordinary order at least two. Every
monomial contains $u$. If $u$ vanishes identically, both quadratic
relations omit $z$; their full quadratic relation space leaves $z$
outside the first-section products, contradicting the actual generic
quadric algebra. The weight action here is the graded rescaling of $z$ and the
corresponding equation and section bases. By
Lemma~\ref{lem:line-rescaling}, the resulting presentation has special
point $u=1$. The preceding Hilbert-function computation gives flatness
of its quotients, and a unit minor identifies the opposite six-plane.

Eliminate $z=L=c^2-be$ at the new center. The ordinary pair is
\begin{equation}\label{eq:v207-ordinary}
\begin{aligned}
 q&=af-cd,\qquad L=c^2-be,\\
 Q&=(L^2,d^2L,cfL,cdL,bfL,bdL,adL,ade^2,a^2L),\\
 R&=\langle cd^2L^2,bd^2L^2,adeL^2,ad^2L^2,acdL^2,a^2dL^2\rangle.
\end{aligned}
\end{equation}
All seventeen base/center/opposite substitutions are exact. No radical
or saturation is taken. The residual augmented lattice is the integral
quotient by $(0,0,1,1,0)$, using unit pivot two. Its spatial characters are
\[
\begin{array}{c|rrr}
a&-2&0&1\\b&-2&1&1\\c&-1&0&1\\
d&-1&0&0\\e&0&-1&1\\f&0&0&0
\end{array}
\]
The generic quadric is still smooth. Its Fano fiber need not
be isomorphic to the specified marked $Y_L$.

\subsubsection{The full ordinary chart and the missing variable}
Eliminate $z$ over the completed DVR itself: its coefficient in the
first quadratic relation is a unit at this new center. Graded
freeness and Nakayama lift the single base equation and all nine
quartics to the full relative ideals. The ordinary chart has
$20+9\cdot96+6(540-6)=4088$ coefficients, retaining every sign.
The opposite basis in \eqref{eq:v207-ordinary} is reversed by its own
invertible normalization matrix before constructing the chart; its
six-plane is unchanged.

Impose the necessary Hilbert ranks through degree sixteen and all
five product ranks. The eighteen-member represented basis (fifteen in a reduced basis) has
153 strict pairs of maximum degree eleven, within that cutoff.
All 2,691 products, 1,011 echelon vectors and 1,680 relations are
reconstructed, including every moving-quadric correction. Full-character
checks verify that columns outside each stated character block vanish.
No deforming Gr\"obner basis is assumed.

All 36 actual linear controls and 576 normalization identities are
checked. Their image has rank 32. The selected gauges have 25
homogeneous Jacobian blocks with determinants in $\{-4,-2,-1,1,2\}$.
Off-diagonal substitutions are elementary automorphisms, and diagonal
ones scale by the formal unit $1+h$. Graph renormalization uses central
unit minors. Lemma~\ref{lem:gauge} puts every arc induced by the family into the slice,
with no sign restriction on the coordinate controls.

The full 4,088-column domain splits into 587 character blocks, largest
size 29. Separate rational reconstruction and exact minors give
\[
\begin{array}{c|rrr|r}
\text{quantity}&\text{gauge}&\text{center syzygies}&\text{product}&\text{total}\\ \hline
\text{rows}&32&745&3274&4051
\end{array}
\]
independent necessary rows, leaving a 37-dimensional upper tangent
space. This is not asserted to be the actual tangent dimension or to
integrate. See \cite[\S7.10 and \S8, M23]{CA}.

Apply the functional $(0,1,-1)$ to the spatial characters. The weights
of $(a,b,c,d,e,f)$ are $(-1,0,-1,0,-2,0)$ and $w(q)=-1$.
All 189 negative-weight blocks have full column rank. The upper
dimensions in the remaining weights are
\[
\begin{array}{c|rrrrrr}
\text{weight}&0&1&2&3&4&5\\ \hline
\text{upper dimension}&2&8&7&7&7&6
\end{array}
\]

The equations, genuine gauges and unit-minor localization are
homogeneous. Lemma~\ref{lem:characters} expresses every coefficient
as a homogeneous formal series in these nonnegative upper parameters.
Every negative coefficient vanishes in the completed defining ring
itself. Weight-zero parameters, nilpotents, residual equations and
arbitrary ramified arcs remain covered.

The six quadratic monomials involving $e$ all have negative
coefficient weight:
\[
\begin{array}{c|rrrrrr}
\text{term}&ae&be&ce&de&e^2&ef\\ \hline
\text{weight}&-2&-1&-2&-1&-3&-1
\end{array}
\]
The central quadric omits $e$. Lemma~\ref{lem:ordinary-singularity}(1)
therefore gives a singular point at $[0:0:0:0:1:0]$ on the generic quadric.

\begin{targetconclusion}\label{prop:v207-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-207.
\end{targetconclusion}
\begin{proof}
Section~\ref{sec:uniform} excludes the $\Q$-Cartier branch. The complete
integral cover permits orientation to 68188-1. Its full weighted chart,
universal line and valuation rescaling send every actual remaining arc
to \eqref{eq:v207-ordinary} while preserving the generic pair.
The full ordinary chart then forces the singular quadric just obtained.
Both marked fibers are retained in the preceding geometric reductions;
the original family remains arbitrary, flat and proper over a connected
smooth curve throughout.
\end{proof}
\subsection{The target v07-4023: three complete model obstructions}
\label{subsec:v4023}

The integral cover permits two oriented representatives, excluded
respectively by degree-one generation and an embedded point. The
$\Q$-Cartier branch has one representative up to a polarized
involution. Its full chart includes a positive coefficient of weight
two and a redundant quartic relation; both are retained in the
coordinate-gauge obstruction below.
The model and equation tables are in \cite[\S6, \S7.11]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,0,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
13478 & $(0,2,0,2,0,0,0,2,2)$ & 13505 & 32\\
13505 & $(0,2,0,2,0,4,1,0,0)$ & 13478 & 32\\
17465 & $(0,0,0,0,0,0,1,0,4)$ & 17469 & 27\\
17469 & $(0,0,0,0,0,0,1,4,0)$ & 17465 & 27\\
\bottomrule\end{tabular}\end{center}

In this order the old surface energies are $2,2,4,4$ and maximal
exceptional corrections $2,2,0,0$. Equality with four forces every
profile. The first pair extracts $(-1,-1,-1,1)$ and $(-1,-1,1,1)$,
each with coefficient zero; the second extracts no surface ray.
The coherent support construction still includes small changes of
fan in the latter case. The four references use $231,231,81,81$
vertex systems, with all twenty dual face degrees independently checked.

The complete remaining domains have 108 coefficient intervals and
raw subset counts $512,64,128,128$. Their curve domains have $6,4,5,5$
rays. The four maximal roofs use $790,482,372,372$ vertex systems
and all give cubic eight. Proposition~\ref{prop:maximal-curve-bound}
forces every curve roof, leaving four actual curve rays in each class.
No intermediate Cartier-rank rejection is used.

Among all twenty original point domains, each class leaves two rays
with one coefficient each. For the first pair they are $\pm e_3$,
both with coefficient zero. For 17465 they are $-e_4$ of coefficient
zero and $e_3$ of coefficient one; for 17469 they are $-e_3$ of
coefficient one and $-e_4$ of coefficient zero. The complete tests are
\[
\begin{array}{c|rrrr|c}
\text{class}&\multicolumn{4}{c|}{F^4\text{ in subset order}}&\text{surviving masks}\\ \hline
13478&4&2&2&0&1,2\\13505&4&2&2&0&1,2\\
17465&10/3&8/3&8/3&2&3\\17469&10/3&8/3&8/3&2&3
\end{array}
\]
All sixteen subsets give actual fans; the six survivors have Cartier
rank two and tuple $(20,20,16,8,2)$. The point domains use
$902,902,512,512$ vertex systems, and 96 direct volumes check the
reference, curve and point polynomials altogether.

The involution
\begin{equation}\label{eq:v4023-involution}
 (x,y,z,w)\longmapsto(x,y,x-y-z,w)
\end{equation}
has determinant $-1$ and zero principal shift. It exchanges masks one
and two within each first-pair class and identifies 17465-3 with
17469-3. Every ray, cone and coefficient is checked. Choose the
actual contraction orientation 13478 or 17465 before adapting the
family. The representatives are 13478-1 and 17465-3, with sixteen
and fifteen rays and Cartier indices two and one. This does not
identify the separately adapted complementary models. Their full
polytopes and nefness are checked using 7,508 vertex systems, 186
slices and 1,256 first/double-section box points. Every survivor has
counts $6,20$; the index-two models have nineteen quadratic products,
the Cartier models twenty. See \cite[\S6, v07-4023]{CA}.

\subsubsection{The complete $\Q$-Cartier branch}
The common cover in Section~\ref{sec:finite-domains} forces coset
$(1/2,1/2,0,0)$ and eight surface rays of height $1/2$. Six remaining
curve rays and three point rays, each with one allowed height, give
512 subsets. Test the 64 curve subsets first: 28 have a selected
inequality that is not a facet, and 35 have nonzero $AB^3$ for
$B=F-A$. The single survivor extracts $(0,0,-1,-1)$ and
$(0,0,1,-1)$, each of height one. Its polynomial is
$20-24t^2+8t^4$, compared with the required
$20-24t^2+6t^4$. Point changes neither alter $AB^3$ nor make a
redundant curve inequality genuine.

The remaining point bits correspond to $-e_3,-e_4,e_3$, all of
height one. Masks two, three, six and seven have a selected nonfacet.
Masks zero and five have $B^4=8,4$ respectively. Only masks one and
four have $B^4=6$, as required. They have twenty rays and Cartier rank
two. See \cite[\S6, v07-4023]{CA}.

Involution~\eqref{eq:v4023-involution} exchanges these two full fans
and preserves $f_v=1-h_v+(v_1+v_2)/2$. Choose point mask one, full
extra mask eleven. All 42 support characters across the two models
satisfy every global inequality. Both primitive divisors are nef of
exact Cartier index two. The contraction has seven rays and seven
vertices; its canonical shift $(7,5,1,2)$ gives $-K=4F$ and integral
anticanonical vertices. Independent full degree-zero-through-nine
counts use 4,470 slices and 118,282 box points across both models.
Thus the contraction and full-center results apply to every actual
family in this branch.

\subsubsection{All three full rings and scheme centers}
Write $\mathrm n$ for 13478-1, $\mathrm c$ for 17465-3 and
$\mathrm q$ for the $\Q$-Cartier mask-one model. Their full rings are
\begin{align}
 A_{\rm n}&=\C[a,b,c,d,e,f,z]/(bf-d^2,ae-bc),\label{eq:v4023-rings}\\
 A_{\rm c}&=\C[a,b,c,d,e,f]/(be-c^2),\nonumber\\
 A_{\rm q}&=\C[a,b,c,d,e,f,z,w]/
 (cf-de,bf-cd,be-c^2,a^2c-fz,a^2b-dz,a^2de-f^2z).\nonumber
\end{align}
Letters $a$ through $f$ have degree one and $z,w$ degree two. The
last quartic is redundant, since
\[
 f(a^2c-fz)-a^2(cf-de)=a^2de-f^2z,
\]
but belongs to the complete printed Gr\"obner basis. The augmented
character tables, in the same order, are
\[
\begin{array}{c|rrrrr}
&\multicolumn{5}{c}{A_{\rm n}}\\ \hline
a&-3&0&0&-1&1\\b&-2&0&0&0&1\\c&-2&1&0&-1&1\\
d&-1&0&0&0&1\\e&-1&1&0&0&1\\f&0&0&0&0&1\\z&-3&1&1&-1&2
\end{array}
\quad
\begin{array}{c|rrrrr}
&\multicolumn{5}{c}{A_{\rm c}}\\ \hline
a&-3&-1&-1&-1&1\\b&-2&-1&-1&0&1\\c&-1&-1&-1&0&1\\
d&-1&0&-1&0&1\\e&0&-1&-1&0&1\\f&0&0&0&0&1
\end{array}
\]
\[
\begin{array}{c|rrrrr}
&\multicolumn{5}{c}{A_{\rm q}}\\ \hline
a&-3&-1&0&-1&1\\b&-2&-1&0&0&1\\c&-1&-1&0&0&1\\
d&-1&0&0&0&1\\e&0&-1&0&0&1\\f&0&0&0&0&1\\
z&-7&-3&0&-2&2\\w&-3&-3&-1&-1&2
\end{array}
\]
The original nine ray coefficients for all three models are
\[
\begin{array}{rrrr|rr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm n}&e_{\rm n}&f_{\rm c}&e_{\rm c}&f_{\rm q}&e_{\rm q}\\ \hline
-1&-1&-1&-1&0&4&0&10&0&14\\-1&-1&-1&3&2&4&0&6&0&6\\
-1&-1&1&-1&0&6&0&4&0&12\\-1&-1&1&3&2&6&0&0&0&4\\
-1&1&-1&-1&0&8&0&6&1&8\\-1&1&-1&3&0&0&0&2&1&0\\
0&2&-1&-1&0&4&1&3&2&0\\1&-1&-1&-1&2&0&0&0&1&4\\
1&-1&3&-1&2&4&4&4&1&0
\end{array}
\]
Their additional rays and coefficients are
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{A_{\rm n}}&f_v&e_v\\ \hline
-1&-1&-1&1&0&0\\-1&-1&1&1&0&2\\
0&0&-1&-1&0&0\\0&0&1&-1&0&2\\
0&1&-1&0&0&0\\0&1&0&0&0&1\\0&0&1&0&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{A_{\rm c}}&f_v&e_v\\ \hline
0&0&1&-1&1&1\\0&1&-1&-1&0&1\\
0&1&-1&0&0&0\\0&1&0&0&1&1\\
0&0&0&-1&0&0\\0&0&1&0&1&0
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{A_{\rm q}}&f_v&e_v\\ \hline
-1&0&-1&-1&0&9\\-1&0&-1&3&0&1\\
-1&0&0&-1&0&8\\-1&0&0&3&0&0\\
0&-1&-1&-1&0&7\\0&-1&-1&1&0&3\\
0&-1&2&-1&0&4\\0&-1&2&1&0&0\\
0&0&-1&-1&0&2\\0&0&-1&0&0&0\\0&0&1&-1&0&0
\end{array}
\]
The canonical shifts are $u_{\rm n}=(6,-2,-1,2)$,
$u_{\rm c}=(5,2,3,1)$ and $u_{\rm q}=(7,5,1,2)$. Every row
satisfies $e_v=4f_v-1-\langle u,v\rangle$. The complete fourth-degree
section test identifies $-u$ as the unique exceptional section in
each model. Thus these orders define the actual center ideals by
Proposition~\ref{prop:center-ideal}.

All primitive extremal generators of the three section cones occur
in the tables at height at most two. Subtracting integer parts in a
five-dimensional simplicial subcone leaves integral height at most
nine. Every section through degree nine is a monomial image of these
generators, proving full generation. The complete denominator-one or
denominator-two polytopes have section counts
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
Period-two Ehrhart interpolation determines the full quadric function.
The printed binomials are Gr\"obner bases for section degree followed
by lexicographic order. Their $1,0,15$ base critical pairs reduce;
independent initial Hilbert numerators are $(1-t^2)^2$, $1-t^2$ and
$(1-t^2)^3$. Each presented ring has series $(1-t^2)/(1-t)^6$.
The surjections to the full section rings are therefore isomorphisms
in every degree. All augmented maximal minors also give lattice index
one. No generation by degree one is imposed on these special rings.

The full ideals and opposite spaces in these coordinates are
\begin{align*}
 Q_{\rm n}&=(z^2,cfz,cez,cdz,bez,bcz,acz,acf^2,a^2z),\\
 R_{\rm n}&=\langle bcez^2,bc^2z^2,acfz^2,acdz^2,abcz^2,a^2cz^2\rangle,\\
 Q_{\rm c}&=(b^2df,adef,ade^2,ad^2f,acdf,abf^2,abdf,a^2df,a^2bf),\\
 R_{\rm c}&=\langle a^2d^2e^2f,a^2c^2df^2,a^2bd^2f^2,
                         a^2bcdf^2,a^2b^2df^2,a^3bdf^2\rangle,\\
 Q_{\rm q}&=(w^2,zw,e^2z,b^2w,aew,adw,acw,abw,a^2w),\\
 R_{\rm q}&=\langle fzw^2,ezw^2,dzw^2,czw^2,bzw^2,azw^2\rangle.
\end{align*}
The complete minimal-exponent bounds and counts are
\[
\begin{array}{c|c|r|r|r}
&\text{caps in variable order}&\text{raw box}&\text{standard box}&\text{minimal}\\ \hline
\rm n&(4,4,3,8,4,3,2)&54000&7776&14\\
\rm c&(3,3,6,5,5,3)&16128&6048&15\\
\rm q&(6,7,9,14,14,8,3,2)&13608000&138060&20
\end{array}
\]
The bound $\alpha_j\leq\max_{v:B_{vj}>0}\lceil e_v/B_{vj}\rceil$
holds because otherwise subtracting that variable preserves every
valuation inequality. Every divisor of a standard monomial is standard.
Forward and reverse enumeration traverse the entire standard boxes,
pruning only multiples of base leaders. The raw 13.6-million box is
never allocated or scanned wholesale. Besides the nine quartics,
all additional minimal monomials have the following factorizations:
\[
\begin{array}{c|c|c}
&\text{minimal monomial}&\text{quartic factorization}\\ \hline
\rm n&d^2ez&f(bez)\\
&c^2d^2f&e(acf^2)\\&c^2d^4&be(acf^2)\\
&acd^2f&b(acf^2)\\&acd^4&b^2(acf^2)\\ \hline
\rm c&c^4df&e^2(b^2df)\\&bc^2df&e(b^2df)\\
&ac^2f^2&e(abf^2)\\&ac^2de&b(ade^2)\\
&ac^4d&b^2(ade^2)\\&a^2c^2f&e(a^2bf)
\end{array}
\]
\[
\begin{array}{c|c}
\multicolumn{2}{c}{A_{\rm q}}\\ \hline
f^4z^3&a^4d^2(e^2z)\\ef^2z^2&a^2d(e^2z)\\
d^4e^2w&f^4(b^2w)\\cd^3ew&f^3(b^2w)\\
c^2ez&b(e^2z)\\c^2d^2w&f^2(b^2w)\\
c^3dw&ef(b^2w)\\c^4w&e^2(b^2w)\\
c^4z&b^2(e^2z)\\bcdw&f(b^2w)\\bc^2w&e(b^2w)
\end{array}
\]
Equal augmented characters verify every identity. Consequently the nine
quartics generate each entire valuation ideal in every degree. The
mixed completions have $28,15,138$ critical pairs and full initial
ideals with $16,16,26$ minimal generators. Their exact Hilbert
numerators give the common center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. Each opposite space has dimension six,
$Q^2$ has rank 42 in degree eight, and $Q^2+A_1R$ spans all 45 sections.
These are full scheme ideals, not radicals or truncated substitutes.

\subsubsection{The two integral-model contradictions}
For $A_{\rm n}$ give $z$ auxiliary weight one and other variables
weight zero. Its full chart has 4,108 coefficients, fifty positive
and 4,058 nonpositive. The sixteen represented basis members have
120 strict pairs and maximum syzygy degree ten; the separate base
pair is also imposed. The five full product maps reconstruct 2,691
products and 1,680 relations with every moving-base correction.
The independent identities number 1,694 for pairs and 4,925 for
products. The resulting 832 rows have rank fifty, certified by 34
disjoint character minors of size at most six and determinant $\pm1$.
See \cite[\S7.11]{CA}.
Lemma~\ref{lem:positive} forces all positive coefficients to vanish
to every order. Both quadratic relations omit $z$ and span the whole
degree-two relation space. Its class remains outside first-section
products, contradicting degree-one generation of the actual generic
quadric algebra. This excludes 13478-1.

For $A_{\rm c}$, dehomogenize the complete center at $f=1$:
\begin{equation}\label{eq:v4023-local-center}
 R=\C[a,b,c,d,e]/(be-c^2,b^2d,ade,ad^2,acd,ab,a^2d).
\end{equation}
Every omitted quartic is a multiple of a displayed monomial, and
every displayed one occurs. The class $\sigma=ad$ is nonzero because
the quadratic relation supports omit it. Every variable kills it:
the witnesses are $a^2d,d(ab),acd,ad^2,ade$.
Modulo $\sigma$ the ideal is $(be-c^2,ab,ad,b^2d)$. In
$T[a]$, where $T=\C[b,c,d,e]/(be-c^2)$, put
$J=a(b,d)+(b^2d)$. Coefficientwise comparison gives $(J:a)=(b,d)$.
Thus the quotient $R'$ fits into
\[
 0\longrightarrow\C[a,c,e]/(c^2)\xrightarrow{\ a\ }R'
 \longrightarrow\C[b,c,d,e]/(be-c^2,b^2d)\longrightarrow0.
\]
Both end modules have dimension and depth two at the origin: the
left is a hypersurface, and the right a complete intersection since
$be-c^2$ is irreducible and $b^2d$ is nonzero in its domain quotient.
The depth lemma and $0\to\C\sigma\to R\to R'\to0$ give
$H^0_{\mathfrak m}(R)=\C\sigma$ and $H^1_{\mathfrak m}(R)=0$,
also after completion. The actual total center is a flat excellent
domain of dimension three, with geometrically integral generic fiber.
Lemma~\ref{lem:embedded-point-persistence} produces an associated
prime of its completion with one-dimensional quotient. This is
impossible in its reduced equidimensional completion. The completion
is not presumed a domain. Thus 17465-3 is excluded as well.

\subsubsection{The full $\Q$-Cartier chart and a genuine gauge}
Give $w$ auxiliary weight one and every other variable, including $z$,
weight zero. The six base relation degrees are $2,2,2,3,3,4$.
The full coefficient count is
\[
 3\cdot20+2\cdot50+105+9\cdot96+6(540-6)=4333.
\]
There are 82 positive coefficients of weight one, one of weight two,
and 4,250 nonpositive coefficients. The redundant quartic has its
own normalized lift and every linking relation is imposed. Actual
degreewise freeness and central unit projection provide this canonical
lift even for a redundant central generator. Both degree-two variables
and every coefficient sign are retained.

Impose all base/center quotient ranks through degree eighteen.
The 29 represented combined basis members have 406 strict critical
pairs, with fifteen separate base pairs. Their maximum degree is
eighteen for this list of represented critical pairs. Differentiation gives 77 nonzero
combined-pair and 157 base-pair rows. The five product maps have
degrees $8,10,16,9,12$, columns $81,900,1035,270,405$ and ranks
$45,300,381,136,149$. Their actual containing modules are the mixed
divisor section spaces of Section~\ref{sec:pair-charts}; flatness of
arbitrary powers of $Q$ is not assumed.

All 2,691 products and 1,680 duplicate relations include corrections
from all six moving base relations. The 1,445 nonzero product rows, together with the base syzygies, give rank 82 on all 83 positive columns. Forty-five disjoint
character minors, size at most nine and determinant $\pm1$, certify
this rank. The full-character functional $(0,0,-1,0,0)$ agrees with
the geometric $w$-weight on every generator; nonpositive columns cannot
enter these positive equations. See \cite[\S7.11]{CA}. The following
vector spans the kernel of the selected necessary rows on the positive columns:
\begin{align*}
 \delta(a^2c-fz)&=-fw,&\delta(a^2b-dz)&=-dw,\\
 \delta(a^2de-f^2z)&=-f^2w,&\delta(e^2z)&=e^2w,\\
 \delta(R_0,\ldots,R_5)&=(f,e,d,c,b,a)w^3.
\end{align*}
All other entries vanish; its full character is $(4,0,-1,1,0)$.

This vector is the derivative of the genuine graded automorphism
\begin{equation}\label{eq:v4023-gauge}
 z\longmapsto z+hw,
\end{equation}
whose inverse uses $-h$. Its action on the three affected base
relations and on $e^2z$ is exactly as displayed. The generator $zw$
becomes $zw+hw^2$; subtract $h$ times the first center generator
$w^2$ to restore graph normalization. All six opposite sections
acquire $h(f,e,d,c,b,a)w^3$. See \cite[\S7.11]{CA}. The coefficient $\ell$ of $fw$ in $a^2c-fz$ has
derivative $-1$ with respect to $h$.

On every arc induced by the family, graph renormalization uses matrices with central
unit determinants. Lemma~\ref{lem:gauge} gives a formal $h$ making
$\ell=0$ identically. The homogeneous slice has no positive tangent
direction. Lemma~\ref{lem:positive} forces every positive coefficient
to vanish in its completed local ring, including the weight-two one.
All nonpositive parameters, nilpotents and arbitrary ramification
remain allowed. This is an all-order identity, not an inference from
first-order rigidity alone.

The three quadratic base relations now omit $w$. The polynomial
degree-two space has dimension $21+2=23$, and the actual flat quotient
has dimension twenty. Their central unit minor keeps the three
relations independent, spanning the entire generic degree-two relation
space. Higher-degree relations add no quadratic relation. Every
first-section product and every quadratic relation has zero $w$
coordinate, so the class of $w$ survives outside the image of those
products. The actual generic ring is the section ring of a smooth
quadric and is generated in degree one, a contradiction.

\begin{targetconclusion}\label{prop:v4023-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-4023.
\end{targetconclusion}
\begin{proof}
The complete integral cover permits orientation to 13478-1 or 17465-3;
their respective generation and embedded-point contradictions exclude
both. The complete $\Q$-Cartier cover and its explicit involution
reduce that branch to the model excluded by the genuine gauge above.
The common geometric reductions retain both marks before completion
and use the generic quadric. No generic isomorphism to the
specified marked $Y_L$, equivariance or prior embedding is assumed.
\end{proof}
\subsection{The target v07-211: a forced singular center}
\label{subsec:v211}

For the non-$\Q$-Cartier class on $X_0$, the generic section ring
would require a generator of degree two. For the $\Q$-Cartier class,
the equations of the center force the $b$-coordinate point to be
singular. Each conclusion contradicts the blowup description in
Proposition~\ref{prop:blowup}.

The model and equation tables are in \cite[\S6, \S7.12 and \S8, M24]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(0,\tfrac12,\tfrac12,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
140147 & $(0,0,0,0,2,2,2,2,0,0,2)$ & 141653 & 27\\
141653 & $(0,0,0,0,0,2,2,4,0,0,2)$ & 140147 & 27\\
\bottomrule\end{tabular}\end{center}

Both classes have old surface energy four and maximum additional
energy zero. Equality forces every surface contribution to vanish;
relative ampleness prohibits extracting a ray at a linear support
point. All seventeen nontrivial profiles and 23 dual face areas are
checked. The old support references have Cartier rank four and
$(AF^3,F^4)=(38/3,179/18)$; their intermediate rank is not an exclusion.

The remaining coefficient domains contain 52 intervals in total.
Each orientation has six possible curve rays and three possible point
rays, giving 512 raw subsets. The maximal curve roof uses 1,030 vertex
systems per orientation and has cubic eight. Equality forces the
whole roof by Proposition~\ref{prop:maximal-curve-bound}, leaving
four actual curve rays. For 140147 these are
\[
\begin{array}{rrrr|r}
\multicolumn{4}{c|}{v}&f_v\\ \hline
-1&0&0&-1&0\\-1&0&0&1&0\\0&1&0&-1&1\\0&1&0&0&1
\end{array}
\]
Every point domain is tested after this roof. Only $\pm e_4$ remain,
each of coefficient zero. The four choices in either orientation
have fourth powers $4,2,2,0$. All eight fans are actual; the four
singletons have Cartier rank two and tuple $(20,20,16,8,2)$.
Each point calculation uses nine local patterns and 997 systems.
There are 32 direct point-volume checks and sixteen reference/curve
volume checks. Thus no raw subset scan is needed beyond these forced
roofs and complete point choices.

The integral maps
\begin{equation}\label{eq:v211-identifications}
 J(x,y,z,w)=(x,y,z,-y-z-w),\qquad S(x,y,z,w)=(x,z,y,w)
\end{equation}
identify all four survivors with 140147-1. The corresponding principal
shifts for $J,S,J\circ S$ are $0,(0,-1,1,0),(0,-1,1,0)$, using
\[
 f_{\mathrm{source},i}-f_{\mathrm{target},\pi(i)}
       =\langle u,v_{\mathrm{target},\pi(i)}\rangle.
\]
Every ray, cone and integral coefficient is checked, as are the
unimodular determinants. The chosen model has sixteen rays and
nineteen cones. Across the four models, 5,496 full support systems,
408 first/double-section box points and 88 slices prove nefness,
Cartier index two and section counts $6,20$. On each of these special models, products span 19 of the 20
dimensions in degree two. To rule out a family by this test we must
show that $G_2$ remains nonzero on its generic fiber. Complete primitive counts
through degree nine use 24,963 box points and 1,595 slices. The values
are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
Denominator-two Ehrhart interpolation proves the quadric Hilbert
function in every degree. All four $A+F$ counts are 38, with 960
box points and 192 slices. This value is a numerical cross-check only.
The mixed Euler equality required for an actual family follows from Proposition~\ref{prop:mixed-euler}. See \cite[\S6, v07-211]{CA}.

The separate $\Q$-Cartier cover in Section~\ref{sec:finite-domains}
forces coset $(0,1/2,1/2,0)$, eight surface rays and six curve rays. All four
point choices have $B^4=8,6,6,4$; the two singletons are exchanged
by $J$ with no principal shift. Choose mask one, with 26 rays and
25 cones. Its primitive divisor is nef of Cartier index two, and
its contraction has eight rays, seven cones and $-K=4F$.
All-degree section equality follows from its complete denominator-two
polytope. No compatibility of the separately adapted complementary
models is imposed.

\subsubsection{Both section rings and scheme centers}
With six degree-one letters and $\deg z=2$, write
\begin{align}
 A_{\rm n}&=\C[a,b,c,d,e,f,z]/(ce-d^2,af-be),\label{eq:v211-rings}\\
 A_{\rm q}&=\C[a,b,c,d,e,f,z]/(bd-ae,af-ce).\nonumber
\end{align}
Their augmented character tables are
\[
\begin{array}{c|rrrrr|rrrrr}
&\multicolumn{5}{c|}{A_{\rm n}}&\multicolumn{5}{c}{A_{\rm q}}\\ \hline
a&-1&-1&0&0&1&0&-1&0&0&1\\
b&-1&0&-1&0&1&0&-1&-1&0&1\\
c&0&-1&-1&0&1&-1&-1&0&0&1\\
d&0&-1&0&0&1&0&0&0&0&1\\
e&0&-1&1&0&1&0&0&-1&0&1\\
f&0&0&0&0&1&-1&0&-1&0&1\\
z&-1&-1&-1&1&2&-1&-2&-2&-1&2
\end{array}
\]
For clarity the $\Q$-Cartier base transport from the v07-102 representative
uses the integral matrix and section translation
\[
 M=\begin{pmatrix}-1&0&0&0\\1&0&1&0\\0&-1&1&0\\2&0&0&1\end{pmatrix},
 \qquad t=(-1,0,-1,0).
\]
It sends a source character $(m,d)$ to $(M^{-T}m+dt,d)$.
All base rays, cones and primitive coefficients are checked. The
own ring can also be identified directly: the coprime squarefree
leaders $bd,af$, obtained by auxiliary weights $(2,3,1,3,1,2,0)$
after section degree, make its quotient reduced. Inverting $a$
eliminates $e=bd/a$ and $f=bcd/a^2$, giving a domain. A minimal
prime containing $a$ contains one of $b,d$ and one of $c,e$, so has
height at least three, contrary to the two-generator height theorem
\tagref{0BBZ}. Thus the quotient is a domain. Its augmented-character
rank is five, so its map to the full section ring is injective.
Both have Hilbert series $(1-t^2)/(1-t)^6$, proving equality in every
degree, without assuming generation in degree one.

For $A_{\rm n}$ every primitive extremal section-cone ray appears in
the character table at height at most two. Subtracting integer parts
in a five-dimensional simplicial subcone reduces generation to height
at most nine. All 7,274 monomial images through that degree equal
the complete section sets. The two binomials have coprime leaders
$ce,af$, with their single critical pair reducing to zero. Their
initial numerator is $(1-t^2)^2$; all-degree Hilbert comparison proves
the asserted full presentation. The augmented maximal minors have
gcd one in both models.

The original eleven model rays have coefficients
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm n}&e_{\rm n}&f_{\rm q}&e_{\rm q}\\ \hline
-1&-1&-1&-1&0&4&0&8\\-1&-1&-1&3&0&8&0&4\\
-1&-1&1&-1&0&0&1&6\\-1&-1&1&1&0&2&1&4\\
-1&0&2&-1&2&4&2&4\\-1&1&-1&-1&2&8&1&6\\
-1&1&-1&1&2&10&1&4\\-1&2&0&-1&2&4&2&4\\
1&-1&-1&-1&0&0&0&4\\1&-1&-1&3&0&4&0&0\\
1&1&1&-1&2&0&2&0
\end{array}
\]
Their additional rays and coefficients are
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{A_{\rm n}}&f_v&e_v\\ \hline
-1&0&0&-1&0&0\\-1&0&0&1&0&2\\
0&1&0&-1&1&0\\0&1&0&0&1&1\\0&0&0&1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{A_{\rm q}}&f_v&e_v\\ \hline
-1&-1&0&-1&0&5\\-1&-1&0&2&0&2\\
-1&0&-1&-1&0&5\\-1&0&-1&2&0&2\\
0&-1&0&-1&0&3\\0&-1&0&2&0&0\\
0&0&-1&-1&0&3\\0&0&-1&2&0&0\\
-1&0&0&-1&0&2\\-1&0&0&1&0&0\\
0&0&1&-1&1&1\\0&0&1&0&1&0\\
0&1&0&-1&1&1\\0&1&0&0&1&0\\0&0&0&-1&0&0
\end{array}
\]
The canonical shifts are $u_{\rm n}=(2,2,2,-1)$ and
$u_{\rm q}=(2,3,3,1)$, with $e_v=4f_v-1-\langle u,v\rangle$.
The unique exceptional section has character $-u$; all 294 generator
orders on the 42 model rays are checked. The actual full centers
and opposite spaces, using these orders and thresholds $E,2E$, are
\begin{align*}
 Q_{\rm n}&=(z^2,cfz,bfz,bez,bdz,b^2z,abz,abc^2,a^2z),\\
 R_{\rm n}&=\langle b^2fz^2,b^2ez^2,b^2dz^2,abcz^2,ab^2z^2,a^2bz^2\rangle,\\
 Q_{\rm q}&=(z^2,f^2z,dfz,cfz,cez,cdz,c^2z,b^2cf,aez),\\
 R_{\rm q}&=\langle cf^2z^2,cefz^2,cdfz^2,c^2fz^2,c^2ez^2,bcfz^2\rangle.
\end{align*}
The complete minimal-exponent domains are
\[
\begin{array}{c|c|r|r|r}
&\text{caps in variable order}&\text{raw box}&\text{standard box}&\text{minimal}\\ \hline
\rm n&(5,4,5,10,1,5,2)&71280&12705&14\\
\rm q&(8,6,6,6,8,6,2)&583443&36855&13
\end{array}
\]
The bound follows by subtracting any variable whose exponent exceeds
$\max_{v:B_{vj}>0}\lceil e_v/B_{vj}\rceil$. Both forward and reverse
standard-box enumerations are complete; they prune only multiples of
base leaders. Apart from the nine displayed quartics, all minimal
feasible monomials have the identities
\[
\begin{array}{c|c|c}
&\text{minimum}&\text{quartic factorization}\\ \hline
\rm n&d^2fz&e(cfz)\\&b^2d^4&ef(abc^2)\\
&b^2cd^2&f(abc^2)\\&abd^4&e^2(abc^2)\\&abcd^2&e(abc^2)\\ \hline
\rm q&c^3e^4&d^2f(b^2cf)\\&bc^2e^2&d(b^2cf)\\
&b^2c^2e&a(b^2cf)\\&ac^2e^3&d^2(b^2cf)
\end{array}
\]
Equality of augmented characters verifies them. Hence the quartics
generate the full valuation ideals in every degree. The complete
mixed bases have 28 and 26 critical pairs and 16 and 15 initial
minimal generators. Independent Hilbert calculations give
\[
 \operatorname{Hilb}(A/Q,t)=\frac{1+3t+5t^2+7t^3}{(1-t)^3}
\]
in both cases. The opposite spaces have dimension six; the quartic
squares have rank 41, and $Q^2+A_1R$ spans all 45 required sections.
See \cite[\S7.12 and \S8, M24]{CA}. No radical or truncated ideal replaces a center.

\subsubsection{The full weighted charts and the integral exclusion}
Give $z$ auxiliary weight one and all other variables weight zero.
Both full charts have
\[
 2\cdot20+9\cdot96+6(540-6)=4108
\]
coefficients, with fifty positive of weight one and 4,058 nonpositive.
The rationally Cartier count below uses the secondary order of family (96) in \cite[\S7.12]{CA}; the first-stage list at secondary weight zero has 17 members. The combined bases have sixteen and fifteen members and 120 and 105
strict pairs, with one separate base pair each. Their maximum pair
degrees are ten and eleven. Retain all quotient ranks through degree
eighteen, so both cutoffs suffice. The five full product maps have
2,691 columns and 1,680 relations altogether, with ranks
$45,300,381,136,149$ as in Section~\ref{sec:pair-charts}.

For $A_{\rm n}$ the resulting 915 rows have rank fifty. Thirty-four disjoint character
minors have maximum size five and determinants in $\{-1,1,2\}$.
For $A_{\rm q}$ the 936 rows have rank 49. Thirty nonempty character
minors have maximum size seven and determinants $\pm1$. The remaining block contributes the empty minor of determinant one. The complete
row characters exclude omitted nonpositive columns; these ranks are
from the full necessary chart, not a restriction to selected families.

For the integral model, Lemma~\ref{lem:positive} kills every positive
coefficient in the completed necessary ring. Both base quadrics omit
$z$ to all orders. Their central unit minor keeps them independent;
the 22 polynomial monomials in degree two map to a module of dimension
twenty, so these two relations span the entire relation space there.
The class of $z$ remains outside first-section products. This contradicts
degree-one generation of the smooth generic quadric algebra,
and excludes the entire integral branch.

\subsubsection{The complete parameter line and actual ordinary pair}
The $\Q$-Cartier positive kernel has a single nonzero entry,
$\delta(bd-ae)=z$. Its full character is $(-1,-1,-1,-1,0)$.
It integrates over the whole parameter ring as
\begin{equation}\label{eq:v211-line}
 bd-ae+uz,\qquad af-ce,\qquad Q_{\rm q},\qquad R_{\rm q}.
\end{equation}
For the section-degree/auxiliary-weight order above, a complete monic
basis consists of these two base relations, the nine quartics, and
\[
 bc^2e^2,\quad b^2c^2e,\quad ac^2e^3,\quad c^3e^4.
\]
All fifteen original-generator representations and 105 strict pair
identities are checked over $\C[u]$, with the base pair checked separately.
The 8,580 lifted terms have nonnegative parameter exponents at most
two. Monic division gives the full base and center Hilbert series
in every degree. All five product maps have exact constant ranks:
2,691 normal-form identities, 2,691 span identities and 1,011 unit
selected leaders give both bounds everywhere on the line. The six
opposite sections are unchanged. These are polynomial identities,
not conclusions from testing $u=1$.

The homogeneous implicit argument writes every positive coordinate as
$\kappa_j u+\psi_j(u,c)$, where $c$ includes all nonpositive coordinates,
every term of $\psi_j$ has weight one and order at least two, and each
has a factor $u$. If an actual arc had $u=0$, all positive coefficients
would vanish, giving the same generic-generation contradiction.
Otherwise $n=\operatorname{ord}_\tau u$ is finite and positive.
Replace $z$ by $\tau^{-n}z$ and multiply each generator by
$\tau^{n\mathrm{wt}(g)}$. Nonpositive coefficients still vanish modulo
$\tau$. Higher positive terms divided by $\tau^n$ also vanish there:
they have either two $u$ factors or one $u$ and at least one $c$.
The special pair is the line at a nonzero residue, normalized to $u=1$
by a constant rescaling. These changes preserve the generic pair.

The transformed graded quotients have generic rank equal to special
dimension in every degree, so the DVR structure theorem makes them
free. This gives flatness of the full base and center, not just selected
Hilbert values. The unit coefficient of $z$ now eliminates it over the
DVR. The special ordinary pair has
\[
 q=af-ce,\qquad L=ae-bd,
\]
and full center and opposite space
\begin{equation}\label{eq:v211-ordinary}
\begin{split}
 Q&=(L^2,f^2L,dfL,cfL,ceL,cdL,c^2L,b^2cf,aeL),\\
 R&=\langle cf^2L^2,cefL^2,cdfL^2,c^2fL^2,c^2eL^2,bcfL^2\rangle.
\end{split}
\end{equation}
The residual lattice is the integral quotient by
$\chi=(-1,-1,-1,-1,0)$, using its unit coordinate zero. Its spatial
characters are
\[
\begin{array}{c|rrr}
a&-1&0&0\\b&-1&-1&0\\c&0&1&1\\d&0&0&0\\e&0&-1&0\\f&1&0&1
\end{array}
\]
Every displayed form is homogeneous for these characters. In the
ordinary chart, reduce each opposite section using $af=ce$ and order
its basis as $(R_4,R_5,R_3,R_2,R_1,R_0)$. Its unit projection minor
normalizes this same six-plane; all original quartics and its scheme
structure remain. The ordinary pair has the actual smooth geometrically
integral surface as generic center, by the family reduction. It is
not a smoothing chosen independently of the original family.

\subsubsection{All-order support and a singular point on the generic center}
The full ordinary chart has $20+9\cdot96+6(540-6)=4088$ coefficients.
Its 23-member represented basis (fourteen in a reduced basis) has 253 strict pairs of maximum degree
thirteen, within cutoff sixteen. Preparation checks every pair,
2,691 products, 1,011 selected span identities and 1,680 relations,
including moving-quadric corrections. Thirty-six genuine linear
coordinate controls have 576 normalization identities and image rank
32, with 23 homogeneous invertible Jacobian blocks. Lemma~\ref{lem:gauge}
puts every arc induced by the family into this slice by elementary changes and unit
scalings, followed by unit graph renormalization.

All 559 full-character blocks, of size at most 31, supply 4,050
independent rows: 32 gauges, 745 pair rows and 3,273 product rows.
Full-character support is checked on every equation. The remaining
38 homogeneous upper parameters have weights
\[
\begin{array}{c|rrrrr}
\text{weight}&0&1&2&3&4\\ \hline
\text{upper dimension}&7&6&14&8&3
\end{array}
\]
for the functional $(1,1,-2)$. On the variables its weights are
\[
 (\mathrm{wt}(a),\ldots,\mathrm{wt}(f))=(-1,-2,-1,0,-1,-1).
\]
All 239 negative blocks have full column rank. Lemma~\ref{lem:characters}
expresses coefficients homogeneously in the nonnegative upper
parameters, modulo all residual equations. Consequently every negative
coefficient vanishes to every order. The seven zero-weight parameters,
nilpotents and arbitrary ramification remain allowed. No integration
of the upper tangent space is asserted.

For the base equation followed by the nine quartics in
\eqref{eq:v211-ordinary}, the central weights are
\[
 (-2,-4,-4,-3,-4,-4,-3,-4,-6,-4).
\]
Thus every actual quadratic monomial has weight at least $-2$, and
every monomial of each actual quartic has weight at least its displayed
central weight, in particular at least $-6$. These are all-order
support restrictions on the actual polynomials, allowing every
higher-weight coefficient.

Consider the point $P_b=[0:1:0:0:0:0]$ over the generic field.
In the affine chart $b=1$, a quadric constant term comes from $b^2$
of weight $-4$, and a linear term in any of $a,c,e,f$ comes from
$b$ times that variable, of weight $-3$. Both are forbidden.
Only $bd$, of weight $-2$, can supply a differential, along $d$.
For any quartic the constant term $b^4$ has weight $-8$, and each
$b^3a,b^3c,b^3e,b^3f$ has weight $-7$. These too are forbidden.
Only $b^3d$, of weight $-6$, can supply a differential. The sole
quartic permitting it is the eighth center generator $b^2cf$.

All ten actual generators therefore vanish at $P_b$, and every
differential lies in the span of $\mathrm{d}d$. Their entire local
ideal lies in $(d)+\mathfrak m^2$. Multiplication by local functions
adds no independent linear term. Saturating a homogeneous ideal adds
no equation on $b\ne0$, because powers of $b$ are units there.
The Zariski tangent space of the center has dimension at least $5-1=4$,
contrary to its required smooth surface dimension two. Both the
quadric and the exceptional quartic may have nonzero aligned
differentials; neither is separately required to vanish.

For a small direct check, enumerate all 21 quadratic and all 126
quartic monomials for each of the nine generators. The 1,155 tests
allow 733 independent coefficients, a superset of the actual chart,
and give precisely these zero values and the single possible
differential direction.  The
support enumeration does not replace the all-order formal argument.

This is the tangent-space obstruction of Lemma~\ref{lem:ordinary-singularity}(2).

\begin{targetconclusion}\label{prop:v211-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-211.
\end{targetconclusion}
\begin{proof}
The complete integral cover reduces to the missing-generator
contradiction. The separate complete $\Q$-Cartier cover, full parameter
line and valuation normalization produce the actual ordinary pair
just excluded by its forced singular center. Both branches retain
the full unpolarized family definition and both marked fibers before
completion. The generic Fano fiber need not be isomorphic to marked
$Y_L$; its actual smooth quadric and center provide the contradictions.
\end{proof}
\subsection{The target v07-338: three integral models and an ordinary center}
\label{subsec:v338}

The integral cover requires all curve and point choices: the maximal
curve bound alone is inconclusive. Its three necessary representatives
are excluded by an embedded-point argument and two genuine coordinate
gauges. The separate $\Q$-Cartier branch has a nontrivial positive
parameter line; its ordinary limit has a forced singular center.
The model and equation tables are in \cite[\S6, \S7.13 and \S8, M25]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(0,\tfrac12,\tfrac12,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
204077 & $(0,0,0,0,2,2,1,5,0,0,1)$ & 204117 & 32\\
204117 & $(0,0,0,0,2,2,3,3,0,0,1)$ & 204077 & 32\\
\bottomrule\end{tabular}\end{center}

For each orientation, old surface energy two plus maximum exceptional
energy two equals the required four. Lemma~\ref{lem:strict-energy}
therefore forces all four surface rays
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{v}&f_{204077}&f_{204117}\\ \hline
-1&0&2&-1&0&1\\-1&0&2&1&0&1\\
-1&2&0&-1&3&2\\-1&2&0&1&3&2
\end{array}
\]
and their whole profiles $(0,1/2,0)$. Their dual degrees are one;
all other exceptional surface contributions vanish. All 23 old dual
face areas are checked. The two fifteen-ray reference fans have
Cartier rank four and $(AF^3,F^4)=(38/3,179/18)$.
The remaining domain has 88 intervals in total and 22 optional rays
per orientation, each with exactly one integral coefficient.
The maximal curve cubic is six, so it cannot force the required
cubic eight and is not used to discard any choices.

Every family supplies both complementary classes. Choose 204077 before
adapting; simultaneous nefness of both orientations is not required.
Its four curve groups have sizes $5,5,1,1$. Their
$32+32+2+2=68$ local subsets are checked in six disjoint batches,
using 129,316 support systems. There are 28 actual local choices
and forty redundant-ray choices. All 576 tuples of actual choices
are tested by disjoint-center additivity. Eight have total cubic
change $-14/3$, hence $AF^3=8$; each of their combined fans is rebuilt.
There are 112 direct curve-volume evaluations, including references.

The integral involution
\begin{equation}\label{eq:v338-involution}
 J(x,y,z,w)=(x,y,z,-2x-y-z-w)
\end{equation}
has determinant $-1$ and zero principal shift. Its permutation of the
eight seeds is
\[
 (0)(1\ 5)(2\ 4)(3\ 7)(6).
\]
Every ray, cone,
coefficient and remaining point interval is checked before reducing
to the five representative seeds. Their complete point calculations give
\[
\begin{array}{r|rrrr}
\text{seed}&\text{local cases}&\text{actual tuples}&F^4=2&\rho=2\\ \hline
0&4&4&2&2\\1&8&12&0&0\\2&8&12&1&1\\
3&68&64&0&0\\6&8&16&2&2
\end{array}
\]
For seed three the 68 local cases yield 64 combined tuples, none with the required fourth power.
Intermediate Cartier ranks never exclude a local choice.

The surviving seed/final pairs are $(0,0)$, $(0,1)$, $(2,0)$, $(6,0)$
and $(6,1)$.
Their tuple is $(20,20,16,8,2)$, with Cartier rank two. The involution
identifies the two seed-zero models and the two seed-six models,
leaving representatives $W_0,W_1,W_2$ with labels $0$--$0$, $2$--$0$
and $6$--$0$. They have $20/22$, $22/25$ and $22/25$ rays/cones.
All extracted rays are primitive and crepant. Global support
inequalities give nef $F$; local denominator lcm two gives its exact
Cartier index. The coherent $A+\epsilon F$ fans are projective.
These statements include nonsimplicial and nonterminal models.

All 23,559 nonsingular primitive support systems, 710 first/double
box points and 150 slices are checked. The six degree-one sections
have eighteen quadratic products but twenty degree-two sections.
On each representative the counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
Complete boxes and slices use 109,473 points and 6,965 slices in total.
Five values in each parity determine the degree-at-most-four Ehrhart
quasipolynomial of period dividing two. Thus the quadric Hilbert
function holds in every degree. All five $A+F$ counts are 38,
checked with 1,500 box points and 300 slices. This value is a numerical cross-check only.
The mixed Euler equality required for an actual family follows from Proposition~\ref{prop:mixed-euler}. See \cite[\S6, v07-338]{CA}.

Separately, the common $\Q$-Cartier cover in
Section~\ref{sec:finite-domains} forces coset $(0,1/2,1/2,0)$,
eight surface rays and eight curve rays. The two singleton point
masks are exchanged by $J$ with zero shift. Choose mask one: its
model $W_{\rm q}$ has 28 rays and 25 cones. Its primitive divisor
is nef of index two; its contraction has nine rays, seven cones
and $-K=4F$. The complete denominator-two polytope gives the same
all-degree primitive section series. The separately adapted models
are not assumed to coexist in one nef chamber.

\subsubsection{Four full primitive rings and their scheme centers}
Put $S=\C[a,b,c,d,e,f,z,w]$, with degrees $1,1,1,1,1,1,2,2$.
The three integral rings and the separate seven-generator ring are
\begin{align}
 A_0&=S/(bf-ce,af-cd,ae-bd,c^2f-ez,bz-c^3),\label{eq:v338-rings}\\
 A_1&=S/(bf-ce,af-cd,ae-bd,ew-fz,bw-cz),\nonumber\\
 A_2&=S/(bf-ce,af-cd,ae-bd,d^2e-fw,bd^2-cw),\nonumber\\
 A_{\rm q}&=\C[a,b,c,d,e,f,z]/(be-af,cd-af).\nonumber
\end{align}
The common first six augmented characters of $A_0,A_1,A_2$ are
\[
\begin{array}{c|rrrrr}
a&-1&-2&0&0&1\\b&-1&-2&1&0&1\\c&-1&-1&0&0&1\\
d&0&-1&0&0&1\\e&0&-1&1&0&1\\f&0&0&0&0&1
\end{array}
\]
and their two degree-two characters are
\[
\begin{array}{c|rrrrr|rrrrr}
i&\multicolumn{5}{c|}{z}&\multicolumn{5}{c}{w}\\ \hline
0&-2&-1&-1&0&2&-1&-2&0&1&2\\
1&-3&-4&0&-1&2&-3&-3&-1&-1&2\\
2&-1&-3&1&1&2&0&-3&1&0&2
\end{array}
\]
For $A_{\rm q}$ the full character table is
\[
\begin{array}{c|rrrrr}
a&-1&-1&-1&0&1\\b&-1&-1&0&0&1\\c&-1&0&-1&0&1\\
d&0&-1&0&0&1\\e&0&0&-1&0&1\\f&0&0&0&0&1\\z&-3&-2&-2&-1&2
\end{array}
\]
All maximal augmented minors have gcd one. In each integral ring,
every primitive extremal section-cone ray occurs at height at most
two. Subtracting integral parts in a simplicial subcone of dimension
five leaves height at most nine. The complete 10,194 monomial images
through that degree generate every section. The first monomials
in the five displayed relations are leaders for weighted degree
then lexicographic order; all ten critical pairs vanish. Their
initial numerator is $(1-t^2)^3$. Comparison with the all-degree
section series proves the entire ring presentation, including odd degrees.

For $A_{\rm q}$ use section degree, then auxiliary weights
$(1,2,2,2,2,1,0)$, then lexicographic order. The coprime squarefree
leaders $be,cd$ give a reduced complete intersection. After inverting
$a$, eliminate $f=be/a$; the remaining relation $cd-be$ is prime.
A minimal prime containing $a$ contains one of $b,e$ and one of
$c,d$, so has height at least three, contradicting the two-generator
height bound \tagref{0BBZ}. Hence the quotient is a domain.
Its augmented-character rank is five, proving injectivity into the
full section ring; equality of the Hilbert series then proves
surjectivity in every degree. In all four cases the series is
$(1-t^2)/(1-t)^6$.

Here is complete ray data for the valuation ideals, compressed by
sharing the original eleven rows. The integral coefficient $f$ is
common to the three integral models; the three columns $e_i$ are
the coefficients of $E_i$. The last two columns describe $W_{\rm q}$.
\[
\begin{array}{rrrr|r|rrr|rr}
\multicolumn{4}{c|}{v}&f&e_0&e_1&e_2&f_{\rm q}&e_{\rm q}\\ \hline
-1&-1&-1&-1&0&4&10&4&0&10\\-1&-1&-1&5&0&10&4&10&0&4\\
-1&-1&1&-1&0&4&10&8&1&8\\-1&-1&1&3&0&8&6&12&1&4\\
-1&1&-1&-1&2&4&6&0&1&8\\-1&1&-1&3&2&8&2&4&1&4\\
-1&1&3&-1&1&0&2&4&3&4\\-1&3&1&-1&5&8&6&4&3&4\\
1&-1&-1&-1&0&0&2&0&0&2\\1&-1&-1&1&0&2&0&2&0&0\\
1&0&0&-1&1&0&0&0&1&0
\end{array}
\]
The integral models also share the four surface rays, with data
\[
\begin{array}{rrrr|r|rrr}
\multicolumn{4}{c|}{v}&f&e_0&e_1&e_2\\ \hline
-1&0&2&-1&0&0&4&4\\-1&0&2&1&0&2&2&6\\
-1&2&0&-1&3&4&4&0\\-1&2&0&1&3&6&2&2
\end{array}
\]
Their remaining ray rows are
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{W_0}&f&e\\ \hline
-1&0&0&-1&0&0\\-1&0&0&3&0&4\\-1&1&0&-1&1&0\\
-1&1&0&2&1&3\\0&0&0&1&0&0
\end{array}
\quad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{W_1}&f&e\\ \hline
-1&0&0&-1&0&4\\-1&0&0&3&0&0\\-1&1&0&-1&1&2\\
-1&1&0&1&1&0\\-1&1&1&1&1&0\\0&0&0&-1&0&0\\0&0&1&-1&0&0
\end{array}
\]
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{W_2}&f&e\\ \hline
-1&0&0&-1&0&0\\-1&0&0&3&0&4\\-1&1&1&-1&1&0\\
-1&1&1&1&1&2\\0&0&0&1&0&0\\0&0&1&-1&0&0\\0&0&1&0&0&1
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{W_{\rm q}}&f&e\\ \hline
-1&-1&0&-1&0&7\\-1&-1&0&4&0&2\\-1&0&-1&-1&0&7\\
-1&0&-1&4&0&2\\0&-1&0&-1&0&3\\0&-1&0&2&0&0\\
0&0&-1&-1&0&3\\0&0&-1&2&0&0\\-1&0&0&-1&0&4\\
-1&0&0&3&0&0\\-1&1&1&-1&1&2\\-1&1&1&1&1&0\\
0&0&1&-1&1&1\\0&0&1&0&1&0\\0&1&0&-1&1&1\\
0&1&0&0&1&0\\0&0&0&-1&0&0
\end{array}
\]
The canonical shifts for $0,1,2,\mathrm q$ are respectively
\[
 (2,4,0,-1),\quad(4,6,0,1),\quad(2,6,-2,-1),\quad(4,3,3,1).
\]
They give $e_v=4f_v-1-\langle u,v\rangle\geq0$, vanishing on the
primitive-polytope facets. The complete degree-four count has exactly
one character with all ray orders at least one, namely $-u$.
Thus $E$ is the unique effective divisor in class $4F-A$.
For a generator $(m,d)$ its ray order is $\langle m,v\rangle+df_v$;
all 708 entries are reconstructed. Proposition~\ref{prop:center-ideal}
therefore gives the full center by the inequalities $\operatorname{ord}_v\geq e_v$
and its opposite space by $\operatorname{ord}_v\geq2e_v$.

Explicitly, the full quartic ideals and opposite six-planes are
\begin{align*}
 Q_0&=(w^2,zw,d^2w,cfw,cew,cdw,c^2w,bcw,a^2z),\\
 R_0&=\langle ezw^2,czw^2,c^2ew^2,c^2dw^2,c^3w^2,azw^2\rangle,\\
 Q_1&=(zw,d^2z,cfz,cez,cdz,c^2w,c^2z,bcz,a^2c^2),\\
 R_1&=\langle c^2fz^2,c^2ez^2,c^2dz^2,c^3zw,c^3z^2,ac^2zw\rangle,\\
 Q_2&=(zw,z^2,cez,c^2z,bez,bdz,bcz,b^2z,a^2bc),\\
 R_2&=\langle bcez^2,bc^2z^2,b^2ez^2,b^2dz^2,b^2cz^2,abcz^2\rangle,\\
 Q_{\rm q}&=(z^2,dez,cfz,c^2z,bfz,bcz,b^2z,afz,a^2bc),\\
 R_{\rm q}&=\langle bcfz^2,bc^2z^2,b^2cz^2,acfz^2,abfz^2,abcz^2\rangle.
\end{align*}
To prove generation of the entire valuation ideal, a coordinatewise
minimal feasible exponent has coordinate at most
$\max_{v:B_{vj}>0}\lceil e_v/B_{vj}\rceil$, with empty maximum zero.
Otherwise division by that variable would preserve every inequality.
Divisors of standard monomials remain standard, so initial pruning
loses no minimum. The complete domains are
\[
\begin{array}{c|c|r|r|r}
 &\text{caps}&\text{raw box}&\text{standard box}&\text{minima}\\ \hline
0&(8,8,5,10,6,4,4,2)&2806650&47850&16\\
1&(6,6,5,10,5,3,3,3)&1241856&34848&16\\
2&(6,5,6,12,6,4,2,5)&2407860&41958&17\\
\rm q&(4,8,8,10,10,8,2)&1323135&48735&12
\end{array}
\]
Besides the nine quartics themselves, the following are all minima,
with explicit quartic factors. Equalities use the augmented characters.
\[
\begin{array}{c|c|c}
 &\text{minimum}&\text{quartic times factor}\\ \hline
0&d^2ez^2&a^2z\,f^3\\&c^2d^2z&a^2z\,f^2\\&c^4d^2&a^2z\,ef\\
 &bc^3d^2&a^2z\,e^2\\&acdz&a^2z\,f\\&ac^3d&a^2z\,e\\&a^2c^3&a^2z\,b\\ \hline
1&fz^2&zw\,e\\&cz^2&zw\,b\\&c^4d^2&a^2c^2\,f^2\\
 &bc^3d^2&a^2c^2\,ef\\&b^2c^2d^2&a^2c^2\,e^2\\
 &ac^3d&a^2c^2\,f\\&abc^2d&a^2c^2\,e
\end{array}
\qquad
\begin{array}{c|c|c}
 &\text{minimum}&\text{quartic times factor}\\ \hline
2&c^4w&a^2bc\,f^2\\&bc^3w&a^2bc\,ef\\&b^2c^2w&a^2bc\,e^2\\
 &ac^3w&a^2bc\,df\\&abc^2w&a^2bc\,de\\&abc^2d&a^2bc\,f\\
 &ab^2cd&a^2bc\,e\\&a^2c^2w&a^2bc\,d^2\\ \hline
\rm q&a^3cf&a^2bc\,e\\&a^3bf&a^2bc\,d\\&a^4f^2&a^2bc\,de
\end{array}
\]
Every feasible standard monomial decreases to one of these minima.
Binomial reduction preserves ray orders. This proves generation in
all degrees. The completed monomial bases have $20,19,17,12$ members;
all $100,95,85,24$ mixed pairs vanish. Separate colon recursions agree
with initial Hilbert numerators and give in every case
\[
 \operatorname{Hilb}(A_i/Q_i,t)=\frac{1+3t+5t^2+7t^3}{(1-t)^3}.
\]
The quartic products span 41 dimensions; adjoining the degree-one
products of $R_i$ gives the full 45-dimensional exceptional-square
module. No radical or reduction has been substituted for the actual center.

\subsubsection{The middle integral model has an impossible embedded point}
In $A_1/Q_1$ take the ordinary chart $a=1$. The base equations
eliminate $e=bd,f=cd$, and the full local center ideal becomes
\begin{equation}\label{eq:v338-local-center}
 J=(bw-cz,c^2,zw,d^2z,cdz,bcz)\subset\C[b,c,d,z,w].
\end{equation}
Indeed the remaining base equations are $d(bw-cz)$ and $bw-cz$;
the nine quartics become
\[
 zw,d^2z,c^2dz,bcdz,cdz,c^2w,c^2z,bcz,c^2.
\]
They generate exactly $J$. The eliminated-variable equations belong
to the original dehomogenized ideal. Substitution in the dehomogenized generators gives the forward inclusion, and the displayed identities give the reverse inclusion.
There is no finite quotient on this degree-one chart.

In the completion of
$(\C[b,c,d,z,w]/J)_{(b,c,d,z,w)}$ at the indicated point put
$\sigma=[cz]=[bw]$. Its class is nonzero:
the sum of the $bw$ and $cz$ coefficients kills the quadratic ideal
spanned by $bw-cz,c^2,zw$ and takes $\sigma$ to one. Each variable
annihilates it; for example $z\sigma=b(zw)-z(bw-cz)$.
To apply Lemma~\ref{lem:embedded-point-persistence} we check the
two local cohomology groups in these same coordinates. The quotient
by $\sigma$ is
\[
 \C[[b,c,d,z,w]]/(c^2,bw,cz,zw,d^2z).
\]
Over $T=\C[[b,d,z,w]]$ it is
$T/(bw,zw,d^2z)\oplus cT/(z,bw)$. The first summand has the
length-two resolution with syzygy columns $(z,-b,0)$ and $(0,d^2,-w)$;
the second is a codimension-two complete intersection. Both have
depth two. Hence $H^0_{\mathfrak m}=\C\sigma$ and
$H^1_{\mathfrak m}=0$ for the original local ring. The second vanishing
is essential to the persistence argument.

The actual algebraic total center supplied by
Propositions~\ref{prop:nef-contraction} and~\ref{prop:center-ideal}
is flat and integral. At this point it is an excellent domain of
dimension three. The lemma forces a one-dimensional associated
quotient in its completion, whereas that completion is reduced and
equidimensional of dimension three. This contradiction excludes $W_1$
for every allowed family, including after ramified base change.

\subsubsection{Two gauges force an extra generator on the generic quadric}
For $W_0,W_2$ name the five base relations $G_0,\ldots,G_4$, the
nine quartics $G_5,\ldots,G_{13}$, and the opposite sections
$V_0,\ldots,V_5$, in printed order. Give auxiliary weight one to
$w$ for $W_0$ and to $z$ for $W_2$, zero to the other letters.
Each full necessary chart has
\[
 (3\cdot20+2\cdot50)+9\cdot96+6(540-6)=4228
\]
coefficients: 63 positive, all of weight one, and 4,165 nonpositive.
Lemma~\ref{lem:canonical-pair-lifts} normalizes every actual family
using saturated degreewise modules and unit central minors. No
complete-intersection assumption is made for the five base equations.
The required Hilbert and product conditions lie in cutoff sixteen.

The represented bases have 25 and 22 members; all 300 and 231
strict pairs have degree at most thirteen and ten. Reduce their derivatives modulo the full center. The five product
maps have columns $81,900,1035,270,405$ and ranks
$45,300,381,136,149$. Their actual containing modules are those in
Lemma~\ref{lem:rank-linearization}; no flatness of ideal powers is assumed.
All 2,691 products and 1,680 duplicate relations per model are checked.
Their derivatives subtract all five moving-base corrections, reduce
modulo the entire base ideal, and project off the entire product span.

The base conditions must also be imposed modulo the base ideal.
In each model the independent selection includes twelve base-syzygy equations.
The resulting ranks are
\[
\begin{array}{c|rrrr}
 &\text{positive columns}&\text{rank}&\text{minors}&\text{largest}\\ \hline
0&63&62&32&6\\2&63&62&40&5
\end{array}
\]
The 72 disjoint full-character minors have determinants in
$\{-2,-1,1\}$. The complete kernels, with every unlisted entry zero, are
\begin{align*}
 W_0:\quad&\delta G_3=-ew,\quad\delta G_4=bw,\quad\delta G_{13}=a^2w,\\
 &\delta V_0=ew^3,\quad\delta V_1=cw^3,\quad\delta V_5=aw^3;\\
 W_2:\quad&\delta G_3=fz,\quad\delta G_4=cz.
\end{align*}
Their augmented characters are $(1,-1,1,1,0)$ and $(-1,0,0,1,0)$.
All rows annihilate these vectors and each has a unit coordinate,
giving matching upper rank bounds. See \cite[\S7.13 and \S8, M25]{CA}.

These kernels are exactly coordinate freedom. For $W_0$ substitute
$z\mapsto z+hw$ and subtract $hw^2=hG_5$ from the $zw$ center
generator $G_6$. For $W_2$ substitute $w\mapsto w-hz$ and add
$hz^2=hG_6$ to its $zw$ generator $G_5$. These are invertible
coordinate and generator changes. All twenty polynomial orbits and
the inverse substitutions are checked, including opposite sections.
Their normalized derivatives are exactly the displayed kernels.
Use the coefficient of $bw$ in $G_4$ (column thirteen) for $W_0$,
and of $fz$ in $G_3$ (column three) for $W_2$. Each has gauge derivative
one and positive homogeneous weight one.

Lemma~\ref{lem:gauge} puts every arc induced by the family into the zero slice of
that coefficient. Canonical graph normalization uses only units,
so the transformed actual arc still satisfies all necessary equations.
Its positive tangent space is zero. Lemma~\ref{lem:positive} forces
all positive coefficients to vanish to every order, with every
nonpositive coefficient retained. This applies to nonreduced charts,
ramified arcs and arbitrarily late first nonzero coefficients.

In either model the three quadratic relations now omit the auxiliary
degree-two variable. They span the entire quadratic relation space:
the weighted polynomial algebra has dimension 23 in degree two,
the actual algebra has dimension twenty, and the unit central pivot
minor gives three independent relations. Cubic relations add none
there. Thus that auxiliary generator cannot lie in the image of
$\operatorname{Sym}^2$ of degree one over the completed generic field.
The actual generic primitive algebra is the section ring of a smooth
quadric, which is generated in degree one. This contradiction excludes
$W_0,W_2$ and their polarized partners. It does not assert generation
in degree one on the toric special fiber.

\subsubsection{The $\Q$-Cartier parameter line and its ordinary limit}
For $A_{\rm q}$ give $z$ auxiliary weight one, all six other letters
weight zero. The full chart has 4,108 coefficients, fifty positive
of weight one and 4,058 nonpositive. Use the secondary order of family (101) in \cite[\S7.13]{CA}; the first-stage list at secondary weight zero has 18 members. Its fourteen-member represented
basis has 91 strict pairs of degree at most ten.  Its 927 necessary rows have rank 49. The 26 disjoint
character minors, of size at most seven and determinant $\pm1$,
leave exactly
\[
 \delta B_0=-z,\quad\delta B_1=-z,\quad
 \delta V_3=cz^3,\quad\delta V_4=bz^3,
\]
where $B_0=be-af,B_1=cd-af$. The parameter character is
$\chi=(-2,-1,-1,-1,0)$. All other positive entries vanish in this
kernel. Its universal line is
\begin{equation}\label{eq:v338-line}
 be-af-uz,\qquad cd-af-uz,
\end{equation}
with the nine $Q_{\rm q}$ unchanged, and opposite sections unchanged
except $V_3=acfz^2+ucz^3$, $V_4=abfz^2+ubz^3$.
A full monic basis over $\C[u]$ consists of these two base equations,
the nine quartics, and
\[
 a^3cf+ua^2cz,\qquad a^3bf+ua^2bz,\qquad a^4f^2.
\]
All 91 strict pairs, the separate base pair and their full polynomial
identities hold over the parameter ring. The 9,894 lifted terms have
nonnegative parameter exponents at most four. Monic division proves
base and center freeness in all degrees. For the products, 2,691
normal-form identities, 2,691 span identities and 1,011 unit selected
leaders prove all five ranks everywhere on the line. These are
universal identities, not tests at a single parameter value.

The homogeneous implicit argument expresses each positive coefficient
as $\kappa_j u+\psi_j(u,c)$, with $c$ containing all nonpositive
coefficients, and $\psi_j$ of order at least two and weight one.
Every term of $\psi_j$ contains $u$. If an actual arc has $u=0$,
positive vanishing leaves the extra generator $z$ on its generic
quadric, a contradiction. Otherwise let $n=\operatorname{ord}_\tau u$.
Substitute $z\mapsto\tau^{-n}z$ and multiply each generator by
$\tau^{n\mathrm{wt}(g)}$. Nonpositive coefficients remain divisible
by $\tau$; every higher positive term divided by $\tau^n$ still
vanishes modulo $\tau$. The special pair is the line at a nonzero
residue, normalized to $u=1$ by constant rescaling. The actual
generic pair is preserved. Generic ranks equal special dimensions
in every degree, so the transformed full quotients are DVR-free.

The unit coefficient of $z$ eliminates it. Set
\[
 q=be-cd,\qquad L=be-af.
\]
The actual ordinary special pair has full ideal and opposite space
\begin{equation}\label{eq:v338-ordinary}
\begin{split}
 Q&=(L^2,deL,cfL,c^2L,bfL,bcL,b^2L,afL,a^2bc),\\
 R&=\langle bcfL^2,bc^2L^2,b^2cL^2,bceL^2,b^2eL^2,abcL^2\rangle.
\end{split}
\end{equation}
For the M25 derivatives use the fixed normal forms of these six
opposite sections modulo $q$, in the order printed in \cite[\S8, M25]{CA}.
The two altered opposite terms follow from the exact identities
$acfL^2+cL^3=bceL^2$ and $abfL^2+bL^3=b^2eL^2$.
The residual lattice is $\Z^5/\Z\chi$, using unit pivot one.
Its spatial character table is
\[
\begin{array}{c|rrr}
a&1&0&1\\b&1&1&1\\c&-1&-1&0\\d&2&1&1\\e&0&-1&0\\f&0&0&0
\end{array}
\]
All these forms are homogeneous. Unit graph normalization preserves
the full center and the opposite six-plane. The generic center is
the actual smooth geometrically integral surface from the original
family; no unrelated smoothing has been substituted.

\subsubsection{A forced singular point of every allowed ordinary center}
The full ordinary chart has 4,088 coefficients. Its twenty-member
represented basis has 190 strict pairs of degree at most eleven,
within cutoff sixteen. All products and moving-quadric corrections
are retained. Thirty-six genuine coordinate controls have 576
normalization identities and rank 32, in nineteen invertible
homogeneous Jacobian blocks. Lemma~\ref{lem:gauge} puts every actual
arc into the corresponding slice.

All 489 full-character blocks, of size at most 37, give 4,050
independent rows: 32 gauges, 745 pair and 3,273 product rows.
The remaining homogeneous upper dimensions are
\[
\begin{array}{c|rrrrr}
\text{weight}&0&1&2&3&4\\ \hline
\text{upper dimension}&7&6&14&8&3
\end{array}
\]
for functional $(0,1,-2)$. Its variable weights are
$(-2,-1,-1,-1,-1,0)$ on $a,\ldots,f$. All 204 negative blocks
have full column rank. Lemma~\ref{lem:characters} expresses every
coefficient homogeneously in the nonnegative upper parameters,
modulo residual equations. Every negative coefficient consequently
vanishes to all orders; zero-weight parameters, nilpotents and
ramification remain permitted.

For $q$ followed by the nine quartics in \eqref{eq:v338-ordinary},
the generator weights are
\[
 (-2,-4,-4,-3,-4,-3,-4,-4,-4,-6).
\]
Every monomial in an actual generator therefore has weight at least
that generator's displayed weight. At $P_a=[1:0:0:0:0:0]$ all
constant terms vanish: $a^2$ has weight $-4$ and $a^4$ has weight
$-8$. On $a=1$, quadratic linear terms in $b,c,d,e$ have weight
$-3$ and are forbidden; only $af$ of weight $-2$ can occur.
Quartic linear terms $a^3b,a^3c,a^3d,a^3e$ have weight $-7$ and
are forbidden. Only $a^3f$ of weight $-6$ is possible, solely in
the last quartic. Thus all ten actual equations vanish at $P_a$
and every differential is a multiple of $\mathrm df$.
Their whole local ideal lies in $(f)+\mathfrak m^2$. Local products
add no differential direction; homogeneous saturation adds no
local equation where $a$ is a unit. The Zariski tangent space of the center
has dimension at least four, contradicting its smooth surface dimension.

A direct enumeration of the 21 quadratic and $9\cdot126$ quartic
monomials checks all 1,155 positions. Its 733 permitted coefficients
are a superset of the actual chart; the only possible linear terms
are $af$ and $a^3f$ in the base and last quartic. Their differentials
may both be nonzero but are aligned. See \cite[\S7.13 and \S8, M25]{CA}.

This is the tangent-space obstruction of Lemma~\ref{lem:ordinary-singularity}(2).

\begin{targetconclusion}\label{prop:v338-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-338.
\end{targetconclusion}
\begin{proof}
The complete integral cover gives three representatives. The middle
one contradicts embedded-point persistence in the actual integral
center; the other two contradict degree-one generation of the actual
generic quadric after genuine coordinate slicing. The separate
$\Q$-Cartier cover and parameter-line normalization give the ordinary
center just excluded by its forced singular point. All models and
both marked fibers are retained in the preceding family reductions.
No equivariance, isotriviality, embedded family or specialization of
very ampleness is imposed. 
\end{proof}
\subsection{The target v07-323: two complementary pairs}
\label{subsec:v323}

The two complementary pairs yield different contradictions. For one
pair the section ring of the generic quadric would need a generator
of degree two. For the other, the 239 negative-weight blocks bound
the span of the linear parts of the quadric and center equations together at
the $b$-coordinate point by one. In the affine chart of $\PP^5$
this leaves a tangent space of dimension at least four, whereas the
generic center must be a smooth surface.

The model and equation tables are in \cite[\S6, \S7.14 and \S8, M26]{CA}.

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
545216 & $(0,0,2,2,2,0,0,0,2,2,1,1,1)$ & 545491 & 32\\
545491 & $(0,0,2,2,2,0,1,1,1,1,1,1,1)$ & 545216 & 32\\
1548029 & $(0,0,0,0,2,2,0,0,0,0,1,1,2)$ & 1561985 & 31\\
1561985 & $(0,0,0,0,0,4,0,0,0,0,1,1,2)$ & 1548029 & 28\\
\bottomrule\end{tabular}\end{center}

\subsubsection{Choosing orientations and completing every necessary model}
Every actual family supplies both members of its complementary pair,
possibly on different adapted models. We choose 545491 for the first
pair and 1548029 for the second. Write their surviving representatives
as $O$ and $P$, respectively. No simultaneous nefness is assumed.
The auxiliary 545216 model is also classified; the inconclusive curve
bound for 1561985 is not used to assert an empty model domain.

The complete surface data are
\[
\begin{array}{r|cc|c}
\text{class}&\text{old energy}&\text{surface cap}&\text{nonzero profile, twice}\\ \hline
545216&2&2&(0,1/2,1,1/2,0)\\
545491&2&2&(0,1/2,1,1/2,0)\\
1548029&8/3&4/3&(0,2/3,1/3,0)\\
1561985&8/3&4/3&(0,1/3,2/3,0)
\end{array}
\]
The profile dual degrees are one. Lemma~\ref{lem:strict-energy}
forces their strict corners. For the first two classes these are
$(-1,-1,1,-1)$ and $(-1,-1,1,3)$, both of coefficient zero.
For 1548029 they are $(-1,0,-1,-1)$ and $(-1,0,-1,3)$, again
of coefficient zero. For 1561985 they are $(-1,1,-1,-1)$ and
$(-1,1,-1,1)$, both of coefficient two. No other surface ray is
allowed: a ray at a linear support point contradicts relative ampleness.
All 26 dual face degrees and the complete old intersection matrix are
checked. Each reference fan has fifteen rays and 687 measured systems;
the cubics $59/5,35/3,25/2,25/2$ exclude none.

All 152 remaining coefficient intervals are rebuilt from the old effective
bounds, full six-section sets and strict extraction inequalities.
The maximal curve computations are
\[
\begin{array}{r|rrr}
\text{class}&\text{systems}&\text{actual curve rays}&AF^3\text{ lower bound}\\ \hline
545216&4661&6&8\\545491&4661&8&8\\1548029&4159&6&8\\1561985&2936&4&6
\end{array}
\]
All eighteen redundant inequalities are checked. By
Proposition~\ref{prop:maximal-curve-bound}, equality with the required
cubic eight forces the first three roofs; point changes do not alter
the cubic. This proves the two chosen roofs are unavoidable.

For each forced roof, all seven original point domains are checked.
Exactly two rays remain, each with one coefficient. The four choices
have fourth powers $4,2,2,0$ in absence-first order. All twelve fans
are constructed and all selected rays are actual facets. Choices one
and two have Cartier rank two and the required fourth power. The
complete local system totals are $3275,4572,3786$. Eighty direct volume
evaluations cover the four surface references, four maximal roofs and
twelve point models; no intermediate-rank rejection is used.

The integral involution
\begin{equation}\label{eq:v323-involution}
 J(x,y,z,w)=(x,y,z,-x-2y-z-w)
\end{equation}
identifies choices one and two in each orientation, with zero principal
shift. Its determinant is $-1$; every ray, cone and integral coefficient
is checked. The small 64-element search that finds it is not used to
assert nonisomorphism of any other pair. Thus $P=1548029$--$1$ has
22 rays and 23 cones, and $O=545491$--$1$ has 24 rays and 24 cones.
The auxiliary 545216--1 has 22 rays and 24 cones.

Each surviving fan is the complete normal fan of an explicit
$A+\epsilon F$, with positive rational $\epsilon$. Every ray is
primitive and crepant. All local $F$ characters satisfy all global
support inequalities, so $F$ is nef; their denominator lcm is two.
The models are projective Gorenstein weak Fano, with intersection tuple
$(20,20,16,8,2)$. All six models use 38,882 nonsingular support systems,
216 slices and 1,008 first/double box points. Their section counts are
$6,20$; the nineteen quadratic products do not by themselves exclude them.

On each of the three representatives, complete counts through degree
nine give
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The total box and slice
counts are 140,823 and 8,955. Denominator-two Ehrhart interpolation,
with five values in each parity, proves the quadric section polynomial
in every degree. All six $A+F$ counts equal 38, using 38,882 separately
reconstructed systems, 432 slices and 2,592 box points. The checked
nefness, Gorenstein and index-two hypotheses allow
Proposition~\ref{prop:mixed-euler}; its odd defect is zero. These are
full section dimensions, without an assertion about multiplication.
See \cite[\S6, v07-323]{CA}.

\subsubsection{The two own full rings and actual scheme centers}
The primitive rings used in the exclusion are
\begin{align}
 A_{\rm p}&=\C[a,b,c,d,e,f,z]/(cf-de,ae-bd),\label{eq:v323-rings}\\
 A_{\rm o}&=\C[a,b,c,d,e,f,z]/(be-cd,af-cd),\nonumber
\end{align}
with degrees $1,1,1,1,1,1,2$. Their augmented characters are
\[
\begin{array}{c|rrrrr|rrrrr}
&\multicolumn{5}{c|}{P}&\multicolumn{5}{c}{O}\\ \hline
a&-2&-1&-1&0&1&-2&0&-1&0&1\\
b&-1&-2&-1&0&1&-1&-1&-1&0&1\\
c&-1&-1&0&0&1&-1&0&-1&0&1\\
d&-1&0&0&0&1&-1&0&0&0&1\\
e&0&-1&0&0&1&-1&1&0&0&1\\
f&0&0&0&0&1&0&0&0&0&1\\
z&-2&-2&-1&1&2&-2&0&-1&1&2
\end{array}
\]
Every primitive extremal section-cone ray occurs among these generators
at height at most two. Subtracting integral parts in a five-dimensional
simplicial subcone leaves an integer height at most nine. All 7,274
weighted monomials through that height map onto the complete section
sets, proving generation in every degree. The two relations have
coprime leaders $cf,ae$ for $P$, and $be,af$ for $O$, under weighted
section degree then lexicographic order. Their single critical pair
vanishes. The initial numerator $(1-t^2)^2$ and all-degree section
comparison prove the full kernels. All 21 augmented maximal minors
per model have gcd one. No degree-one specialization is assumed.

The complete original-ray data for $F,E=4F-A$ are
\[
\begin{array}{rrrr|rr|rr}
\multicolumn{4}{c|}{v}&f_{\rm p}&e_{\rm p}&f_{\rm o}&e_{\rm o}\\ \hline
-1&-1&-1&-1&0&8&0&4\\-1&-1&-1&5&0&14&0&10\\
-1&-1&3&-1&0&0&2&4\\-1&-1&3&1&0&2&2&6\\
-1&0&3&-1&2&4&2&4\\-1&2&-1&-1&2&4&0&4\\
0&-1&-1&-1&0&4&1&4\\0&-1&-1&4&0&9&1&9\\
0&-1&1&-1&0&0&1&0\\0&-1&1&2&0&3&1&3\\
1&0&-1&-1&1&0&1&0\\1&0&-1&1&1&2&1&2\\
1&1&-1&-1&2&0&1&0
\end{array}
\]
The remaining ray rows are
\[
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{P}&f&e\\ \hline
-1&0&-1&-1&0&4\\-1&0&-1&3&0&8\\
-1&0&1&-1&0&0\\-1&0&1&1&0&2\\
0&0&-1&-1&0&0\\0&0&-1&2&0&3\\
0&1&-1&-1&1&0\\0&1&-1&0&1&1\\0&0&0&1&0&0
\end{array}
\qquad
\begin{array}{rrrr|rr}
\multicolumn{4}{c|}{O}&f&e\\ \hline
-1&-1&1&-1&0&0\\-1&-1&1&3&0&4\\
-1&0&1&-1&0&0\\-1&0&1&1&0&2\\
0&0&-1&-1&0&0\\0&0&-1&2&0&3\\
0&0&1&-1&1&0\\0&0&1&0&1&1\\
0&1&-1&-1&0&0\\0&1&-1&0&0&1\\0&0&0&1&0&0
\end{array}
\]
The canonical shifts are $u_{\rm p}=(4,4,2,-1)$ and
$u_{\rm o}=(4,0,2,-1)$. They give
$e_v=4f_v-1-\langle u,v\rangle\geq0$, with equality on every
primitive-polytope facet. The complete degree-four space has exactly
one character of order at least one on every ray, namely $-u$.
Thus this is the unique actual effective $E$. All 322 generator orders
$\langle m,v\rangle+df_v$ are reconstructed. By
Proposition~\ref{prop:center-ideal}, inequalities of order at least
$e_v$, respectively $2e_v$, give the full center and opposite space.
They are
\begin{align*}
 Q_{\rm p}&=(z^2,c^2z,bfz,bdz,afz,adz,acz,ab^2c,a^2z),\\
 R_{\rm p}&=\langle ac^2z^2,abdz^2,abcz^2,a^2fz^2,a^2dz^2,a^2cz^2\rangle,\\
 Q_{\rm o}&=(z^2,d^2z,cfz,cez,cdz,aez,adz,ab^2d,a^2z),\\
 R_{\rm o}&=\langle cd^2z^2,ad^2z^2,acdz^2,abdz^2,a^2ez^2,a^2dz^2\rangle.
\end{align*}
A minimal feasible standard exponent has coordinate cap
\[
 \max_{v:B_{vj}>0}\lceil e_v/B_{vj}\rceil,
\]
with empty maximum zero. Otherwise division by that variable preserves all inequalities.
Standard divisors remain standard. The complete domains are
\[
\begin{array}{c|c|r|r|r}
 &\text{caps}&\text{raw box}&\text{standard box}&\text{minima}\\ \hline
\rm p&(5,4,9,14,14,2,2)&607500&54000&13\\
\rm o&(6,6,5,10,3,9,2)&388080&31680&14
\end{array}
\]
Besides the quartics themselves, all minima and their exact factors are
\[
\begin{array}{c|c|c}
 &\text{minimum}&\text{quartic times factor}\\ \hline
\rm p&d^2e^2z&c^2z\,f^2\\&cdez&c^2z\,f\\
 &b^3d^2&ab^2c\,f\\&b^3cd&ab^2c\,e\\ \hline
\rm o&c^3d^4&ab^2d\,e^2f\\&bc^2d^3&ab^2d\,ef\\
 &b^2cd^2&ab^2d\,f\\&ac^2d^3&ab^2d\,e^2\\&abcd^2&ab^2d\,e
\end{array}
\]
Every feasible standard monomial decreases to a minimum; reduction
preserves all ray orders. These identities prove generation of the
entire valuation ideal. The 13/14 completed monomial basis members
have all 26/28 mixed pairs checked. Independent colon recursions of
44/39 states give
\[
 \operatorname{Hilb}(A_i/Q_i,t)=\frac{1+3t+5t^2+7t^3}{(1-t)^3}.
\]
Quartic products span 41 dimensions; adding degree-one products of
$R_i$ gives the complete 45-dimensional exceptional-square module.
The scheme structure is retained throughout.

\subsubsection{The second complementary pair is impossible}
Give $z$ auxiliary weight one, the six other letters weight zero.
Both necessary charts retain
$2\cdot20+9\cdot96+6(540-6)=4108$ coefficients: fifty positive
of weight one and 4,058 nonpositive. Lemma~\ref{lem:canonical-pair-lifts}
places every actual completed pair in the full chart, by degreewise
freeness, saturation and unit central projection minors. The necessary
Hilbert conditions have cutoff sixteen; the five product ranks are
$45,300,381,136,149$ on $81,900,1035,270,405$ columns.
Their actual containing section modules give the upper bounds, without
flatness of arbitrary center-ideal powers.

The arithmetic is
\[
\begin{array}{c|rrrrrr}
 &\text{basis}&\text{pairs}&\text{rows}&\text{rank}&\text{minors}&\text{largest}\\ \hline
\rm p&15&105&1150&50&33&4\\
\rm o&16&120&949&49&28&6
\end{array}
\]
The maximum strict pair degrees are ten and eleven.  The base pair is imposed separately. Product
derivatives subtract every moving-base correction, reduce modulo the
whole base, and project off the entire central product span, as in
Lemma~\ref{lem:rank-linearization}. All full-character supports are
checked. The 33 minors for $P$ have determinants in $\{-1,1,2\}$;
the 28 for $O$ have determinants $\pm1$.
See \cite[\S7.14 and \S8, M26]{CA}.

For $P$, the fifty positive columns have full rank. Lemma~\ref{lem:positive}
makes every positive coefficient vanish to every formal order, with
all nonpositive coefficients retained. Both quadratic relations therefore
omit $z$. They span the entire generic degree-two relation space:
the raw weighted space has dimension 22, the actual quotient twenty,
and the two central pivots remain units. Thus $z$ lies outside the
image of degree-one products on the actual generic algebra. That algebra
is the complete hyperplane section algebra of the actual smooth quadric,
which is generated in degree one. This contradiction excludes $P$ and
hence the pair 1548029/1561985. It does not require any classification
of the other orientation's inconclusive curve bound.

\subsubsection{The first pair reduces through a full parameter line}
For $O$ the kernel of the selected necessary rows on the positive columns is spanned by
$\delta(be-cd)=z$, with character $(0,0,0,1,0)$. All other entries
are zero. It is not asserted to be a coordinate gauge. Its whole
parameter line is
\begin{equation}\label{eq:v323-line}
 be-cd+uz,\qquad af-cd,
\end{equation}
with the nine $Q_{\rm o}$ and six $R_{\rm o}$ unchanged. Over
$\C[u]$, a full monic combined basis consists of these two base
relations, the nine quartics, and
\[
 abcd^2,\quad b^2cd^2,\quad ac^2d^3,\quad bc^2d^3,\quad c^3d^4.
\]
For section degree followed by lexicographic order, all sixteen leaders
are the complete central leaders. Every representation and all 120
strict critical pairs hold over the parameter ring, with the base pair checked separately. All 7,963 lifted terms have nonnegative parameter
exponents, at most two. Monic division proves base and full-center
freeness in every degree. The five product maps have 2,691 normal-form
identities, 2,691 span identities and 1,011 distinct unit selected
leaders. Their ranks are constant on the entire line. These are
polynomial identities, not an inference from the point $u=1$.

The homogeneous implicit argument solves the other 49 positive
coordinates as series $\Phi_j(u,c)$ of weight one and order at least
two, keeping every nonpositive coordinate $c$. Each monomial has a
factor $u$. On $c=0$ the series vanish by weight; the complete line
also satisfies all residual equations, so its closed positive slice
is $\C[[u]]$. This is an auxiliary pair, not a degeneration of the Fano.

On every arc induced by the family, $u$ is nonzero, or the generic missing-generator
contradiction just given would apply. Put $n=\operatorname{ord}_\tau u>0$.
Substitute $z\mapsto\tau^{-n}z$ and multiply each generator or section
by $\tau^{n\mathrm{wt}(g)}$. Nonpositive coefficients remain in
$\tau B$. Every higher positive term still vanishes modulo $\tau$
after division by $\tau^n$: it has either two factors $u$, or one
factor $u$ and at least one $c$. These changes converge and preserve
the generic pair. The special pair lies on the line at a nonzero
residue, normalized to one by rescaling $z$.

Generic ranks and special dimensions of both full graded quotients
agree in every degree. The DVR structure theorem therefore makes
them free; torsion would increase a special dimension. Relative Proj
gives flat projective base and center, and the opposite projection
minors stay units. The determinantal presentation near the marked smooth
fiber supplies the generic center. Thus it is the smooth geometrically
integral surface belonging to the given family.

Eliminating the unit $z$ coefficient gives
\[
 q=af-cd,\qquad L=cd-be,
\]
and the full special center and opposite space
\begin{equation}\label{eq:v323-ordinary}
\begin{split}
 Q&=(L^2,d^2L,cfL,ceL,cdL,aeL,adL,ab^2d,a^2L),\\
 R&=\langle cd^2L^2,ad^2L^2,acdL^2,abdL^2,a^2eL^2,a^2dL^2\rangle.
\end{split}
\end{equation}
All fifteen substitutions retain the full scheme ideal. The residual
lattice deletes coordinate three of the augmented characters, the unit
pivot of $(0,0,0,1,0)$. Its six spatial characters are
\[
\begin{array}{c|rrr}
a&-2&0&-1\\b&-1&-1&-1\\c&-1&0&-1\\
d&-1&0&0\\e&-1&1&0\\f&0&0&0
\end{array}
\]
Use opposite order $(R_5,R_4,R_3,R_2,R_1,R_0)$ in the ordinary chart.
This normalization removes no scheme equation.

\subsubsection{All-order support forces a singular surface center}
The full ordinary chart has $20+9\cdot96+6(540-6)=4088$ coefficients.
Graded Nakayama makes the actual quadric and nine lifted quartics
generate the entire relative ideals, using the all-degree freeness
just proved. Unit graph normalization gives the stated chart, with
no sign restriction. Its eighteen-member represented central basis
has all 153 strict pairs of degree at most eleven, within cutoff
sixteen. The 2,691 products, 1,011 echelon identities and 1,680 product
relations include every moving-quadric correction.

All 36 linear coordinate controls are checked through 576 normalization
identities. Their image has rank 32, with nineteen homogeneous invertible
Jacobian blocks, whose determinants lie in $\{-2,-1,1,2,3\}$.
Elementary off-diagonal changes and diagonal unit scalings are genuine
coordinate changes. Lemma~\ref{lem:gauge}, followed by unit graph
normalization, puts every arc induced by the family in their slice.

All 524 full-character blocks, of size at most 34, give 4,051 independent
rows: 32 gauges, 745 pair and 3,274 product rows. Every selected row's
full character is checked, including all columns outside its block.
The 37 remaining parameters are only an upper bound; no integration
of arbitrary tangent vectors is asserted. For functional $(0,1,0)$
their weight bounds are
\[
\begin{array}{c|rrrrr}
\text{weight}&0&1&2&3&4\\ \hline
\text{upper dimension}&6&6&14&8&3
\end{array}
\]
All 239 negative blocks have full column rank. Subtract section degree
from the variable weights to obtain
\[
 (\mathrm{wt}(a),\ldots,\mathrm{wt}(f))=(-1,-2,-1,-1,0,-1).
\]
For a monomial $m$ inserted in a generator $g$ the new coefficient
weight is $(w(m)-\deg m)-(w(g)-\deg g)=w(m)-w(g)$, since the two
section degrees agree. Lemma~\ref{lem:characters}
expresses every coefficient homogeneously in the nonnegative upper
parameters, modulo residual equations. Every negative coefficient
vanishes to all orders. All six zero-weight parameters, nilpotents
and arbitrary ramification remain permitted.

For $q$ followed by the nine quartics, the generator weights are
\[
 (-2,-4,-4,-4,-3,-4,-3,-4,-6,-4).
\]
At $P_b=[0:1:0:0:0:0]$ the quadric constant would be $b^2$ of
weight $-4$, and linear terms in $a,c,d,f$ would have weight $-3$.
All are forbidden by threshold $-2$. Only $be$ can supply a
differential, along $e$. In any quartic $b^4$ has weight $-8$ and
$b^3a,b^3c,b^3d,b^3f$ have weight $-7$, below every threshold.
Only $b^3e$ of weight $-6$ can contribute a differential, solely
in the eighth quartic $ab^2d$.

Every actual generator vanishes at $P_b$, and all differentials are
multiples of $\mathrm de$. The full ideal lies in $(e)+\mathfrak m^2$
in five affine variables. Local multiples add no independent differential,
and saturation adds no equation where $b$ is a unit. The center has
tangent dimension at least four, contrary to a smooth surface.
The two allowed differentials need not vanish separately; they are aligned.

A direct enumeration checks all 21 quadratic and $9\cdot126$ quartic
monomials, 1,155 positions. The 733 permitted coefficients form a
superset of the actual chart and yield exactly these two possible
linear terms. In the ordered coefficient list, column 11 is the coefficient of
$be$ in the quadric, and column 753 that of $b^3e$ in the eighth
quartic; all 58
other value/first-jet positions are forbidden. See \cite[\S7.14 and \S8, M26]{CA}. It supplements the all-order proof.

This is the tangent-space obstruction of Lemma~\ref{lem:ordinary-singularity}(2).

\begin{targetconclusion}\label{prop:v323-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v07-323.
\end{targetconclusion}
\begin{proof}
Section~\ref{sec:uniform} excludes the $\Q$-Cartier branch. The full
integral quotient leaves two complementary pairs. Choosing an available
orientation in each, the complete model cover reduces to $P$ or $O$.
The first contradicts generation of the generic quadric algebra;
the second reduces to the ordinary center just proved singular.
All preceding reductions start with the unpolarized flat proper family,
retain both marked fibers before completion and allow varying smooth
fibers. Neither equivariance nor an isotrivial or embedded degeneration
definition is imposed, and no singular or nonsimplicial target is omitted.
\end{proof}
\subsection{The target v07-425: a second-weight quadric obstruction}
\label{subsec:v425}

The only class that survives on $X_0$ is $\Q$-Cartier. We will show
that after a linear change of coordinates the generic quadratic
equation has no term involving $b$. The $b$-coordinate point then
lies on the quadric and all its first derivatives vanish there.

The model and equation tables are in \cite[\S6, \S7.15 and \S8, M27]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,0,\tfrac12,0)\bmod M$.
This is the sole surviving class on the original fan.

The remaining class can be represented by the first nine $f_i$ in the
model table below.

The common cover in Section~\ref{sec:finite-domains} forces eight
surface rays and six curve rays. There are exactly two optional point
rays, each of height one. For $B=F-A$ the four masks give $B^4=8,6,6,4$. Only masks
1 and 2 give the required $B^4=6$. The fourth power of the
primitive quadric class itself is $F^4=2$ on each survivor.
The integral involution
\begin{equation}\label{eq:v425-involution}
 J(x,y,z,w)=(x,y,z,-3x-2y-z-w)
\end{equation}
identifies those masks with their primitive divisor classes. Every cone
and coefficient is checked in the common cover. Mask 1 has 24 rays,
24 maximal cones and Cartier Picard rank two. Its complete ray data,
including the effective divisor $E=4F-A$, are
\[
\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&12\\
1&-1&-1&-1&7&0&4\\
2&-1&-1&1&-1&1&10\\
3&-1&-1&1&5&1&4\\
4&-1&1&3&-1&2&4\\
5&-1&3&-1&-1&0&4\\
6&1&-1&-1&-1&1&2\\
7&1&-1&-1&1&1&0\\
8&1&0&-1&-1&1&0\\
9&-1&-1&0&-1&0&9\\
10&-1&-1&0&6&0&2\\
11&-1&0&2&-1&1&5\\
12&-1&0&2&2&1&2\\
13&0&-1&-1&-1&0&5\\
14&0&-1&-1&4&0&0\\
15&0&0&1&-1&1&1\\
16&0&0&1&0&1&0\\
17&-1&0&1&-1&0&4\\
18&-1&0&1&3&0&0\\
19&-1&1&1&-1&0&2\\
20&-1&1&1&1&0&0\\
21&0&1&-1&-1&0&1\\
22&0&1&-1&0&0&0\\
23&0&0&0&-1&0&0
\end{array}
\]
The full support inequalities show that $F$ is nef of Cartier index
two. Both masks have intersection tuple $(20,20,16,8,2)$. Their complete
primitive section counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The section polytope has denominator two. Five values in each parity
therefore give the quadric Hilbert polynomial in every degree, as in
Section~\ref{sec:finite-domains}. These are full section dimensions,
without an assumption about multiplication.

\subsubsection{The full primitive ring and the scheme center}

The augmented generators in the original lattice are
\[
\begin{array}{c|rrrrr}
a&-1&0&-1&0&1\\
b&-2&-1&-1&0&1\\
c&0&0&0&0&1\\
d&-1&1&-1&0&1\\
e&-2&0&-1&0&1\\
f&-1&0&0&0&1\\
z&-5&-2&-2&-1&2
\end{array}
\]
They give the full ring
\begin{equation}\label{eq:v425-ring}
 A_0=\C[a,b,c,d,e,f,z]/(bd-ae,af-ce).
\end{equation}
Here is an all-degree verification. The two relations have coprime
squarefree leaders $bd,af$, so their quotient is reduced, has dimension
five and has Hilbert series $(1-t^2)/(1-t)^6$. After inverting $a$ it
is a domain: eliminate $e=bd/a$ and $f=bcd/a^2$. A prime containing
$a$ and both relations has height at least three, since it contains
$a,bd,ce$; it cannot be a minimal prime over two equations. Thus the
quotient is a domain. The 21 augmented maximal minors have gcd one.
Its map to the full semigroup algebra is injective by dimension, and
the equal all-degree Hilbert functions make it surjective. This also
proves that the displayed seven elements generate the full section ring.

For $\ell=(7,2,3,1)$ the last column of the ray table is
$e_i=4f_i-1-\langle\ell,v_i\rangle$. All entries are nonnegative.
Among all 105 degree-four characters, $-\ell$ is the unique one with
order at least one on every model ray. This identifies the effective
exceptional section. The 168 generator orders are
$B_{ij}=\langle m_j,v_i\rangle+n_jf_i$. By
Proposition~\ref{prop:center-ideal}, the full center ideal is the
valuation ideal $Bu\geq e$, whose generators and opposite space are
\begin{equation}\label{eq:v425-center}
\begin{split}
 Q&=(z^2,f^2z,efz,e^2z,dfz,dez,cez,b^2ef,acz),\\
 R&=\langle ef^2z^2,e^2fz^2,defz^2,cefz^2,ce^2z^2,befz^2\rangle.
\end{split}
\end{equation}
These are this target's own center and opposite sections.

The minimal feasible standard exponents have caps
$(10,5,10,12,5,12,2)$: deletion of an occupied factor must violate
some positive valuation inequality. Standard monomials avoid $bd,af$.
Their box is the disjoint union
\[
 (a=0\text{ or }f=0),\qquad(b=0\text{ or }d=0),
\]
where each second alternative uses a strictly positive first exponent.
It contains $(13+10)(13+5)\cdot11\cdot6\cdot3=81,972$ points;
the raw box has 2,208,492. Forward and reverse enumeration agree on
63,349 feasible points and thirteen minima. Nine are $Q$; putting
$P=b^2ef$, the other four are
\[
 bce^3=Pd,\qquad b^2ce^2=Pa,\qquad
 ace^4=Pd^2,\qquad c^2e^5=Pd^2f.
\]
Every feasible standard monomial has a minimal standard divisor, and
reduction preserves every valuation. These identities prove generation
in every degree. Sheafifying the even Veronese gives the actual center
ideal, including its nonreduced and embedded structure. The complete
degree-seven exceptional-square space is $R$. Its six sections are the
reduction of the actual opposite module by ordinary restriction and a
unit rank-six minor. Quartic products have rank 41; adjoining linear
products with $R$ gives rank 45. See \cite[\S6, v07-425]{CA}.

\subsubsection{Every actual pair has a fixed normalized limit}

Give $z$ auxiliary weight one and the other variables weight zero.
The full necessary chart has $2\cdot20+9\cdot96+6(540-6)=4108$
coefficients: fifty positive, all of weight one, and 4058 nonpositive.
Use the secondary order of the family through (110) in \cite[\S7.15]{CA}; the first-stage list at secondary weight zero has 19 members. Its complete pair basis has fifteen members and 105 strict pairs of
degree at most eleven. The degree-sixteen chart of
Lemma~\ref{lem:rank-linearization} contains all their necessary rows.
The positive syzygy rows vanish. The five product maps give 985 projected rows, retaining
both moving-base corrections and all nonpositive coefficients.
Twenty-nine character minors, of size at most seven and determinant
$\pm1$, cover 49 positive columns. Their sole kernel is the coefficient
$\alpha$ of $z$ in $bd-ae$. See \cite[\S7.15 and \S8, M27]{CA}.

Homogeneous implicit elimination writes every other positive coordinate
as $u_j=\Phi_j(\alpha,v)$, of weight one and ordinary order at least
two. Since all $v$ have nonpositive weight, every monomial in $\Phi_j$
contains $\alpha$. Thus $u_j=\alpha\Psi_j$ with $\Psi_j$ in the maximal
ideal. All residual equations are retained. On an arc induced by the family, $\alpha$
is nonzero; otherwise both quadratic relations omit $z$ and its
independent degree-two class contradicts the actual generic smooth
quadric's generation in degree one.

Over the actual fraction field apply $z\mapsto\alpha^{-1}z$, with
the corresponding homogeneous generator rescalings. A coefficient of
weight $w$ becomes $\alpha^{-w}$ times that coefficient. Consequently
$\alpha\mapsto1$, $u_j\mapsto\Psi_j$, and every nonpositive coefficient
extends with zero residue. This works at any positive valuation of
$\alpha$ and preserves the generic pair. The special equations are
\begin{equation}\label{eq:v425-normalized}
 bd-ae+z,\qquad af-ce,
\end{equation}
with $Q,R$ unchanged.

The complete normalized monic basis $G_0,\ldots,G_{14}$ consists, in
order, of \eqref{eq:v425-normalized}, the nine entries of $Q$, and
\[
 bce^3,\qquad b^2ce^2,\qquad ace^4,\qquad c^2e^5.
\]
Use section degree, then weights $(2,3,1,3,1,2,0)$, then lexicographic
order. For $i<j$ let $S_{ij}$ be the standard monic $S$-polynomial.
The 78 pairs between monomial members vanish. All other standard
representations are as follows; each nonzero summand has leading
monomial strictly below the relevant least common multiple.
\begin{center}\small
\begin{longtable}{cl}
\toprule
Pair & Representation\\\midrule\endhead
$(0,1)$ & $ceG_0+(z-ae)G_1$\\
$(0,2)$ & $(z-ae)G_2$\\
$(0,3)$ & $-efzG_1+f^2G_2-ceG_4$\\
$(0,4)$ & $-e^2zG_1+efG_2-ceG_5$\\
$(0,5)$ & $e^2G_2-aeG_5$\\
$(0,6)$ & $-ezG_1+fG_2-cG_5$\\
$(0,7)$ & $eG_2-aG_5$\\
$(0,8)$ & $ceG_2-acG_5$\\
$(0,9)$ & $-be^2G_1+bG_4-G_{11}$\\
$(0,10)$ & $acG_2-a^2G_8$\\
$(0,11)$ & $ceG_5-G_{13}$\\
$(0,12)$ & $bcG_5-aG_{11}$\\
$(0,13)$ & $ace^2G_5-aeG_{13}$\\
$(0,14)$ & $c^2e^3G_5-ce^2G_{13}$\\
$(1,2)$ & $-ceG_2$\\
$(1,3)$ & $-cG_4$\\
$(1,4)$ & $-cG_5$\\
$(1,5)$ & $-ceG_5$\\
$(1,6)$ & $-cG_7$\\
$(1,7)$ & $-cdG_5$\\
$(1,8)$ & $-c^2G_5$\\
$(1,9)$ & $-G_{12}$\\
$(1,10)$ & $-cG_8$\\
$(1,11)$ & $-ceG_{11}$\\
$(1,12)$ & $-bcG_{11}$\\
$(1,13)$ & $-G_{14}$\\
$(1,14)$ & $-ceG_{14}$\\\bottomrule
\end{longtable}
\end{center}
The original pair has the same thirteen monomial members and the
same complete leading ideal. Hence the full base and center Hilbert
functions agree in every degree. The five normalized product maps have
\[
\begin{array}{c|rrrrr}
\text{degree}&8&10&16&9&12\\\hline
\text{columns}&81&900&1035&270&405\\
\text{rank}&45&300&381&136&149
\end{array}
\]
All 2691 normal-form and 2691 span identities hold, with 1011 distinct
unit selected leaders. Each extended graded piece is a finite module
over the DVR whose special dimension equals its generic rank, so it is
free. Relative Proj gives the flat projective base and full center,
with the smooth generic quadric and smooth integral center
preserved. This proves the necessary actual-family normalization.

\subsubsection{The ordinary chart and its genuine gauges}

Put $Z=ae-bd$ and eliminate $z$. The ordinary pair is
\begin{equation}\label{eq:v425-ordinary}
\begin{split}
 q&=af-ce,\\
 Q'&=(Z^2,f^2Z,efZ,e^2Z,dfZ,deZ,ceZ,b^2ef,acZ),\\
 R'&=\langle ef^2Z^2,e^2fZ^2,defZ^2,
                    cefZ^2,ce^2Z^2,befZ^2\rangle.
\end{split}
\end{equation}
Equation~\eqref{eq:v425-ordinary} describes the central pair.
For M27 reduce its six opposite sections once by $af=ce$, and hold
the resulting polynomials fixed for all derivatives and gauges.
For example the first fixed lift is
$c^2e^5-2bcde^3f+b^2d^2ef^2$. To see the effect, the factored lift
satisfies $a(ef^2Z^2)-(efZ)(ceZ)=efZ^2q$. Varying $q$ by
$\epsilon bd$ gives $-bdefZ^2$, zero in the product cokernel since
$bdefZ^2=(ceZ)(e^2Z)-Z^2(efZ)$ modulo $q$.
With the fixed reduced lift the same product column gives
$-2,+2$ in rows 8 and 9 of B005, column 3
\cite[\S8, M27]{CA}. The complete ordinary basis has
fifteen members, 105 strict pairs and maximum represented degree eleven.
It gives the full 4088-coordinate chart with complements of dimensions
20, 96 and $540-6=534$, respectively. Unit pivots and graded Nakayama put every actual
normalized pair in this chart.

Give $(a,b,c,d,e,f)$ weights $(1,2,0,0,1,0)$. Then $q$ has weight
one and $Z$ has weight two. Exactly 1315 coefficients are positive;
all 2773 others remain. Every necessary rank equation is homogeneous,
including the expansions of the inverted unit minors. The five maps
have the preceding ranks and degree cutoff sixteen. In degree ten use
the nineteen quadratics avoiding $af,bd$, together with $Z$; their
change-of-basis matrix is invertible. Ordinary product projection uses
the full echelonized polynomial span, and its derivative includes the
moving-base term. All 2691 product columns, 1011 span identities and
1680 central relations are checked.

There are eleven elementary positive-weight linear substitutions.
Their normalized images, including the full opposite-plane projection,
have rank eleven. With $F_0=q$ and $F_{j+1}=Q'_j$, the following
controls and coefficient gauges have invertible Jacobians:
\begin{center}\small
\begin{tabular}{lll}
\toprule
Controls & Coefficients set to zero & Determinant\\\midrule
$f\mapsto f+ta$ & $a^2$ in $F_0$ & $1$\\
$f\mapsto f+tb$ & $ab$ in $F_0$ & $1$\\
$d\mapsto d+ta,\ e\mapsto e+sb$ & $bc$ in $F_0$, $ab^2d$ in $F_1$ & $2$\\
$c\mapsto c+ta,\ f\mapsto f+se$ & $ae$ in $F_0$, $abde$ in $F_7$ & $1$\\
$d\mapsto d+tb$ & $b^3d$ in $F_1$ & $2$\\
$c\mapsto c+tb$ & $be$ in $F_0$ & $-1$\\
$a\mapsto a+tb,\ d\mapsto d+se$ & $bf$ in $F_0$, $b^2de$ in $F_1$ & $2$\\
$c\mapsto c+te$ & $e^2$ in $F_0$ & $-1$\\\bottomrule
\end{tabular}
\end{center}
All 176 normalization identities and the eight full Jacobian matrices
are checked. These are actual invertible coordinate changes, followed
by quotient and graph normalization with unit minors. Lemma~\ref{lem:gauge}
therefore places every arc induced by the family in the indicated homogeneous slice.

The complete positive domain has 177 character blocks, each with at
most 34 columns. The selected square matrices cover all 1315 columns
exactly once, using eleven gauges, 251 pair rows and 1053 product rows.
Their determinant distribution is
\[
\begin{array}{c|rrrr}
\text{determinant}&-2&-1&1&2\\\hline
\text{blocks}&4&39&133&1
\end{array}
\]
Every selected nongauge row is a derivative of an actual necessary
equation in the full chart and annihilates the coordinate controls.
See \cite[\S7.15 and \S8, M27]{CA}.

\subsubsection{The all-order contradiction}

Lemma~\ref{lem:positive} makes every positive coefficient vanish in the
completed gauged chart: the selected linear matrix is invertible, and
every higher monomial of positive weight contains a positive variable.
This retains all nonpositive parameters and residual equations and
allows arbitrary orders of vanishing and ramification.

The six coefficients of $ab,b^2,bc,bd,be,bf$ have respective weights
$(2,3,1,1,2,1)$. They all vanish to every order. Thus the actual generic
quadric omits $b$ and is singular at $[0:1:0:0:0:0]$, contradicting
the preserved smoothness of that very quadric.

\begin{targetconclusion}\label{prop:v425-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original toric
fiber v07-425.
\end{targetconclusion}
\begin{proof}
The uniform comparison forces the single old class above. The common
surface, curve and point cover leaves the two polarized-isomorphic
$\Q$-Cartier masks. The foregoing normalization and full ordinary-chart
argument exclude their representative. Every construction starts with
the arbitrary allowed flat proper family and preserves its actual
generic objects. Neither an isotrivial nor an embedded or equivariant
degeneration definition is imposed. The initial connected-base
reductions retain both marked fibers and include every singular toric
target permitted by the definition.
\end{proof}
\subsection{The target v08-060: three integral models and an invariant family}
\label{subsec:v60}

The non-$\Q$-Cartier branch has three polarized model representatives.
On the first, a change of coordinates removes the only possible
positive-weight direction. The center of the second has an embedded
point. Each of the three limits arising from the third has a center
that remains singular. On the $\Q$-Cartier branch, a flat six-parameter family determines the weight-zero part
of its full formal chart and forces the quadric discriminant to vanish.
The model and equation tables are in \cite[\S6, \S7.16 and \S8, M28--M31]{CA}.

\subsubsection{The surviving classes and models}
The surviving rationally Cartier class has $\eta=(\tfrac12,\tfrac12,0,0)\bmod M$.
The other possibilities are listed below.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
60374 & $(0,0,1,0,0,0,2,2,2,2,2,1)$ & 61555 & 32\\
61555 & $(0,0,1,0,0,1,2,2,3,0,0,3)$ & 60374 & 32\\
147756 & $(0,0,0,2,2,1,0,0,1,2,2,2)$ & 150648 & 27\\
150648 & $(0,0,0,0,0,1,2,2,1,2,2,2)$ & 147756 & 27\\
\bottomrule\end{tabular}\end{center}

The four six-section sets, in the displayed class order, are
\[
\begin{array}{c|rrrr|rrrr|rrrr|rrrr}
&\multicolumn{4}{c|}{60374}&\multicolumn{4}{c|}{61555}
 &\multicolumn{4}{c|}{147756}&\multicolumn{4}{c}{150648}\\\hline
&-2&1&1&0&-1&0&-1&0&-1&-1&0&0&-2&1&1&0\\
&-1&0&0&0&-1&1&0&0&-1&0&1&0&-1&-1&0&0\\
&-1&0&1&0&0&-1&-2&0&0&-1&-1&0&-1&0&0&0\\
&-1&1&0&0&0&-1&-1&0&0&-1&0&0&-1&0&1&0\\
&0&0&-1&0&0&0&-1&0&0&-1&1&0&0&-1&-1&0\\
&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0
\end{array}
\]
They bound every new-ray coefficient. The old surface energies are
$2,2,4,4$, and the maximum exceptional energies are $2,2,0,0$.
The first two classes have the same four strict corners:
\[
\begin{array}{rrrr|r|c|c}
\multicolumn{4}{c|}{v}&f&\text{endpoints}&\text{gain}\\\hline
-1&-1&0&-1&0&(0,2)&1/2\\
-1&-1&0&1&0&(1,2)&1/2\\
1&1&0&-1&1&(9,11)&1/2\\
1&1&0&1&1&(10,11)&1/2
\end{array}
\]
Equality in Lemma~\ref{lem:strict-energy} forces those profiles; the
last two classes have no surface extraction. No ray at a linear point
is permitted by relative ampleness. The full own surface calculation
reconstructs all 26 dual face areas and the entire old intersection
matrix. It uses arbitrary old integral coefficients.

The coherent surface references use $730,730,230,230$ four-ray systems.
Their cubics are $10,10,12,12$ and fourth powers $6,6,26/3,26/3$.
Their Cartier ranks $3,3,4,4$ are diagnostic only. The complete effective,
section and strict-support inequalities give four optional curve rays
and two optional point rays per class, each with one coefficient.
All 96 original-boundary coefficient intervals are checked.

The maximal curve roofs have cubics $6,6,8,8$. Equality in
Proposition~\ref{prop:maximal-curve-bound} forces the last two roofs.
For the first two classes the lower bound six is inconclusive, so all
sixteen curve subsets are required. Their ordered curve options are
\[
\begin{array}{c|rrrr|r|rrrr|r}
&\multicolumn{5}{c|}{60374}&\multicolumn{5}{c}{61555}\\
j&\multicolumn{4}{c|}{v}&f&\multicolumn{4}{c|}{v}&f\\\hline
0&0&1&0&-1&0&-1&0&0&-1&0\\
1&0&1&0&0&0&-1&0&0&0&0\\
2&1&0&1&-1&1&0&-1&1&-1&1\\
3&1&0&1&0&1&0&-1&1&0&1
\end{array}
\]
In absence-first lexicographic order, both complete cubic lists are
\[
 10,9,9,8,9,8,8,7,9,8,8,7,8,7,7,6.
\]
All sixteen are genuine curve models; precisely indices $3,5,6,9,10,12$
pass. The independent roofs check all 22 candidate curve domains per
class, not merely these retained options.

Each of the resulting fourteen curve configurations has two point
options, and all four subsets are checked above its own curve roof.
For either of the first two classes the complete fourth-power table is
\[
\begin{array}{r|rrrr|c}
\text{curve index}&\multicolumn{4}{c|}{F^4}&\text{accepted point indices}\\\hline
3&4&2&2&0&1,2\\
5&28/9&2&1/9&-1&1\\
6&3&1&1&-1&\varnothing\\
9&3&1&1&-1&\varnothing\\
10&28/9&1/9&2&-1&2\\
12&4&2&2&0&1,2
\end{array}
\]
For either last class it is $(4,2,2,0)$, retaining indices 1,2. All
56 point choices are genuine coherent models; the sixteen with $F^4=2$
have Cartier rank two. No intermediate rank removes a choice.  See \cite[\S6, v08-060]{CA}.

Call the three representatives
\[
 M_0=(60374,3,1),\quad M_1=(60374,5,1),\quad M_2=(147756,0,1),
\]
where the entries are class, curve index and point index. They have
ray/cone counts $19/24,19/25,17/22$ and cover $8,4,4$ models. For
explicit polarized maps define, on column rays,
\[
 S=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\1&-1&-2&-1\end{pmatrix},\quad
 T=\begin{pmatrix}0&1&0&0\\1&0&0&0\\-1&1&1&0\\0&0&0&1\end{pmatrix},\quad
 U=\begin{pmatrix}0&-1&0&0\\-1&0&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
All are unimodular. The following thirteen witnesses cover every
other retained model; the character $u$ satisfies
$\langle u,Mv_i\rangle=f_i-f'_{\pi(i)}$ on every ray.
\[
\begin{array}{c|c|c|rrrr}
\text{source}&\text{target}&M&\multicolumn{4}{c}{u}\\\hline
M_0&(60374,3,2)&S&0&0&0&0\\
M_1&(60374,10,2)&S&0&0&0&0\\
M_0&(60374,12,1)&T&-1&1&0&0\\
M_0&(60374,12,2)&ST&-1&1&0&0\\
M_0&(61555,3,1)&U&0&-1&-1&0\\
M_0&(61555,3,2)&SU&0&-1&-1&0\\
M_1&(61555,5,1)&U&0&-1&-1&0\\
M_1&(61555,10,2)&SU&0&-1&-1&0\\
M_0&(61555,12,1)&TU&-1&0&-1&0\\
M_0&(61555,12,2)&STU&-1&0&-1&0\\
M_2&(147756,0,2)&S&0&0&0&0\\
M_2&(150648,0,1)&T&0&0&0&0\\
M_2&(150648,0,2)&ST&0&0&0&0
\end{array}
\]
Each ray permutation carries the complete fan to the target fan.
The proof uses these witnesses, not completeness of an automorphism
search. An earlier size guard stopped that search before enumeration;
it is not a proof input. On all sixteen models, the complete local
support-character set equals the vertex set of $P_F$, proving nefness.
The denominator lcm is two. Exact enumeration of 35,356 systems and
3074 first/double box points gives $h^0(F)=6,h^0(2F)=20$.
Thus the common actual-contraction and full-center lemmas apply to
every model. The separately adapted complementary models are not
assumed to coincide.

\subsubsection{The three full primitive rings and scheme centers}

Use degree-one variables $a,b,c,d,e,f$ and degree-two variables $z,w$
when present. The full base ideals are
\begin{align*}
 I_0&=(bf-ce,af-cd,ae-bd,bce-dz,az-b^2c,c^2e^2-dfz),\\
 I_1&=(bf-ce,af-cd,ae-bd,dw-fz,aw-cz),\\
 I_2&=(ce-d^2,af-bc).
\end{align*}
The first two quotients use eight variables, the third seven. The
sixth relation of $I_0$ is redundant, but will remain in its necessary
chart. With weighted degree then lexicographic order, these are complete
base Gr\"obner bases. The following tables give every model ray, its
$F$ and $E$ coefficients and the augmented generators. In each table,
$B_{ij}=\langle m_j,v_i\rangle+\deg(m_j)f_i$. The canonical shifts
are $(2,0,0,-1),(3,-1,0,-1),(2,2,-2,-1)$, with
$e_i=4f_i-1-\langle\ell,v_i\rangle$.

For $M_0$, the full quartic and opposite systems are
\begin{align*}
 Q_0&=(w^2,zw,f^2w,e^2z,dfw,cfw,cew,cdw,b^2w),\\
 R_0&=(fzw^2,ezw^2,dzw^2,cf^2w^2,cefw^2,cdfw^2).
\end{align*}
% Own model 0; exported from the retained original ray/character certificate.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&0\\
1&-1&-1&-1&3&0&4\\
2&-1&-1&1&-1&1&4\\
3&-1&1&-1&-1&0&0\\
4&-1&1&-1&1&0&2\\
5&-1&1&0&-1&0&0\\
6&1&-1&1&-1&2&4\\
7&1&-1&1&1&2&6\\
8&1&-1&2&-1&2&4\\
9&1&1&-1&-1&2&4\\
10&1&1&-1&3&2&8\\
11&1&1&1&-1&1&0\\
12&-1&-1&0&-1&0&0\\
13&-1&-1&0&1&0&2\\
14&1&1&0&-1&1&0\\
15&1&1&0&1&1&2\\
16&1&0&1&-1&1&0\\
17&1&0&1&0&1&1\\
18&0&0&0&1&0&0\\
\end{array}\]
The augmented generators, in these coordinates, are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-2&1&1&0&1\\
b&-1&0&0&0&1\\
c&-1&0&1&0&1\\
d&-1&1&0&0&1\\
e&0&0&-1&0&1\\
f&0&0&0&0&1\\
z&-1&-1&0&0&2\\
w&-1&0&0&1&2\\
\end{array}\]
The higher minimal feasible monomials have the following factors:
\[\begin{array}{rcl}
dfz^{2}&=&e^{2}z\cdot c^{2}\\
dez^{2}&=&e^{2}z\cdot bc\\
d^{2}z^{2}&=&e^{2}z\cdot ac\\
bdez&=&e^{2}z\cdot a\\
b^{2}d^{2}z&=&e^{2}z\cdot a^{2}\\
b^{4}cd^{2}&=&e^{2}z\cdot a^{3}\\
\end{array}\]

For $M_1$, they are
\begin{align*}
 Q_1&=(zw,f^2z,dfz,cfz,cez,cdz,b^2w,b^2z,b^2e^2),\\
 R_1&=(cf^2z^2,cefz^2,cdfz^2,bcezw,bcez^2,b^2ezw).
\end{align*}
% Own model 1; exported from the retained original ray/character certificate.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&0\\
1&-1&-1&-1&3&0&4\\
2&-1&-1&1&-1&1&4\\
3&-1&1&-1&-1&0&2\\
4&-1&1&-1&1&0&4\\
5&-1&1&0&-1&0&2\\
6&1&-1&1&-1&2&2\\
7&1&-1&1&1&2&4\\
8&1&-1&2&-1&2&2\\
9&1&1&-1&-1&2&4\\
10&1&1&-1&3&2&8\\
11&1&1&1&-1&1&0\\
12&-1&-1&0&-1&0&0\\
13&-1&-1&0&1&0&2\\
14&1&1&0&-1&1&0\\
15&1&1&0&1&1&2\\
16&0&1&0&0&0&0\\
17&1&0&1&0&1&0\\
18&0&0&0&1&0&0\\
\end{array}\]
The augmented generators, in these coordinates, are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-2&1&1&0&1\\
b&-1&0&0&0&1\\
c&-1&0&1&0&1\\
d&-1&1&0&0&1\\
e&0&0&-1&0&1\\
f&0&0&0&0&1\\
z&-2&1&0&1&2\\
w&-1&0&0&1&2\\
\end{array}\]
The higher minimal feasible monomials have the following factors:
\[\begin{array}{rcl}
fz^{2}&=&zw\cdot d\\
cz^{2}&=&zw\cdot a\\
c^{2}e^{2}w&=&b^{2}w\cdot f^{2}\\
c^{2}e^{4}&=&b^{2}e^{2}\cdot f^{2}\\
bcew&=&b^{2}w\cdot f\\
bce^{3}&=&b^{2}e^{2}\cdot f\\
b^{3}de&=&b^{2}e^{2}\cdot a\\
b^{4}d^{2}&=&b^{2}e^{2}\cdot a^{2}\\
\end{array}\]

For $M_2$, they are
\begin{align*}
 Q_2&=(z^2,efz,bfz,bez,bdz,bcd^2,b^2z,aez,abz),\\
 R_2&=(befz^2,bd^2z^2,b^2ez^2,b^2dz^2,b^3z^2,abez^2).
\end{align*}
% Own model 2; exported from the retained original ray/character certificate.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&0\\
1&-1&-1&-1&3&0&4\\
2&-1&-1&1&-1&0&4\\
3&-1&1&-1&-1&2&4\\
4&-1&1&-1&1&2&6\\
5&-1&1&0&-1&1&2\\
6&1&-1&1&-1&0&0\\
7&1&-1&1&1&0&2\\
8&1&-1&2&-1&1&6\\
9&1&1&-1&-1&2&0\\
10&1&1&-1&3&2&4\\
11&1&1&1&-1&2&4\\
12&-1&0&0&-1&0&0\\
13&-1&0&0&0&0&1\\
14&0&1&0&-1&1&0\\
15&0&1&0&0&1&1\\
16&0&0&0&1&0&0\\
\end{array}\]
The augmented generators, in these coordinates, are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-1&-1&0&0&1\\
b&-1&0&1&0&1\\
c&0&-1&-1&0&1\\
d&0&-1&0&0&1\\
e&0&-1&1&0&1\\
f&0&0&0&0&1\\
z&-1&-1&1&1&2\\
\end{array}\]
The higher minimal feasible monomials have the following factors:
\[\begin{array}{rcl}
d^{2}fz&=&efz\cdot c\\
bd^{4}&=&bcd^{2}\cdot e\\
ad^{2}z&=&aez\cdot c\\
\end{array}\]

Here are the all-degree justifications. Complete counts in degrees
zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The Ehrhart degree bound of four with period dividing two proves the full
quadric Hilbert function, with series $(1-t^2)/(1-t)^6$. Every primitive
extremal cone generator has height at most two and appears among the
displayed generators. Subtracting integer parts in a simplicial subcone
of dimension five leaves height at most nine. Complete generation
through degree nine therefore proves generation in every degree.
The 15,10,1 base critical pairs vanish, and the full initial numerators
are $(1-t^2)^3,(1-t^2)^3,(1-t^2)^2$. Surjectivity and Hilbert equality
prove the full presentations, including the odd non-Cartier degrees.

The componentwise-minimal valuation argument for $Bu\geq E$ bounds
every ideal generator by these complete boxes:
\[
\begin{array}{c|c|r|r|r|r}
&\text{caps}&\text{raw}&\text{standard}&\text{minimal}&\text{mixed pairs}\\\hline
M_0&(4,8,3,4,6,4,4,2)&472500&14910&15&96\\
M_1&(2,8,2,4,4,4,2,2)&91125&4905&17&85\\
M_2&(6,3,3,6,2,6,2)&49392&6552&12&24
\end{array}
\]
The displayed factors cover all higher minimal monomials; the other
nine are the quartics themselves. Complete standard bases and their
initial ideals give the center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. The opposite systems are complete; the
quartic-square rank is 41 and adjoining the degree-one multiples of
the opposite space gives rank 45. The additional four directions are
retained in every necessary chart. Proposition~\ref{prop:center-ideal},
with the Cartier double, identifies these full valuation ideals with
the actual central schemes, including embedded structure. 

\subsubsection{The middle model has an impossible embedded point}

In $M_1$ set $e=1$. The base eliminates $a=bd,c=bf$ and the entire
center ideal becomes
\[
 (dw-fz,b^2,zw,zf^2,zdf,zbf)\subset\C[b,d,f,z,w].
\]
In the completed ring, $\sigma=fz=dw$ is nonzero: the sum of the
$dw$ and $fz$ coefficients kills the degree-two ideal but takes $fz$
to one. Every variable annihilates $\sigma$. Removing it gives
\[
 R'=\C[[b,d,f,z,w]]/(b^2,dw,fz,zw)=U\oplus bU,
 \qquad U=\C[[d,f,z,w]]/(dw,zw,fz).
\]
Over $T=\C[[d,f,z,w]]$, a free resolution of $U$ is
\[
0\longrightarrow T^2
 \xrightarrow{\left(\begin{smallmatrix}z&0\\-d&f\\0&-w\end{smallmatrix}\right)}
 T^3\xrightarrow{(dw,zw,fz)}T\longrightarrow U\longrightarrow0.
\]
Indeed reduce a relation first modulo $z$, then modulo $w$, and cancel
in the power-series domain. This expresses every relation in the two
displayed columns, which are independent. The minimal primes of $U$
are $(d,z),(w,z),(w,f)$; the resolution and depth lemma give depth two.
Since $b^2=0$, $R'$ also has depth two. The exact sequence with kernel
$\C\sigma$ then gives $H^0_{\mathfrak m}(R)=\C\sigma$ and
$H^1_{\mathfrak m}(R)=0$.

Lemma~\ref{lem:embedded-point-persistence} contradicts the completion
of the actual integral excellent total center: it would have an
associated prime with one-dimensional quotient, whereas that completion
is reduced and equidimensional of dimension three. Its being a domain
is not assumed. This excludes $M_1$ and its four-model group.

\subsubsection{The first model: the separate base equations and a genuine gauge}

Give $w$ weight one and the other variables weight zero. Retain the
redundant six base relations of $I_0$, all nine quartics and all six
opposite sections. The full chart has 4333 coefficients, comprising
265 base, 864 center and 3204 opposite entries. It retains all 4250
nonpositive entries; 83 are positive. The combined basis has 22 members,
with critical-pair degrees at most twelve. The five full product maps have the usual column counts
$(81,900,1035,270,405)$ and ranks $(45,300,381,136,149)$, with every
moving-base correction retained.

Include also the derivatives of the separate base equations. The independent selection includes 32 base-syzygy rows. The combined system has rank 82 on 83 columns. Forty-two small character
minors certify this rank. The remaining line is exactly the coordinate
change $z\mapsto z+hw$:
\begin{align*}
 \delta(bce-dz)&=-dw,&\delta(az-b^2c)&=aw,&
 \delta(c^2e^2-dfz)&=-dfw,\\
 \delta(e^2z)&=e^2w,&
 \delta(R_{0,0},R_{0,1},R_{0,2})&=(fw^3,ew^3,dw^3).
\end{align*}
The change of $zw$ is removed by subtracting $h w^2$ in the center
basis. The inverse substitution is obtained by replacing $h$ by $-h$. The $aw$ coefficient of the cubic
$az-b^2c$ is column 14 and has gauge derivative one. It can therefore
be killed on every actual formal arc by Lemma~\ref{lem:gauge} and
canonical graph normalization.

On that genuine slice the positive tangent kernel is zero, so
Lemma~\ref{lem:positive} kills every positive coefficient to every
order. The three quadratic base relations omit $w$ and span the whole
degree-two relation space. Thus the degree-two class of $w$ lies
outside the image of $\operatorname{Sym}^2$ of degree one. This
contradicts generation in degree one of the actual generic smooth
quadric section algebra. The contradiction transfers to all eight
models in $M_0$'s group. No generation property was specialized to
the original toric fiber.

\subsubsection{The last model: a complete plane and three ordinary strata}

Give $z$ weight one. The full 4108-coordinate chart of $M_2$ retains
4058 nonpositive entries and fifty positive entries of weight one.
Its fourteen-member combined basis has 91 strict pairs. The 754
necessary rows have rank 48, certified by 29 small minors. The two
remaining directions integrate into the following full plane:
\begin{align*}
 F_0&=ce-d^2+\alpha z,&F_1&=af-bc-\beta z,\\
 Q&=(z^2,efz,bfz,bez,bdz,bcd^2+\beta d^2z,b^2z,aez,abz),\\
 R&=(befz^2,bd^2z^2+\beta ez^3,b^2ez^2,b^2dz^2,b^3z^2,abez^2).
\end{align*}
Over $\C[\alpha,\beta]$, append
$d^2fz,bd^4+\beta ed^2z,ad^2z$ to $F_0,F_1,Q$. These fourteen
monic forms have fixed leaders. Their represented 91 strict pairs,
2691 product normal forms and 2691 span identities are polynomial in
both parameters, without division; 1011 selected leaders are unit and
triangular. They prove full base/center Hilbert equality and all five
product ranks on the entire plane. The characters
$(-1,1,1,1,0)$ and $(0,0,1,1,0)$ are independent. 

Homogeneous implicit elimination expresses every other positive entry
as its stated linear part in $\alpha,\beta$ plus a weight-one series
of ordinary order at least two in these and all nonpositive entries.
If both parameters vanish on an actual arc, both quadratic relations
omit $z$, contradicting generic degree-one generation. Otherwise set
$n_\alpha=\operatorname{ord}_\tau\alpha$,
$n_\beta=\operatorname{ord}_\tau\beta$, using $\infty$ for a zero
parameter. Put $n=\min(n_\alpha,n_\beta)$ and rescale
$z$ by $\tau^{-n}$. A higher term has either two positive factors,
or one positive and a positive-order nonpositive factor. After division
by $\tau^n$ it still vanishes. All nonpositive coefficients remain
integral and vanish in the residue. The two independent characters
normalize the residue to $(1,0)$ if $n_\alpha<n_\beta$,
to $(0,1)$ if $n_\beta<n_\alpha$, and to $(1,1)$ if
$n_\alpha=n_\beta<\infty$. This covers arbitrary ramification and first nonzero
orders. Full special/generic Hilbert equality and the DVR structure
theorem prove degreewise flatness of the transformed actual pair.

Eliminating $z=L$ gives the following three ordinary pairs:
\[
\begin{array}{c|c|c|c|c}
&q&L&G&H\\\hline
\alpha&af-bc&d^2-ce&bcd^2&bd^2\\
\beta&ce-d^2&af-bc&afd^2&aef\\
\text{mixed}&af-bc+ce-d^2&d^2-ce&afd^2&aef+bL
\end{array}
\]
Their full centers and opposite spaces, modulo their own $q$, are
\begin{align*}
 Q&=(L^2,efL,bfL,beL,bdL,G,b^2L,aeL,abL),\\
 R&=L^2(bef,H,b^2e,b^2d,b^3,abe).
\end{align*}
The only nonzero simplifications, beyond the base elimination, are
\begin{align*}
 d^2(bc+L)-afd^2&=-d^2q&&\text{(mixed)},\\
 (bd^2+eL)L^2-aefL^2&=-bqL^2&&\text{(beta)},\\
 (bd^2+eL)L^2-(aef+bL)L^2&=-eqL^2&&\text{(mixed)}.
\end{align*}
Thus the full schemes and subspaces, not just their radicals, are
identified. The generic pair is preserved by invertible generic
coordinate and basis changes.

\subsubsection{A singular point persists in all three ordinary centers}

Each full ordinary chart has 4088 coefficients. The opposite
sections are first reduced modulo the quadric and normalized by
an invertible six-by-six matrix. The full combined bases have
$17,17,18$ members and $136,136,153$ strict pairs, of degree at most
eleven. Every product rank includes its moving-quadric correction.
The complete independently checked block bounds are
\[
\begin{array}{c|r|r|r|r|r}
&\text{blocks}&\text{gauges}&\text{pair rows}&\text{product rows}&\text{upper dimension}\\\hline
\alpha&601&32&742&3278&36\\
\beta&601&32&742&3278&36\\
\text{mixed}&145&33&742&3278&35
\end{array}
\]
All 36 linear coordinate controls are normalized in each branch;
their selected Jacobians give the genuine gauges. Off-diagonal
controls are elementary automorphisms and diagonal ones multiply by
$1+h$, a formal unit. The complete 1347-block partition covers every
coefficient once. All 704 negative blocks have full column rank.

For geometric weights $(0,1,-1,0,1,0)$ on $(a,b,c,d,e,f)$, the upper
parameter multiplicities in weights $0,1,2,3,4$ are
$(1,8,16,8,3)$ for either axis and $(0,8,16,8,3)$ for mixed. The
functionals on the residual characters are $(0,1,-1),(0,0,1)$
and $(0,1)$ respectively. Lemma~\ref{lem:characters} therefore makes
every negative-weight coefficient vanish in the full completed gauge
slice. This uses all residual equations and allows weight-zero
parameters, nilpotents and obstructed directions.

At $P=[0:0:1:0:0:0]$, on $c=1$, the local weights of $(a,b,d,e,f)$
are $(1,2,1,2,1)$. The quadric has weight zero and hence no constant
term at $P$. The nine central quartic weights are
$(0,1,1,2,1,0,2,1,1)$; every permitted quartic term has local weight
at least four. Constants and linear terms have local weight at most
two, so all quartics lie in the square of the point ideal. Their
differentials vanish, and the single quadric cuts out at most one
linear equation in five variables. The generic center has
tangent dimension at least four at $P$.

These are its \emph{full} equations: graded Nakayama lifts the nine
generators of the exact central ideal because the base/center graded
quotients are degreewise free. No omitted equation can reduce that
tangent dimension. The generic center is a smooth surface by
the contraction family through the marked smooth center and openness
of smoothness. Thus its tangent dimension must be two, a contradiction.
See \cite[\S7.16 and \S8, M28--M31]{CA}. This
excludes all three strata and hence $M_2$'s four-model group. The
longer auxiliary embedded-point argument for this branch is unused.

\subsubsection{The separate $\Q$-Cartier model and its full center}

On this branch the decisive coefficient is $\theta$, the coefficient
of $cd$ in the ordinary quadric reached below. The weight calculation
eliminates the other five terms involving $d$, leaving a Hessian
determinant $-\theta^2\det B$ with $\det B$ a unit. Of the 37 remaining
parameters six have weight zero. Since $\theta$ also has weight zero
and all parameter weights are nonnegative, its entire series depends
only on those six. A six-parameter auxiliary family with invertible
Jacobian in these directions will therefore determine $\theta$.
For a hand calculation of a moving-quadric matrix column see
\cite[p.~6]{CA}.

The common $\Q$-Cartier cover leaves point masks 1 and 2, identified
by an integral polarized symmetry. Use mask 1. Its 29 rays and 29
maximal cones give nef $F$ of Cartier index two. The full primitive
ring, center and opposite system in its characters are
\begin{align*}
 B&=\C[a,b,c,d,e,f,z]/(be-af,cd-af),\qquad \deg z=2,\\
 Q&=(z^2,efz,cfz,bfz,afz,aez,ad^2f,acz,abz),\\
 R&=afz^2(f,e,d,c,b,a).
\end{align*}
Here are all its ray coefficients, augmented generators and higher
minimal factors. These data are separate from the three integral models.
% Own model q; exported from the retained original ray/character certificate.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&6\\
1&-1&-1&-1&3&0&2\\
2&-1&-1&1&-1&0&2\\
3&-1&1&-1&-1&1&4\\
4&-1&1&-1&1&1&2\\
5&-1&1&0&-1&1&2\\
6&1&-1&1&-1&1&4\\
7&1&-1&1&1&1&2\\
8&1&-1&2&-1&1&2\\
9&1&1&-1&-1&2&6\\
10&1&1&-1&3&2&2\\
11&1&1&1&-1&2&2\\
12&-1&0&-1&-1&0&3\\
13&-1&0&-1&2&0&0\\
14&0&-1&0&-1&0&3\\
15&0&-1&0&2&0&0\\
16&0&1&-1&-1&1&3\\
17&0&1&-1&2&1&0\\
18&1&0&0&-1&1&3\\
19&1&0&0&2&1&0\\
20&-1&0&0&-1&0&1\\
21&-1&0&0&0&0&0\\
22&0&-1&1&-1&0&1\\
23&0&-1&1&0&0&0\\
24&0&1&0&-1&1&1\\
25&0&1&0&0&1&0\\
26&1&0&1&-1&1&1\\
27&1&0&1&0&1&0\\
28&0&0&0&-1&0&0\\
\end{array}\]
The augmented generators, in these coordinates, are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-1&0&0&0&1\\
b&0&0&0&0&1\\
c&-1&0&1&0&1\\
d&0&-1&-1&0&1\\
e&-1&-1&0&0&1\\
f&0&-1&0&0&1\\
z&0&-2&-2&-1&2\\
\end{array}\]
The higher minimal feasible monomials have the following factors:
\[\begin{array}{rcl}
a^{2}df^{2}&=&ad^{2}f\cdot c\\
a^{3}f^{3}&=&ad^{2}f\cdot c^{2}\\
\end{array}\]

The ring presentation can be checked directly. In the six-variable
degree-one quotient, the two relations form a complete intersection.
Every minimal prime avoids $a$, since adjoining $a$ gives
$(a,be,cd)$ of height three. Unmixedness makes $a$ a nonzerodivisor.
After inverting $a$, eliminate $f$ and use the irreducibility of
$be-cd$. The quotient therefore embeds in a domain and is a domain.
The displayed augmented characters span rank five with lattice index
one, so the character map from $B$ to the full section algebra is
injective. The full Hilbert series is $(1-t^2)/(1-t)^6$ on both sides,
giving equality in every degree. The integral transport from the
common base has section translation $(0,-1,0,0)$ in degree one, not
zero; the retained map checks this on every ray and generator.

The valuation bound has caps $(6,4,4,4,4,6,2)$, raw box 91,875 and
11,907 standard monomials. Its eleven minimal feasible monomials are
the nine quartics and two displayed higher factors. The complete
monomial part of the center basis has eleven members; all 22 mixed
pairs vanish. Its thirteen minimal initial generators give, by exact
inclusion-exclusion over 8192 subsets, the center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. All 203 generator orders are checked on
the original model rays. The opposite space is complete and adds four
directions to the quartic-square rank 41, giving 45. The Cartier
double and Proposition~\ref{prop:center-ideal} identify the full ideal
with the actual central scheme. No radical or support replacement is
made.

\subsubsection{Every $\Q$-Cartier family reaches the ordinary pair}

Put weight one on $z$ and zero on the other variables. The complete
4108-coordinate chart has fifty positive entries, all of weight one,
and retains all 4058 nonpositive entries. With section degree, secondary
weights $(1,2,2,2,2,1,0)$ and lexicographic order, the combined
basis has thirteen members and 78 strict pairs, of degree at most ten.
The first-stage entry at zero secondary weight in \cite[\S7.16]{CA} has seventeen basis members and the same positive kernel. The five product maps retain all 2691 products, 1680 relations and both
moving-base corrections. The 808 necessary product rows have positive
rank 49, certified by 26 character minors, each of determinant $\pm1$.
The sole upper direction changes $cd-af$ to $cd-af+\alpha z$.

The complete $\alpha$ line keeps $Q,R$ fixed. At $\alpha=1$ its
thirteen-member monic basis consists of the eleven original forms
$be-af,cd-af+z,Q$ and
\[
 a^2df^2,\qquad a^3f^3.
\]
It has the same complete leading ideal as at zero; all 78 strict pairs
and all product identities are certified. The five ranks are
$45,300,381,136,149$, with 1011 unit triangular selected leaders.
Scaling $z$ gives exactly the zero and nonzero parameter strata,
including after field extension, so these checks cover the entire line.
In every degree, constant fiber dimension and generic rank over the
reduced line prove local freeness. Thus the base and full center are
flat in every degree, and the whole line lies in the necessary scheme.

Homogeneous implicit elimination writes each dependent positive entry
as a weight-one series of ordinary order at least two in $\alpha$ and
all nonpositive coordinates. Every monomial contains $\alpha$. If
$\alpha$ vanished on an actual arc, both quadratic relations would
omit $z$, contrary to generation in degree one of its actual generic
quadric algebra. For finite $n=\operatorname{ord}\alpha$, rescale
$z$ by $\tau^{-n}$. Every higher positive term still vanishes after
division by $\tau^n$, and all nonpositive terms remain integral and
vanish in the residue. A constant rescaling gives residue one.
The DVR structure theorem and full Hilbert equality prove degreewise
flatness of the transformed actual pair. Eliminating $z=Z=af-cd$
gives the ordinary special pair
\begin{align*}
 q&=be-af,\qquad Z=af-cd,\\
 Q&=(Z^2,efZ,cfZ,bfZ,afZ,aeZ,ad^2f,acZ,abZ),\\
 R&=afZ^2(f,e,d,c,b,a).
\end{align*}
Every generic coordinate change was invertible, so the actual generic
quadric and center are preserved, at arbitrary ramification and first
nonzero order.

\subsubsection{The full ordinary chart and the invariant coordinates}

The ordinary chart retains all 4088 coefficients, using the fourteen-member combined basis and 91 strict pairs of degree at most
ten. All 36 linear coordinate controls are normalized; 19 nonzero
character Jacobians give 32 genuine gauges. The complete 489-block
partition has 4051 independent rows: 32 gauge, 745 pair and 3274
product rows. These yield 37 upper formal parameters, without asserting
that all of them integrate. The product derivatives include the
moving-quadric term, and every selected nongauge row is a derivative
of an actual necessary equation.

Use the residual characters
\[
\begin{array}{c|rrr}
a&1&0&0\\b&0&1&0\\c&0&0&1\\d&1&0&-1\\e&1&-1&0\\f&0&0&0
\end{array}
\]
and take their third component. All 204 negative blocks, containing
1627 coefficients, have full rank. The 37 upper-parameter multiplicities
in weights $0,1,2,3,4$ are $6,6,14,8,3$. The six weight-zero
parameters and their full characters are
\[
\begin{array}{c|rrr}
s_5&-1&1&0\\s_7&0&-1&0\\s_9&0&1&0\\
s_{10}&1&-1&0\\s_{13}&-1&2&0\\s_{14}&1&-2&0
\end{array}
\]
Lemma~\ref{lem:characters} makes every negative-weight coefficient
vanish to all orders. In particular the coefficients of
$ad,bd,d^2,de,df$ vanish. The remaining quadric has form
\[
 q_4(a,b,e,f)+c\lambda(a,b,e,f)+\eta c^2+\theta cd.
\]
The function $\theta$, and the coefficients of $q_4$, have weight zero
and therefore have lifts depending only on the six displayed parameters.
Ordering variables as $(a,b,e,f,c,d)$ gives
\[
 \operatorname{Hess}(q)=
 \begin{pmatrix}B&v&0\\v^t&u&\theta\\0&\theta&0\end{pmatrix},
 \qquad\det\operatorname{Hess}(q)=-\theta^2\det B.
\]
At the central point $\det B=1$, so it stays a formal unit. The
determinant identity follows by expansion in the last row and column.
Finite-order vanishing of $\theta$ would not suffice; we now determine
it in the entire formal ring.

\subsubsection{A flat family filling the six weight-zero parameters}

Put $C=\C[u_1,\ldots,u_6]$ and
\begin{align*}
 h&=af+u_1bf+u_2ae+u_3b^2+u_4e^2+u_5ef+u_6ab,\\
 L&=h-cd,\qquad g=afd^2,\qquad
 J=(ef,cf,bf,af,ae,ac,ab).
\end{align*}
In $R_C=C[a,b,c,d,e,f]/(be-af)$ define
\[
 I=(L^2,LJ,g),\qquad R^{\mathrm{opp}}=afL^2(f,e,d,c,b,a).
\]
At the origin this is precisely the ordinary pair. Its quadric
is fixed of rank four. We prove it maps to the full necessary scheme
on a neighborhood of the origin, including all product ranks.

First $L$ is a nonzerodivisor modulo $g$, both universally and in
every parameter fiber. Modulo $af$, the ideal is $(af,be)$, the
intersection of the four primes $(a,b),(a,e),(f,b),(f,e)$. The term
$-cd$ is nonzero in each quotient domain, so $L$ is regular there.
Modulo $d$, the ring is a domain and $h\ne0$ in every fiber: its
$af$ coefficient is one and the other displayed monomials are linearly
independent from $af$ modulo $be-af$. Reduction modulo $d$ and
cancellation prove regularity modulo $d^2$. As $d$ is an independent
variable, $(af)\cap(d^2)=(afd^2)$. Injection into the two quotients
therefore proves regularity modulo $g$.

If $Lr\in I$, reduce the defining identity modulo $g$ and cancel $L$.
Since $g\in J$, this gives $(I:L)=(L,J)$ and the exact sequence
\[
0\longrightarrow R_C/(L,J)(-2)\xrightarrow{\cdot L}R_C/I
 \longrightarrow R_C/(L,g)\longrightarrow0.
\]
The first quotient has presentation
\[
C[a,b,c,d,e,f]/(af,be,ef,cf,bf,ae,ac,ab,cd-u_3b^2-u_4e^2).
\]
These nine quadrics are monic for degree refined by weights
$(1,1,3,3,1,1)$. Apart from monomial or coprime pairs, the only
critical identities are
\begin{align*}
a(cd-u_3b^2-u_4e^2)-d(ac)&=-u_3b(ab)-u_4e(ae),\\
f(cd-u_3b^2-u_4e^2)-d(cf)&=-u_3b(bf)-u_4e(ef).
\end{align*}
Thus standard monomials are a free $C$-basis. The allowed squarefree
edges are
\[
 ad,bc,bd,ce,de,df.
\]
There are six vertices and no triangles, giving series
$(1+4t+t^2)/(1-t)^2$.

In every fiber the relation $be-af$, then $g$, then $L$ form a
regular sequence. The other outer quotient has series
$(1-t^2)^2(1-t^4)/(1-t)^6$. Each graded piece is locally free over
$C$: its presentation matrix has constant rank at every complex closed
point; larger minors vanish identically on the reduced polynomial base,
and the open subsets where a maximal-rank minor is invertible cover the
base. The cokernels are free on these subsets.
The exact sequence makes $R_C/I$ degreewise flat, with series
\[
 \frac{1-t^2-9t^4+16t^5-7t^6}{(1-t)^6}.
\]
Consequently the nine quartics give a rank-nine subbundle. In every
fiber, multiplication by the nonzero $afL^2$ in the domain quadric
ring gives six independent opposite forms, hence a rank-six subbundle.
Homogeneous localization and degree-zero summands prove flatness of
relative Proj, which is closed in $\PP^5_{\C}$ and projective.

\subsubsection{All five product-rank conditions hold on this family}

Use the equivalent monomial presentation
\[
 C[a,b,c,d,e,f,L]/(be-af,cd-h+L),\qquad\deg L=2.
\]
It is a domain, as is every parameter fiber. The nine quartics and six
opposite forms are now the original monomials with $z$ replaced by $L$.
Take the twenty degree-two basis elements to be the nineteen monomials
in $a,\ldots,f$ other than $be,cd$, together with $L$. Replacement
of $cd$ by $L=h-cd$ has unit coefficient $-1$.

Order the 81 degree-eight products first as $Q_iQ_j$ with $i\leq j$
in lexicographic index order, then as $x_iR_j$ in the displayed variable
and opposite orders, with $i$ the outer index and $j$ the inner index. Select for $H$ the zero-based indices
\[
\begin{gathered}
0,1,2,3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,21,22,23,24,25,\\
27,29,31,32,33,34,35,36,37,38,39,40,41,42,43,44,47,53,63,64.
\end{gathered}
\]
The remaining maps are $H T_2,H^2,(a,\ldots,f)H,QH$, with
900,1035,270,405 columns. Thus all 2691 products are specified.

Give $c,d$ weights $1,-1$ and the other spatial variables and all
parameters weight zero. Split each map by weight, first reduce $be$
to $af$, then cancel its block's componentwise common monomial and
remove duplicates. Cancellation preserves dependence in every fiber,
since the ring is a domain. There are 47 blocks and 1149 distinct
normalized monomials, at most 123 in a block. For any such monomial
$m$ containing $cd$, the identity
\[
 m=\frac m{cd}\bigl(af+u_1bf+u_2ae+u_3b^2+u_4e^2+u_5ef+u_6ab-L\bigr)
\]
is retained whenever all eight tails, after $be=af$, lie in the same
finite block. Order spatial monomials by section degree, secondary
weights $(1,2,4,4,2,1,0)$ and lexicographic exponents. Every tail is
strictly smaller, with unit leading coefficient on $m$. All 138
retained identities therefore give triangular elimination over $C$
without parameter division. Here is the complete block count:
\begin{center}\small
\begin{longtable}{r|rrrrrr}
$i$&degree&weight&common factor&distinct&rewrites&rank\\\hline\endhead
0&8&-4&$a^{2}d^{4}f^{2}$&1&0&1\\
1&8&-2&$ad^{2}fL$&6&0&6\\
2&8&-1&$adfL$&6&0&6\\
3&8&0&$L^{2}$&20&1&19\\
4&8&1&$cL^{2}$&10&0&10\\
5&8&2&$c^{2}L^{2}$&3&0&3\\
6&10&-6&$a^{2}d^{6}f^{2}$&1&0&1\\
7&10&-5&$a^{2}d^{5}f^{2}$&4&0&4\\
8&10&-4&$ad^{4}f$&15&0&15\\
9&10&-3&$ad^{3}f$&22&2&20\\
10&10&-2&$d^{2}$&48&7&41\\
11&10&-1&$dL$&64&10&54\\
12&10&0&$L$&102&27&75\\
13&10&1&$cL$&58&10&48\\
14&10&2&$c^{2}L^{2}$&27&0&27\\
15&10&3&$c^{3}L^{2}$&12&0&12\\
16&10&4&$c^{4}L^{2}$&3&0&3\\
17&16&-8&$a^{4}d^{8}f^{4}$&1&0&1\\
18&16&-6&$a^{3}d^{6}f^{3}L$&6&0&6\\
19&16&-5&$a^{3}d^{5}f^{3}L$&6&0&6\\
20&16&-4&$a^{2}d^{4}f^{2}L^{2}$&19&0&19\\
21&16&-3&$a^{2}d^{3}f^{2}L^{2}$&26&2&24\\
22&16&-2&$ad^{2}fL^{2}$&54&7&47\\
23&16&-1&$adfL^{3}$&68&10&58\\
24&16&0&$L^{3}$&123&27&96\\
25&16&1&$cL^{3}$&74&10&64\\
26&16&2&$c^{2}L^{4}$&37&0&37\\
27&16&3&$c^{3}L^{4}$&18&0&18\\
28&16&4&$c^{4}L^{4}$&5&0&5\\
29&9&-5&$a^{2}d^{5}f^{2}$&1&0&1\\
30&9&-4&$a^{2}d^{4}f^{2}$&4&0&4\\
31&9&-3&$ad^{3}f$&7&0&7\\
32&9&-2&$ad^{2}fL$&18&2&16\\
33&9&-1&$dL$&27&1&26\\
34&9&0&$L$&52&10&42\\
35&9&1&$cL^{2}$&28&3&25\\
36&9&2&$c^{2}L^{2}$&12&0&12\\
37&9&3&$c^{3}L^{2}$&3&0&3\\
38&12&-6&$a^{3}d^{6}f^{3}$&1&0&1\\
39&12&-4&$a^{2}d^{4}f^{2}L$&6&0&6\\
40&12&-3&$a^{2}d^{3}f^{2}L$&6&0&6\\
41&12&-2&$ad^{2}fL^{2}$&19&0&19\\
42&12&-1&$adfL^{2}$&26&2&24\\
43&12&0&$L^{2}$&54&7&47\\
44&12&1&$cL^{3}$&28&0&28\\
45&12&2&$c^{2}L^{3}$&14&0&14\\
46&12&3&$c^{3}L^{3}$&4&0&4\\
\end{longtable}
\end{center}
In each row, distinct count minus rewrite count equals the displayed
rank. Summing by map gives $45,300,381,136,149$. This proves all
upper-minor equations universally, including their scheme structure.
At the origin, 1011 independent vectors give the matching lower ranks.
The five nonzero central minors remain nonzero on a common open
neighborhood. There $H$ is the degree-eight image subbundle, making
the other four maps exactly the intrinsic necessary maps. Together
with the flatness and subbundle proof above, this establishes a map
to the \emph{full} necessary scheme, rather than its ambient chart.

The displayed products determine the monic rewrites, whose leading terms decrease in the given order. See \cite[\S7.16 and \S8, M28--M31]{CA}.

\subsubsection{Filling the invariant slice forces the full discriminant to vanish}

The general formal fact needed here is short. Suppose
\[
 A=\C[[s_1,\ldots,s_m,v_1,\ldots,v_n]]/J
\]
has zero weights on the $s$'s and positive weights on the $v$'s.
Suppose a continuous local map $\rho\colon A\to\C[[u_1,\ldots,u_m]]$
kills the $v$'s and has invertible $s$-Jacobian. The composite
$\C[[s]]\to A\to\C[[u]]$ is an isomorphism by recursive formal
inversion. In particular $\C[[s]]\to A$ is injective. A homogeneous
weight-zero series cannot contain a $v$, so any weight-zero function
whose image under $\rho$ vanishes is zero in $A$ itself. A nilpotent
image also vanishes, since $\C[[u]]$ is a domain. No reducedness or
regularity of $A$ is required.

Apply the 32 genuine homogeneous gauges to the auxiliary family. The
full derivative calculation, after graph normalization in all 4088
positions, is
\[
 u_1\mapsto2s_5,\quad u_2\mapsto2s_{10},\quad
 u_3\mapsto2s_{13},\quad u_4\mapsto2s_{14},\quad
 u_5\mapsto-s_7,\quad u_6\mapsto-s_9.
\]
Its Jacobian determinant is 16 in that order. The family and its
normalization are invariant under the third weight, so all 31 positive
free parameters have zero image. Thus it satisfies every premise of
the formal fact for the full 37-parameter necessary quotient, retaining
all its residual equations.

The normalized auxiliary quadric still has rank four, since every
gauge is an invertible coordinate change. Hence its Hessian determinant
vanishes. The identity $-\theta^2\det B$ and the unit $\det B$ give
$\rho(\theta)^2=0$ in the reduced auxiliary power-series ring, hence
$\rho(\theta)=0$. Since $\theta$ has weight
zero, the formal fact gives $\theta=0$ in the \emph{entire} completed
gauge slice. Together with the other five vanished $d$ coefficients,
every normalized quadric omits $d$ and has rank at most five. Undoing
the genuine coordinate changes preserves rank. This contradicts the
smooth generic quadric of rank six in every hypothetical family,
and excludes both $\Q$-Cartier masks.

\begin{targetconclusion}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original toric
fiber v08-060.
\end{targetconclusion}
\begin{proof}
The complete integral class, surface, curve and point cover gives the
sixteen models and the three representatives just excluded. The
separate $\Q$-Cartier proof excludes its representative and both point
masks. Every necessary construction starts with the full unpolarized
flat proper connected-curve definition, retaining both marks before
completion and preserving the actual generic objects. No isotrivial,
equivariant, simplicial or terminal restriction is imposed.
\end{proof}
\subsection{The target v08-076: two models and one ordinary quadric}
\label{subsec:v76}

For one of the two polarized models, $P_1$, the only positive-weight
tangent direction comes from a change of variables. Removing it
leaves a degree-two section outside the span of products of linear
sections. For the other model, $P_0$, the 163 negative-weight
blocks in the ordinary quadric calculation force its equation to
omit $e$. This makes the $e$-coordinate point singular.

The model and equation tables are in \cite[\S6, \S7.17 and \S8, M32]{CA}.

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
22713592 & $(0,0,0,1,1,1,1,0,2,2,0,3,3,3,3,0)$ & 23743514 & 31\\
22745009 & $(0,0,0,1,1,1,1,1,1,1,1,1,1,2,2,2)$ & 23712097 & 32\\
23176558 & $(0,0,0,1,1,2,2,1,0,0,1,1,1,2,2,2)$ & 23280548 & 28\\
23280548 & $(0,0,0,0,0,0,0,1,2,2,1,2,2,2,2,2)$ & 23176558 & 31\\
23712097 & $(0,0,0,0,0,1,1,1,1,1,1,2,2,2,2,2)$ & 22745009 & 32\\
23743514 & $(0,0,0,0,0,1,1,2,0,0,2,0,0,1,1,4)$ & 22713592 & 28\\
\bottomrule\end{tabular}\end{center}

\subsubsection{Every surface, curve and point model}

The old surface energies, in the six-class order above, are
$(3,2,3,3,2,3)$; the maximal exceptional gains are $(1,2,1,1,2,1)$.
Equality in Lemma~\ref{lem:strict-energy} forces precisely these corners:
\[
\begin{array}{r|l|r}
\text{class}&\text{rays}&f\\\hline
22713592&(1,1,1,\pm1)&1\\
22745009&(0,-1,-1,-1),(0,-1,-1,2)&0\\
 &(0,1,0,-1),(0,1,0,2)&1\\
23176558&(1,-1,0,\pm1)&0\\
23280548&(1,-1,0,\pm1)&1\\
23712097&(0,-1,-1,-1),(0,-1,-1,2)&0\\
 &(0,1,0,-1),(0,1,0,2)&1\\
23743514&(1,1,1,\pm1)&2
\end{array}
\]
The full own surface computation uses all 32 dual face areas, the
complete old intersection matrix, and 144 boundary-ray domains. Its
reference cubics are
\[
 23/2,\quad182/15,\quad23/2,\quad23/2,\quad12,\quad23/2.
\]
The corresponding maximal curve cubics are $(6,8,6,6,8,6)$. The two
redundant maximal-curve inequalities are checked on every vertex of
their polytope; deleting them does not change the volume calculation.

There are three cases, according to the unordered pair supplied by
Proposition~\ref{prop:complementary-classes}. For
$\{22745009,23712097\}$ use 22745009, for $\{23176558,23280548\}$
use 23176558, and for $\{23743514,22713592\}$ use 23743514.
In each case the family supplies a model for the chosen class.
The complete six first-section sets for these orientations are
\[\begin{array}{c|rrrr|rrrr|rrrr}
&\multicolumn{4}{c|}{22745009}&\multicolumn{4}{c|}{23176558}&\multicolumn{4}{c}{23743514}\\\hline
&-1&-1&0&0&-1&-1&0&0&-1&0&-1&0\\
&-1&0&0&0&0&-2&1&0&0&-1&-1&0\\
&0&-1&0&0&0&-1&0&0&0&-1&0&0\\
&0&-1&1&0&0&-1&1&0&0&0&-2&0\\
&0&0&-1&0&0&0&-1&0&0&0&-1&0\\
&0&0&0&0&0&0&0&0&0&0&0&0\\
\end{array}\]
Their inequalities, effectivity and strict relative support bound
every further coefficient. For 22745009 the cubic bound eight is
sharp, so Proposition~\ref{prop:maximal-curve-bound} forces its maximal
curve roof. The remaining two point options are $(0,0,0,\pm1)$ with
coefficient zero. For the other orientations the cubic bound six is
inconclusive: every curve subset must be retained. Their ordered
options, including points, are
\[
\begin{array}{c|rrrr|r|c|rrrr|r|c}
&\multicolumn{6}{c|}{23176558}&\multicolumn{6}{c}{23743514}\\
j&\multicolumn{4}{c|}{v}&f&\text{codim}&\multicolumn{4}{c|}{v}&f&\text{codim}\\\hline
0&-1&0&0&-1&0&3&-1&0&0&-1&0&3\\
1&-1&0&0&0&0&3&-1&0&0&0&0&3\\
2&0&0&0&-1&0&4&0&-1&0&-1&0&3\\
3&0&0&0&1&0&4&0&-1&0&0&0&3\\
4&0&1&1&-1&1&3&0&0&0&-1&0&4\\
5&0&1&1&0&1&3&0&0&0&1&0&4
\end{array}
\]
The complete 52 remaining domains give $4+64+64=132$ choices. Solve the four-ray systems and retain the feasible supporting vertices. Every compatible refinement gives the same support model
by the support-plane criterion, so no triangulation choice is omitted.
For each of the last two orientations the cubic is
\[
 AF^3=\frac{23}{2}-\frac74s-t,
\]
where $s$ counts the first two curve options and $t$ the other two.
The condition $AF^3=8$ forces $s=2,t=0$. For each of the resulting
three curve models the four point choices give $F^4=(4,2,2,0)$;
exactly one point must be present. Thus the six survivors, in the
absence-first lexicographic numbering of the full option lists, are
\[
 22745009\text{-}1,\ 22745009\text{-}2,\quad
 23176558\text{-}52,\ 23176558\text{-}56,\quad
 23743514\text{-}49,\ 23743514\text{-}50.
\]
The complete decision counts are 120 wrong cubics, six wrong fourth
powers and six survivors. Independent direct volume calculations
check 528 model values and 48 surface/curve values.

Put $P_0=22745009\text{-}1$ and $P_1=23176558\text{-}52$. Both have
Cartier rank two, nef integral $F$ of Cartier index two, and intersection
tuple $(20,20,16,8,2)$. They have respectively 29,21 rays and 30,23
maximal cones. The support characters solve the equalities on the rays of each cone and satisfy the inequalities on every ray. Seven rational
vertices in each primitive polytope have denominators dividing two.
The four explicit polarized identifications use matrices acting on
column ray vectors:
\[
 S=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\1&1&-2&-1\end{pmatrix},
 \qquad
 T=\begin{pmatrix}1&0&0&0\\0&-1&0&0\\0&-1&1&0\\0&0&0&1\end{pmatrix}.
\]
In the table, the character $u$ satisfies
$f_i-f'_{\pi(i)}=\langle u,v'_{\pi(i)}\rangle$; the ray permutation
$\pi$ is determined uniquely by the displayed matrix.
\[
\begin{array}{c|c|c|rrrr}
\text{source}&\text{target}&\text{matrix}&\multicolumn{4}{c}{u}\\\hline
P_0&(22745009,2)&S&0&0&0&0\\
P_1&(23176558,56)&S&0&0&0&0\\
P_1&(23743514,49)&T&0&-1&-1&0\\
P_1&(23743514,50)&ST&0&-1&-1&0
\end{array}
\]
Each map preserves every maximal cone and $A,F$, hence the unique
effective class $E=4F-A$, its full center and opposite system. These maps carry all six models to $P_0$ or $P_1$. Excluding both
representatives therefore covers all six, regardless of whether the
two representatives are themselves isomorphic. See \cite[\S6, v08-076]{CA}.

\subsubsection{The two full section algebras and scheme centers}

Set $S_0=\C[a,b,c,d,e,f,z]$ and $S_1=S_0[w]$, where
$a,\ldots,f$ have degree one and $z,w$ degree two.
The full section rings of $P_0$ and $P_1$ are respectively $S_0/I_0$
and $S_1/I_1$, with the following standard bases:
\begin{align*}
 I_0&=(cf-de,af-bc,ade-bc^2),\\
 I_1&=(cf-de,bf-cd,be-c^2,ac^2-fz,abc-dz,acde-f^2z,ad^2e^2-f^3z).
\end{align*}
In degree two the quotient dimensions are $21+1-2=20$ on $P_0$
and $21+2-3=20$ on $P_1$. The last one and two equations,
respectively, are redundant. The
identities $G_2=cG_1-aG_0$ for $P_0$, and
$G_5=fG_3-acG_0$, $G_6=fG_5-adeG_0$ for $P_1$, exhibit this directly.
The full quartic center ideals and opposite degree-seven bases are
\begin{align*}
 Q_0&=(z^2,dez,bfz,bdz,bcz,bce^2,adz,acz,abz),\\
 R_0&=(bdez^2,bcez^2,bc^2z^2,b^2cz^2,abdz^2,abcz^2),\\
 Q_1&=(w^2,zw,e^2z,c^2w,afw,adw,acw,abw,a^2w),\\
 R_1&=(fzw^2,ezw^2,azw^2,a^2dw^2,a^2cw^2,a^2bw^2).
\end{align*}
Here all ideals are the scheme ideals, including nonreduced and
embedded structure. No saturation or radical replaces the valuation
ideal in Proposition~\ref{prop:center-ideal}.

For a reproducible intrinsic description, the following tables give
every model ray, its primitive coefficient $f_i$, exceptional coefficient
$e_i$, and every augmented generator. The valuation matrix is
\[
 B_{ij}=\langle m_j,v_i\rangle+\deg(m_j)f_i,
 \qquad e_i=4f_i-1-\langle u,v_i\rangle,
\]
where $u=(2,2,0,-1)$ for $P_0$ and $(2,4,0,-1)$ for $P_1$.
All 371 orders and 77 augmented lattice minors are checked. The gcd
of the maximal minors is one in each case.

\paragraph{The data for $P_0$.}
% Own v08-076 model P0; exact ray and character export.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&2\\
1&-1&-1&-1&1&0&4\\
2&-1&-1&0&-1&0&2\\
3&-1&0&-1&-1&1&4\\
4&-1&0&-1&2&1&7\\
5&-1&1&0&-1&1&2\\
6&-1&1&0&1&1&4\\
7&-1&1&1&-1&1&2\\
8&1&-1&-1&-1&1&2\\
9&1&-1&-1&3&1&6\\
10&1&-1&1&-1&1&2\\
11&1&0&-1&-1&1&0\\
12&1&0&-1&4&1&5\\
13&1&1&0&-1&2&2\\
14&1&1&0&3&2&6\\
15&1&1&2&-1&2&2\\
16&0&-1&-1&-1&0&0\\
17&0&-1&-1&2&0&3\\
18&0&1&0&-1&1&0\\
19&0&1&0&2&1&3\\
20&-1&0&0&-1&0&0\\
21&-1&0&0&0&0&1\\
22&0&-1&0&-1&0&0\\
23&0&-1&0&0&0&1\\
24&0&1&1&-1&1&0\\
25&0&1&1&0&1&1\\
26&1&0&1&-1&1&0\\
27&1&0&1&0&1&1\\
28&0&0&0&1&0&0\\
\end{array}\]
The augmented generators are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-1&-1&0&0&1\\
b&-1&0&0&0&1\\
c&0&-1&0&0&1\\
d&0&-1&1&0&1\\
e&0&0&-1&0&1\\
f&0&0&0&0&1\\
z&-1&-1&0&1&2\\
\end{array}\]
The higher minimal feasible monomials factor as follows in the full ring:
\[\begin{array}{rcl}
bde^{3}&=&bce^{2}\cdot f\\
b^{2}c^{3}e&=&bce^{2}\cdot ad\\
b^{3}c^{5}&=&bce^{2}\cdot a^{2}d^{2}\\
\end{array}\]
\paragraph{The data for $P_1$.}
% Own v08-076 model P1; exact ray and character export.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&4\\
1&-1&-1&-1&1&0&6\\
2&-1&-1&0&-1&0&4\\
3&-1&0&-1&-1&1&4\\
4&-1&0&-1&2&1&7\\
5&-1&1&0&-1&2&4\\
6&-1&1&0&1&2&6\\
7&-1&1&1&-1&1&0\\
8&1&-1&-1&-1&0&0\\
9&1&-1&-1&3&0&4\\
10&1&-1&1&-1&1&4\\
11&1&0&-1&-1&1&0\\
12&1&0&-1&4&1&5\\
13&1&1&0&-1&2&0\\
14&1&1&0&3&2&4\\
15&1&1&2&-1&2&0\\
16&1&-1&0&-1&0&0\\
17&1&-1&0&1&0&2\\
18&-1&0&0&-1&0&0\\
19&-1&0&0&0&0&1\\
20&0&0&0&1&0&0\\
\end{array}\]
The augmented generators are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-1&-1&0&0&1\\
b&0&-2&1&0&1\\
c&0&-1&0&0&1\\
d&0&-1&1&0&1\\
e&0&0&-1&0&1\\
f&0&0&0&0&1\\
z&-1&-3&0&0&2\\
w&-1&-2&0&1&2\\
\end{array}\]
The higher minimal feasible monomials factor as follows in the full ring:
\[\begin{array}{rcl}
f^{2}z^{3}&=&e^{2}z\cdot a^{2}b^{2}\\
f^{3}z^{2}&=&e^{2}z\cdot ad^{2}\\
efz^{2}&=&e^{2}z\cdot ab\\
d^{2}fz^{4}&=&e^{2}z\cdot a^{3}b^{4}\\
d^{2}ez^{3}&=&e^{2}z\cdot a^{2}b^{3}\\
d^{2}e^{2}w&=&c^{2}w\cdot f^{2}\\
d^{4}z^{5}&=&e^{2}z\cdot a^{4}b^{6}\\
cdew&=&c^{2}w\cdot f\\
cdez^{2}&=&e^{2}z\cdot ab^{2}\\
cd^{3}z^{4}&=&e^{2}z\cdot a^{3}b^{5}\\
c^{2}ez&=&e^{2}z\cdot b\\
c^{2}d^{2}z^{3}&=&e^{2}z\cdot a^{2}b^{4}\\
c^{3}dz^{2}&=&e^{2}z\cdot ab^{3}\\
c^{4}z&=&e^{2}z\cdot b^{2}\\
\end{array}\]

The full primitive counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The period-dividing-two
Ehrhart degree bound gives the full Hilbert function, with
series $(1-t^2)/(1-t)^6$. Every extremal section-cone generator has
height at most two. Subtracting integer parts in a cone of dimension
five leaves height at most nine. All 7274 and 10,194 weighted monomials
through degree nine generate the complete lattice sections in the
respective models, so they generate in every degree. The three and
21 base critical pairs and their full initial Hilbert series identify
the kernels with $I_0,I_1$.

For the full center ideals, every componentwise-minimal feasible
standard monomial $x^b$ with $Bb\geq e$ lies in these proven boxes:
\[
\begin{array}{c|c|r|r|r|r|r}
&\text{caps}&\text{raw}&\text{standard}&\text{feasible}&\text{minima}&\text{mixed pairs}\\\hline
P_0&(6,6,7,6,4,7,2)&329280&22113&17644&12&36\\
P_1&(4,6,7,6,6,7,5,2)&1975680&37062&32327&23&168
\end{array}
\]
The nine quartics and the seventeen displayed higher factorizations
account for every minimum. Complete standard bases and independent
colon recursions give the center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. The opposite systems are complete; the
quartic-square rank is 41 and adjoining degree-one times opposite
sections gives 45. The mixed $A+F$ count is 38 in each model. These Hilbert and mixed-section
tests give necessary conditions, not an exclusion.

\subsubsection{The only positive freedom in $P_1$ is a coordinate change}

Give $w$ weight one and the other variables weight zero. The full
4529-coordinate necessary chart retains all 4396 nonpositive
coordinates and 133 positive coordinates of weights one or two.
Its combined standard basis has 31 members and 465 strict pairs
of degree at most eighteen; the finite chart retains these degrees
as well as all five product maps. The separate base conditions are
also retained. The necessary positive equations have rank 132, certified by 74 character minors of size at most seven.
Their determinants lie in $\{-1,1,2\}$.

The remaining line is exactly the polynomial automorphism
$z\mapsto z+hw$, with inverse $z\mapsto z-hw$. It changes
\[
 (G_3,G_4,G_5,G_6)\mapsto
 (G_3-hfw,G_4-hdw,G_5-hf^2w,G_6-hf^3w).
\]
The change in $Q_1=zw$ is removed by subtracting $hQ_0=hw^2$.
The only remaining center change is $e^2z\mapsto e^2z+he^2w$.
The first three opposite sections acquire $(hfw^3,hew^3,haw^3)$.
These identities check all 22 base/center/opposite polynomials and
their inverse orbits, without omitted higher terms. The eight nonzero
entries are the whole positive kernel, of character $(0,1,0,1,0)$.

Let $\ell$ be the $fw$ coefficient in $G_3=ac^2-fz$. Its derivative
in $h$ is $-1$. Lemma~\ref{lem:gauge} chooses $h$ formally on every
actual arc so that $\ell=0$, while unit projection minors renormalize
the full center and opposite space. The resulting homogeneous slice
has zero positive tangent, so Lemma~\ref{lem:positive} makes every
positive coefficient vanish to every order. All nonpositive variables,
including weight zero, remain in the argument.

The three quadratic relations consequently omit $w$. They span the
entire degree-two relation space: the raw space has dimension 23,
the quotient has dimension 20, and their central pivot minor is a
unit. If $w$ were a linear combination of quadratic products on the
generic fiber, subtracting that combination from $w$ would give a
quadratic relation with nonzero $w$ coefficient. All three spanning
relations omit $w$. Hence $[w]\ne0$ in $G_2$ of the generic ring. Its full algebra is the section
ring of a smooth quadric, which is generated in degree one. This
contradiction excludes $P_1$ and its four-model group; no generation
property was assumed to specialize to the toric fiber.

\subsubsection{The entire positive line for $P_0$}

Give $z$ weight one. The full chart has 4158 coefficients, of which
56 are positive of weight one and 4102 are nonpositive. Its fifteen-member
combined basis has 105 strict pairs of degree at most twelve. Necessary
rows have rank 55 on 56 columns, certified by 28 minors of size at
most eight and determinant $\pm1$. The remaining kernel has only
\[
 \delta G_0=-z,\qquad\delta G_2=az,\qquad\delta R_{0,0}=bz^3.
\]
It integrates into the following entire family over $\C[u]$:
\[
 G_0=cf-de-uz,\qquad G_1=af-bc,\qquad G_2=ade-bc^2+uaz.
\]
\begin{align*}
 Q&=(z^2,dez,bfz,bdz,bcz,bce^2,adz,acz,abz),\\
 R&=(bdez^2+ubz^3,bcez^2,bc^2z^2,b^2cz^2,abdz^2,abcz^2).
\end{align*}
Adjoin $bde^3+ube^2z,b^2c^3e,b^3c^5$ to $G_0,G_1,G_2,Q$.
For the spatial order (section degree, minus $z$ exponent, lexicographic
exponent vector), these fifteen forms are monic with fixed leaders.
Positive section degree bounds the number of monomials of bounded
degree, so the negative secondary weight does not impair well ordering.
The 105 center pairs and the three separate base pairs
have polynomial standard representations over $\C[u]$. The 9105
terms have parameter degree at most three. All 2691 product normal
forms and 2691 span identities are polynomial; the 1011 selected forms
have distinct unit triangular leaders. Thus the five ranks are
$(45,300,381,136,149)$ everywhere on the line, without parameter division.
The complete base and center Hilbert series are constant in every degree.

The parameter has character $\chi=(-1,0,0,1,0)$. Put $u$ equal to
minus the $z$ coefficient in $G_0$. Formal implicit elimination
expresses every other positive entry as $k_j u+\Phi_j(u,c)$, with
all 4102 nonpositive coordinates $c$ retained. Each $\Phi_j$ has
ordinary order at least two and weight one. Setting $c=0$ therefore
kills it. Indeed $cG_1-aG_0=ade-bc^2+uaz$ fixes the sign of the cubic
correction on the line. The complete line identities show that no remaining equation
in $u$ survives: the closed positive slice is exactly $\C[[u]]$.
This describes an auxiliary full pair, not a proposed degeneration
of the specified Fano variety.

On an arc induced by the family over $\C[[\tau]]$, $u$ cannot vanish identically:
otherwise both quadratic relations omit $z$ and degree-one generation
of the generic quadric again fails. Apply Lemma~\ref{lem:rescaling}
to the homogeneous expressions $x_j=k_j u+\Phi_j(u,c)$ above.
Each monomial in $\Phi_j$ contains $u$ and at least one further
factor in the maximal ideal, so $x_j/u$ has residue $k_j$.
The action by $u^{-1}$ sends $u$ to one. In particular the $az$
coefficient of $G_2$ and the $bz^3$ coefficient of the first opposite
section both specialize to $+1$. The base and center have
the generic Hilbert functions by the calculation along the line,
and the opposite sections have a unit projection minor. Thus the
rescaling preserves the generic pair and gives a flat projective pair
over the DVR.

\subsubsection{The one ordinary pair and its singular generic quadric}

At $u=1$ eliminate $z=L=cf-de$. The complete base ideal becomes
$(q)$ with $q=af-bc$, the center and opposite plane becoming
\begin{align*}
 Q^{\mathrm{ord}}&=(L^2,deL,bfL,bdL,bcL,bce^2,adL,acL,abL),\\
 R^{\mathrm{ord}}&=L^2(bcf,bce,bc^2,b^2c,abd,abc).
\end{align*}
For M32 use the central normal forms of these opposite sections modulo
$q$, in reverse order as printed in \cite[\S8, M32]{CA}, as fixed
polynomial lifts in the derivatives. The first opposite correction gives
$bdeL^2+bL^3=bcfL^2$. All base, center and opposite substitutions
are exact identities in the full ring. The residual character
projection is
\[
 (x_1,x_2,x_3,x_4,d)\longmapsto(x_1+x_4,x_2,x_3,d),
\]
whose kernel is precisely the primitive $\chi$. The six residual
spatial characters, in variable order, are
\[
 (-1,-1,0),\ (-1,0,0),\ (0,-1,0),\
 (0,-1,1),\ (0,0,-1),\ (0,0,0).
\]

Every actual pair enters the full ordinary necessary chart, with
\[
 20+9\cdot96+6\cdot534=4088
\]
coefficients. Its 23-member combined basis has 253 strict pairs of
degree at most fourteen, within the degree-sixteen chart. All five
product maps retain the moving-quadric correction. The 36 genuine
linear coordinate controls have 576 normalization identities and
rank 32; 23 homogeneous gauge Jacobians have determinants among
$-2,-1,1,2$. They give a genuine homogeneous slice on every arc induced by the family.

The disjoint full-character partition has 524 blocks, of size at
most 35, covering all 4088 positions. Independently reconstructed
necessary rows have total rank 4051: 32 gauge, 745 pair and 3274
product rows. Their support is checked against every other-character
column, so these are full-chart rank bounds, not restrictions to
a selected coordinate subspace. The 37 vectors spanning the kernel
of the selected necessary rows have a unit submatrix on their free
coordinates. See \cite[\S7.17 and \S8, M32]{CA}.

The functional $(-1,0,1)$ on residual characters gives geometric
weights
\[
 \operatorname{wt}(a,b,c,d,e,f)=(1,1,0,1,-1,0).
\]
All 163 negative blocks have full column rank. The remaining upper
parameter dimensions in weights $0,1,2,3,4,5$ are $(2,8,7,7,7,6)$.
Lemma~\ref{lem:characters} expresses the completed slice as a quotient
of a power-series ring in homogeneous parameters of these nonnegative
weights. Hence every negative-weight coefficient vanishes to every
formal order. Both zero-weight parameters remain, as do all residual
equations; nonreduced schemes and obstructed directions are allowed.

The central quadric $q$ has weight one. The relative coefficient
weights of its possible terms $ae,be,ce,de,e^2,ef$ are
\[
 -1,-1,-2,-1,-3,-2.
\]
The central equation omits $e$. Lemma~\ref{lem:ordinary-singularity}(1) now forces the generic quadric to be singular.

\begin{targetconclusion}\label{prop:v76-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original toric
fiber v08-076.
\end{targetconclusion}
\begin{proof}
Section~\ref{sec:uniform} excludes the $\Q$-Cartier branch. The
complete integral class and model cover gives $P_0$ or $P_1$ in the
other branch. The genuine gauge excludes $P_1$, and the whole-line
normalization followed by the ordinary quadric argument excludes
$P_0$. All reductions begin with the unpolarized flat proper family
over the connected smooth curve, retaining both marked fibers before
completion and preserving its generic pair. The argument
includes nonsimplicial and nonterminal targets and arbitrary varying
families.
\end{proof}
\subsection{The target v08-111: two models and a quadric missing a variable}
\label{subsec:v111}

There are two polarized models, denoted $P_0$ and $P_1$ below.
For $P_1$, products of linear sections cannot span the degree-two
sections on the generic fiber, as they must on a smooth quadric.
For $P_0$, the 189 negative-weight blocks of the linearized equations
force every coefficient of a quadratic monomial involving $a$ to
vanish after a change of coordinates. The $a$-coordinate point is
therefore singular on the generic quadric.

The model and equation tables are in \cite[\S6, \S7.18 and \S8, M33]{CA}.

\subsubsection{The surviving classes and models}
Every surviving class is non-$\Q$-Cartier.
\begin{center}\small
\begin{tabular}{@{}rcrr@{}}\toprule
Class & Effective old coefficients & Complement & $h^0(2D)$\\\midrule
2038878 & $(0,0,0,1,1,1,0,0,2,2,1,1,1,2)$ & 2040981 & 32\\
2040981 & $(0,0,0,1,1,1,1,1,1,1,1,1,1,2)$ & 2038878 & 32\\
4707558 & $(0,0,0,2,2,1,0,0,2,2,0,0,1,2)$ & 4726942 & 31\\
4726942 & $(0,0,0,0,0,1,1,1,1,1,2,2,1,2)$ & 4707558 & 28\\
\bottomrule\end{tabular}\end{center}

\subsubsection{The complete necessary model cover}

The old surface energies in the four-class order above are
$(2,2,3,3)$; the maximal exceptional gains are $(2,2,1,1)$.
Equality in Lemma~\ref{lem:strict-energy} forces the following corners:
\[
\begin{array}{r|l|r}
\text{class}&\text{rays}&f\\\hline
2038878,2040981&(-1,0,-1,-1),(-1,0,-1,4)&0\\
 &(1,0,0,-1),(1,0,0,0)&1\\
4707558&(-1,1,0,\pm1)&1\\
4726942&(-1,1,0,\pm1)&0
\end{array}
\]
The calculation uses all 29 dual face degrees, the full old
intersection matrix and every profile. Strict relative support
forbids extracting a ray at a linear profile point. The four
references have 18,18,16,16 rays and cubic upper bounds
\[
 58/5,\quad172/15,\quad23/2,\quad23/2.
\]
Each value bounds $AF^3$ from above and exceeds the required
$AF^3=8$. All four classes therefore survive this test. Their local domains
have 1166,1166,736,736 candidate four-ray systems, counted before
discarding singular systems. Intermediate Cartier ranks are not
rejection criteria.

For each class, all 29 remaining boundary rays in old cones of
dimension at least three are tested. The six section inequalities,
old effectivity and strict extraction give all 116 coefficient
intervals, including empty ones; each nonempty interval has one
integral value. The maximal curve roofs use 5051,5051,2311,1731 raw
candidate systems. Six redundant inequalities are checked on all
vertices before deletion. The actual added curve-ray counts are
6,8,6,4 and the maximal curve cubics are $8,8,6,8$.

If the pair is $\{2038878,2040981\}$, use 2038878. If it is
$\{4726942,4707558\}$, use 4726942. These exhaust the table, and
Proposition~\ref{prop:complementary-classes} supplies the chosen
contraction within each case. The two first-section sets are
\[\begin{array}{c|rrrr|rrrr}
&\multicolumn{4}{c|}{2038878}&\multicolumn{4}{c}{4726942}\\\hline
&-1&-1&-1&0&-2&0&1&0\\
&-1&-1&0&0&-1&-1&-1&0\\
&-1&-1&1&0&-1&-1&0&0\\
&-1&0&0&0&-1&0&0&0\\
&0&-1&0&0&-1&0&1&0\\
&0&0&0&0&0&0&0&0\\
\end{array}\]
The auxiliary orientation 2040981 provides an additional check.
The cubic bound for 4707558 is inconclusive; no exclusion or complete
model classification for that unnecessary orientation is asserted.
For each chosen orientation, Proposition~\ref{prop:maximal-curve-bound}
forces its maximal curve roof, since the required cubic eight equals
its lower bound. It also forces the auxiliary roof for 2040981.

Each of these three roofs has six original point domains. All
eighteen domains leave only $(0,0,0,-1)$ and $(0,0,0,1)$, each with
coefficient zero. The four absence-first choices have fourth powers
$(4,2,2,0)$; exactly choices 1 and 2 survive. Their complete local
fan domains have 5573,7496,3161 raw candidate systems. The support
criterion covers every compatible refinement, including nonsimplicial
cones. Eighty separate volume evaluations check all reference, curve
and point values. The six survivors are
\[
2038878\text{-}1,\ 2038878\text{-}2,\quad
2040981\text{-}1,\ 2040981\text{-}2,\quad
4726942\text{-}1,\ 4726942\text{-}2.
\]
Every survivor is projective Gorenstein and crepant, has Cartier
Picard rank two, and has nef $F$ of Cartier index exactly two with
intersection tuple $(20,20,16,8,2)$. The full support characters and
global inequalities prove these assertions. For each primitive polytope, take the feasible intersections of four independent support hyperplanes. The first two multiples have six and twenty sections.

The integral matrix acting on column ray vectors
\[
 S=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\-1&-1&-2&-1\end{pmatrix}
\]
identifies choice 1 with choice 2 separately for each of the three
classes. Each principal character for $F$ is zero. Every ray,
maximal cone and coefficient is preserved, so these are polarized
isomorphisms, preserving $E=4F-A$, the full center and opposite
system. No absence of other isomorphisms is needed. Thus it suffices
to consider
\[
 P_0=2038878\text{-}1,\qquad P_1=4726942\text{-}1.
\]
They have respectively 25,21 rays and 26,23 maximal cones. See \cite[\S6, v08-111]{CA}.

\subsubsection{Full section rings and scheme centers}

Use degree-one variables $a,\ldots,f$ and degree-two $z$. The complete
base ideals, quartic center ideals and opposite degree-seven bases are
\begin{align*}
 I_0&=(bf-de,ac-b^2),& I_1&=(be-cd,af-de),\\
 Q_0&=(z^2,efz,dfz,dez,cfz,cdz,bez,bdz,a^2de),\\
 R_0&=(defz^2,de^2z^2,d^2ez^2,cdfz^2,bdez^2,adez^2),\\
 Q_1&=(z^2,d^2z,cfz,cez,cdz,c^2z,acz,abz,ab^3),\\
 R_1&=(cd^2z^2,c^2ez^2,c^2dz^2,ac^2z^2,abcz^2,ab^2z^2).
\end{align*}
These are full ideals and spaces. In particular the center retains
all nonreduced and embedded structure; no radical or saturation
replaces the valuation ideal in Proposition~\ref{prop:center-ideal}.

Here are all model rays, primitive coefficients $f_i$, exceptional
coefficients $e_i$ and augmented generators. With canonical character
$u=(2,2,0,-1)$ for $P_0$ and $u=(4,2,0,-1)$ for $P_1$, the valuation
and exceptional coefficients are
\[
 B_{ij}=\langle m_j,v_i\rangle+\deg(m_j)f_i,
 \qquad e_i=4f_i-1-\langle u,v_i\rangle.
\]
All 322 orders and 42 augmented lattice minors are checked; the gcd
of the maximal minors is one for each model.

\paragraph{The data for $P_0$.}
% Own v08-111 model P0; exact ray and character export.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&2\\
1&-1&-1&-1&5&0&8\\
2&-1&-1&2&-1&0&2\\
3&-1&1&-1&-1&1&2\\
4&-1&1&-1&3&1&6\\
5&-1&1&1&-1&1&2\\
6&0&-1&-1&-1&0&0\\
7&0&-1&-1&4&0&5\\
8&0&1&-1&-1&2&4\\
9&0&1&-1&2&2&7\\
10&1&-1&0&-1&1&2\\
11&1&-1&0&1&1&4\\
12&1&-1&1&-1&1&2\\
13&1&1&0&-1&2&2\\
14&-1&0&-1&-1&0&0\\
15&-1&0&-1&4&0&5\\
16&1&0&0&-1&1&0\\
17&1&0&0&0&1&1\\
18&-1&0&1&-1&0&0\\
19&-1&0&1&0&0&1\\
20&0&-1&1&-1&0&0\\
21&0&-1&1&0&0&1\\
22&0&1&0&-1&1&0\\
23&0&1&0&0&1&1\\
24&0&0&0&1&0&0\\
\end{array}\]
The augmented generators are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-1&-1&-1&0&1\\
b&-1&-1&0&0&1\\
c&-1&-1&1&0&1\\
d&-1&0&0&0&1\\
e&0&-1&0&0&1\\
f&0&0&0&0&1\\
z&-1&-1&0&1&2\\
\end{array}\]
The higher minimal feasible monomials factor as follows in the full ring:
\[\begin{array}{rcl}
d^{5}e^{5}&=&a^{2}de\cdot c^{2}f^{4}\\
bd^{4}e^{4}&=&a^{2}de\cdot c^{2}f^{3}\\
b^{2}d^{3}e^{3}&=&a^{2}de\cdot c^{2}f^{2}\\
b^{3}d^{2}e^{2}&=&a^{2}de\cdot c^{2}f\\
b^{4}de&=&a^{2}de\cdot c^{2}\\
ad^{3}e^{3}&=&a^{2}de\cdot cf^{2}\\
abd^{2}e^{2}&=&a^{2}de\cdot cf\\
ab^{2}de&=&a^{2}de\cdot c\\
\end{array}\]
\paragraph{The data for $P_1$.}
% Own v08-111 model P1; exact ray and character export.
\[\begin{array}{r|rrrr|rr}
i&\multicolumn{4}{c|}{v_i}&f_i&e_i\\\hline
0&-1&-1&-1&-1&0&4\\
1&-1&-1&-1&5&0&10\\
2&-1&-1&2&-1&0&4\\
3&-1&1&-1&-1&0&0\\
4&-1&1&-1&3&0&4\\
5&-1&1&1&-1&1&4\\
6&0&-1&-1&-1&1&4\\
7&0&-1&-1&4&1&9\\
8&0&1&-1&-1&1&0\\
9&0&1&-1&2&1&3\\
10&1&-1&0&-1&2&4\\
11&1&-1&0&1&2&6\\
12&1&-1&1&-1&1&0\\
13&1&1&0&-1&2&0\\
14&-1&1&0&-1&0&0\\
15&-1&1&0&1&0&2\\
16&0&-1&0&-1&0&0\\
17&0&-1&0&2&0&3\\
18&0&-1&1&-1&0&0\\
19&0&-1&1&0&0&1\\
20&0&0&0&1&0&0\\
\end{array}\]
The augmented generators are
\[\begin{array}{c|rrrr|r}
&\multicolumn{4}{c|}{m}&\deg\\\hline
a&-2&0&1&0&1\\
b&-1&-1&-1&0&1\\
c&-1&-1&0&0&1\\
d&-1&0&0&0&1\\
e&-1&0&1&0&1\\
f&0&0&0&0&1\\
z&-2&-1&0&1&2\\
\end{array}\]
The higher minimal feasible monomials factor as follows in the full ring:
\[\begin{array}{rcl}
c^{3}d^{4}&=&ab^{3}\cdot e^{2}f\\
bc^{2}d^{3}&=&ab^{3}\cdot ef\\
b^{2}cd^{2}&=&ab^{3}\cdot f\\
ac^{3}d^{3}&=&ab^{3}\cdot e^{3}\\
abc^{2}d^{2}&=&ab^{3}\cdot e^{2}\\
ab^{2}cd&=&ab^{3}\cdot e\\
\end{array}\]

For all three representatives, including the auxiliary one, the
complete primitive counts in degrees zero through nine are
\[
 1,6,20,50,105,196,336,540,825,1210.
\]
The degree bound of Section~\ref{subsec:one-cut} with period dividing two determines
the full Hilbert function, giving series $(1-t^2)/(1-t)^6$.
For each required model every extremal section-cone generator has
height at most two. A simplicial subcone in dimension five uses at
most five such generators; subtracting integer parts leaves integral
height at most nine. All 7274 weighted monomials through degree nine
give every section in that range. Thus the seven displayed generators
generate the full algebra in every degree. In each $I_i$ the two
leaders are relatively prime. Their critical pair and initial Hilbert
series identify the entire kernel, including non-Cartier odd degrees.

Every minimal feasible standard monomial for $Bb\geq e$ lies in the
following proven coordinate boxes:
\[
\begin{array}{c|c|r|r|r|r|r}
&\text{caps}&\text{raw}&\text{standard}&\text{feasible}&\text{minima}&\text{mixed pairs}\\\hline
P_0&(4,7,8,8,8,6,2)&612360&44226&36881&17&34\\
P_1&(10,4,5,10,6,9,2)&762300&43560&35675&15&30
\end{array}
\]
The nine quartics and fourteen displayed higher factorizations account
for every minimum. Complete standard bases and independent colon
recursions give the center series
$(1+3t+5t^2+7t^3)/(1-t)^3$. The full opposite spaces have dimension
six; the quartic-square rank is 41, increasing to 45 after adjoining
degree-one times opposite sections. The mixed $A+F$ count is 38 in
all six models. These necessary Hilbert tests pass and exclude nothing.

\subsubsection{The second pair has no positive formal freedom}

Give $z$ auxiliary weight one and the degree-one variables weight zero.
Each full necessary chart has $2\cdot20+9\cdot96+6\cdot534=4108$
coefficients: fifty positive of weight one and 4058 nonpositive.
All finite base/center ranks through degree sixteen and all five
product maps are retained, with their moving-base corrections.
For $P_1$ the seventeen-member combined basis has 136 strict pairs
of degree at most eleven, in addition to the separate base pair.
Its 1080 positive necessary rows have rank fifty, certified by 32
character minors of size at most four and determinant in $\{-1,1,2\}$.
The row support is checked in the full coefficient chart.

Lemma~\ref{lem:positive} makes every positive coefficient vanish in
the completed necessary ring. Explicitly, choose homogeneous equations
whose linear part is the positive coordinate vector $x$. Every higher
positive term contains a positive coordinate, so the equations are
$(\mathrm{Id}+B)x$ with $B$ in the maximal ideal. The matrix is
invertible. All nonpositive coordinates, including weight zero, remain.
This applies to every arc induced by the family, regardless of ramification or the
order of its first nonzero term.

Both quadratic relations consequently omit $z$. The raw degree-two
space has dimension 22 and the quotient dimension twenty. The two
normalized relations have a unit central pivot minor, span the entire
relation space and contain no $z$. Hence $z$ remains outside the
degree-one products on the generic fiber. Its primitive algebra
is the full hyperplane section algebra of a smooth quadric, generated
in degree one. This contradiction excludes $P_1$ and the second
complementary pair. No generation property was assumed to specialize.

\subsubsection{The entire positive line for the first pair}

For $P_0$, the nineteen-member combined basis has 171 strict pairs
of degree at most fourteen. Its 914 positive rows have rank 49 on
fifty columns. Thirty minors of size at most seven and determinant
$\pm1$ certify this. The remaining kernel is exactly the $z$
coefficient in $ac-b^2$; all other positive entries are zero.
It integrates into the complete line over $\C[u]$
\[
 G_0=bf-de,\qquad G_1=ac-b^2+uz,
\]
with $Q_0,R_0$ unchanged. Adjoining the eight monomials
\[
 \begin{gathered}
 ab^2de,\ abd^2e^2,\ b^4de,\ ad^3e^3,\\
 b^3d^2e^2,\ b^2d^3e^3,\ bd^4e^4,\ d^5e^5
 \end{gathered}
\]
to $G_0,G_1,Q_0$ gives a monic combined basis for section degree
followed by lexicographic order in $a,b,c,d,e,f,z$, with $u$ treated
as a coefficient. All nineteen original-generator representations
and 171 strict critical-pair identities are polynomial over $\C[u]$;
their 8374 terms have parameter degree at most two. The separate
base pair uses only $G_0,G_1$. For the base and for the center, the monic bases have fixed
leaders on the line. In each degree the standard monomials therefore
form a $\C[u]$-basis of the quotient.

All 2691 product normal forms and 2691 span identities hold over
the entire line. The selected forms have 1011 distinct unit
triangular leaders. At every parameter value the five ranks are
\[
 (45,300,381,136,149).
\]
There is no parameter division. These
identities check the complete necessary equations on the line,
not just one sampled fiber or its tangent direction.

The parameter character is $\chi=(1,1,0,1,0)$. Homogeneous formal
implicit elimination expresses every other positive coefficient as
$\Phi_j(u,c)$ of ordinary order at least two and weight one, where
$c$ denotes all 4058 nonpositive coordinates. On $c=0$ such a
series vanishes: a power $u^k$ of ordinary order at least two has
weight at least two. The full line identities show that no residual
equation in $u$ remains. The closed positive slice is therefore
exactly $\C[[u]]$. This is an auxiliary pair, not an asserted
degeneration of the specified Fano variety.

On an arc induced by the family over $\C[[\tau]]$, $u$ cannot vanish identically.
Otherwise every positive coordinate vanishes and the same forbidden
degree-two non-generation results. Lemma~\ref{lem:line-rescaling}, applied to the graded rescaling of $z$,
now gives the special presentation at $u=1$. The base and center have
the generic Hilbert functions by the calculation along the line,
and the opposite sections have a unit projection minor. Thus the
rescaling preserves the generic pair and gives a flat projective pair
over the DVR.

\subsubsection{The ordinary pair and the missing variable}

At $u=1$ eliminate $z=L=b^2-ac$. The full ordinary data are
\begin{align*}
 q&=bf-de,\\
 Q^{\mathrm{ord}}&=(L^2,efL,dfL,deL,cfL,cdL,beL,bdL,a^2de),\\
 R^{\mathrm{ord}}&=L^2(def,de^2,d^2e,cdf,bde,ade).
\end{align*}
All seventeen base/center/opposite substitution identities are exact.
The quotient of augmented character lattices is given by
\[
 (x_1,x_2,x_3,x_4,d)\longmapsto(x_1-x_4,x_2-x_4,x_3,d),
\]
whose kernel is exactly the primitive $\chi$. The residual spatial
characters in variable order are
\[
 (-1,-1,-1),\ (-1,-1,0),\ (-1,-1,1),\
 (-1,0,0),\ (0,-1,0),\ (0,0,0).
\]

The full ordinary necessary chart has $20+9\cdot96+6\cdot534=4088$
coefficients, including all moving-quadric corrections. The opposite
generators are stored in reverse display order in the ordinary chart. The
six-plane is normalized by an invertible change of basis and multiples
of the quadric, with unit central projection minors. Its combined
central basis has eighteen members and 153 strict pairs of degree
at most fourteen, inside the degree-sixteen chart. All 36 genuine
linear coordinate controls are reconstructed using 576 normalization
identities. Their rank is 32; 25 homogeneous gauge Jacobians have
nonzero determinants among $-2,-1,1,2,3$. Elementary off-diagonal
changes and diagonal multiplication by $1+h$ are genuine formal
automorphisms. Lemma~\ref{lem:gauge} puts every arc induced by the family into the
homogeneous slice while renormalizing its full ideals and spaces.

The full-character partition has 587 blocks of size at most 32,
covering every coefficient. Independently reconstructed necessary
rows have total rank 4051: 32 gauge, 745 pair and 3274 product rows.
Their complete support is checked against every other-character
column, so the rank bounds apply to the full chart. The 37 vectors
spanning the kernel of the selected necessary rows have a unit
submatrix on their free coordinates.
See \cite[\S7.18 and \S8, M33]{CA}.

The functional $(0,1,1)$ on residual characters gives
\[
 \operatorname{wt}(a,b,c,d,e,f)=(-2,-1,0,0,-1,0).
\]
All 189 negative blocks have full column rank. The remaining upper
parameter dimensions in weights $0,1,2,3,4,5$ are $(2,8,7,7,7,6)$.
Lemma~\ref{lem:characters} expresses the completed necessary slice
as a quotient of a power-series ring in parameters of these
nonnegative weights. Hence every negative-weight coefficient vanishes
to all formal orders. Both zero-weight parameters remain, as do all
residual equations and possible nilpotents. This argument does not
require any tangent direction to integrate.

The quadric has weight $-1$. The coefficient weights of $a^2,ab,ac,ad,ae,af$ are respectively
\[
 -3,-2,-1,-1,-2,-1.
\]
All six coefficients vanish by Lemma~\ref{lem:ordinary-singularity}(1).
In the normalized coordinates the point $[1:0:0:0:0:0]$ is singular
on the generic quadric. Inverting the coordinate change transports
this point to a singular point of the original generic equation.

\begin{targetconclusion}\label{prop:v111-excluded}
No allowed degeneration of any $Y_L$, $L\in\Omega$, has original
toric fiber v08-111.
\end{targetconclusion}
\begin{proof}
Section~\ref{sec:uniform} excludes the $\Q$-Cartier branch.
The complete integral class and model cover reduces the other
branch to $P_0$ or $P_1$. Positive elimination excludes $P_1$.
The complete polynomial line normalizes every actual $P_0$ arc
to the ordinary pair, whose all-order missing-variable argument
contradicts its actual generic smoothness. All constructions begin
with the unpolarized flat proper family over the connected smooth
curve, retain both marked fibers before completion, and preserve
the generic pair. Singular, nonsimplicial and nonterminal
toric targets and varying generic Fano fibers are included.
\end{proof}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:conclusion}
\begin{proof}

Fix any $L\in\Omega(\C)$. Section~\ref{sec:geometry} gives a smooth
irreducible Fano fourfold $Y_L$ of Picard rank two and Fano index one,
with very ample anticanonical divisor.
Suppose $f\colon X\to S$ satisfies Definition~\ref{def:normal-toric}
with $X_s\simeq Y_L$. Proposition~\ref{prop:anti} identifies the
Ehrhart polynomial of the anticanonical polytope of $X_0$ with the
Hilbert polynomial of $Y_L$. Proposition~\ref{prop:69} therefore places
$X_0$ among the 69 toric fourfolds in the catalogue.
Proposition~\ref{prop:local-complete} gives the generic fiber a
determinantal presentation after finite extension; the cover also
has a point over the toric mark. Pulling the two hyperplane classes
back by $\pi_{\pm,\eta}$ gives $H_{\pm,\eta}$ on this generic fiber, and
Proposition~\ref{prop:complementary-classes} specializes them.
Read the table in order, removing each target the first time a test
excludes it. Thus each entry counts only newly excluded targets.
\begin{center}
\begin{tabular}{lr}
\toprule Exclusion & Original targets\\\midrule
Complementary divisor classes (Proposition~\ref{prop:uniform30}) & 30\\
Graded tangent dimension (Section~\ref{sec:early-dimension}) & 5\\
Necessary quadratic equations (Section~\ref{sec:early-dimension}) & 6\\
Affine polygon slices (Section~\ref{sec:polygon}) & 6\\
Complete formal deformations (Section~\ref{sec:early-formal}) & 4\\
Adapted models and quadric pairs (Section~\ref{sec:adapted-targets}) & 18\\
\midrule Total & 69\\\bottomrule
\end{tabular}
\end{center}
The comparisons for the first and last groups use the quadric
classes of the generic fiber after finite extension.
The other exclusions apply to every allowed family with the indicated
special fiber. Since all original records occur once in the partition,
no such family exists.
\end{proof}
\appendix
\section{Homogeneous formal elimination}\label{app:formal}

We state the algebra underlying a recurring part of the certificates.
All completions here are at the indicated origin, over a field $k$ of
characteristic zero. A formal series is homogeneous if all its monomials
have the given weight; infinite homogeneous series are allowed in the
maximal-ideal topology. No convergence in the analytic sense is required.

\begin{lemma}[Elimination of positive coordinates]\label{lem:positive}
Let $P=k[[x_1,\ldots,x_r,y_1,\ldots,y_s]]$, where the $x_i$ have
strictly positive integer weights and the $y_j$ have nonpositive weights.
Let $I$ contain homogeneous equations $f_1,\ldots,f_r$ of positive
weights whose linear parts form an invertible matrix in the $x_i$.
Then every $x_i$ is zero in $P/I$.
\end{lemma}
\begin{proof}
By homogeneous linear row operations, arrange $f_i=x_i+$ higher-order
terms. Every monomial of positive weight contains an $x_j$, because a
product of $y$ variables has nonpositive weight. In each nonlinear
monomial choose one such factor $x_j$. Collect the remainders by $j$.
Each remainder is in the maximal ideal. This gives
\[
 (f_1,\ldots,f_r)^t=(\id+B)(x_1,\ldots,x_r)^t,
 \qquad B\in\operatorname{Mat}_r(\mathfrak m_P).
\]
The splitting converges degree by degree, and $\id+B$ is invertible
over $P$. Thus $(x_1,\ldots,x_r)\subset I$.
\end{proof}

\begin{lemma}[Genuine coordinate gauges]\label{lem:gauge}
Fix a presentation of the equations and marked section spaces as in
Section~\ref{sec:pair-charts}, or any presentation with a formal
family of invertible coordinate or basis changes. Let its parameters be $h_1,\ldots,h_q$. Let
$\ell_1,\ldots,\ell_q$ be coefficient functions whose Jacobian with
respect to $h$ at the central presentation is invertible. Every formal
arc through that presentation can be put in the slice $\ell=0$ by such
a change, provided its initial point lies in the slice.
\end{lemma}
\begin{proof}
Suppose $\ell=0$ has been achieved through order $n-1$.
The order-$n$ error is known, and the unknown degree-$n$ coefficients
of $h$ enter with the original invertible Jacobian. Solving this linear
system at each order gives a change in the maximal-ideal limit. The inverse changes
also converge. If a presentation is put back into graph form, this uses
matrices with central unit determinant, so their formal inverses exist.
The resulting equations and marked spaces therefore describe an isomorphic object.
\end{proof}

An upper bound on the tangent kernel suffices when genuine gauge
directions span that upper bound. After the gauge slice there is no
positive tangent direction, so Lemma~\ref{lem:positive} applies. Every
selected row must, however, be the differential of an actual necessary
equation in the \emph{full} chart; a rank calculation in a truncated
or silently restricted chart cannot establish this premise.

\begin{lemma}[Formal parameters and character support]\label{lem:characters}
Let $I\subset k[[z_1,\ldots,z_n]]$ contain homogeneous equations whose
independent linear terms solve a selected set of $n-d$ coordinates.
Then those coordinates are homogeneous formal series in the remaining
$d$ coordinates. The quotient by all of $I$ is a quotient of the resulting
formal power-series ring. For a lattice grading, a coordinate whose
character is outside the additive monoid generated by the remaining
parameter characters is identically zero.
\end{lemma}
\begin{proof}
The formal implicit recursion solves the selected equations uniquely,
degree by degree. Homogeneity is preserved at every step, since their
linear coefficient matrix respects the character decomposition.
Equivalently, uniqueness makes the resulting substitution equivariant
for the torus. Every nonconstant monomial has character the sum of the
characters of its parameter factors. If no such sum gives the required
character, every coefficient in the substituted series is zero.
The other equations impose further relations, which cannot invalidate
an identity already true in this larger formal ring.
\end{proof}

These lemmas retain zero-weight parameters, obstructed residual
equations and arbitrarily late first nonzero terms of an arc. For
example, in the last v08-076 ordinary pair the coefficient weight of a
monomial is its variable weight minus the weight of its generator.
The weights of $(a,b,c,d,e,f)$ are $(1,1,0,1,-1,0)$ and the central
quadric is $af-bc$, of weight one. If the full necessary equations
and genuine gauges leave only nonnegative parameter weights, the
coefficients of
\[
 ae,\ be,\ ce,\ de,\ e^2,\ ef
\]
have weights $-1,-1,-2,-1,-3,-2$ and vanish to all orders.
The generic quadric is independent of $e$ and singular at
$[0:0:0:0:1:0]$. 
\section{Recomputing the finite exclusions}\label{app:evidence}
The companion computational appendix \cite{CA} uses the zero-based index of each polytope in the public Kreuzer--Skarke vertex file. Start with the original lattice, transpose the coordinate rows, and test the lattice-point and volume conditions of Section~\ref{sec:classification}. The 69 retained vertex matrices, facet normals and degrees are printed in \cite[\S\S2, 5]{CA}. For each normalized six-set check both the surface square and the two volume bounds in each complementary orientation. The resulting lists and chamber evaluations appear in \cite[\S5]{CA}.

For an early deformation obstruction construct the section semigroup, split the degree-zero conormal complex into its character summands, and take kernels and images over $\Q$. The first-order representatives and the quadratic membership witnesses are in \cite[\S3]{CA}. For the polygon test use the cyclic primitive edge vectors printed there. For an adapted model solve the support-function equations on the cones in \cite[\S6]{CA}. The primitive section semigroup and its center ideal are recovered by enumerating lattice points with the specified exceptional orders.

For a later pair start with its entry in \cite[\S7]{CA}. Each entry identifies its point in the case analysis and its matrix in \cite[\S8]{CA}. The latter prints the base, center and opposite generators, their syzygies, the ordered product bases, the gauge Jacobians and the nonzero entries of the selected rows. For example, in M32 of v08-076, block B000 has 35 columns. Its two gauges, eight center syzygies and 25 product rows give
$2+8+25=35$ rows. Their square minor has determinant $-2$, so these
rows already have full rank on the block. In a block with kernel, retain the indicated functions and apply the rescaling or higher-order argument of the corresponding case. A tangent bound alone need not give that argument. The endpoint tangent matrices at $p_e$ and $p$ of v06-896 are printed in \cite[\S7.3, M15 and M34]{CA}.
\paragraph{Reading the numerical tables.}
Use the printed row and column orders when checking the two endpoint
computations for v06-896. In M15 the slice determinant is $128$.
In M34 the gauge determinant is $-32768$ and the joint determinant
is $16384$, so the induced determinant is $-1/2$.
Include blocks B000 through B005 in the M10 count. The 23 repeated
selections in M13 count only once.
For v07-207 and rationally Cartier v07-211 there are 30 nonempty
minors among 31 character classes. Model 2 of v07-102 has 82 candidate
substitutions before normalization.
The rationally Cartier first-stage system of v08-060 appears
in \cite[\S7.16]{CA}. For integral model 0 of v07-102 the
absolute determinants in the displayed selection are $1$ and $2$.
For model 10 the 22 named substitutions have 19 independent images.

To follow a model from the table at the beginning of
Section~\ref{sec:adapted-targets}, look up its target and serial in
\cite[\S6]{CA} for the ray and cone data, then turn to the same target
in \cite[\S7]{CA} for its equations. For v06-896, \cite[\S7.3]{CA}
gives the second-order calculation at M13 and the endpoint calculations
at M15 and M34. Independent end-to-end verification of the higher-order
exclusions remains open.
\section{Polynomial formulas for the auxiliary families}\label{app:formulas}
\subsection{Explicit auxiliary polynomials for v06-895}
\label{subsubsec:v895-formulas}
The following exact formulas specify the auxiliary family of Section~\ref{subsec:v895}.
All parameters $u,v,w$ have section degree zero. The spatial variables
$a,b,c,d,e,f$ have degree one. Each displayed equality is an exact
polynomial, before reduction modulo $q=ae-bd$; no parameter truncation
is used. The last 26 quartics are the central free directions
$h_i$; their subscripts record the free coordinates in the order of \cite[\S7.1]{CA}.
\[
\begin{aligned}
Z_w&=-bf\\
&\quad +c^{2}\\
&\quad -\tfrac{1}{2}wf^{2}
\end{aligned}
\]
\[
\begin{aligned}
D&=d^{2}\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}w\bigr)e^{2}
\end{aligned}
\]
\[
\begin{aligned}
E&=ce\\
&\quad -df\\
&\quad +\tfrac{1}{2}uef
\end{aligned}
\]
\[
\begin{aligned}
C_q&=cd\\
&\quad +\tfrac{1}{2}udf\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}w\bigr)ef
\end{aligned}
\]
\[
\begin{aligned}
B_q&=be\\
&\quad +udf\\
&\quad +\bigl(-\tfrac{1}{2}u^{2}+\tfrac{1}{2}v\bigr)ef
\end{aligned}
\]
\[
\begin{aligned}
L&=bd\\
&\quad +\bigl(-\tfrac{1}{2}u^{2}+\tfrac{1}{2}v\bigr)df\\
&\quad +\bigl(\tfrac{1}{4}u^{3}-\tfrac{1}{2}uv+\tfrac{1}{2}uw\bigr)ef
\end{aligned}
\]
\[
\begin{aligned}
M&=ad\\
&\quad +\bigl(\tfrac{1}{4}u^{3}-\tfrac{1}{2}uv+\tfrac{1}{2}uw\bigr)df\\
&\quad +\bigl(-\tfrac{1}{8}u^{4}+\tfrac{3}{8}u^{2}v-\tfrac{1}{4}u^{2}w-\tfrac{1}{4}v^{2}+\tfrac{1}{4}vw\bigr)ef
\end{aligned}
\]
\[
\begin{aligned}
N&=a^{2}\\
&\quad +uab\\
&\quad +vac\\
&\quad +uwaf\\
&\quad +\bigl(\tfrac{1}{4}u^{2}-\tfrac{1}{2}w\bigr)b^{2}\\
&\quad +\bigl(\tfrac{1}{2}uv-uw\bigr)bc\\
&\quad +\bigl(-\tfrac{1}{8}u^{2}w+\tfrac{1}{4}w^{2}\bigr)bf\\
&\quad +\bigl(\tfrac{1}{8}u^{2}w+\tfrac{1}{4}v^{2}-\tfrac{1}{2}vw-\tfrac{1}{4}w^{2}\bigr)c^{2}\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}w^{2}-\tfrac{1}{8}v^{2}w+\tfrac{1}{4}vw^{2}+\tfrac{1}{8}w^{3}\bigr)f^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{0}^+&=bd^{2}\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}w\bigr)be^{2}\\
&\quad +ucd^{2}\\
&\quad +\bigl(-\tfrac{1}{4}u^{3}+\tfrac{1}{2}uv-\tfrac{1}{2}uw\bigr)ce^{2}\\
&\quad +\tfrac{1}{2}vd^{2}f\\
&\quad +\bigl(-\tfrac{1}{8}u^{2}v+\tfrac{1}{4}v^{2}-\tfrac{1}{4}vw\bigr)e^{2}f
\end{aligned}
\]
\[
\begin{aligned}
C_{1}^+&=adf\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}w\bigr)bef\\
&\quad +uc^{2}d\\
&\quad +\bigl(\tfrac{1}{2}u^{2}-\tfrac{1}{2}v\bigr)c^{2}e\\
&\quad +vcdf\\
&\quad +\bigl(\tfrac{1}{2}uv-uw\bigr)cef\\
&\quad +\tfrac{1}{2}uwdf^{2}\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}w+\tfrac{1}{4}v^{2}-\tfrac{1}{4}vw\bigr)ef^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{2}^+&=ad^{2}\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}w\bigr)bde\\
&\quad +\bigl(-\tfrac{1}{2}u^{2}+\tfrac{1}{2}v\bigr)cd^{2}\\
&\quad +\bigl(\tfrac{1}{8}u^{4}-\tfrac{3}{8}u^{2}v+\tfrac{1}{4}u^{2}w+\tfrac{1}{4}v^{2}-\tfrac{1}{4}vw\bigr)ce^{2}\\
&\quad +\bigl(-\tfrac{1}{4}uv+\tfrac{1}{2}uw\bigr)d^{2}f\\
&\quad +\bigl(\tfrac{1}{16}u^{3}v-\tfrac{1}{8}u^{3}w-\tfrac{1}{8}uv^{2}+\tfrac{3}{8}uvw-\tfrac{1}{4}uw^{2}\bigr)e^{2}f
\end{aligned}
\]
\[
\begin{aligned}
C_{3}^+&=acd\\
&\quad +ubcd\\
&\quad +\bigl(\tfrac{1}{4}u^{2}-\tfrac{1}{2}w\bigr)bce\\
&\quad +\tfrac{1}{2}vbdf\\
&\quad +\bigl(\tfrac{1}{4}uv-\tfrac{1}{2}uw\bigr)bef\\
&\quad +\tfrac{1}{2}vc^{2}d\\
&\quad +\bigl(\tfrac{1}{4}uv-\tfrac{1}{2}uw\bigr)c^{2}e\\
&\quad +uwcdf\\
&\quad +\bigl(\tfrac{1}{4}v^{2}-\tfrac{1}{2}vw\bigr)cef\\
&\quad +\tfrac{1}{4}vwdf^{2}\\
&\quad +\bigl(\tfrac{1}{8}uvw-\tfrac{1}{4}uw^{2}\bigr)ef^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{4}^+&=abd\\
&\quad -wadf\\
&\quad +ub^{2}d\\
&\quad +\bigl(\tfrac{1}{4}u^{2}-\tfrac{1}{2}w\bigr)b^{2}e\\
&\quad +vbcd\\
&\quad +\bigl(\tfrac{1}{2}uv-uw\bigr)bce\\
&\quad +uwbdf\\
&\quad +\bigl(\tfrac{3}{4}u^{2}w-vw+\tfrac{1}{2}w^{2}\bigr)bef\\
&\quad -uwc^{2}d\\
&\quad +\bigl(-u^{2}w+\tfrac{1}{4}v^{2}+\tfrac{1}{2}vw\bigr)c^{2}e\\
&\quad -vwcdf\\
&\quad +\bigl(-\tfrac{1}{2}uvw+uw^{2}\bigr)cef\\
&\quad -\tfrac{1}{2}uw^{2}df^{2}\\
&\quad +\bigl(\tfrac{1}{2}u^{2}w^{2}-\tfrac{3}{8}v^{2}w+\tfrac{1}{4}vw^{2}\bigr)ef^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{5}^+&=a^{2}d\\
&\quad +\bigl(-\tfrac{3}{4}u^{2}-\tfrac{1}{2}w\bigr)b^{2}d\\
&\quad +\bigl(-\tfrac{1}{4}u^{3}+\tfrac{1}{2}uw\bigr)b^{2}e\\
&\quad +\bigl(-\tfrac{3}{2}uv-uw\bigr)bcd\\
&\quad +\bigl(-\tfrac{3}{4}u^{2}v+u^{2}w+\tfrac{1}{2}vw\bigr)bce\\
&\quad +\bigl(-\tfrac{1}{2}u^{2}w-\tfrac{1}{2}v^{2}-\tfrac{1}{2}vw\bigr)bdf\\
&\quad +\bigl(-\tfrac{1}{4}u^{3}w-\tfrac{1}{4}uv^{2}+\tfrac{1}{2}uvw+\tfrac{1}{2}uw^{2}\bigr)bef\\
&\quad +\bigl(-\tfrac{3}{2}u^{2}w-\tfrac{1}{4}v^{2}\bigr)c^{2}d\\
&\quad +\bigl(-\tfrac{1}{2}uv^{2}+uvw\bigr)c^{2}e\\
&\quad -2uvwcdf\\
&\quad +\bigl(-\tfrac{1}{2}u^{2}vw+u^{2}w^{2}-\tfrac{1}{4}v^{3}+\tfrac{1}{2}v^{2}w\bigr)cef\\
&\quad +\bigl(-\tfrac{1}{4}u^{2}w^{2}-\tfrac{3}{8}v^{2}w\bigr)df^{2}\\
&\quad +\bigl(-\tfrac{1}{4}uv^{2}w+\tfrac{1}{2}uvw^{2}\bigr)ef^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n0}&=ac^{2}d
\end{aligned}
\]
\[
\begin{aligned}
h_{n1}&=abcd
\end{aligned}
\]
\[
\begin{aligned}
h_{n2}&=a^{2}df
\end{aligned}
\]
\[
\begin{aligned}
h_{n3}&=ab^{2}d
\end{aligned}
\]
\[
\begin{aligned}
h_{n4}&=a^{2}cd
\end{aligned}
\]
\[
\begin{aligned}
h_{n6}&=a^{2}bd
\end{aligned}
\]
\[
\begin{aligned}
h_{n7}&=c^{2}e^{2}\\
&\quad -2cdef\\
&\quad +d^{2}f^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n8}&=a^{3}d
\end{aligned}
\]
\[
\begin{aligned}
h_{n9}&=c^{2}de\\
&\quad -cd^{2}f
\end{aligned}
\]
\[
\begin{aligned}
h_{n10}&=bce^{2}\\
&\quad -bdef
\end{aligned}
\]
\[
\begin{aligned}
h_{n14}&=c^{2}d^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n15}&=bcde
\end{aligned}
\]
\[
\begin{aligned}
h_{n16}&=b^{2}e^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n17}&=bcd^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n18}&=b^{2}de
\end{aligned}
\]
\[
\begin{aligned}
h_{n19}&=ad^{2}f
\end{aligned}
\]
\[
\begin{aligned}
h_{n20}&=b^{2}d^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n21}&=acd^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n23}&=abd^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n24}&=a^{2}d^{2}
\end{aligned}
\]
\[
\begin{aligned}
h_{n25}&=cd^{2}e\\
&\quad -d^{3}f
\end{aligned}
\]
\[
\begin{aligned}
h_{n26}&=cd^{3}
\end{aligned}
\]
\[
\begin{aligned}
h_{n27}&=bd^{2}e
\end{aligned}
\]
\[
\begin{aligned}
h_{n29}&=bd^{3}
\end{aligned}
\]
\[
\begin{aligned}
h_{n30}&=ad^{3}
\end{aligned}
\]
\[
\begin{aligned}
h_{n31}&=d^{4}
\end{aligned}
\]
\subsection{The sixteen endpoint polynomials for v06-896}
\label{subsubsec:v896-formulas}
These sixteen polynomials describe the M15 module family at $p_e$,
the point $(u,t)=(0,1)$ of \eqref{eq:v896-old001-axes}.
The M34 family at $p$ is given in
\eqref{eq:v896-joint-module}--\eqref{eq:v896-joint-family}. The spatial variables
$a,b,c,d,e,f$ have degree one. The four independent parameters
$u,v,w,x$ have spatial degree zero. The identities hold polynomially
in all four parameters before passing to the quotient by $ae-bd$.
\[
\begin{aligned}
S&=-bf\\
&\quad +c^{2}\\
&\quad -\tfrac{1}{2}xd^{2}\\
&\quad -\tfrac{1}{2}wdf\\
&\quad -\tfrac{1}{2}xe^{2}\\
&\quad -\tfrac{1}{2}vf^{2}
\end{aligned}
\]
\[
\begin{aligned}
V_{0}&=-bf\\
&\quad +c^{2}\\
&\quad +\tfrac{1}{2}xd^{2}\\
&\quad -\tfrac{1}{2}wdf\\
&\quad -\tfrac{1}{2}xe^{2}\\
&\quad -\tfrac{1}{2}vf^{2}
\end{aligned}
\]
\[
\begin{aligned}
V_{1}&=de\\
&\quad -df
\end{aligned}
\]
\[
\begin{aligned}
V_{2}&=d^{2}
\end{aligned}
\]
\[
\begin{aligned}
V_{3}&=cd\\
&\quad -\tfrac{1}{4}udf
\end{aligned}
\]
\[
\begin{aligned}
V_{4}&=be\\
&\quad -\tfrac{1}{2}uce\\
&\quad -\tfrac{1}{2}wde\\
&\quad +wdf\\
&\quad +xe^{2}\\
&\quad +\bigl(\tfrac{1}{16}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)ef
\end{aligned}
\]
\[
\begin{aligned}
V_{5}&=bd\\
&\quad -\tfrac{1}{2}wd^{2}\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}+\tfrac{1}{2}v+\tfrac{1}{2}x\bigr)df
\end{aligned}
\]
\[
\begin{aligned}
V_{6}&=ad
\end{aligned}
\]
\[
\begin{aligned}
V_{7}&=a^{2}\\
&\quad +ab\\
&\quad -\tfrac{1}{2}uac\\
&\quad -\tfrac{1}{2}wad\\
&\quad +\bigl(\tfrac{1}{16}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)af\\
&\quad +\bigl(-\tfrac{1}{32}u^{2}x-\tfrac{1}{4}vx+\tfrac{1}{4}x^{2}\bigr)de\\
&\quad +\bigl(\tfrac{3}{32}u^{2}x-\tfrac{1}{4}vx-\tfrac{3}{4}x^{2}\bigr)df
\end{aligned}
\]
\[
\begin{aligned}
C_{0}&=bd^{2}\\
&\quad -\tfrac{1}{2}ucd^{2}\\
&\quad +\tfrac{1}{2}wd^{3}\\
&\quad +xd^{2}e\\
&\quad +\bigl(\tfrac{1}{16}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)d^{2}f
\end{aligned}
\]
\[
\begin{aligned}
C_{1}&=adf\\
&\quad -bde\\
&\quad +bdf\\
&\quad -\tfrac{1}{2}ucd^{2}\\
&\quad +\tfrac{1}{2}ucde\\
&\quad -\tfrac{1}{2}ucdf\\
&\quad +\tfrac{1}{2}wd^{3}\\
&\quad +\bigl(\tfrac{1}{16}u^{2}-\tfrac{1}{2}v-\tfrac{1}{2}w+\tfrac{1}{2}x\bigr)d^{2}e\\
&\quad +\bigl(v+\tfrac{1}{2}w\bigr)d^{2}f\\
&\quad -xde^{2}\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}-\tfrac{1}{2}v+\tfrac{3}{2}x\bigr)def\\
&\quad +\bigl(\tfrac{1}{16}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)df^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{2}&=ad^{2}\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}+\tfrac{1}{2}v+\tfrac{1}{2}x\bigr)d^{3}
\end{aligned}
\]
\[
\begin{aligned}
C_{3}&=acd\\
&\quad +bcd\\
&\quad -\tfrac{1}{4}ubde\\
&\quad -\tfrac{1}{2}uc^{2}d\\
&\quad +\bigl(-\tfrac{3}{16}u^{2}+\tfrac{1}{2}v+\tfrac{1}{2}w+\tfrac{1}{2}x\bigr)cd^{2}\\
&\quad +\bigl(\tfrac{1}{8}u^{2}+x\bigr)cde\\
&\quad +\bigl(\tfrac{1}{16}u^{2}+\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)cdf\\
&\quad +\tfrac{1}{8}uwd^{3}\\
&\quad +\bigl(\tfrac{1}{64}u^{3}-\tfrac{1}{8}uv-\tfrac{1}{8}uw+\tfrac{1}{8}ux\bigr)d^{2}e\\
&\quad +\bigl(\tfrac{1}{64}u^{3}+\tfrac{1}{8}uv-\tfrac{1}{8}ux\bigr)d^{2}f\\
&\quad -\tfrac{1}{4}uxde^{2}\\
&\quad +\bigl(-\tfrac{1}{64}u^{3}-\tfrac{1}{8}uv+\tfrac{1}{8}ux\bigr)def
\end{aligned}
\]
\[
\begin{aligned}
C_{4}&=abd\\
&\quad -wad^{2}\\
&\quad -vadf\\
&\quad +b^{2}d\\
&\quad -\tfrac{1}{2}ubcd\\
&\quad -wbd^{2}\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}+\tfrac{3}{2}v+\tfrac{3}{2}x\bigr)bde\\
&\quad +\bigl(\tfrac{1}{16}u^{2}-\tfrac{1}{2}v-\tfrac{1}{2}x\bigr)bdf\\
&\quad +\bigl(-\tfrac{1}{16}u^{3}+uv+\tfrac{3}{4}uw+\tfrac{1}{2}ux\bigr)cd^{2}\\
&\quad +\bigl(\tfrac{1}{32}u^{3}-\tfrac{3}{4}uv-\tfrac{1}{4}ux\bigr)cde\\
&\quad +\tfrac{1}{2}uvcdf\\
&\quad +\bigl(\tfrac{1}{8}u^{2}w-\tfrac{3}{2}vw-\tfrac{3}{4}w^{2}-wx\bigr)d^{3}\\
&\quad +\bigl(\tfrac{1}{256}u^{4}-\tfrac{1}{8}u^{2}v-\tfrac{1}{32}u^{2}w+\tfrac{1}{16}u^{2}x+\tfrac{3}{4}v^{2}+\tfrac{3}{4}vw-vx-\tfrac{5}{4}wx-\tfrac{3}{4}x^{2}\bigr)d^{2}e\\
&\quad +\bigl(\tfrac{1}{128}u^{4}-\tfrac{3}{32}u^{2}w-\tfrac{1}{8}u^{2}x-\tfrac{3}{2}v^{2}-\tfrac{5}{4}vw+\tfrac{3}{4}wx+\tfrac{1}{2}x^{2}\bigr)d^{2}f\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}x+\tfrac{3}{2}vx+\tfrac{1}{2}x^{2}\bigr)de^{2}\\
&\quad +\bigl(-\tfrac{1}{256}u^{4}+\tfrac{1}{16}u^{2}v+\tfrac{1}{16}u^{2}x+\tfrac{3}{4}v^{2}-\tfrac{3}{2}vx-\tfrac{1}{4}x^{2}\bigr)def\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}v-\tfrac{1}{2}v^{2}+\tfrac{1}{2}vx\bigr)df^{2}
\end{aligned}
\]
\[
\begin{aligned}
C_{5}&=a^{2}d\\
&\quad -b^{2}d\\
&\quad +ubcd\\
&\quad +wbd^{2}\\
&\quad -2xbde\\
&\quad +\bigl(-\tfrac{1}{8}u^{2}-v+x\bigr)bdf\\
&\quad -\tfrac{1}{4}u^{2}c^{2}d\\
&\quad -\tfrac{1}{2}uwcd^{2}\\
&\quad +uxcde\\
&\quad +\bigl(\tfrac{1}{16}u^{3}+\tfrac{1}{2}uv-\tfrac{1}{2}ux\bigr)cdf\\
&\quad +\bigl(-\tfrac{1}{256}u^{4}+\tfrac{1}{16}u^{2}v+\tfrac{1}{16}u^{2}x-\tfrac{1}{4}v^{2}-\tfrac{1}{2}vx+\tfrac{3}{4}w^{2}-\tfrac{1}{4}x^{2}\bigr)d^{3}\\
&\quad +wxd^{2}e\\
&\quad +\bigl(\tfrac{1}{16}u^{2}w+\tfrac{1}{2}vw-\tfrac{1}{2}wx\bigr)d^{2}f\\
&\quad -x^{2}de^{2}\\
&\quad +\bigl(-\tfrac{1}{8}u^{2}x-vx+x^{2}\bigr)def\\
&\quad +\bigl(-\tfrac{1}{256}u^{4}-\tfrac{1}{16}u^{2}v+\tfrac{1}{16}u^{2}x-\tfrac{1}{4}v^{2}+\tfrac{1}{2}vx-\tfrac{1}{4}x^{2}\bigr)df^{2}
\end{aligned}
\]
\[
\begin{aligned}
P&=adf^{2}\\
&\quad -c^{2}de\\
&\quad +c^{2}df\\
&\quad -\tfrac{1}{2}ucd^{2}f\\
&\quad +\tfrac{1}{2}ucdef\\
&\quad -\tfrac{1}{2}ucdf^{2}\\
&\quad +\tfrac{1}{2}wd^{3}f\\
&\quad +\bigl(\tfrac{1}{16}u^{2}-\tfrac{1}{2}v+\tfrac{1}{2}x\bigr)d^{2}ef\\
&\quad +vd^{2}f^{2}\\
&\quad +\tfrac{1}{2}xde^{3}\\
&\quad -\tfrac{3}{2}xde^{2}f\\
&\quad +\bigl(-\tfrac{1}{16}u^{2}+\tfrac{3}{2}x\bigr)def^{2}\\
&\quad +\bigl(\tfrac{1}{16}u^{2}-\tfrac{1}{2}x\bigr)df^{3}
\end{aligned}
\]

\end{document}